\documentclass{article}
\usepackage[margin=1in]{geometry}    

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[cal=euler]{mathalpha}
\usepackage{cochineal}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{microtype}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\setlist{itemsep=1pt, topsep=3pt, parsep=0pt}
\allowdisplaybreaks[2]
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{5pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{5pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{3pt plus 2pt minus 2pt}%
}
\usepackage{hyperref}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{oiBlue}{HTML}{0072B2}
\definecolor{oiVermilion}{HTML}{D55E00}
\definecolor{oiGrey}{HTML}{999999}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!70!black,
  citecolor=red!70!black,
  urlcolor=blue!70!black,
  pdftitle={Information geometry of graph path measures},
  pdfsubject={Path-space variational principles on graphs}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{algorithm_env}[theorem]{Algorithm}

\DeclareMathOperator{\KL}{D}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator*{\argmin}{argmin}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\cP}{\mathcal{P}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\ent}{\mathrm{H}}
\newcommand{\sprod}[2]{\langle #1,#2\rangle}

\title{Information geometry of graph path measures}

\author{Akshay Balsubramani \\ {\small \texttt{akshay@vac.bio}}}
\date{}

\newcommand{\akshay}[1]{}
\newcommand{\vac}[1]{}

\providecommand{\cH}{\mathcal{H}}

\providecommand{\cW}{\mathcal{W}} \providecommand{\cX}{\mathcal{X}}

\providecommand{\Z}{\mathbb{Z}}

\providecommand{\KL}{\mathrm{KL}}

\makeatletter
\@ifundefined{argmax}{}{}
\@ifundefined{argmin}{\DeclareMathOperator*{\argmin}{arg\,min}}{}
\@ifundefined{diam}{}{}
\@ifundefined{rank}{}{}
\@ifundefined{supp}{}{}
\@ifundefined{tr}{}{}
\@ifundefined{claim}{}{}
\@ifundefined{problem}{}{}
\@ifundefined{question}{}{}
\@ifundefined{fact}{}{}
\makeatother

\makeatletter
\def\bvapx@title{}
\AtBeginDocument{\providecommand{\phantomsection}{}}
\let\bvapx@maketitle\maketitle
\def\maketitle{\global\let\bvapx@title\@title\bvapx@maketitle}
\newcommand{\appendixtitle}{%
  \clearpage
  \suppressfloats[t]%
  \phantomsection
  \begin{center}
    {\LARGE\bfseries Appendices\ifx\bvapx@title\@empty\else\space to ``\bvapx@title''\fi\par}%
  \end{center}
  \vspace{1.5\baselineskip}%
}
\makeatother

\newcounter{pnote}
\newcommand{\pnote}[1]{\par\medskip\noindent\refstepcounter{pnote}\label{#1}\textbf{\thepnote.}\ }
\makeatletter
\newcommand{\appendixletterskipI}{\renewcommand{\thesection}{\ifnum\value{section}>8 \@Alph{\numexpr\value{section}+1\relax}\else\@Alph{\value{section}}\fi}}
\makeatother

\providecommand{\akshay}[1]{}\renewcommand{\akshay}[1]{}\providecommand{\vac}[1]{}\renewcommand{\vac}[1]{}
\begin{document}
\maketitle

\begin{abstract}
Three tasks on a network are known to be cases or limits of one problem about random walks: moving goods at low cost, ranking the nodes by how often a maximally random walk visits them, and finding cheap routes of a fixed length.
The problem fixes the start and end distributions of a walk.
Among all such walks, it asks for the one closest to a reference walk, which can favor cheap edges.
As the resulting walk goes on, its position tells less and less about the start and more and more about the end.
Both changes split exactly among the edges of the network.
We also compute how strongly the answer of the standard solver can react to a small change in the start distribution.
For several independent walks, we compute how fast the chance that all take the same path falls with the length of the path.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Four standard computations on a graph come from one convex problem over its paths.
The maximal-entropy random walk ranks the vertices by its stationary law, a centrality from network physics \cite{burda2009localization,sinatra2011,delvenne2011centralityc}.
The Schr\"odinger bridge, which began as Schr\"odinger's 1931 thought experiment and developed in stochastic control \cite{leonard2014survey,chen2016relationb,chen2016modeling}, couples two laws on the vertices through the graph's paths.
Entropically regularized optimal transport adds a cost to that coupling and is solved by Sinkhorn iterations \cite{cuturi2013sinkhornb}.
Its zero-temperature limit routes along the minimum-cost paths of a fixed length.
All four optimize one trade, an expected log-weight on paths against relative entropy to a reference walk, at different settings of an inverse temperature~$\beta$ that scales the edge costs and of two endpoint factors that fix the marginals, the laws of a path's source and destination (Section~\ref{sec:tools}).
Figure~\ref{fig:four-algorithms_capstone} draws them on one graph, with the route over shorter paths than the bridge's, and the transport plan from a static variant whose cost depends only on a path's ends.
The first three are identified as one problem on a graph, read along one inverse-temperature axis, in the work on robust transport over networks \cite{chen2017robust,chen2018efficient}.
With the natural random walk as reference and paths of every length, the same problem is the randomized-shortest-path and randomized optimal-transport model \cite{kivimaki2014randomized,guex2019randomized}.
Its link to optimal transport off the graph is surveyed in \cite{leonard2014survey}.

Each computation returns a law on paths: the one closest in relative entropy to a reference walk whose weights can already favor cheap edges, among those with the given marginals, or a limit of such laws.
The closest law is the Schr\"odinger bridge; at $\beta>0$ it is also the plan of entropic transport, which moves goods from sources to destinations at low cost.
The limit that gives the route is in the work on robust transport (Section~\ref{sec:tools}).
The chain rule gives accounts, exact splits into non-negative parts: step by step for the law's relative entropy to this reference and edge by edge for the information that the walk loses about its source, gains about its destination and has about its temperature.
Every term comes from forward and backward passes of the kind that solves the bridge, so each account can be checked by computing its two sides separately.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.86\linewidth]{figures/four-algorithms_capstone.pdf}
\caption{\textbf{Three settings of one problem on one graph give a centrality, a bridge and a route; a static variant gives a transport plan.} Zachary's karate club ($n=34$), with each edge's recorded interaction strength as its length, so a dark edge is expensive to cross; $\mathcal D$ is the shortest-path distance in these lengths. Panels (b) and (c) use the horizon $T=5$ and the $T$-step walk counts as reference. (a)~$\beta=0$: the maximal-entropy walk's stationary law $\pi_{\mathrm{MERW}}\propto\psi^2$ (node size and color), a centrality peaking at the two faction leaders; $\psi$ is the Perron vector of the adjacency matrix. (b)~Each endpoint marginal uniform on its faction, no cost: the Schr\"odinger bridge from the faction of member~$0$ (blue) to the faction of member~$33$ (orange). Arcs join paired members, with width set by the coupling mass, for every pair with at least a tenth of the largest mass. (c)~$\beta=1$ with endpoint-pair cost $\mathcal D$: the entropic transport plan of the static variant for the same marginals on the same arc scale, concentrated on the pairs that light edges make cheap (mean transport cost $5.98$ versus the bridge's $6.54$). The variant charges each $T$-step walk the distance $\mathcal D$ between its ends in place of the sum of its edge lengths, and the plan differs from the problem's coupling at $\beta=1$. (d)~$\beta\to\infty$ at $T=2$, the hop length of the cheapest route: that route under $\mathcal D$ between the leaders (green).}
\label{fig:four-algorithms_capstone}
\end{figure}

Every computation but the zero-temperature route has exact companions, quantities that a user reads off a leading (Perron) eigenvector the computation produces, off one singular value decomposition of the solved coupling as a dense matrix, or off further Perron solves.
The accounts and the companions answer how two walks with one stationary law differ along their paths, which part of the path cost moves the bridge when its temperature changes, and which change of the marginals moves its endpoint factors most.
Table~\ref{tab:summary} lists the accounts and the companions beside the four computations.

\begin{itemize}
  \item \textbf{Information along a walk} (Section~\ref{sec:information_ledger}).
  At every step the relative entropy of the computed law to its cost-weighted reference splits into a part already past, a part shown by the current vertex and a part still to come, with non-negative transfers between them (Theorem~\ref{thm:ledger}).
  Two walks on a ring can diverge by a fixed amount per step while their vertex laws agree at every time, so no snapshot shows the divergence.
  Information about the source falls and information about the destination rises by amounts contributed by single edges (Proposition~\ref{prop:endpoint_maps}). The bridge's sensitivity to its temperature is a sum of local Fisher information, set by the part of the path cost that the endpoint factors cannot absorb (Proposition~\ref{prop:temperature_fisher}).
  On the karate-club bridge of Figure~\ref{fig:four-algorithms_capstone}(b), a snapshot midway shows little of the divergence (Figure~\ref{fig:information_ledger}(a)). Along that bridge the walk forgets most of its source at its first step (Figure~\ref{fig:information_ledger}(b)).
  \item \textbf{Rate and sensitivity of the solver} (Section~\ref{sec:certificates}).
  Suppose that neither marginal is a point mass and that the solved coupling has a connected support (its pairs of positive mass form a connected bipartite graph). Then one singular value decomposition of the coupling gives the Sinkhorn iteration's asymptotic per-cycle rate and the first-order sensitivity of the potentials, the logarithms of the endpoint factors found by the iteration, to the marginals (Proposition~\ref{prop:sharp_stability} and Theorem~\ref{thm:sparse_support}).
  From a generic start the rate is $\cos^2\theta_{\mathrm F}$, the coupling's chi-squared contraction coefficient (Proposition~\ref{prop:sdpi}), with $\theta_{\mathrm F}$ the Friedrichs angle between the two marginal constraints.
  The potential of the source factor responds most to a change of the source marginal along the second singular direction, with the exact one-sided stability norm $1/\sin^2\theta_{\mathrm F}$.
  The implemented iteration attains the rate and the norm on six instances from five graph families, while the classical worst-case Birkhoff--Hopf envelope inflates the iteration count by factors from $3.8$ to $32$ (Figure~\ref{fig:eval-sinkhorn-rate}).
  \item \textbf{Diagnostics of two walks} (Section~\ref{sec:diagnostics}).
  The simple random walk and the maximal-entropy walk separate in their stationary laws, whose Bhattacharyya affinity is the overlap of two Perron vectors (Proposition~\ref{prop:merw_srw_affinity}), in their entropy rates, whose gap is a relative entropy per step, and in the spread of their path probabilities.
  That spread shows in the pressure, which at integer order~$q$ is the growth rate of the probability that $q$ independent copies of a walk follow one path.
  The spread is zero for the maximal-entropy walk, whose pressure is affine in $q$ on every graph (Corollary~\ref{cor:merw_coalescent_exact}).
  The simple walk's positive-order width, the range of its pressure's slope from $q=0$, where every path counts once, to the most probable paths as $q\to\infty$, is the maximal-entropy mean log-degree minus its least mean over an edge's ends.
  The degree sequence fixes neither term, as two witness graphs show (Proposition~\ref{prop:width_corrected}, Figure~\ref{fig:width_slopes}).
  The width divides among the vertices as Fisher information integrated over the order (Proposition~\ref{prop:width_fisher}).
  \item \textbf{Several walkers} (Section~\ref{sec:several}).
  The coalescent pressure of $N$ walkers is the growth rate of a weighted probability that all follow one path, the plain probability for independent walkers when every weight is one.
  It equals the log spectral radius of the entrywise product of their kernels, each raised to its weight, when that product is irreducible and the walkers can all start at one state (Proposition~\ref{prop:pressure}).
  For non-negative weights that sum to one the negative logarithm of that probability, the coalescent free energy, grows at minus that rate through a ledger of non-negative per-step increments (Theorem~\ref{thm:predictive}, Figure~\ref{fig:coalescent-ledger}).
  When the walkers share a strongly connected support and can all start at one state, minus the smallest pressure over such weights is the error exponent for excluding one walker from an observed path (Proposition~\ref{prop:exclusion}).
\end{itemize}

The new results are the stability norms, the affinity, the positive-order width formula with its witnesses and its growth when the degree laws of a sequence of graphs converge, together with their means, to a power law, and the pressure of several heterogeneous walkers with any non-negative weights.
The rate identity is classical \cite{knight2008sinkhorn,peyr2019computationalc}.
For one walk, or two whose weights sum to one, the pressure is a known multiple of a R\'enyi entropy or divergence rate \cite{rached2001renyi}.
The affine pressure of the maximal-entropy walk follows from Parry's cylinder law \cite{parry1964intrinsicb}.
The limits of the slope of the pressure as the order tends to $\pm\infty$ follow from Friedland's limit theorem for the Perron roots of entrywise powers of a non-negative matrix \cite{friedland1986limit}.
The accounts of Section~\ref{sec:information_ledger} apply the chain rule of relative entropy, of mutual information and of Fisher information to the computed laws.

\paragraph{Related work.}
Diffusion Schr\"odinger bridges learn the bridge as a generative model \cite{bortoli2021diffusiond,shi2024diffusionb,liu2023i2sb,gushchin2024building,gushchin2024lightschrodinger,choi2024euot}, including on discrete and graph spaces \cite{kim2024discrete}.
Flow matching, with its optimal-transport and discrete variants, is a related transport-based generator \cite{lipman2023flow,tong2024improving,campbell2024generative,gat2024discrete}.
Sinkhorn convergence, the dependence of entropic transport on its regularization, and statistical optimal transport are studied in \cite{ghosal2025convergence,nutz2022entropicb,nutz2023stability,pooladian2024entropic,conforti2021formula,chewi2024statistical,rigollet2025sample,eckstein2022quantitative}.
The maximal-entropy walk sits within the theory of random walks on networks \cite{masuda2017random} and appears in physics, machine learning and graph methods \cite{faber2024stationary,li2011linkprediction,deleu2024discreteb,bengio2023gflownet}.
On a directed acyclic graph the relative-entropy projection of the uniform path law onto a terminal constraint gives the forward policy of a maximum-entropy generative flow network (Note~\ref{note:gflownet}).
A directed-hypergraph maximal-entropy walk has its kernel inferred by the same relative-entropy projection and solved by Sinkhorn--Schr\"odinger iteration \cite{dong2026maximumentropy}.
The pressure of a Markov chain is the log Perron root of a tilted transition matrix, the scaled cumulant generating function of an additive functional \cite[Appendix~E]{chetrite2015nonequilibriumb}.
The Gibbs variational formula (Theorem~\ref{thm:gibbs_var}) is taken in the form of the pathwise framework of \cite{balsubramani2026trajectories}.
The variational selection of the Gibbs law is the minimum-cross-entropy principle, whose axiomatic characterization is classical \cite{johnson1979axiomatic}.
Notes~\ref{note:wl} and~\ref{note:pool} connect the problem to graph neural networks and to opinion pooling.

\section{One problem, four computations}
\label{sec:tools}

Let $G=(V,E)$ be a finite, irreducible and aperiodic graph with $n$ vertices, adjacency matrix $A$ and edge cost $c$.
Fix an inverse temperature $\beta\ge0$, a horizon $T$ and two endpoint marginals $\mu_0$ and $\mu_T$ on $V$.
The four computations are cases of the Donsker--Varadhan variational formula \cite{dembo1998b,csisz1975idivergenceb} (Theorem~\ref{thm:gibbs_var}): for a finite positive measure $\mu$ on a finite space, a positive factor $F$ and probability laws $Q\ll\mu$,
\begin{equation}\label{eq:gibbs_body}
  \log\int F\,d\mu=\sup_{Q}\bigl\{\E_Q[\log F]-\KL(Q\|\mu)\bigr\}
\end{equation}
and the supremum is attained only by the Gibbs law $dQ^\star/d\mu=F/\!\int F\,d\mu$.
On path space, $\mu$ is a reference walk and $F$ a product of edge weights and endpoint factors.
The Doob transform of the weight matrix $W_\beta=A\odot e^{-\beta c}$ by its Perron root $\rho(\beta)$ and right Perron vector $\psi_\beta$
\[
  P_\beta(x,y)=\frac{W_\beta(x,y)}{\rho(\beta)}\,\frac{\psi_\beta(y)}{\psi_\beta(x)}
\]
is the free-energy walk, the walk that maximizes its entropy rate less $\beta$ times its expected edge cost (Theorem~\ref{thm:free_energy_var}).\footnote{The maximal-entropy walk is the Parry measure of the graph \cite{parry1964intrinsicb}, introduced on networks in \cite{burda2009localization}. The stationary law of the free-energy walk generalizes the Free Energy Rank of \cite{delvenne2011centralityc}, defined on the complete directed graph with self-loops and two energy levels.}
The reference walk $R_\beta$ is the path law of $P_\beta$ with an initial law of full support.
The problem is to find the path law closest in relative entropy to $R_\beta$ among those with endpoint marginals $(\mu_0,\mu_T)$.

\begin{proposition}[Three constructions, one optimizer]
\label{prop:headline}
Let $G$ be a finite irreducible aperiodic graph with adjacency matrix $A$ and edge cost $c$, fix an inverse temperature $\beta\ge 0$ and a horizon $T$, and let $R_\beta$ be the path law of the free-energy walk of the edge weights $A(x,y)e^{-\beta c(x,y)}$, with an initial law of full support.
Assume every state of $\mathrm{supp}(\mu_0)$ reaches every state of $\mathrm{supp}(\mu_T)$ in $T$ steps.
Among the path laws whose endpoint marginals are $(\mu_0,\mu_T)$, the one closest in relative entropy to $R_\beta$ is unique and factorizes at the boundary,
\[
  P^\star(x_0,\ldots,x_T) \;\propto\; f(x_0)\,g(x_T)\,R_\beta(x_0,\ldots,x_T)
\]
Its three named specializations are the settings of $(\beta,\mu_0,\mu_T)$: the maximal-entropy walk at $\beta=0$ with stationary marginals, the Schr\"odinger bridge at any $\beta$ with prescribed marginals, and entropically regularized transport at any $\beta>0$ read as a regularization strength $\beta^{-1}$.
\end{proposition}

\noindent This is Theorem~\ref{thm:master} with its feasibility hypothesis stated in words.
The identification is in \cite[Proposition~4.2]{chen2017robust} for the maximal-entropy walk and in \cite[Problems~2--3]{chen2018efficient} for the cost-weighted bridge.
The first specialization needs no reachability hypothesis, since the stationary walk has the prescribed marginals itself.
Each specialization is an equality.
The spectral and coalescent companions of Sections~\ref{sec:certificates} to~\ref{sec:several} are identities too (Table~\ref{tab:summary}).
All proofs are in Appendix~\ref{app:proofs}.

\paragraph{Centrality.}
At $\beta=0$ with stationary marginals the optimizer is the maximal-entropy random walk (MERW),
\begin{equation}\label{eq:merw_kernel_body}
  P_{\mathrm{MERW}}(x,y)=\frac{A(x,y)}{\lambda_1}\,\frac{\psi(y)}{\psi(x)}
\end{equation}
with $\lambda_1$ the Perron root of $A$ and $\psi$ its right Perron vector.
It is the unique walk of maximal entropy rate, which is $\log\lambda_1$.
Its stationary law is $u\psi$ for the left Perron vector $u$, so $\pi_{\mathrm{MERW}}\propto\psi^2$ on an undirected graph, a discrete form of Born's rule (Proposition~\ref{prop:merw_gibbs}).
One sparse Perron solve of $A$ computes the walk.\footnote{On a directed graph $\pi_{\mathrm{MERW}}=u\psi$ also needs the left vector, by Arnoldi or power steps in place of Lanczos.}
The $\psi^2$ profile is repelled from the ends of a path graph (Appendix~\ref{app:worked_path}).
On the karate club it peaks at the two faction leaders (Figure~\ref{fig:four-algorithms_capstone}(a)).

\paragraph{Coupling.}
With prescribed marginals the optimizer is the Schr\"odinger bridge (Figure~\ref{fig:four-algorithms_capstone}(b)).
Its factors solve $\mu_0=f\odot\mathsf K_Tg$ and $\mu_T=g\odot\mathsf K_T^\top f$, where $\mathsf K_T$ is the $T$-step kernel and the initial law of the reference is absorbed into $f$ (Theorem~\ref{thm:dyn_SB} and Corollary~\ref{cor:schrodinger_system}).
The Sinkhorn iteration alternates
\begin{equation}\label{eq:sinkhorn_cycle}
  f^{(k+1)}=\mu_0\oslash\mathsf K_Tg^{(k)},
  \qquad
  g^{(k+1)}=\mu_T\oslash\mathsf K_T^{\top}f^{(k+1)}
\end{equation}
with $\oslash$ the entrywise quotient (Algorithm~\ref{alg:sinkhorn}).
A cycle applies the one-step kernel and its transpose $T$ times each, so it costs $O(T|E|)$ on a graph.

\paragraph{Transport.}
At finite $\beta>0$ the same optimizer minimizes $\E_P[C_T]-\beta^{-1}\ent(P)$ over the path laws with the prescribed marginals, where $C_T$ is the total path cost: it is entropically regularized optimal transport at regularization strength $\beta^{-1}$ (Proposition~\ref{prop:cost_entropy}).
The relative entropy to the reference started at its stationary law splits exactly into the expected cost, the path entropy, $T\log\rho$ and two Perron boundary terms \eqref{eq:cost_entropy}.
The transport panel, Figure~\ref{fig:four-algorithms_capstone}(c), uses a static variant, which weights the $T$-step walk count of each endpoint pair $(x,y)$ by $e^{-\beta\mathcal D(x,y)}$ with $\mathcal D$ the weighted shortest-path distance.

\paragraph{Routing.}
As $\beta\to\infty$ the law of paths between two fixed endpoints concentrates on the least-cost paths of length~$T$, uniformly over ties (Proposition~\ref{prop:zero_temp} and Figure~\ref{fig:four-algorithms_capstone}(d)).
At finite $\beta$ each costlier path keeps a conditional probability below $e^{-\beta\vartheta}$, with $\vartheta$ the smallest excess of a costlier path's cost over the minimum, so $\beta$ sets how sharply the plan commits.
The conditional law has the Boltzmann form of the randomized-shortest-path law \cite{kivimaki2014randomized}.
Both temperature limits of the cost-weighted bridge are in \cite[Theorem~4]{chen2018efficient}.
Because the first three are one optimizer, several results transfer among them (Note~\ref{note:transfer}).

\section{Information along a walk}
\label{sec:information_ledger}

One relative entropy compares each computed path law with its reference, but it does not say where along the walk the two laws differ.
The chain rule splits it exactly at every step into amounts computed by one forward and one backward pass.
Let $Q$ be a Markov path law on $V^{T+1}$ with initial law $\mu_0$ and kernels $L_t$, and let $R$ be a Markov reference with initial law $\nu_0$ and kernels $K_t$, with $\KL(Q\|R)<\infty$.
The case in view is the bridge $P^\star$ of Proposition~\ref{prop:headline} against its reference $R_\beta$, with $L_t$ the bridge kernel \eqref{eq:bridge_kernel}.
Write $\mu_t$ and $\nu_t$ for the two marginals at time $t$, and $J_t(x,y)=\mu_t(x)L_t(x,y)$ for the law of the step $(X_t,X_{t+1})$ under $Q$.

\paragraph{Past, present and future.}
At each time the divergence splits into a part shown by the current vertex, a part shown only by the past, and a part to be shown only by the future.

\begin{theorem}[Three-part ledger]
\label{thm:ledger}
For every $t\in\{0,\ldots,T\}$,
\begin{equation}\label{eq:ledger}
  \KL(Q\|R)=\mathrm{Past}_t+\mathrm{Now}_t+\mathrm{Next}_t
\end{equation}
where $\mathrm{Now}_t=\KL(\mu_t\|\nu_t)$, $\mathrm{Past}_t=\E_Q\,\KL\bigl(Q(X_{0:t-1}\in\cdot\mid X_t)\,\big\|\,R(X_{0:t-1}\in\cdot\mid X_t)\bigr)$ with $\mathrm{Past}_0=0$, and $\mathrm{Next}_t=\E_Q\,\KL\bigl(Q(X_{t+1:T}\in\cdot\mid X_t)\,\big\|\,R(X_{t+1:T}\in\cdot\mid X_t)\bigr)$ with $\mathrm{Next}_T=0$.
For $t<T$ let $\delta_t=\sum_x\mu_t(x)\,\KL\bigl(L_t(x,\cdot)\,\|\,K_t(x,\cdot)\bigr)$ and $\overleftarrow{\delta}_t=\sum_y\mu_{t+1}(y)\,\KL\bigl(\overleftarrow{L}_t(y,\cdot)\,\|\,\overleftarrow{K}_t(y,\cdot)\bigr)$, with the reversed kernels $\overleftarrow{L}_t(y,x)=J_t(x,y)/\mu_{t+1}(y)$ and $\overleftarrow{K}_t(y,x)=\nu_t(x)K_t(x,y)/\nu_{t+1}(y)$.
Then
\begin{equation}\label{eq:transfer}
  \mathrm{Past}_{t+1}=\mathrm{Past}_t+\overleftarrow{\delta}_t,
  \qquad
  \mathrm{Next}_{t+1}=\mathrm{Next}_t-\delta_t,
  \qquad
  \mathrm{Now}_{t+1}=\mathrm{Now}_t+\delta_t-\overleftarrow{\delta}_t
\end{equation}
\end{theorem}

\noindent The past part only grows and the future part only shrinks, by the non-negative step divergences $\overleftarrow{\delta}_t$ and $\delta_t$.
The part that the current vertex shows moves either way. It can stay at zero while the path laws part by a fixed amount per step.
Two walks on a ring, both started uniform, that step clockwise and counterclockwise with swapped probabilities $p$ and $q$ have the same marginals at every time, so $\mathrm{Now}_t=0$, while $\mathrm{Past}_t$ grows and $\mathrm{Next}_t$ falls by $(p-q)\log(p/q)$ per step (Appendix~\ref{app:worked_ring}).
A snapshot of either walk then shows none of the divergence between the path laws.
For the bridge the future part has a backward recursion in the bridge kernel: $\mathrm{Next}_t=\sum_x\mu_t(x)\,\mathcal I_t(x)$, where
\begin{equation}\label{eq:info_to_go}
  \mathcal I_t(x)=\KL\bigl(L_t(x,\cdot)\,\|\,K_t(x,\cdot)\bigr)+\sum_yL_t(x,y)\,\mathcal I_{t+1}(y),
  \qquad \mathcal I_T=0
\end{equation}
is the divergence still to come from the vertex $x$ at time $t$.
The past part has the mirror recursion in the reversed kernels.
Both passes cost $O(T|E|)$, the cost of one Sinkhorn cycle.

\paragraph{Source and destination.}
Labels on the endpoints give a second pair of accounts.
Let $U_0$ be a label of the source, a function of $X_0$ such as its community, and $U_T$ a label of the destination, a function of $X_T$.
Under $Q$, write $a_t^x$ and $b_t^x$ for the laws of $U_0$ and of $U_T$ given $X_t=x$.

\begin{proposition}[Source loss and destination gain, edge by edge]
\label{prop:endpoint_maps}
For $t<T$,
\begin{align}
  I(U_0;X_t)-I(U_0;X_{t+1})&=\sum_{x,y}J_t(x,y)\,\KL\bigl(a_t^x\,\|\,a_{t+1}^y\bigr)\label{eq:source_loss}\\
  I(X_{t+1};U_T)-I(X_t;U_T)&=\sum_{x,y}J_t(x,y)\,\KL\bigl(b_{t+1}^y\,\|\,b_t^x\bigr)\label{eq:destination_gain}
\end{align}
Summed over $t$, the first sum totals $\ent(U_0)-I(U_0;X_T)$ and the second $\ent(U_T)-I(X_0;U_T)$.
\end{proposition}

\noindent Information about the source falls, and information about the destination rises, by sums of non-negative amounts contributed by single edges.
The edges into a vertex contribute source loss when they bring in different mixtures of source labels. The edges out of a vertex contribute destination gain when they lead to different mixtures of destination labels.
So the map of these amounts can differ from the map of traffic: a busy edge loses nothing when every source is equally likely at both of its ends.

\paragraph{Temperature.}
With the marginals held fixed, the inverse temperature moves the plan only through the endpoint pairs it couples and the routes it takes between them.
At fixed marginals the bridges form the one-parameter family $P^\star_\beta\propto f_\beta(x_0)\,g_\beta(x_T)\,e^{-\beta C(x_{0:T})}R_0(x_{0:T})$, with $C=C_T$ the total path cost and the endpoint factors refitted at each $\beta$ (Appendix~\ref{app:ledger_proofs}).

\begin{proposition}[Sensitivity to temperature is Fisher information]
\label{prop:temperature_fisher}
Assume every state of $\mathrm{supp}(\mu_0)$ reaches every state of $\mathrm{supp}(\mu_T)$ in $T$ steps.
Let $C_\perp$ be the path cost less its $L^2(P^\star_\beta)$ projection $\Pi C$ onto the functions $\eta_0(x_0)+\eta_T(x_T)$, and let $\xi_t=\partial_\beta\log L_t$ be the derivative of the bridge kernel, refitted factors included.
Then
\begin{equation}\label{eq:temperature_fisher}
  \chi_\beta:=-\frac{d}{d\beta}\E_{P^\star_\beta}[C]
  =\E\bigl[C_\perp^2\bigr]
  =\sum_{t<T}\sum_{x,y}J_t(x,y)\,\xi_t(x,y)^2
\end{equation}
and $\chi_\beta$ is the Fisher information about $\beta$ of the path.
The prefix $X_{0:t}$ has Fisher information equal to the partial sum through $t-1$.
The current vertex alone has Fisher information $\E\bigl[\E(C_\perp\mid X_t)^2\bigr]$, which vanishes at $t=0$ and at $t=T$.
The endpoint pair has Fisher information $\E\bigl[(\E[C\mid X_0,X_T]-\Pi C)^2\bigr]$. The route accounts for the remainder, $\E\,\Var(C\mid X_0,X_T)$.
\end{proposition}

\noindent The prefix's Fisher information never decreases in $t$, but the current vertex's can fall: with both marginals fixed, the current vertex shows nothing of the temperature at either end of the walk, only in between.
The endpoint pair and the route split $\chi_\beta$ into the variation of the cost between endpoint pairs and its variation within them.
Relative entropy and Fisher information on path space are established measures of sensitivity to a parameter, for stationary dynamics \cite{pantazis2013relative} and in transient regimes \cite{arampatzis2015pathwise}; the bridge's endpoint constraints enter only through the projection $\Pi C$.

\paragraph{Measured.}
On the karate-club bridge of Figure~\ref{fig:four-algorithms_capstone}(b), against the maximal-entropy walk started at its stationary law, $\KL(P^\star\|R)=3.17$ nats (Figure~\ref{fig:information_ledger}(a)).
The current vertex shows more of it at the two ends than at any time between, since each endpoint marginal sits on one faction: $\mathrm{Now}_0=1.38$ and $\mathrm{Now}_5=1.34$.
At $t=3$ the current vertex shows $0.095$ of the $3.17$ nats, while the past and the future account for the remainder.
The walk forgets its source vertex mostly at the first step, $1.75$ of a total loss of $2.82$ nats. First-step moves into member~$0$ alone account for $36\%$ of those $2.82$ nats. The walk settles its destination mostly at the last step, $1.75$ nats. Last-step moves out of member~$33$ alone account for $30\%$ of a total gain of $2.82$ nats (panels (b), (d) and (e)).
Ties between the two factions account for $10\%$ of the source loss and $14\%$ of the destination gain.
With Zachary's interaction strengths as edge costs, the path has Fisher information $\chi_0=6.35$ at $\beta=0$, of which the endpoint pair has $0.082$, or $1.3\%$. The temperature shows almost entirely in the routes.
The current vertex alone has at most $1.41$, at $t=3$, and none at $t=5$ (panel (c)).
Computed separately, the two sides of each identity of this section agree on this instance (Appendix~\ref{sec:eval-ledger}).

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/information_ledger.pdf}
\caption{\textbf{Along the karate-club bridge the divergence from the reference passes from the future through the current vertex into the past.} The source is mostly forgotten at the first step and the destination mostly settled at the last. The current vertex shows nothing of the temperature at either end. The bridge of Figure~\ref{fig:four-algorithms_capstone}(b), from the faction of member~$0$ to the faction of member~$33$ at $T=5$, against the maximal-entropy walk started at its stationary law. (a)~The three parts of Theorem~\ref{thm:ledger}; their sum is $\KL(P^\star\|R)$ at every $t$ (dashed). (b)~Information about the source vertex, $I(X_0;X_t)$, and about the destination vertex, $I(X_t;X_T)$; each end is uniform on the $17$ members of a faction, so both curves start or end at $\log17$. (c)~Fisher information about $\beta$ at $\beta=0$, with Zachary's interaction strengths as edge costs, in the prefix $X_{0:t}$ and in the current vertex $X_t$ alone; the dashed line is $\chi_0$. (d)~Source loss of Proposition~\ref{prop:endpoint_maps} on each tie, summed over steps and directions; a tie's shade and width both show its value, and each vertex is colored by its faction, blue for member~$0$'s and orange for member~$33$'s. (e)~Destination gain, likewise. Lines join discrete times.}
\label{fig:information_ledger}
\end{figure}

\section{Rate and sensitivity of the Sinkhorn solver}
\label{sec:certificates}

Two exact quantities describe the Sinkhorn iteration \eqref{eq:sinkhorn_cycle} on a given instance: how fast it converges from a generic start and how its output moves when the marginals move.
Both are read off one matrix.
Let $(\hat f,\hat g)$ be the solved factors, $\mathcal J(x,y)=\hat f(x)\,\mathsf K_T(x,y)\,\hat g(y)$ the solved coupling, and
\[
  \tilde{\mathcal J}=\diag(\mu_0)^{-1/2}\,\mathcal J\,\diag(\mu_T)^{-1/2}
\]
the balanced coupling, each row and each column divided by the square root of its marginal mass.
Its top singular value is one, with singular vectors $\sqrt{\mu_0}$ and $\sqrt{\mu_T}$.
Its second singular value $\sigma_2$ is the largest correlation, under the coupling, between a function of the start and a function of the end \cite{dembo2001remarks}.
A coupling has a connected support when the bipartite graph with classes $\mathrm{supp}(\mu_0)$ and $\mathrm{supp}(\mu_T)$, taken disjoint, and an edge for each pair of positive mass, is connected.
When neither marginal is a point mass and the solved coupling has a connected support (Theorem~\ref{thm:sparse_support}), $\sigma_2$ is the cosine of the Friedrichs angle $\theta_{\mathrm F}$ between the two marginal constraint subspaces, the functions of the start and the functions of the end in $\ell^2(\mathcal J)$.
Held fixed as a channel from start to end, the solved coupling passes to the end at most the fraction $\sigma_2^2$ of a chi-squared divergence from the start marginal, and the $\sigma_2$ direction attains it, so $\sigma_2^2$ is the coupling's contraction coefficient for that divergence \cite{raginsky2016strong} (Proposition~\ref{prop:sdpi}).

\paragraph{Rate.}
The Birkhoff--Hopf coefficient $\lambda(M)=\tanh(\tfrac14\operatorname{diam}_H M)$ of a positive matrix $M$ is its exact worst-case contraction in the Hilbert projective metric over the whole positive cone \cite{birkhoff1957}.\footnote{The Hilbert projective metric is $d_H(u,v)=\log\max_x(u(x)/v(x))-\log\min_x(u(x)/v(x))$. The diameter $\operatorname{diam}_H M$ is the supremum of $\log\bigl(M(x,y)M(x',y')/(M(x,y')M(x',y))\bigr)$ over all index quadruples.}
When $\mathsf K_T$ is entrywise positive, the iterates obey $d_H(f^{(k)},\hat f)\le\lambda(\mathsf K_T)^{2(k-1)}\,d_H(f^{(1)},\hat f)$ for every pair of marginals (Proposition~\ref{prop:hilbert_contract}).
During the run, that distance is bounded by the observed distance between successive iterates, $d_H(f^{(k)},\hat f)\le d_H(f^{(k)},f^{(k+1)})/(1-\lambda(\mathsf K_T)^2)$, a stopping rule that extends to the error of the coupling (Corollary~\ref{cor:sinkhorn_residual} and Figure~\ref{fig:eval-sinkhorn-rate}(a)).
On a fixed instance whose solved coupling has a connected support, the error from a generic start contracts asymptotically by
\begin{equation}\label{eq:instance_rate}
  \rho_\star=\sigma_2(\tilde{\mathcal J})^2=\cos^2\theta_{\mathrm F}\;\le\;\lambda(\mathsf K_T)^2
\end{equation}
per cycle, generically faster than the envelope on the right, and the error from any other start contracts at least as fast.
This rate is also the coupling's chi-squared contraction coefficient.
The rate is in \cite[Theorem~4.5]{knight2008sinkhorn} for doubly stochastic scaling and in \cite[Remark~4.15]{peyr2019computationalc} for general marginals.
A nonasymptotic local analysis matching the rate is given in \cite[Theorem~3.2]{gao2026tight}.

\paragraph{Sensitivity.}
Linearizing the Schr\"odinger system returns the response of the potentials to the marginals as an identity.

\begin{proposition}[Exact linear response and the sharp one-sided stability constant]
\label{prop:sharp_stability}
Assume $\mathsf K_T(x,y)>0$ for every $(x,y)\in\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$.
Let $\mathcal J(x,y)=\hat f(x)\,\mathsf K_T(x,y)\,\hat g(y)$ be the Schr\"odinger coupling for $(\mu_0,\mu_T)$, and let $P(x,y)=\mathcal J(x,y)/\mu_0(x)$,
$P^{*}(y,x)=\mathcal J(x,y)/\mu_T(y)$ be its source-to-sink and sink-to-source conditional (row-stochastic) kernels.
In log-potential form $\phi=\log\hat f$, $\eta=\log\hat g$ the Schr\"odinger system linearizes exactly to
\begin{equation}\label{eq:sbp_jacobian}
  \begin{pmatrix} I & P \\ P^{*} & I \end{pmatrix}
  \begin{pmatrix} \mathrm d\phi \\ \mathrm d\eta \end{pmatrix}
  =
  \begin{pmatrix} \mathrm d\log\mu_0 \\ \mathrm d\log\mu_T \end{pmatrix}
\end{equation}
so the potential Jacobian is the block resolvent $\bigl(\begin{smallmatrix} I & P \\ P^{*} & I \end{smallmatrix}\bigr)^{-1}$,
with source-to-forward block $(I-PP^{*})^{-1}$ and sink-to-forward block $-(I-PP^{*})^{-1}P$.
Assume now that $\mathrm{supp}(\mu_0)$ has at least two points.
Here $PP^{*}$ is self-adjoint on $\ell^2(\mu_0)$ with eigenvalues $1=\sigma_1^2>\sigma_2^2\ge\cdots$, and $\sigma_2=\cos\theta_{\mathrm F}$.
On the gauge-fixed (constant-free) subspace the response operators have the exact norms
\begin{equation}\label{eq:sharp_constants}
  \bigl\|\text{source}\to\text{forward}\bigr\|=\frac{1}{1-\sigma_2(P)^2}
  =\frac{1}{\sin^2\theta_{\mathrm F}},
  \qquad
  \bigl\|\text{sink}\to\text{forward}\bigr\|=\frac{\sigma_2(P)}{1-\sigma_2(P)^2}
  =\frac{\cos\theta_{\mathrm F}}{\sin^2\theta_{\mathrm F}}
\end{equation}
in the coupling-weighted (canonical-correlation) metric.
The first of these norms is the sharp one-sided source stability constant.
The forward response to a joint perturbation is $(I-PP^{*})^{-1}(\mathrm d\log\mu_0-P\,\mathrm d\log\mu_T)$.
If instead $\mu_0$ is a point mass, the constant-free subspace of $\ell^2(\mu_0)$ is $\{0\}$ and both response operators are zero.
\end{proposition}

\noindent The norms are attained along the $\sigma_2$ eigendirection of $PP^{*}$, so the constant is tight in its own metric.
The coupling's mutual information is a different quantity: a two-state coupling can have $1.5\times10^{-5}$ nats of mutual information while $1/\sin^2\theta_{\mathrm F}=5.0\times10^{5}$ (Appendix~\ref{app:convergence}).
The linearization and its block resolvent appear in \cite[Lemmas~2.6 and~2.7]{gonzalezsanz2022weak} for compactly supported marginals.
A Friedrichs-angle convergence rate for iterative proportional fitting is in \cite{eckstein2025exponential}.
The classical stability constant $1/(1-\lambda(\mathsf K_T))$ of Proposition~\ref{prop:nutz_wiesel} rests on the worst-case Hilbert diameter and bounds a two-sided response in the Hilbert projective metric.
The exact norms of the response of both potentials to both marginals and of the response of the coupling, each in a named metric, and the relative-entropy cost of moving the marginals are in Proposition~\ref{prop:response_norms} (Appendix~\ref{sec:sinkhorn_convergence}).
Since $\sigma_2\le\lambda(\mathsf K_T)$, the norm $1/(1-\sigma_2^2)$ of $(I-PP^{*})^{-1}$ on the mean-zero functions of $\ell^2(\mu_0)$ is also bounded by the constant $1/(1-\lambda(\mathsf K_T)^2)$ of a $\lambda^2$-contraction.
Likewise, the norm $1/(1-\sigma_2)$ of the joint response, the block resolvent of \eqref{eq:sbp_jacobian}, on the pairs of mean-zero functions in $\ell^2(\mu_0)\oplus\ell^2(\mu_T)$ with the direct-sum norm is bounded by the classical constant $1/(1-\lambda(\mathsf K_T))$.

\paragraph{Connected support.}
Zeros of $\mathsf K_T$ on $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$ make the envelope vacuous, but $\sigma_2<1$ whenever the solved coupling has a connected support.

\begin{theorem}[Feasibility, active support and local spectrum on a sparse kernel]
\label{thm:sparse_support}
Let $V_0=\mathrm{supp}(\mu_0)$ and $V_T=\mathrm{supp}(\mu_T)$ have at least two states each.
Let $\mathcal B=\{(x,y)\in V_0\times V_T:\mathsf K_T(x,y)>0\}$, and for $S\subseteq V_0$ let $\mathcal B(S)$ be the set of $y\in V_T$ with $(x,y)\in\mathcal B$ for some $x\in S$.
The support graph of a set of pairs is the bipartite graph with vertex classes $V_0$ and $V_T$, taken disjoint, and those pairs as edges.
\begin{enumerate}[label=(\roman*)]
\item A coupling of $\mu_0$ and $\mu_T$ supported in $\mathcal B$ exists if and only if $\mu_0(S)\le\mu_T(\mathcal B(S))$ for every $S\subseteq V_0$.
\item Assume that such a coupling exists, and let the active support $\mathcal B_\star\subseteq\mathcal B$ be the set of pairs to which at least one such coupling gives positive mass.
A unique coupling $\mathcal J$ of $\mu_0$ and $\mu_T$ supported in $\mathcal B$, the Schr\"odinger coupling, minimizes $\sum_{(x,y)\in\mathcal B}J(x,y)\log\bigl(J(x,y)/\mathsf K_T(x,y)\bigr)$.
Its support is $\mathcal B_\star$, and $\mathcal J(x,y)=\hat f(x)\,\mathsf K_T(x,y)\,\hat g(y)$ for $(x,y)\in\mathcal B_\star$, with $\hat f>0$ on $V_0$ and $\hat g>0$ on $V_T$.
The factors are unique up to multiplying $\hat f$ by a positive constant and $\hat g$ by its reciprocal on each connected component of the support graph of $\mathcal B_\star$.
\item Under the assumption of (ii), $\sigma_2(\tilde{\mathcal J})<1$ if and only if the support graph of $\mathcal B_\star$ is connected.
\item Assume that some coupling of $\mu_0$ and $\mu_T$ supported in $\mathcal B$ is positive on every pair of $\mathcal B$, so that $\mathcal B_\star=\mathcal B$, and that the support graph of $\mathcal B$ is connected.
For marginals with supports $V_0$ and $V_T$ near $(\mu_0,\mu_T)$, the logarithms $\phi=\log\hat f$ and $\eta=\log\hat g$ of the factors, with the gauge fixed, are then differentiable functions of the marginals.
Their derivative solves \eqref{eq:sbp_jacobian} with $P(x,y)=\mathcal J(x,y)/\mu_0(x)$ and $P^{*}(y,x)=\mathcal J(x,y)/\mu_T(y)$.
The response norms are those of \eqref{eq:sharp_constants}.
On the gauge-fixed subspace, the derivative of the cycle \eqref{eq:sinkhorn_cycle} at its fixed point $(\hat f,\hat g)$ has spectral radius $\cos^2\theta_{\mathrm F}<1$.
\end{enumerate}
\end{theorem}

\noindent One maximum-flow computation decides (i).
In its network, a source is joined to each $x\in V_0$ with capacity $\mu_0(x)$, each edge of the support graph of $\mathcal B$ is directed from $V_0$ to $V_T$ with unbounded capacity, and each $y\in V_T$ is joined to a sink with capacity $\mu_T(y)$.
The couplings supported in $\mathcal B$ are the flows of value one from the source to the sink.
Part (i) is the Hall-type supply--demand criterion for that network~\cite{gale1957theorem}.
Part (ii) is the support and product form of an I-projection \cite{csisz1975idivergenceb}, \cite[Theorem~3.1 and Remark~3.1]{csiszar2004information}.
A connected support graph of $\mathcal B_\star$ forces $\mathcal B_\star=\mathcal B$ (Appendix~\ref{app:proofs}), so (iv) applies whenever the solved coupling has a connected support.
When $\mathsf K_T>0$ on $V_0\times V_T$, the product coupling $\mu_0\otimes\mu_T$ is positive on $\mathcal B=V_0\times V_T$, whose support graph is complete, and (iv) returns Proposition~\ref{prop:sharp_stability} and the rate \eqref{eq:instance_rate}.

\paragraph{Measured.}
Figure~\ref{fig:eval-sinkhorn-rate} measures both quantities on six instances from five graph families, among them Zachary's karate club under the maximal-entropy and the free-energy references (Appendix~\ref{sec:eval-sinkhorn-rate-vs-envelope}).
On the karate club the distance of the iterate to the solution contracts asymptotically by the factor $\sigma_2^2=0.144$ per cycle under the maximal-entropy reference and by $0.151$ under the free-energy reference.
It reaches $10^{-12}$ in $15$ cycles, while the bound of Proposition~\ref{prop:hilbert_contract}, at $\lambda^2=0.608$ and $0.609$, needs $55$ and $56$ (panel (a)).
The stopping rule of Corollary~\ref{cor:sinkhorn_residual} certifies that tolerance after $15$ and $16$ cycles. Over the six instances it stops at most three cycles after the error reaches the tolerance, while the bound needs up to $895$ cycles.
Over the six instances the rate read from the singular values agrees with the rate of a finite-difference Jacobian of the implemented cycle.
The envelope inflates the iteration count for a fixed tolerance by factors from $3.8$ to $32$ (panel (b)).
Perturbing $\log\mu_0$ along the $\sigma_2$ eigendirection and solving the bridge again recovers $1/\sin^2\theta_{\mathrm F}$ on all six instances.
No random direction, of eight per instance, exceeds the constant (Appendix~\ref{sec:eval-sinkhorn-rate-vs-envelope}).
Each cone constant exceeds the sharp constant of the same response: $1/(1-\lambda^2)$ of a $\lambda^2$-contraction exceeds $1/(1-\sigma_2^2)$ by factors from $2.2$ to $20.9$; the classical $1/(1-\lambda)$ exceeds the joint constant $1/(1-\sigma_2)$ by factors from $2.8$ to $25.7$ (panel (c)).
One singular value decomposition of a solved coupling thus gives the generic asymptotic rate, which estimates the number of cycles needed for a tolerance, together with the first-order sensitivity of the potentials to the marginals.

\paragraph{Sparse kernels.}
At a short horizon a sparse $\mathsf K_T$ keeps zero entries, so its Hilbert diameter is infinite.
The first horizon at which every entry is positive is the kernel's primitivity index.
At that horizon a hard $k$-nearest-neighbor kernel has a finite Hilbert diameter, but between random endpoint laws on rings of equally spaced points with six nearest neighbors, $\sin^2\theta_{\mathrm F}$ still falls as the ring grows, from $0.541$ at $n=40$ to $0.126$ at $n=220$ (panel (d)).
Damping the kernel by a rank-one teleportation term, $K_\Omega=(1-\Omega)K+(\Omega/n)\,\one\one^\top$, makes every entry at least $\Omega/n$, while a product still costs $O(|E|+n)$.
At $\Omega=0.05$ per step, $\sin^2\theta_{\mathrm F}$ stays above $0.77$ on the same rings, with the same endpoint laws and horizons.
Those horizons grow with the ring, and with them the probability $1-(1-\Omega)^T$ that a walk under $K_\Omega$ teleports at least once in $T$ steps.
In these measurements the damping trades conditioning against fidelity: when every state of $\mathrm{supp}(\mu_0)$ reaches every state of $\mathrm{supp}(\mu_T)$ in $T$ steps, the damped coupling at fixed $T$ approaches the hard one linearly in $\Omega$ as $\Omega\downarrow0$ (Appendix~\ref{subsec:graphon_sbp}).

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/sinkhorn_rate_vs_envelope.pdf}
\caption{\textbf{On six instances the implemented Sinkhorn iteration runs at the instance rate $\cos^2\theta_{\mathrm F}$ and attains the sharp stability constants; the cone envelope overstates both.} On growing rings the hard kernel's $\sin^2\theta_{\mathrm F}$ falls. (a)~Karate club under the maximal-entropy reference and the $\beta=1$ free-energy reference with random edge costs, between endpoint laws drawn from a Dirichlet distribution. Hilbert-metric distance of the $k$-th iterate to the solution (large markers), the instance rate $\sigma_2^2$ per cycle (dashed), the Birkhoff--Hopf bound $d_H(f^{(1)},\hat f)\,\lambda^{2(k-1)}$ (dotted) and the stopping-rule certificate $d_H(f^{(k)},f^{(k+1)})/(1-\lambda^2)$ (solid). On the same axis the small markers are the symmetrized relative entropy $\KL(\mathcal J^{(k)}\|\mathcal J)+\KL(\mathcal J\|\mathcal J^{(k)})$ of the $k$-th coupling, and the solid line beside them is its bound from Corollary~\ref{cor:sinkhorn_residual}. (b)~Per-cycle rate on six instances: $\sigma_2^2$ from the singular values (circles), the Jacobian of the implemented cycle (plus signs) and the envelope $\lambda^2$ (squares, labeled with the factor by which it inflates the iteration count). (c)~Two pairs per instance, each a sharp constant and the cone constant that bounds the same response. Right: the one-sided constant $1/(1-\sigma_2^2)=1/\sin^2\theta_{\mathrm F}$ on $\ell^2(\mu_0)$ (circles) and $1/(1-\lambda^2)$ (squares). Left: the joint constant $1/(1-\sigma_2)$ on $\ell^2(\mu_0)\oplus\ell^2(\mu_T)$ (filled triangles) and the classical $1/(1-\lambda)$ (open triangles). Each cone constant is labeled with its ratio to the sharp constant of its pair; plus signs mark the responses measured along the extremal directions. (d)~$\sin^2\theta_{\mathrm F}$ on rings with six nearest neighbors at the hard kernel's primitivity index $T$, for the hard kernel (filled circles), for its damping at $\Omega=0.05$ per step (open circles) and at a fixed $r=0.30$ (small diamonds, which meet the open circles at $n=40$). Here $r=1-(1-\Omega)^T$ is the probability that the damped walk teleports at least once in $T$ steps. The horizon grows with the ring, from $T=7$ at $n=40$ to $T=37$ at $n=220$, and at $\Omega=0.05$ per step $r$ grows with it, from $0.30$ to $0.85$ (top axis). KC: karate club; ER, BA, SBM, WS: Erd\H{o}s--R\'enyi, Barab\'asi--Albert, stochastic block model and Watts--Strogatz graphs (Appendix~\ref{sec:eval-sinkhorn-rate-vs-envelope}).}
\label{fig:eval-sinkhorn-rate}
\end{figure}

\section{Two walks on one graph: three exact diagnostics}
\label{sec:diagnostics}

On an undirected graph with degree matrix $D$, the simple random walk (SRW) $P_{\mathrm{SRW}}=D^{-1}A$ and the maximal-entropy walk coincide on regular graphs and on biregular bipartite graphs \cite{burda2009localization}.
The coincidence class is given in \cite[Observation~15]{duda2012extended}.
Elsewhere three exact quantities measure how far they separate: their stationary laws, their entropy rates, and the spread of their path probabilities.

\paragraph{Stationary laws.}
Both stationary laws are squares of unit Perron vectors, $\pi_{\mathrm{MERW}}$ of $A$ and $\pi_{\mathrm{SRW}}$ of $D^{-1/2}AD^{-1/2}$, so the simple walk's law is a Born rule too, for a different operator.

\begin{proposition}[The MERW--SRW affinity is a Perron overlap]
\label{prop:merw_srw_affinity}
Let $G$ be connected and undirected with adjacency $A$, degree matrix $D$, $2m=\sum_x d(x)$, and let $\psi$ be the unit-$\ell^2$ Perron eigenvector of $A$. Then $\pi_{\mathrm{MERW}}=\psi^{2}$ (Proposition~\ref{prop:nonrev_born_exact}) and $\pi_{\mathrm{SRW}}=\psi_{\mathrm n}^{2}$, where $\psi_{\mathrm n}=\sqrt{d}/\sqrt{2m}$ is the unit-$\ell^2$ Perron eigenvector of the normalized adjacency $D^{-1/2}AD^{-1/2}$ (eigenvalue $1$). Consequently the Bhattacharyya coefficient of the two stationary laws is exactly the eigenvector overlap
\[
  \mathrm{BC}\bigl(\pi_{\mathrm{MERW}},\pi_{\mathrm{SRW}}\bigr)
  =\sum_{x}\sqrt{\pi_{\mathrm{MERW}}(x)\,\pi_{\mathrm{SRW}}(x)}
  =\langle \psi,\psi_{\mathrm n}\rangle
  =\frac{\langle \psi,\sqrt{d}\,\rangle}{\sqrt{2m}}
\]
and the squared Hellinger distance is $\mathrm{Hel}^2(\pi_{\mathrm{MERW}},\pi_{\mathrm{SRW}})=1-\langle\psi,\psi_{\mathrm n}\rangle$. Both laws coincide iff $\sqrt{d}$ is a Perron eigenvector of $A$, i.e.\ iff $\sum_{y\sim x}\sqrt{d(y)}=\lambda_1\sqrt{d(x)}$ at every $x$. Regular graphs satisfy this, with $\psi=\psi_{\mathrm n}=n^{-1/2}\mathbf 1$; so does every complete bipartite $K_{a,b}$, where $\lambda_1=\sqrt{ab}$ and the two walks agree as kernels because $d(x)d(y)=\lambda_1^{2}$ on every edge.
\end{proposition}

\noindent Regularity is thus sufficient for the two laws to coincide but not necessary.
The total-variation gap follows the deficit $\mathrm{Hel}^2=1-\mathrm{BC}$ only up to the universal sandwich $\mathrm{Hel}^2\le\mathrm{TV}\le\mathrm{Hel}\sqrt{2-\mathrm{Hel}^2}$.
The affinity is $0.969$ on Zachary's karate club and $0.883$ on the co-occurrence network of the characters of Les Mis\'erables (Appendix~\ref{sec:eval-protocols}).

\paragraph{Entropy rates.}
Write $h(P)=-\sum_{x,y}\pi_P(x)P(x,y)\log P(x,y)$ for the entropy rate of a walk $P$ with stationary law $\pi_P$.
The maximal-entropy walk has entropy rate $\log\lambda_1$, the largest of any walk on the graph.
The simple walk falls short of it by an exact relative entropy per step,
\begin{equation}\label{eq:entropy_ledger}
  \log\lambda_1-h(P_{\mathrm{SRW}})
  =\sum_x\pi_{\mathrm{SRW}}(x)\,\KL\bigl(P_{\mathrm{SRW}}(x,\cdot)\,\big\|\,P_{\mathrm{MERW}}(x,\cdot)\bigr)
\end{equation}
by the identity in the proof of Theorem~\ref{thm:free_energy_var} at $\beta=0$, read at the simple walk.
The identity uses only that $\pi_P$ is stationary for $P$, so it holds on every connected graph.
For any walk $P$, the identity bounds $h(P)$ by $\log\lambda_1$.
The simple walk's entropy rate is $1.789$ nats per step against $\log\lambda_1=1.906$ on the karate club and $2.249$ against $2.485$ on Les Mis\'erables.

\paragraph{Path probabilities.}
Let $P_t(\gamma)$ be the probability of the path $\gamma=(x_0,\dots,x_t)$ under a walk with kernel $K$ started from its initial law.
For integer $q$ the probability that $q$ independent copies of the walk follow one path of length $t$ is $Z_t(q)=\sum_\gamma P_t(\gamma)^q$, a graph form of the R\'enyi collision probability.
The same sum defines $Z_t(q)$ for every $q>0$.
Its negative logarithm $\mathcal C_t(q)=-\log Z_t(q)$ is the coalescent free energy of the copies.
For an irreducible kernel and $q>0$ it grows at the exact rate
\begin{equation}\label{eq:coalescent_scaling}
  \lim_{t\to\infty}\frac{\mathcal C_t(q)}{t}
  \;=\; -\,P(q)
  \;=\; -\log \rho\bigl(K^{\circ q}\bigr)
\end{equation}
set by the pressure $P(q)$ of the entrywise power of the kernel (Corollary~\ref{cor:renyi_pressure_single}).
The pressure is $(1-q)$ times the order-$q$ R\'enyi entropy rate of the chain \cite[Section~V]{rached2001renyi}.
It is convex, with $P(1)=0$ and $P'(1)=-h(K)$ (Proposition~\ref{prop:pressure_basic}).
The range of its slope over positive orders, $w(K)=P'(\infty)-P'(0^+)$, is the positive-order width.
It measures how far the slope of the pressure moves from the unweighted path ensemble at $q=0$, where every path counts once, to the most probable paths as $q\to\infty$.
It vanishes exactly when $\log K(x,y)=c+\phi(y)-\phi(x)$ on the support for a constant $c$ and a potential $\phi$, in which case every path of length $t$ has probability $e^{ct}$ up to a bounded factor.\footnote{One conversion places the width on the scale of the fractal-geometry literature: coding each path of length $t$ as a cylinder of the full shift on $|V|$ letters divides it by $\log|V|$ (Appendix~\ref{sec:merw_spectral_exact}).}
The maximal-entropy walk weights a path of length $t$ by $\lambda_1^{-t}$ times a ratio of endpoint values, Parry's cylinder law \cite{parry1964intrinsicb} in the form of \cite[Eq.~(8)]{burda2009localization} and \cite[Eq.~(3.15)]{burda2010various}.
Its pressure follows by a diagonal similarity.

\begin{corollary}[Affine pressure of the maximal-entropy walk]
\label{cor:merw_coalescent_exact}
Let $A\in\{0,1\}^{n\times n}$ be the adjacency matrix of a simple irreducible graph, $\lambda_1$ its Perron root, and $K=P_{\mathrm{MERW}}$ the maximal-entropy kernel $K(x,y)=A(x,y)\,\psi(y)/(\lambda_1\psi(x))$ with $\psi$ the right Perron eigenvector.  Then for every $q>0$
\begin{equation}\label{eq:merw_coalescent_exact}
  \log \rho\bigl(P_{\mathrm{MERW}}^{\circ q}\bigr)=(1-q)\log\lambda_1
\end{equation}
so the coalescent rate \eqref{eq:coalescent_scaling} of the MERW is $-(1-q)\log\lambda_1$ for every graph.
\end{corollary}

\noindent The maximal-entropy walk therefore has zero width on every graph, so the spread of path probabilities that separates the two walks comes from the simple walk.
For the simple walk the pressure reduces to one symmetric eigenvalue problem: with $B_q:=D^{-q/2}AD^{-q/2}$, a diagonal similarity of $D^{-q}A$, it is $P(q)=\log\lambda_{\max}(B_q)$ (Proposition~\ref{prop:srw_reduction}).
Its positive-order width has a closed form.

\begin{proposition}[The positive-order width of the simple random walk]
\label{prop:width_corrected}
Let $K=P_{\mathrm{SRW}}=D^{-1}A$, so $P(q)=\log \rho(D^{-q}A)=\log\lambda_{\max}(B_q)$.
\begin{enumerate}[label=(\roman*)]
\item\textup{(Exact width.)} If $G$ is connected and undirected, the positive-order width is
\[
  w=\sum_x\pi_{\mathrm{MERW}}(x)\log d_x-\tfrac12\min_{x\sim y}\log(d_xd_y)
\]
It admits the upper bound $w\le\log d_{\max}-\log d_{\min}$.
The bound can be arbitrarily loose: a star has $w=0$ despite $\log d_{\max}-\log d_{\min}=\log(n-1)\to\infty$.
\item\textup{(Degree law is insufficient.)} There are connected graphs with identical degree sequences but different widths $w$.
The witnesses are $K_{2,5}$, with $w=0$, and its image under one degree-preserving swap, with $w=0.5225$.
\end{enumerate}
\end{proposition}

\noindent Both terms of (i) have counterparts in the large-deviation analysis of the time-averaged log-degree on Erd\H{o}s--R\'enyi graphs \cite[Section~IV]{coghi2019large}.
The two witnesses of (ii) share the degree sequence $(5,5,2,2,2,2,2)$ and differ by one swap, which joins their two degree-$5$ vertices.
On $K_{2,5}$ both terms equal $\tfrac12\log 10$; after the swap the first rises to $1.216$ and the second falls to $\log 2$ (Figure~\ref{fig:width_slopes}(a)).
On the karate club and the Les Mis\'erables network the computed curves also start and end on the two predicted values (Figure~\ref{fig:width_slopes}(b)).
The positive-order widths of 200 degree-preserving rewirings of the karate club run from $1.04$ to $1.78$, all above the club's own $0.954$, so on a real network too the degrees leave the width free.
The width is at least $\log\lambda_1$ minus the edge minimum.
When more than half of the edge endpoints sit at vertices of degree at most $k_0$, it is also at least $\tfrac12\log d_{\max}-\log k_0$ (Corollary~\ref{cor:width_lower}).
Suppose that the degree laws of a sequence of graphs converge, together with their means, to a power law $\text{\upshape Pr}(d>k)\sim c\,k^{-(\theta-1)}$ for some $c>0$ and $\theta>2$, with $d_{\max}\asymp|V|^{1/(\theta-1)}$. Then the second bound and the upper bound of (i) make the width diverge with the graph size on every connected undirected graph with those degrees, growing to leading order between $\log|V|/(2(\theta-1))$ and $\log|V|/(\theta-1)$ (Appendix~\ref{sec:srw_spectrum}).
The convergence of the means cannot be dropped: for every $\theta>3$ the other hypotheses are met by graphs whose positive-order width stays bounded (Proposition~\ref{prop:width_weak_limit}).
Negative orders weight the least probable paths and move the slope of the pressure to its opposite end.
Appendix~\ref{app:diagnostics_negative} gives the slope $P'(-\infty)$ at that end for the simple walk on a connected undirected graph with at least two vertices, and with it the complete width, the range of the slope over all real orders (Proposition~\ref{prop:width_complete}).

\paragraph{The width by vertex.}
The positive-order width also divides among the vertices.
Write $\hat K_q$ for the walk obtained from $D^{-q}A$ by the Doob transform, $\pi_q$ for its stationary law and $r_q$ for the right Perron vector of $D^{-q}A$.

\begin{proposition}[The positive-order width is integrated Fisher information]
\label{prop:width_fisher}
Let $G$ be connected and undirected.
For every real $q$,
\begin{equation}\label{eq:width_fisher}
  P''(q)=\sum_x i_q(x),
  \qquad
  i_q(x)=\pi_q(x)\,\Var_{\hat K_q(x,\cdot)}\bigl(\partial_q\log r_q\bigr)
\end{equation}
and $P''(q)$ is the Fisher information about $q$ of one step of the stationary walk $\hat K_q$, given the current vertex.
Hence $w=\sum_xw_x$ with $w_x=\int_0^\infty i_q(x)\,dq\ge0$, and $w_x=0$ exactly when $\partial_q\log r_q$ is constant on the neighbors of $x$ for every $q$.
\end{proposition}

\noindent The term $i_q(x)$ measures how much the step from $x$ changes as the order $q$ moves the walk from the maximal-entropy walk at $q=0$ toward the edges that minimize $\tfrac12\log(d_xd_y)$.
On the one-swap image of $K_{2,5}$ the whole positive-order width $0.5225$ sits on the four vertices of the two new edges: $0.0921$ on each degree-$5$ vertex and $0.1692$ on each degree-$2$ vertex that the swap joined.
The three other degree-$2$ vertices see their two neighbors exchanged by a symmetry and have none.
On the karate club member~$0$ has $0.234$ of the width $0.954$ and members~$5$ and~$6$ have $0.169$ each, more than member~$33$ of degree~$17$; the five largest shares make up $74\%$ (Figure~\ref{fig:width_slopes}(c)).
Member~$16$, the shared end of two of the three minimizing edges, has none, since an automorphism exchanges its two neighbors.
The sum \eqref{eq:width_fisher} writes the Green--Kubo variance in the proof of Proposition~\ref{prop:pressure_basic}(iii) as non-negative terms.
The reading of the pressure's curvature as Fisher information is the information geometry of exponential families of Markov chains \cite{nagaoka2017exponential,hayashi2014information}.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/width_slopes.pdf}
\caption{\textbf{The degree sequence does not fix the positive-order width of the simple random walk, the distance between the two predicted ends of the slope of its pressure over $q\ge0$.} Each curve is $-P'(q)$, a weighted average of $\tfrac12\log(d_xd_y)$ over the edges, with weights that depend on $q$, plotted against $q/(1+q)$. Filled circles mark the maximal-entropy average of $\log d$ at $q=0$ and open circles the edge minimum $\tfrac12\min_{x\sim y}\log(d_xd_y)$ at $q=\infty$, the two terms of Proposition~\ref{prop:width_corrected}(i). (a)~$K_{2,5}$ and its one-swap image share the degree sequence $(5,5,2,2,2,2,2)$. The first is flat at $\tfrac12\log 10$, while the second falls by a width of $0.5225$. The star $K_{1,6}$ is flat at $\tfrac12\log 6$ although its degrees range from $1$ to $6$. (b)~Zachary's karate club and the Les Mis\'erables network, with widths $0.95$ and $2.24$. The short bars on the width arrows mark $\log\lambda_1$, the constant value of $-P'$ for the maximal-entropy walk. The lower bound of Corollary~\ref{cor:width_lower}(i) reads $0.87$ and $2.14$ against the upper bound $\log d_{\max}-\log d_{\min}$ of $2.83$ and $3.58$ (Appendix~\ref{sec:eval-protocols}). (c)~Each member's share $w_x$ of the karate club's positive-order width (Proposition~\ref{prop:width_fisher}), by color and size: member~$0$, the largest disc, has $0.234$ and members~$5$ and~$6$ have $0.169$ each.}
\label{fig:width_slopes}
\end{figure}

\section{Several walkers: the coalescent pressure and its ledger}
\label{sec:several}

Let $P^{(1)},\ldots,P^{(N)}$ be $N$ Markov chain laws on $V$ with transition matrices $K_1,\ldots,K_N$ and initial distributions $\mu_1,\ldots,\mu_N$.
The mixed partition function is
\begin{equation}\label{eq:path_partition}
  Z_t(\alpha)
  = \sum_\gamma \prod_{i=1}^N P^{(i)}_t(\gamma)^{\alpha_i},
  \qquad \alpha\in\R^N_+
\end{equation}

For positive integer weights, $Z_t(\alpha)$ is the probability that $\alpha_i$ independent copies of walker~$i$, for every $i$, all follow one path up to time~$t$; for weights in the simplex it is a weighted form of that coincidence probability.
Its negative logarithm, the coalescent free energy, grows one step at a time.

\begin{theorem}[Predictive coincidence decomposition]
\label{thm:predictive}
Let the $K_i$ be stochastic matrices, $\alpha\in\Delta_N$ and $Z_t(\alpha)>0$.
Define the one-step predictive coincidence kernel $\zeta^\alpha_t(x) := \sum_{y\in V}\prod_{i=1}^N K_i(x,y)^{\alpha_i}$ and the Gibbs law on prefixes $Q^\alpha_t(\gamma)\propto \prod_i P^{(i)}_t(\gamma)^{\alpha_i}$.
Then
\begin{equation}\label{eq:predictive_decomp}
  Z_{t+1}(\alpha) = Z_t(\alpha)\,\E_{Q^\alpha_t}[\zeta^\alpha_t(X_t)]
\end{equation}
and the coalescent free energy $\mathcal C_t(\alpha):=-\log Z_t(\alpha)$ satisfies
\begin{equation}\label{eq:free_energy_decomp}
  \mathcal C_{t+1}(\alpha) - \mathcal C_t(\alpha)
  = -\log\E_{Q^\alpha_t}[\zeta^\alpha_t(X_t)]
  \;\ge\; 0
\end{equation}
For $\alpha$ in the relative interior of $\Delta_N$, equality holds iff $K_1(x,\cdot)=\cdots=K_N(x,\cdot)$ almost surely under $Q^\alpha_t(X_t\in \cdot)$.
When $\alpha\in\R^N_+$ is outside the simplex, \eqref{eq:predictive_decomp} still holds but the sign of \eqref{eq:free_energy_decomp} may flip.
\end{theorem}

\noindent For weights in the simplex the increments form a ledger.
Each step adds a non-negative amount of free energy.
When every weight is positive the amount is zero exactly when the walkers' kernels agree row-wise on the support of $X_t$ under the Gibbs law $Q^\alpha_t$.
Theorem~\ref{thm:predictive} is the graph form of the predictive decomposition of the pathwise framework \cite{balsubramani2026trajectories}.
The partition function can also be read at a random observation time of the walk (Note~\ref{note:randomtimes}).
Iterating the theorem, $Z_t(\alpha)=\sprod{\mu_\alpha}{T_\alpha^t\one}$ for the transfer operator $T_\alpha(x,y)=\prod_{i=1}^N K_i(x,y)^{\alpha_i}$ and the initial vector $\mu_\alpha(x)=\prod_i\mu_i(x)^{\alpha_i}$.
The operator $T_\alpha$ is primitive when some power of it has every entry positive.
Appendix~\ref{app:several_paths} shows that the laws $Q^\alpha_t$ are in general not projectively consistent in $t$ and that each is a Markov law whose kernel at each step depends on the horizon.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/coalescent_ledger.pdf}
\caption{\textbf{The coalescent free energy of several walkers accrues as a ledger of non-negative per-step increments, which on the Les Mis\'erables network converge to minus the coalescent pressure.} The Les Mis\'erables network ($77$ vertices) and three walkers of the $q$-deformed family: the simple walk, the half-MERW and the maximal-entropy walk, each started at its stationary law. (a)~Increments $\Delta_t=\mathcal C_{t+1}-\mathcal C_t$ for the three walkers at equal weights and for the pair of the simple and maximal-entropy walks, with their limits $-\log\rho(T_\alpha)$ (dashed), $0.0214$ and $0.0321$ nats per step. Proposition~\ref{prop:pressure} gives $-\log\rho(T_\alpha)$ as the limit of $\mathcal C_t/t$; the increments themselves converge here because $T_\alpha$ is primitive (Proposition~\ref{prop:coalescent_limits}). (b)~Single-walker pressures $P(q)=\log\rho(K^{\circ q})$: the maximal-entropy walk's computed pressures (circles) lie on its line $(1-q)\log\lambda_1$ (Corollary~\ref{cor:merw_coalescent_exact}), while the other two bend (Appendix~\ref{sec:eval-protocols}).}
\label{fig:coalescent-ledger}
\end{figure}

\begin{proposition}[Pressure formula]
\label{prop:pressure}
If $T_\alpha$ is irreducible (equivalently, the weighted graph $\{(x,y) : T_\alpha(x,y)>0\}$ is strongly connected) and $\mu_\alpha\neq0$, then
\begin{equation}\label{eq:pressure}
  \lim_{t\to\infty}\frac{1}{t}\log Z_t(\alpha)
  = \log \rho(T_\alpha)
\end{equation}
where $\rho(T_\alpha)$ is the Perron--Frobenius spectral radius.
The function $\Psi(\alpha):=\log \rho(T_\alpha)$ is the \emph{coalescent pressure}.
It is convex on the simplex:
\[
  \Psi(p\alpha+(1-p)\alpha')
  \le p \Psi(\alpha) + (1-p)\Psi(\alpha')
\]
\end{proposition}

\noindent For one walk with weight $q$ this is the pressure of Section~\ref{sec:diagnostics}.
For two walks with weights $(a,1-a)$ it is $a-1$ times their order-$a$ R\'enyi divergence rate \cite[Lemma~1]{rached2001renyi}.
The statement for several heterogeneous walkers with any non-negative weights extends that lemma.
Convexity is Kingman's theorem \cite{kingman1961convexity,nussbaum1986convexity}.

Figure~\ref{fig:coalescent-ledger} takes three of the walks $\hat K_q$ of Section~\ref{sec:diagnostics}, the $q$-deformed family of Proposition~\ref{prop:half_merw}, on the Les Mis\'erables network: the simple walk ($q=1$), the half-MERW ($q=\tfrac12$) and the maximal-entropy walk ($q=0$), each started at its stationary law.
At equal weights their increments fall geometrically to $-\log\rho(T_\alpha)=0.0214$ nats per step; those of the pair of the simple and maximal-entropy walks fall to $0.0321$ (panel (a)).
For walkers of this family the limit has a closed form.
Each walker is the Doob transform of $D^{-q_i}A$.
Because $A$ has $0/1$ entries, $\prod_i(D^{-q_i}A)^{\circ\alpha_i}=D^{-\bar q}A$ with $\bar q=\sum_i\alpha_iq_i$.
The transfer operator $T_\alpha$ is therefore a diagonal similarity of $D^{-\bar q}A$ divided by $\prod_i\rho(D^{-q_i}A)^{\alpha_i}$, so $\log\rho(T_\alpha)=P(\bar q)-\sum_i\alpha_iP(q_i)$ with $P$ the pressure of the simple walk.
Both mixtures have $\bar q=\tfrac12$, so the triple's limit is exactly two thirds of the pair's.
The maximal-entropy walk's own pressure lies on its line $(1-q)\log\lambda_1$ at every computed order $q$ (panel (b)).

Appendix~\ref{app:several_paths} divides the limit rate $-\log\rho(T_\alpha)$ among the vertices for weights in the simplex and kernels with a common support. It also shows that the increments of $\mathcal C_t(\alpha)$ and the marginals of $Q^\alpha_t$ at the end of a long path and in its bulk converge geometrically when $\mu_\alpha\neq0$ and $T_\alpha$ is primitive (Proposition~\ref{prop:coalescent_limits}).

For walkers that share a strongly connected support and can all start at one state, the rate's maximum over the simplex is an error exponent: after a path of length $T$, a walker that did not produce it can be named with error $e^{-T(\mathcal E+o(1))}$, where $\mathcal E=\max_\alpha\{-\log\rho(T_\alpha)\}$ (Proposition~\ref{prop:exclusion}).
For the three walkers of Figure~\ref{fig:coalescent-ledger}, whose stationary laws charge every vertex, $\mathcal E=0.0331$ nats per step, the value for the simple and maximal-entropy walks alone: the half-MERW gets weight zero.
Posed on the state space, the same maximum is the information radius, and the smallest such maximum over two of the laws is the multi-way Bayes error exponent of independent draws \cite{balsubramani2026information}.
Minimizing $Z_t(q)$ over a routing scheme makes it less likely that $q$ agents routed at once all follow one route (Appendix~\ref{sec:applications}).

\section{Discussion}
\label{sec:conclusion}

Every account and every companion is an information quantity of path laws on the graph, or a function of such quantities: a relative entropy, a mutual information, a Fisher information, a chi-squared contraction coefficient, a R\'enyi entropy or divergence rate, an affinity or an error exponent.
Table~\ref{tab:summary} collects the computations, their accounts and their companions, each with its exact form.
Along each computed law, one forward and one backward pass, at the cost of a Sinkhorn cycle, account for its divergence from the reference step by step.
Passes of the same kind, at that cost per label value, account edge by edge for the information lost about the source label and gained about the destination label.
The companions come from a few spectral computations.
One Perron solve gives, besides the centrality, the affinity of the two walks, their entropy-rate gap and the positive-order width of the simple walk.
One singular value decomposition of the coupling, formed as a dense matrix from the solved factors, gives, when the coupling has a connected support, the generic asymptotic Sinkhorn rate and the sensitivity of the potentials to the marginals.
The pressure of any number of walkers is one more Perron root.

\begin{table}[tbp]
\centering
\footnotesize
\caption{\textbf{The computations come with exact accounts, read off forward and backward passes, and exact companions, read off a Perron vector, a singular value decomposition of the dense coupling or further Perron solves.} Notation is as in the section named in the last column, where each exact form is stated. Figure~\ref{fig:four-algorithms_capstone} draws the computations, with the transport plan from a static variant; Figures~\ref{fig:information_ledger} to~\ref{fig:coalescent-ledger} set the accounts and companions against the computations they describe.}
\label{tab:summary}
\begin{tabular}{@{}p{0.2\linewidth}p{0.43\linewidth}p{0.18\linewidth}p{0.11\linewidth}@{}}
\toprule
Quantity & Exact form & Computed from & Where \\
\midrule
Centrality & $\pi_{\mathrm{MERW}}\propto\psi^2$ on an undirected graph & one Perron solve & Sec.~\ref{sec:tools} \\
\midrule
Coupling and plan & $P^\star\propto f(x_0)\,g(x_T)\,R_\beta(x_0,\ldots,x_T)$ & Sinkhorn, $O(T|E|)$ per cycle & Sec.~\ref{sec:tools} \\
\midrule
Route & least-cost paths of length $T$, uniform over ties & the limit $\beta\to\infty$ & Sec.~\ref{sec:tools} \\
\midrule
Past, present, future & $\KL(Q\|R)=\mathrm{Past}_t+\mathrm{Now}_t+\mathrm{Next}_t$ at every $t$ & forward and backward passes & Sec.~\ref{sec:information_ledger} \\
\midrule
Source and destination & $\sum_{x,y}J_t(x,y)\,\KL(a_t^x\|a_{t+1}^y)$ and $\sum_{x,y}J_t(x,y)\,\KL(b_{t+1}^y\|b_t^x)$ & forward and backward passes per label value & Sec.~\ref{sec:information_ledger} \\
\midrule
Temperature sensitivity & $\chi_\beta=\E[C_\perp^2]=\sum_t\sum_{x,y}J_t(x,y)\,\xi_t(x,y)^2$ & forward and backward passes, differentiated & Sec.~\ref{sec:information_ledger} \\
\midrule
Sinkhorn rate & $\sigma_2(\tilde{\mathcal J})^2=\cos^2\theta_{\mathrm F}\le\lambda(\mathsf K_T)^2$ (connected support) & SVD of the coupling & Sec.~\ref{sec:certificates} \\
\midrule
Sensitivity to the marginals & one-sided norm $1/\sin^2\theta_{\mathrm F}$ (connected support, no point-mass marginal) & SVD of the coupling & Sec.~\ref{sec:certificates} \\
\midrule
Affinity of the two walks & $\langle\psi,\sqrt d\rangle/\sqrt{2m}$ & one Perron solve & Sec.~\ref{sec:diagnostics} \\
\midrule
Entropy-rate gap & $\sum_x\pi_{\mathrm{SRW}}(x)\,\KL\bigl(P_{\mathrm{SRW}}(x,\cdot)\,\|\,P_{\mathrm{MERW}}(x,\cdot)\bigr)$ & one Perron solve & Sec.~\ref{sec:diagnostics} \\
\midrule
Pressure of the maximal-entropy walk & $(1-q)\log\lambda_1$ on every graph & the Perron root & Sec.~\ref{sec:diagnostics} \\
\midrule
Positive-order width of the simple walk & $\sum_x\pi_{\mathrm{MERW}}(x)\log d_x-\tfrac12\min_{x\sim y}\log(d_xd_y)$ & one Perron solve & Sec.~\ref{sec:diagnostics} \\
\midrule
Positive-order width by vertex & $w_x=\int_0^\infty\pi_q(x)\Var_{\hat K_q(x,\cdot)}(\partial_q\log r_q)\,dq$ & Perron solves along $q$ & Sec.~\ref{sec:diagnostics} \\
\midrule
Pressure of $N$ walkers & $\log\rho\bigl(\prod_i K_i^{\circ\alpha_i}\bigr)$, entrywise & one more Perron solve & Sec.~\ref{sec:several} \\
\midrule
Excluding a walker & $\max_{\alpha\in\Delta_N}\{-\log\rho(T_\alpha)\}$ & Perron solves over the simplex & Sec.~\ref{sec:several} \\
\bottomrule
\end{tabular}
\end{table}

The problem needs a coupling of its marginals supported on the $T$-step reach set.
Where none exists, a relative-entropy penalty on the terminal marginal keeps the problem finite as long as every source state reaches the target support in $T$ steps (Proposition~\ref{prop:relaxed_bridge}).
On sparse kernels (Section~\ref{sec:certificates}) zeros make the envelope vacuous, and at the primitivity index, the first horizon at which the $T$-step kernel has none, the instance rate still degrades as a nearest-neighbor ring grows.
Damping at $\Omega=0.05$ per step keeps $\sin^2\theta_{\mathrm F}$ large at that horizon on the rings tested, but the probability that the damped walk teleports within it grows with the ring.
The bridge carries over to a compact continuous state space under a kernel bounded between two positive constants, and the pressure under a compact, strongly positive transfer operator \cite{chen2016entropicb,duan2026scaling,birkhoff1957} (Appendix~\ref{sec:continuous}).
The same transfer-operator calculus turns the off-diagonal heat-kernel estimate of spectral graph theory into an exact identity followed by two relaxations (Appendix~\ref{sec:varopoulos}).

\appendix
\appendixletterskipI
\appendixtitle

\section{Two walks on one graph: negative orders}
\label{app:diagnostics_negative}

The diagnostics of Section~\ref{sec:diagnostics} extend to the negative orders of the simple random walk's pressure, which weight its least probable paths.
The matrix $B_q$ and the positive-order width $w$ are those of Section~\ref{sec:diagnostics} (Proposition~\ref{prop:width_corrected}).

\begin{proposition}[The complete width of the simple random walk]
\label{prop:width_complete}
Let $G$ be connected and undirected with at least two vertices, let $K=P_{\mathrm{SRW}}=D^{-1}A$, and let $P(q)=\log\rho(D^{-q}A)=\log\lambda_{\max}(B_q)$ for every real $q$.
Let $E_{\min}$ and $E_{\max}$ be the sets of pairs $(x,y)$ with $x\sim y$ at which $d_xd_y$ is smallest and largest, and let $\rho_A(E)$ be the spectral radius of the indicator matrix $\one_E$ of a set $E$ of pairs.
\begin{enumerate}[label=(\roman*)]
\item\textup{(The two ends.)} $P$ is convex and real-analytic on $\R$, and
\begin{align*}
  P(q)&=-\tfrac q2\min_{x\sim y}\log(d_xd_y)+\log\rho_A(E_{\min})+o(1)&&\text{as }q\to\infty\\
  P(q)&=-\tfrac q2\max_{x\sim y}\log(d_xd_y)+\log\rho_A(E_{\max})+o(1)&&\text{as }q\to-\infty
\end{align*}
Hence $P'(\infty)=-\tfrac12\min_{x\sim y}\log(d_xd_y)$ and $P'(-\infty)=-\tfrac12\max_{x\sim y}\log(d_xd_y)$.
\item\textup{(Negative-order and complete widths.)} The negative-order width $w^-:=P'(0)-P'(-\infty)$ and the complete width $w^{\pm}:=P'(\infty)-P'(-\infty)$ are
\begin{align*}
  w^-&=\tfrac12\max_{x\sim y}\log(d_xd_y)-\sum_x\pi_{\mathrm{MERW}}(x)\log d_x\\
  w^{\pm}&=w+w^-=\frac12\log\frac{\max_{x\sim y}d_xd_y}{\min_{x\sim y}d_xd_y}
\end{align*}
Each of $w$, $w^-$ and $w^{\pm}$ vanishes exactly when $d_xd_y$ takes the same value on every edge.
\item\textup{(Complete spectrum.)} The complete spectrum $\mathcal F^{\pm}(\xi)=\inf_{q\in\R}\{P(q)-q\xi\}$ is concave and finite exactly on $[P'(-\infty),P'(\infty)]$, with $\mathcal F^{\pm}(P'(-\infty))=\log\rho_A(E_{\max})$ and $\mathcal F^{\pm}(P'(\infty))=\log\rho_A(E_{\min})$, and it equals the coalescent spectrum $\mathcal F$ of Appendix~\ref{sec:coalescent_spectrum} on $[P'(0),\infty)$.
For every real $\xi$, the rate function of the large-deviation principle for the empirical coincidence exponent $t^{-1}\log\prod_{s<t}K(X_s,X_{s+1})$ of the simple walk, from any initial law, is $-\xi-\mathcal F^{\pm}(\xi)$.
\end{enumerate}
\end{proposition}

\noindent The complete width depends on the degrees only through the largest and the smallest product $d_xd_y$ over the edges, while the positive-order width also depends on the maximal-entropy law.
The two widths vanish on the same graphs.
On every other graph the complete width is the larger.
Neither width measures how fast the walk mixes: both vanish on every regular graph.
Appendix~\ref{subsec:width_general} gives the complete width of every irreducible kernel, reversible or directed (Proposition~\ref{prop:width_general}).

The coalescent spectrum $\mathcal F$ uses only the orders $q>0$ and stays at $P(0)$ below $P'(0)$.
Proposition~\ref{prop:width_complete}(iii) shows that the complete spectrum continues $\mathcal F$ below $P'(0)$ and that the rate function of the simple walk's coincidence exponent is finite exactly on $[P'(-\infty),P'(\infty)]$.

The slopes in Proposition~\ref{prop:width_complete}(i), and with them $w^{\pm}$, follow from Friedland's limit theorem \cite{friedland1986limit}, applied to $B_q$ as $q\to\pm\infty$ (Appendix~\ref{subsec:width_general}).
For a H\"older potential $f$ on the full shift, the pressure of $qf$ approaches as $q\to\infty$ an asymptote whose constant is the largest entropy of a law that maximizes the mean of $f$ (Section~3.1.5 of \cite{baraviera2013ergodic}).
On a subshift of finite type, the entropies of the equilibrium laws of $qf$ tend to that largest entropy, a case of Theorem~4.1 of \cite{jenkinson2019ergodic}, and with the variational principle this gives the same asymptote there.
Here the stationary path laws that maximize or minimize the mean of $\log K$ are those supported on $E_{\min}$ or on $E_{\max}$. Their largest entropy rates are the constant terms in (i), which are also the end values in (iii).
The connected graphs on which $d_xd_y$ is constant on the edges are the regular and the biregular bipartite graphs, the class on which the simple walk is the maximal-entropy walk, whose pressure $(1-q)\log\lambda_1$ is affine at every order by Parry's cylinder law \cite{parry1964intrinsicb}.
On a graph with all degrees at least two, the other direction of the equality case in (ii) follows from the dichotomy of Edgar and Mauldin (Proposition~3.3 of \cite{edgar1992multifractal}), applied with equal contraction ratios.
By that dichotomy the pressure is strictly convex unless $\log K$ is cohomologous to a constant. Summing $\log K$ around a two-cycle shows that $\log K$ is cohomologous to a constant only if $d_xd_y$ is constant on the edges.
A related split of the width of a singularity spectrum at its maximum, into the parts set by the positive and by the negative orders as in $w^{\pm}=w+w^-$, appears for time series in Eq.~(3) of \cite{drozdz2015detecting}.

\section{Several walkers: the laws along a long path}
\label{app:several_paths}

This appendix follows the laws $Q^\alpha_t$ of Theorem~\ref{thm:predictive} along a long path, for the transfer operator $T_\alpha$ and the initial vector $\mu_\alpha$ of Section~\ref{sec:several}.
The laws $Q^\alpha_t$ are in general not projectively consistent in $t$: the law of $X_{0:t}$ under $Q^\alpha_{t+1}$ is $Q^\alpha_t$ reweighted by $\zeta^\alpha_t(X_t)$, which differs from $Q^\alpha_t$ unless $\zeta^\alpha_t$ is constant on the support of $Q^\alpha_t(X_t\in\cdot)$.
Each $Q^\alpha_t$ is the boundary-weighted law \eqref{eq:boundary_weighted} with horizon $t$, $W_s=T_\alpha$, initial factor $\mu_\alpha$ and terminal factor $\one$.
By Proposition~\ref{prop:doob}(iii) it is a Markov law whose kernel at step $s$ depends on the horizon through the backward potentials $g_s=T_\alpha^{t-s}\one$.

By Proposition~\ref{prop:pressure} the free energy $\mathcal C_t(\alpha)$ grows at the limit rate $-\log\rho(T_\alpha)$ per step, $0.0214$ nats for the three walkers of Figure~\ref{fig:coalescent-ledger} at equal weights.
Like the positive-order width (Proposition~\ref{prop:width_fisher}), the limit rate divides among the vertices.
With $H_\alpha$ the Doob transform of $T_\alpha$ and $\pi_\alpha$ its stationary law,
\begin{equation}\label{eq:pressure_vertices}
  -\log\rho(T_\alpha)=\sum_x\pi_\alpha(x)\sum_{i=1}^N\alpha_i\,\KL\bigl(H_\alpha(x,\cdot)\,\|\,K_i(x,\cdot)\bigr)
\end{equation}
when the kernels share their support and $\alpha\in\Delta_N$, by \eqref{eq:flow_identity} in Appendix~\ref{app:proofs}.
The compromise walk $H_\alpha$ incurs, at each vertex it occupies, the weighted relative entropy of its next step to each walker's.
On the Les Mis\'erables network five characters, Valjean, Marius, Gavroche, Javert and Th\'enardier, account for $49\%$ of the $0.0214$ nats per step of the three walkers.

\begin{proposition}[Terminal and bulk limits]
\label{prop:coalescent_limits}
Let $\alpha\in\R^N_+$ and $\mu_\alpha\neq0$, and let $T_\alpha$ be primitive: some power of $T_\alpha$ has every entry positive.
Let $\ell,r>0$ satisfy $\ell^\top T_\alpha=\rho(T_\alpha)\,\ell^\top$, $T_\alpha r=\rho(T_\alpha)\,r$ and $\sprod{\ell}{r}=1$, and let $\rho_2(T_\alpha)$ be the largest modulus of an eigenvalue of $T_\alpha$ other than $\rho(T_\alpha)$, or $0$ if there is none.
Then $Z_t(\alpha)>0$ for every $t\ge0$, and for every $\kappa\in(\rho_2(T_\alpha)/\rho(T_\alpha),1)$ there is a constant $C$ such that, for all $0\le s\le t$ and $x\in V$,
\begin{enumerate}[label=(\roman*)]
  \item $\bigl|Q^\alpha_t(X_t=x)-\ell(x)/\sprod{\ell}{\one}\bigr|\le C\kappa^t$;
  \item $\bigl|Q^\alpha_t(X_s=x)-\ell(x)r(x)\bigr|\le C\kappa^{\min(s,t-s)}$, and $\ell(x)r(x)=\pi_\alpha(x)$;
  \item $\bigl|\mathcal C_{t+1}(\alpha)-\mathcal C_t(\alpha)+\log\rho(T_\alpha)\bigr|\le C\kappa^t$.
\end{enumerate}
\end{proposition}

\noindent The weights $\pi_\alpha$ of the per-vertex split \eqref{eq:pressure_vertices} are the bulk limit, the marginal far from both ends of the path, while the increments of Theorem~\ref{thm:predictive} average $\zeta^\alpha_t$ over the terminal law, whose limit is $\ell/\sprod{\ell}{\one}$.
The bounds can fail at $\kappa=\rho_2(T_\alpha)/\rho(T_\alpha)$ itself, since a Jordan block of $T_\alpha$ at an eigenvalue of that modulus can add a factor polynomial in $t$.
Irreducibility does not suffice: on the star of Appendix~\ref{app:worked_star}, where $T_\alpha$ has period two, the increments alternate between $\log\tfrac54$ and $0$, and only their average converges, to $-\log\rho(T_\alpha)=\tfrac12\log\tfrac54$ as in Proposition~\ref{prop:pressure}.

\section{Notes}
\label{app:notes}

\pnote{note:gflownet}On a directed acyclic graph the terminally constrained relative-entropy projection is a Doob transform of the reference by a backward desirability recursion \cite{todorov2006linearly,chertkov2025samplingdecisions}.
When the reference is the uniform path measure, the projection's kernel is the forward policy of the maximum-entropy generative flow network (GFlowNet), whose backward policy makes every path from the initial state to a given terminal state equally likely \cite{mohammadpour2024maxentgfn}.

\pnote{note:wl}Aggregation-based graph neural networks distinguish no more graphs than the Weisfeiler--Lehman test \cite{xu2019gin}.
The predictive coincidence kernel of Theorem~\ref{thm:predictive} inherits that bound when its kernels are the simple and maximal-entropy walks of the bare graph.
More generally, it inherits the bound whenever each transition probability depends only on adjacency and the stable Weisfeiler--Lehman colors of the two endpoints, since its value at a vertex is then a function of the vertex's color.

\pnote{note:pool}The logarithmic opinion pool, the normalized weighted geometric mean of the experts' laws, is the only externally Bayesian pooling rule under regularity conditions \cite{genest1984}.
It is also the optimal aggregate under a relative-entropy score against each expert's law \cite{abbas2009klloglinearpool}.
That pool is the optimizer of the same problem posed on a finite state space (Corollary~\ref{cor:mixed}).

\pnote{note:transfer}The Sinkhorn rate and sensitivity of Section~\ref{sec:certificates} govern both couplings: the Schr\"odinger coupling of the bridge and the entropically regularized transport plan of the same optimizer at $\beta>0$.
Replacing the terminal reward of the free-energy walk's backward recursion by a data-determined Schr\"odinger potential turns that walk, and at $\beta=0$ the maximal-entropy walk, into its endpoint-constrained finite-horizon form, the Schr\"odinger bridge with that walk as reference (Appendix~\ref{sec:weighted_ferank}).
A geometric mixture of bridges is again a bridge, with the geometric means of the interior weights and of the factors as its interior weights and factors (Proposition~\ref{prop:closure}).

\pnote{note:randomtimes}The coalescent partition function can also be read at a random time $\tau$ of the walk.
The variational identity of Corollary~\ref{cor:mixed} then gains one term, the expected logarithm of an anticipation martingale.
For a statistic monitored at $\tau$, that term is the peeking penalty \cite[Lemma~7.4, Theorems~7.5 and~7.6]{balsubramani2026trajectories}.
The construction uses the graph only through the walk's filtration.
The anticipation term vanishes for a stopping time and for an almost surely finite pseudo-stopping time \cite{balsubramani2026trajectories,NY05}.

\section{The path-space problem and its specializations}
\label{app:frame}

The four computations of Section~\ref{sec:tools} are Gibbs optimizers of one variational problem on path space.

\subsection{The path-space Gibbs problem}
\label{sec:identity}

The results stated in this appendix are proved in Appendix~\ref{app:proofs}, except Theorems~\ref{thm:gibbs_var} and~\ref{thm:dyn_SB} and Proposition~\ref{prop:merw_gibbs}, which are classical and are cited where they stand.

The log-partition function of any positive measure equals a variational optimum over probability laws; the gap the optimum closes is an exact relative entropy.
Every construction below is that variational optimum on graph path space with a different choice of factor.
MERW is the long-horizon limit of the no-factor case, which is uniform on the paths of each length.
The graph Schr\"odinger bridge is the endpoint-factor case, with a pair of boundary weights.
Graph entropic transport adds a cost factor, a Boltzmann weight on edge costs, to the bridge's pair of boundary weights.

\begin{theorem}[Gibbs variational formula for finite measures]
\label{thm:gibbs_var}
Let $\mu$ be a finite positive measure on a measurable space $(\mathcal{X},\mathcal{A})$ and let $g:\mathcal{X}\to[0,\infty)$ be measurable with $0 < Z := \int g\,d\mu < \infty$.
Then, with the convention $0\log 0 = 0$ and with the bracket read as the single integral $\E_Q[\log\{g/(dQ/d\mu)\}]$, whose integrand is defined $Q$-almost surely,
\begin{equation}\label{eq:gibbs}
  \log Z
  \;=\;
  \sup_{Q \ll \mu}\Bigl\{\E_Q[\log g] - \KL(Q\|\mu)\Bigr\}
\end{equation}
where the supremum ranges over all probability measures $Q$ on $(\mathcal{X},\mathcal{A})$ that are absolutely continuous with respect to~$\mu$.
That integral is defined for every such $Q$.
The supremum is attained by a unique maximizer, $\frac{dQ^\star}{d\mu} = g/Z$,
which is the \emph{Gibbs law} associated with the factor~$g$.
\end{theorem}

The theorem is the Donsker--Varadhan variational formula and is classical \cite{dembo1998b,csisz1975idivergenceb}.
It is stated as in the pathwise coincidence framework~\cite{balsubramani2026trajectories}.

The \emph{mixed} version allows multiple factors.

\begin{corollary}[Mixed coincidence identity]
\label{cor:mixed}
Let $\Pi_1,\ldots,\Pi_N$ be positive measurable functions and $\alpha\in\R^N$ with $0 < Z(\alpha) := \int \prod_{i=1}^N \Pi_i^{\alpha_i}\,d\mu < \infty$.
Then, with the bracket read as the single integral $\E_Q[\log\{\prod_i\Pi_i^{\alpha_i}/(dQ/d\mu)\}]$,
\begin{equation}\label{eq:mixed}
  \log Z(\alpha)
  = \sup_{Q\ll\mu}\left\{\sum_{i=1}^N \alpha_i \E_Q[\log\Pi_i]
    - \KL(Q\|\mu)\right\}
\end{equation}
with optimizer $dQ^\star_\alpha/d\mu \propto \prod_i \Pi_i^{\alpha_i}$.
\end{corollary}

\noindent The corollary also comes from the pathwise coincidence calculus of~\cite{balsubramani2026trajectories}. Appendix~\ref{app:proofs} derives it from Theorem~\ref{thm:gibbs_var}.

\begin{proposition}[Thermodynamic structure]
\label{prop:thermo}
Let $\Lambda := \operatorname{int}\{\alpha\in\R^N : 0 < Z(\alpha) < \infty\}$ be the interior of the effective domain of the partition function.
The function $\Phi:\Lambda\to\R$, $\Phi(\alpha) := \log Z(\alpha)$, is real-analytic and convex, with
\[
  \frac{\partial\Phi}{\partial\alpha_i}
  = \E_{Q^\star_\alpha}[\log\Pi_i],
  \qquad
  \frac{\partial^2\Phi}{\partial\alpha_i\partial\alpha_j}
  = \Cov_{Q^\star_\alpha}(\log\Pi_i,\log\Pi_j)
\]
In particular, $s\mapsto\Phi(\alpha+s)-\Phi(\alpha)$ is the cumulant-generating function of the random vector $(\log\Pi_1,\ldots,\log\Pi_N)$ under the optimizer~$Q^\star_\alpha$, and $\Phi$ is strictly convex on $\Lambda$ unless some nontrivial linear combination of $\log\Pi_1,\ldots,\log\Pi_N$ is constant on the support of every $Q^\star_\alpha$.
\end{proposition}

The effective domain in Proposition~\ref{prop:thermo} is convex by H\"older's inequality but need not be open; on a finite path space it is all of $\R^N$.

The three constructions are points of the $\alpha$-family.
Each point $Q^\star_\alpha$ is in turn the law closest in relative entropy to $\mu$ among the laws $Q$ that share its moments $\E_Q[\log\Pi_i]$ (Corollary~\ref{cor:mixed}).
The converse, for constraints met by a law of full support, is Csisz\'ar's I-projection theorem \cite{csisz1975idivergenceb}, in the form of \cite[Theorem~3.2 and Remark~3.1]{csiszar2004information}.
Its uniform-reference case is the maximum-entropy principle of \cite{jaynes1957informationc}.

\begin{proposition}[Constrained path laws of full support are points of the $\alpha$-family]
\label{prop:axis-representation}
Let $R$ be a reference path measure with $R(\gamma)>0$ on a finite path set, and let $Q^\star$ minimize $\KL(Q\|R)$ over the probability laws satisfying finitely many linear constraints $\E_Q[\Pi_i]=c_i$, $i=1,\dots,N$.
If some law satisfying the constraints is strictly positive on every path, then $Q^\star$ exists, is unique, and is a point of the exponential family generated by $R$,
\begin{equation}\label{eq:axis-representation}
  Q^\star(\gamma)\;=\;\frac{R(\gamma)\,\exp\bigl(\sum_i\lambda_i\Pi_i(\gamma)\bigr)}{Z(\lambda)},
  \qquad \lambda\in\R^N\ \text{the multipliers of the active constraints}
\end{equation}
i.e.\ a point of the $\alpha$-family of Corollary~\ref{cor:mixed} generated by the factors $e^{\Pi_i}$, with $\alpha=\lambda$.
\end{proposition}

\noindent The constraints can fix endpoint marginals, expected edge costs, expected occupation numbers, or any mixture of these.
The linear-constraint optimizer is exponential-additive in the $\Pi_i$, while the power-product form of Corollary~\ref{cor:mixed} is additive in the $\log\Pi_i$, so the two families agree only under the substitution $\Pi_i\mapsto\log\Pi_i$.

\noindent The maximal-entropy walk, the graph Schr\"odinger bridge and graph entropic transport are then the three choices of constraint: none, endpoint marginals, and endpoint marginals together with an expected cost.
The three-way unification rests on the converse direction.
A new graph construction defined as ``minimum relative entropy to a reference subject to such-and-such expectations'' is already in the family whenever some law meeting those expectations charges every path.
In \eqref{eq:axis-representation} the maximal-entropy walk has no multiplier, the bridge has a pair of endpoint potentials, and entropic transport has that pair together with the scalar conjugate to the expected cost.

The graph specializations stated below follow from Theorem~\ref{thm:gibbs_var} and Corollary~\ref{cor:mixed} together with the Perron--Frobenius theory of non-negative matrices.

\subsection{Maximal-entropy random walks as Gibbs optimizers}
\label{sec:MERW}

The maximal-entropy walk is the case $\beta=0$ of the problem, where the only factor is the adjacency matrix itself.
Its kernel is a Doob $h$-transform of $A$ by the Perron eigenvector, so the walk is determined by spectral data alone.
On an undirected graph its stationary law is proportional to the squared eigenvector components, the discrete counterpart of Born's rule.
Attaching a Boltzmann weight to edge costs deforms the walk into the free-energy walk, the reference measure on which the bridge and transport constructions are built.

Let $G = (V,E)$ be a finite, strongly connected, aperiodic directed graph on $n$ vertices with adjacency matrix $A\in\{0,1\}^{n\times n}$.

\subsubsection{Path counting and the adjacency partition function}

The number of length-$t$ paths of a graph is itself a partition function.
Its exponential growth rate is the topological entropy, the largest entropy rate of a walk on the graph, attained by the maximal-entropy walk.

A path of length $t$ is a sequence $\gamma = (x_0,x_1,\ldots,x_t)$ with $A(x_s,x_{s+1})=1$ for all~$s$.
The total number of paths of length~$t$ is $Z_t := \one^\top A^t \one = \sum_{x,y} A^t(x,y)$.
By the Perron--Frobenius theorem~\cite{horn2013}, $A$ has a unique largest real eigenvalue $\lambda_1 > 0$ with positive right and left eigenvectors $\psi,u > 0$ satisfying $A\psi = \lambda_1\psi$, $u^\top A = \lambda_1 u^\top$,
and $\sprod{u}{\psi} = 1$.
Then $A^t(x,y) = \lambda_1^t[\psi(x)\,u(y) + o(1)]$ and $\frac{1}{t}\log Z_t \to \log\lambda_1$.

\subsubsection{MERW as a Gibbs law on path space}

MERW is the long-horizon limit of the optimizer with no factor beyond the adjacency.
That optimizer spreads its probability uniformly over all valid paths of a given length.

Equip the set of paths of length~$t$ with the counting measure $\mathfrak m_t(\gamma) = 1$ for valid paths.
The Gibbs formula \eqref{eq:gibbs} with $g \equiv 1$ applied to $\mathfrak m_t$ gives
\begin{equation}\label{eq:merw_var}
  \log Z_t = \sup_Q \{-\KL(Q\|\mathfrak m_t)\} = \sup_Q H_{\mathfrak m_t}(Q)
\end{equation}
where $H_{\mathfrak m_t}(Q) = -\sum_\gamma Q(\gamma)\log Q(\gamma)$ is the Shannon entropy.
The unique optimizer is the uniform distribution on valid paths:
$Q^\star_t(\gamma) = 1/Z_t$.

The \emph{maximal-entropy random walk} is the Markov chain whose kernel is the limit of the one-step conditionals of $Q^\star_t$ as the number of steps left to the horizon grows.
Its transition matrix is
\begin{equation}\label{eq:merw_transition}
  P_{\mathrm{MERW}}(x,y)
  = \frac{A(x,y)}{\lambda_1}\,\frac{\psi(y)}{\psi(x)}
\end{equation}

\begin{proposition}[MERW as a Gibbs optimizer]
\label{prop:merw_gibbs}
The kernel \eqref{eq:merw_transition} uniquely maximizes the entropy rate $h(P) = -\sum_{x,y}\pi_P(x)P(x,y)\log P(x,y)$, with $\pi_P$ the stationary law of $P$, over all walks on~$G$.
The maximum entropy rate equals $\log\lambda_1$.
The stationary distribution is
\begin{equation}\label{eq:merw_stationary}
  \pi_{\mathrm{MERW}}(x) = u(x)\,\psi(x)
\end{equation}
For undirected graphs ($A = A^\top$), the choice $u = \psi$ is admissible, so $\pi_{\mathrm{MERW}}(x) \propto \psi(x)^2$, the discrete Born rule.
\end{proposition}

The proposition is classical.
The stationary walk with this kernel is the Parry measure of the graph \cite[Theorems~4 and~5]{parry1964intrinsicb}, introduced on networks as the maximal-entropy random walk \cite{burda2009localization}.

\noindent The boundary repulsion exhibited by this walk is already visible on the path graph $P_n$.
The path graph is periodic, but the product form \eqref{eq:merw_stationary} needs only irreducibility (Proposition~\ref{prop:nonrev_born_exact}).
There the MERW stationary law $\pi_{\mathrm{MERW}}(k)\propto\sin^2(k\pi/(n+1))$ is smallest at the endpoints, while the degree-proportional law of the simple random walk (SRW) stays near-uniform.
This is the simplest case of MERW localization in the interior, which grows stronger on heterogeneous graphs.
Appendix~\ref{app:worked_path} carries out the computation.

The identification $\pi_{\mathrm{MERW}}\propto\psi^2$ is a direct discrete analogue of Born's rule in quantum mechanics.
Row-stochasticity of a Doob kernel $A(x,y)\tilde\psi(y)/(c\,\tilde\psi(x))$ with $\tilde\psi>0$ forces $\tilde\psi\propto\psi$ and $c=\lambda_1$, so the row-sum constraint selects the amplitude.
On a connected undirected graph, stationarity of that kernel then selects $\psi^2$ as the probability.
The argument that a \emph{squared amplitude} is the normalizable quantity, and therefore the probability, appears already in the form Born introduced it for collision processes \cite{born1983quantum}.
It has been re-derived from many angles since, including on graphs \cite{burda2009localization,faber2024stationary}.
In the coincidence calculus it is a forced consequence of the path-space Gibbs identity.
Equation~\eqref{eq:merw_var} fixes a uniform-on-paths optimizer, and the left/right Perron eigenvectors of the path-counting operator each appear once in the forward/backward marginal product $\pi_{\mathrm{MERW}}=u\psi$, which collapses to $\psi^2$ on undirected graphs.

The product form~\eqref{eq:merw_stationary} also covers non-reversible oriented edge flows.
Appendix~\ref{app:further_specializations} gives the condition under which the product collapses to a squared amplitude, and the order of the departure near that condition.

\subsubsection{Weighted graphs and the free-energy walk}
\label{sec:weighted_ferank}

For a weighted graph, setting $W_\beta(x,y) = A(x,y)\,e^{-\beta U(x,y)}$ for edge energies $U(x,y)$, the edge costs $c(x,y)$ of Section~\ref{sec:tools}, gives
\[
  Z^{U}_t(\beta) = \one^\top W_\beta^t \one
  = \sum_\gamma e^{-\beta \sum_{s=0}^{t-1} U(x_s,x_{s+1})}
\]
At $\beta=0$ the weights reduce to $A$, so $Z^{U}_t(0)=Z_t$ is the path count.

The variational principle of Theorem~\ref{thm:free_energy_var} is stated in \cite[Section~IV]{delvenne2011centralityc} on the complete directed graph with self-loops, with two energy levels and unit temperature.
Its $\beta=0$ case, the maximal-entropy walk on a strongly connected aperiodic graph, is in \cite[Section~III]{delvenne2011centralityc}.
In large-deviation form, the theorem's variational principle is the driven-process representation of \cite[Appendix~C]{chetrite2015variational}.

\begin{theorem}[Free-energy variational principle]
\label{thm:free_energy_var}
Let $W_\beta$ be irreducible and aperiodic with Perron eigenvalue $\rho(\beta)$, right eigenvector $\psi_\beta$, and left eigenvector $u_\beta$ normalized by $\sprod{u_\beta}{\psi_\beta}=1$.  Then
\begin{equation}\label{eq:free_energy_principle}
  \log\rho(\beta)
  \;=\;
  \sup_{P}\bigl\{h(P) - \beta\,\E_{\pi_P,P}[U]\bigr\}
\end{equation}
where the supremum ranges over all ergodic Markov kernels $P$ on $G$ with $\pi_P P=\pi_P$, $h(P)$ is the entropy rate, and $\E_{\pi_P,P}[U]=\sum_{x,y}\pi_P(x)P(x,y)U(x,y)$.
The unique maximizer is the \emph{free-energy walk}:
\begin{equation}\label{eq:free_energy_transition}
  P_\beta(x,y)
  = \frac{W_\beta(x,y)}{\rho(\beta)}\,
    \frac{\psi_\beta(y)}{\psi_\beta(x)}
\end{equation}
with stationary distribution $\pi_\beta(x) = u_\beta(x)\psi_\beta(x)$.
\end{theorem}

\paragraph{Free-energy walk and graph thermodynamics.}
On the complete directed graph with self-loops and two energy levels, Delvenne and Libert \cite{delvenne2011centralityc} call the stationary distribution $\pi_\beta$ of \eqref{eq:free_energy_transition} the \emph{Free Energy Rank}.
For a general graph $G$, $\pi_\beta$ at $\beta=0$ is $\pi_{\mathrm{MERW}}$, their \emph{Entropy Rank}; as $\beta\to\infty$ it concentrates on the vertices of the cycles of minimum mean energy.
This interpolation is a one-parameter family of Gibbs laws, with $\log\rho(\beta)$ as the convex pressure and $-\partial\log\rho/\partial\beta = \E_{\pi_\beta,P_\beta}[U]$ as the expected energy.
By the eigenvalue-perturbation identity in the proof of Proposition~\ref{prop:pressure_basic}(iii), the graph heat capacity $\beta^2\,\partial^2\log\rho/\partial\beta^2$ is $\beta^2$ times the \emph{asymptotic} (Green--Kubo) variance of the edge energy $U$ along the $\beta$-tilted walk.
That variance is the one-step variance $\mathrm{Var}_{\pi_\beta,P_\beta}(U)$ plus its temporal autocovariances.
It vanishes at every $\beta$ when $U$ is a constant plus a coboundary $\phi(y)-\phi(x)$ on the edges, as in Proposition~\ref{prop:pressure_basic}(iii), and is positive at every $\beta$ otherwise.

\paragraph{Backward-recursion recipe.}
Finite-horizon simulation and the Schr\"odinger bridge problem (SBP) both use a backward recursion.
Given a weight matrix~$W_\beta$ and a terminal reward $b:V\to(0,\infty)$:
\begin{enumerate}[leftmargin=1.5em,itemsep=0.2em]
  \item Initialize $\varphi_T = b$.
  \item For $t = T{-}1, T{-}2,\ldots,0$, compute $\varphi_t(x) = \sum_y W_\beta(x,y)\,\varphi_{t+1}(y)$.
  \item Use transitions $P_t(x,y) = W_\beta(x,y)\,\varphi_{t+1}(y)/\varphi_t(x)$.
\end{enumerate}
The stationary free-energy walk corresponds to $b=\psi_\beta$, which renders $\varphi_t\propto\rho(\beta)^{T-t}\psi_\beta$ and freezes the kernels in time.
At $\beta=0$ this walk is the maximal-entropy walk.

The free-energy walk fixes the \emph{interior} of the path law: the edge weights, and through them where mass flows.
Its endpoint data remain free.
Constraining both endpoint marginals while staying closest in relative entropy to this interior reference is exactly the Schr\"odinger bridge problem.
The backward recursion above is already its computational skeleton.
The bridge replaces the terminal reward $b$ with a data-determined backward potential and re-runs the same recursion.

\subsection{Schr\"odinger bridges on finite graphs}
\label{sec:SB}

The Schr\"odinger bridge encodes its marginal constraints as a pair of boundary factors.
The laws of that form make up a class closed under relative-entropy barycenters and under rebridging, that is, solving a new bridge with a member of the class as the reference.
Every Markov walk on the graph is a member, so the class contains every dynamic bridge with a Markov prior on the graph, whatever its endpoints.
A single variational problem over boundary factors reaches every member of the class, with no need for one argument per instance.

\subsubsection{The boundary-weighted graph Gibbs law}
\label{def:boundary_gibbs}

Fix a horizon $T \in \N$ and non-negative matrices $W_t \in \R_+^{V\times V}$, $t=0,\ldots,T{-}1$, supported on~$E$.
The feasible path space is $\Gamma_{0:T} = \bigl\{x_{0:T}\in V^{T+1} : W_t(x_t,x_{t+1})>0,\; 0\le t<T\bigr\}$.
Let $f_0,g_T:V\to[0,\infty)$ be boundary functions.

\medskip\noindent With those fixed, define the partition function $Z_T(W,f,g) := \sum_{x_{0:T}\in\Gamma_{0:T}} f_0(x_0)\prod_t W_t(x_t,x_{t+1})\,g_T(x_T)$.
It is finite.
The data $W,f_0,g_T$ are \emph{admissible} when $Z_T(W,f,g)>0$, which we assume throughout.
For strictly positive $f_0$ and $g_T$ this says only that $W_0\cdots W_{T-1}$ has a nonempty support.
The associated \emph{boundary-weighted graph Gibbs law} is
\begin{equation}\label{eq:boundary_weighted}
  Q_T^{W,f,g}(x_{0:T})
  = \frac{1}{Z_T(W,f,g)}\,
    f_0(x_0)\prod_{t=0}^{T-1}W_t(x_t,x_{t+1})\,g_T(x_T)
\end{equation}
viewed as a probability measure on the feasible path space $\Gamma_{0:T}$.
The class $\mathcal{G}_T:=\{Q_T^{W,f,g}: W,f_0,g_T\text{ admissible}\}$ contains every boundary-constrained graph Gibbs law.
It is closed under endpoint-factor multiplication (Proposition~\ref{prop:bridge_of_bridge}), under relative-entropy barycenters (Proposition~\ref{prop:closure}), and under conditioning on $(X_0,X_T)=(i,j)$.

By the Gibbs variational formula on the counting measure on $\Gamma_{0:T}$, $Q_T^{W,f,g}$ uniquely maximizes $\E_Q[\log f_0(X_0) + \sum_t \log W_t(X_t,X_{t+1}) + \log g_T(X_T)]
+ \ent(Q)$.

\begin{proposition}[Doob-transform representation]
\label{prop:doob}
Let $f_0,g_T:V\to[0,\infty)$ with $Z_T(W,f,g)>0$, and let $Q_T^{W,f,g}$ be the law \eqref{eq:boundary_weighted}.
Define backward potentials by $g_t = W_t g_{t+1}$ for $t=T-1,\ldots,0$, starting from the boundary function $g_T$, and forward potentials by $f_{t+1} = W_t^\top f_t$ for $t=0,\ldots,T-1$, starting from $f_0$.
Then:
\begin{enumerate}[label=(\roman*)]
  \item $Z_T(W,f,g) = \sprod{f_t}{g_t}$ for every~$t$.
  \item The marginal is $\mu_t(x) = f_t(x)g_t(x)/Z_T(W,f,g)$.
  \item The process is Markov with transition kernels
    \begin{equation}\label{eq:bridge_kernel}
      P_t(x,y) = \frac{W_t(x,y)\,g_{t+1}(y)}{g_t(x)}
    \end{equation}
    at every $x$ with $\mu_t(x)>0$, and with any probability row $P_t(x,\cdot)$ at every $x$ with $\mu_t(x)=0$.
\end{enumerate}
\end{proposition}

\subsubsection{The dynamic Schr\"odinger bridge}

The dynamic bridge is the path law that matches two prescribed endpoint marginals with the least relative entropy to a prior.
Its multiplicative form $\hat{f}(x_0)\,\hat{g}(x_T)\,R(\gamma)$ is precisely the endpoint-factor case of the path-space problem: one boundary weight at each end, and the prior in between.

Let $R(x_{0:T}) = \nu(x_0)\prod_{t=0}^{T-1}K_t(x_t,x_{t+1})$ be a prior Markov law.
Given marginals $\mu_0,\mu_T\in\cP(V)$, the dynamic SBP is
\begin{equation}\label{eq:dyn_SB}
  \hat{P} = \argmin\bigl\{\KL(P\|R) : P_0=\mu_0,\;P_T=\mu_T\bigr\}
\end{equation}

The bridge is a boundary-weighted Gibbs law, with a dual variational form.

\begin{theorem}[Dynamic SBP from path-space coincidence]
\label{thm:dyn_SB}
Let $\mathsf{K}_T:=K_0K_1\cdots K_{T-1}$ be the $T$-step kernel of $R$.
Assume that $\nu>0$ on $\mathrm{supp}(\mu_0)$ and that $\mathsf{K}_T(x_0,x_T)>0$ for every pair $(x_0,x_T)\in\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$.
Then the solution of \eqref{eq:dyn_SB} takes the form
\begin{equation}\label{eq:SB_solution}
  \hat{P}(\gamma) = \hat{f}(x_0)\,\hat{g}(x_T)\,R(\gamma)
\end{equation}
The Schr\"odinger factors $\hat{f},\hat{g}:V\to[0,\infty)$ are strictly positive on $\mathrm{supp}(\mu_0)$ and $\mathrm{supp}(\mu_T)$ respectively and satisfy the system
\begin{equation}\label{eq:schrodinger_system}
  \mu_0(x) = \hat{f}(x)\,[\mathsf{K}_T\hat{g}](x)\,\nu(x),
  \qquad
  \mu_T(y) = \hat{g}(y)\,[\mathsf{K}_T^{\top}(\hat{f}\cdot\nu)](y)
\end{equation}
Each factor can be chosen to vanish off the support of its marginal.
A zero of $\mu_0$ at a state $x$ with $\nu(x)>0$ and $[\mathsf{K}_T\hat g](x)>0$ forces $\hat f(x)=0$.
When $\nu>0$ on $V$ and no column of $\mathsf{K}_T$ vanishes, factors strictly positive on all of $V$ exist exactly when $\mu_0,\mu_T$ have full support.
The Gibbs identity gives the dual:
\begin{equation}\label{eq:sb_dual}
  \inf_{Q:\,Q_0=\mu_0,\,Q_T=\mu_T}\KL(Q\|R)
  = \sup_{\phi,\eta}\bigl\{
    \sprod{\phi}{\mu_0}+\sprod{\eta}{\mu_T}
    - \log \E_R[e^{\phi(X_0)+\eta(X_T)}]\bigr\}
\end{equation}
\end{theorem}

The theorem is classical \cite{leonard2014survey,chen2016entropicb,chen2017robust}.
It is stated here for a reference walk on a graph, with kernels $K_t$ that may change with $t$; when $K_t\equiv K$, $\mathsf{K}_T=K^T$.
Its hypothesis holds when $\nu>0$ and $\mathsf{K}_T$ is entrywise positive.
With $\nu>0$ on $\mathrm{supp}(\mu_0)$, a coupling of $\mu_0,\mu_T$ supported on the reach set $\{(x_0,x_T):\mathsf{K}_T(x_0,x_T)>0\}$ is enough for a finite minimum, but the minimizer can then fail to factorize.
For instance, take the states $\{0,1\}$, $K=\bigl(\begin{smallmatrix}1/2&1/2\\0&1\end{smallmatrix}\bigr)$, $T=2$ and $\nu=\mu_0=\mu_T$ uniform.
The only feasible coupling is the diagonal one.
Every product form with positive mass on both diagonal pairs also puts positive mass on the pair $(0,1)$.

\begin{corollary}[Forward-backward Schr\"odinger system]
\label{cor:schrodinger_system}
The bridge marginals are $\mu_t(x) = \hat{\varphi}_t(x)\,\varphi_t(x)$.
The bridge kernels are $K_t^*(x,y) = K_t(x,y)\,\varphi_{t+1}(y)/\varphi_t(x)$ at every $x$ with $\varphi_t(x)>0$,
with any probability row $K_t^*(x,\cdot)$ at every $x$ with $\varphi_t(x)=0$,
where $\varphi_T = \hat{g}$, $\varphi_t = K_t\varphi_{t+1}$, and $\hat{\varphi}_0 = \hat{f}\cdot\nu$,
$\hat{\varphi}_{t+1} = K_t^\top \hat{\varphi}_t$.
The endpoint constraints are $\hat{\varphi}_0 \odot \varphi_0 = \mu_0$,
$\hat{\varphi}_T \odot \varphi_T = \mu_T$.
\end{corollary}

\noindent The recursions give $\varphi_0=\mathsf{K}_T\hat g$ and $\hat{\varphi}_T=\mathsf{K}_T^{\top}(\hat f\cdot\nu)$, so the two equations of \eqref{eq:schrodinger_system} are the two endpoint constraints.

The bipartite graph $K_{2,2}$ provides a small finite instance where Sinkhorn converges in a single iteration.
Take $K_{2,2}$ with left side $\{a_1,a_2\}$ and right side $\{b_1,b_2\}$ and all four cross-edges present.
The graph is $2$-regular. The reference is its simple random walk:
each vertex transitions uniformly to its two opposite-side neighbors.
In the block ordering $(a_1,a_2,b_1,b_2)$ the reference kernel is therefore the block-antidiagonal stochastic matrix
\begin{equation*}
  K = \begin{pmatrix} 0 & \tfrac{1}{2}J \\[3pt] \tfrac{1}{2}J & 0 \end{pmatrix},
  \qquad J = \one\one^\top \in \R^{2\times 2}
\end{equation*}
with uniform stationary law.  Set $T=2$ and fix endpoint marginals $\mu_0 = (p_0,1-p_0)$ and $\mu_2 = (p_2,1-p_2)$, \emph{both on the left side}, with $p_0,p_2\in(0,1)$.
Bipartite parity forces a two-step walk that starts on the left to return to the left, so at the even horizon $T=2$ the left side is the only reachable support for $\mu_2$.
The two-step kernel is block-diagonal,
$K^2 = \diag\!\bigl(\tfrac{1}{2}J,\,\tfrac{1}{2}J\bigr)$, and its left-side block $\mathsf{K}_{\mathrm L} := \tfrac{1}{2}J = \tfrac{1}{2}\one\one^\top$ is the constant $2\times 2$ matrix (two steps from the left, the walk is uniform on the left).
Here the prior $\nu$ is absorbed into $\hat f$, which stands for the product $\hat f\cdot\nu$ of \eqref{eq:schrodinger_system}.
The Schr\"odinger system $\mu_0 = \hat f \odot (\mathsf{K}_{\mathrm L}\hat g)$,
$\mu_2 = \hat g \odot (\mathsf{K}_{\mathrm L}^\top \hat f)$ has the closed-form solution $\hat f \propto \mu_0$,
$\hat g \propto \mu_2$ (with the common normalization $\sum_x\hat f(x)\sum_y\hat g(y) = 2$).
The bridge has the rank-one endpoint coupling $\mu_0 \otimes \mu_2$ on the left side.
For every pair of endpoints it passes through each right vertex with probability $\tfrac12$.
The strict-positivity hypothesis of Proposition~\ref{prop:hilbert_contract} is met by $\mathsf{K}_{\mathrm L}$ being constant, so its Birkhoff contraction coefficient $\lambda(\mathsf{K}_{\mathrm L})$, defined there, is $0$.
The iteration is exact at $k=1$.
Each product with $\mathsf{K}_{\mathrm L}$ is a constant vector, so the first update gives $\hat f^{(1)}\propto\mu_0$ and $\hat g^{(1)}\propto\mu_2$, the closed-form solution.

\begin{algorithm_env}[Sinkhorn iteration for graph SBP]
\label{alg:sinkhorn}
On finite graphs, the Schr\"odinger system is solved by alternating Gibbs projections:
\begin{enumerate}[label=\arabic*.]
  \item Initialize $g^{(0)}_T \equiv 1$.
  In steps 2(b) and 2(d) a quotient $0/0$ is read as $0$, so the updated factors vanish off the supports of their marginals.
  \item For $k = 0,1,2,\ldots$:
  \begin{enumerate}[label=(\alph*)]
    \item Backward pass: $\varphi^{(k)}_t = K_t \cdots K_{T-1}
      g^{(k)}_T$.
    \item Update source factor: $f^{(k+1)}_0(x) =
      \mu_0(x)/[\nu(x)\,\varphi^{(k)}_0(x)]$.
    \item Forward pass: $\hat{\varphi}^{(k+1)}_t =
      K_{t-1}^\top \cdots K_0^\top [f^{(k+1)}_0 \cdot \nu]$.
    \item Update target factor: $g^{(k+1)}_T(y) =
      \mu_T(y)/\hat{\varphi}^{(k+1)}_T(y)$.
  \end{enumerate}
  \item Under the hypothesis of Theorem~\ref{thm:dyn_SB}, the iteration converges, on $\mathrm{supp}(\mu_0)$ and $\mathrm{supp}(\mu_T)$ respectively, to the Schr\"odinger factors $(\hat{f},\hat{g})$, which are unique there up to multiplying $\hat f$ by a positive constant and $\hat g$ by its reciprocal.
\end{enumerate}
Convergence is guaranteed by Hilbert metric contractivity of the iterated projections \cite{chen2016modeling}.
\end{algorithm_env}

\subsubsection{Closure under relative-entropy barycenters}

A geometric (log-linear) mixture of bridges is again a bridge: the bridge class is closed under its pooling operation.
Pooling bridges fitted to different endpoint constraints therefore needs no re-solve: the pooled law's factors are read off as the geometric means of the constituent factors. Its endpoint marginals are set by those factors and in general differ from the arithmetic and the geometric mixture of the constituent marginals with the same weights.
This closed-form tractability is a property of the entropic geometry:
Wasserstein barycenters of distributions on $\R^d$, by contrast, are NP-hard to compute when the dimension $d$ is part of the input~\cite{altschuler2022wasserstein}.

\begin{proposition}[Geometric closure]
\label{prop:closure}
Let $Q^{(i)}=Q_T^{W^{(i)},f^{(i)},g^{(i)}}$, $i=1,\ldots,m$, and $\alpha\in\Delta_m$.
Use the conventions $0^0:=0$ and $\alpha_i\KL(Q\|Q^{(i)}):=+\infty$ whenever $Q$ is not absolutely continuous with respect to $Q^{(i)}$, also when $\alpha_i=0$.
Define geometric means $W_t^\alpha(x,y)=\prod_i W_t^{(i)}(x,y)^{\alpha_i}$,
$f_0^\alpha=\prod_i (f_0^{(i)})^{\alpha_i}$,
$g_T^\alpha=\prod_i (g_T^{(i)})^{\alpha_i}$, and assume $Z_T(W^\alpha,f^\alpha,g^\alpha)>0$.
Then the relative-entropy barycenter $\argmin_Q \sum_i \alpha_i \KL(Q\|Q^{(i)})$ is exactly $Q_T^{W^\alpha,f^\alpha,g^\alpha}$, with the mixed log-partition function given by
\begin{equation}\label{eq:mixed_graph_pressure}
  \log \sum_\gamma \prod_i Q^{(i)}(\gamma)^{\alpha_i}
  = \log Z_T(W^\alpha,f^\alpha,g^\alpha)
    - \sum_i \alpha_i \log Z_T(W^{(i)},f^{(i)},g^{(i)})
\end{equation}
\end{proposition}

\begin{proposition}[Bridge of a bridge]
\label{prop:bridge_of_bridge}
Start from $Q = Q_T^{W,f,g}$.  If we solve a new endpoint-fitting problem with reference $Q$ and additional endpoint factors $\tilde{f}_0,\tilde{g}_T$, the resulting bridge is $Q_T^{W,f\tilde{f},g\tilde{g}}$.
In particular, rebridging acts by boundary-factor multiplication, and iterated Sinkhorn on the same graph never leaves the boundary-weighted Gibbs class.
\end{proposition}

\begin{proposition}[Most-probable paths are invariant under rebridging]
\label{prop:invariant_paths}
Fix endpoints $i,j\in V$ and consider any law of the boundary-weighted form $Q(\gamma)\propto f_0(x_0)\prod_t W(x_t,x_{t+1})g_T(x_T)$ with $W$ strictly positive on supported edges, $f_0(i)>0$ and $g_T(j)>0$.
Among paths $\gamma$ with $x_0=i,\,x_T=j$, the ranking of path probabilities is determined solely by the interior product $\prod_t W(x_t,x_{t+1})$:
neither changing endpoint factors nor rebridging alters the maximum-probability $i\to j$ path set.
\end{proposition}

This invariance underlies the ``robust routing'' perspective of \cite{chen2017robust}.
Once the interior weight~$W$ is fixed, the bridge is completely characterized by its endpoint potentials.

This separation of the interior weight from the endpoint factors has an algorithmic consequence in continuous time.
On a fixed directed graph the bridge kernel~\eqref{eq:bridge_kernel} becomes a controlled transition rate, the reference rate on the edge $(x,y)$ scaled by $\varphi_t(y)/\varphi_t(x)$, in the same potential-ratio form.
When the reference is held fixed and the cost enters the objective as a separate term, a state-dependent running cost enters the forward and backward potential dynamics with opposite signs, so it cancels in the sum that alternating endpoint projection minimizes \cite{theodoropoulos2026generalizedschrodingergraphs}.
Endpoint fitting then enforces the marginals but not consistency with the cost, which that approach restores through a separate local-consistency residual.
The cancellation is an artifact of the parameterization: the cost-augmented bridge is a plain bridge against the generator tilted by the cost, so the endpoint projections run against the tilted generator and the cost-dependence is exact \cite{balsubramani2026costaugmented}.
Proposition~\ref{prop:invariant_paths} is the static counterpart.
With the endpoints held fixed, the conditional law depends on the interior weight alone, so the endpoint factors that Sinkhorn adjusts do not change the conditional law.

\subsection{Entropically regularized transport and the Ruelle--Bowen prior}
\label{sec:EOT}

Entropic optimal transport specializes the bridge construction to a prior that already encodes the graph's combinatorial geometry.
The Ruelle--Bowen path measure, the path law of the stationary maximal-entropy walk, plays that role.
It makes every admissible route of a given length between given endpoints equiprobable, so adding edge costs as a Gibbs factor recovers robust transport as one more instance of the regularized path problem.

\subsubsection{The Ruelle--Bowen path measure}

The \emph{Ruelle--Bowen path measure} on $G$ is
\begin{equation}\label{eq:RB}
  \mathfrak{M}_{\mathrm{RB}}(\gamma)
  = \pi_{\mathrm{MERW}}(x_0)
    \prod_{t=0}^{T-1} P_{\mathrm{MERW}}(x_t,x_{t+1})
  = \frac{u(x_0)\,\psi(x_T)}{\lambda_1^T}
    \prod_{t=0}^{T-1} A(x_t,x_{t+1})
\end{equation}

Conditioning on endpoints $(X_0=i,X_T=j)$, the Ruelle--Bowen measure is \emph{uniform over all admissible paths of length~$T$ from $i$ to $j$},
the mechanism behind entropy rank and robust routing.

\subsubsection{Entropic optimal transport on graphs}

Consider transporting mass from $\mu_0$ to $\mu_T$ over $G$ in $T$ steps with edge costs $c:E\to\R_+$.
The entropically regularized problem is
\begin{equation}\label{eq:EOT}
  \min_{P:\,P_0=\mu_0,\,P_T=\mu_T}
  \left\{\E_P\!\left[\sum_{t=0}^{T-1}c(X_t,X_{t+1})\right]
    + \frac{1}{\beta}\KL(P\|R)\right\}
\end{equation}
The Sinkhorn iteration that solves \eqref{eq:EOT} is exactly the scheme of alternating Bregman (relative-entropy) projections onto the marginal constraint sets \cite{benamou2026iterative}.

\begin{proposition}[Cost-entropy decomposition]
\label{prop:cost_entropy}
Let $A$ be irreducible, let $\varepsilon>0$, and let $W^\varepsilon(x,y)=A(x,y)e^{-c(x,y)/\varepsilon}$.
Let $\rho_\varepsilon$ be the Perron root of $W^\varepsilon$, and let $l_\varepsilon,r_\varepsilon>0$ be its left and right Perron vectors with $\sprod{l_\varepsilon}{r_\varepsilon}=1$.
Let $R_T^\varepsilon$ be the weighted Ruelle--Bowen law, which is \eqref{eq:RB} with $W^\varepsilon$, $\rho_\varepsilon$, $l_\varepsilon$ and $r_\varepsilon$ in place of $A$, $\lambda_1$, $u$ and $\psi$.
For any path law~$Q$ with marginals $(\mu_0,\mu_T)$,
\begin{equation}\label{eq:cost_entropy}
  \KL(Q\|R_T^\varepsilon)
  = \frac{1}{\varepsilon}\E_Q[C_T] - \ent(Q) + T\log\rho_\varepsilon
    - \E_{\mu_0}[\log l_\varepsilon] - \E_{\mu_T}[\log r_\varepsilon]
\end{equation}
where $C_T = \sum_t c(X_t,X_{t+1})$ is the total path cost.
For fixed marginals, minimizing $\KL(Q\|R_T^\varepsilon)$ is equivalent to $\min_{Q:\,Q_0=\mu_0,\,Q_T=\mu_T} \bigl\{\E_Q[C_T] - \varepsilon\,\ent(Q)\bigr\}$.
\end{proposition}

\noindent The decomposition is the free-energy identity of \cite[Eqs.~(18)--(19)]{chen2018efficient}, written with the Perron boundary terms of the weighted Ruelle--Bowen normalization.
Irreducibility of $A$ makes every $W^\varepsilon$ irreducible, so its Perron vectors are strictly positive and their logarithms are finite on $V$.

\subsubsection{Robust transport: combining edge costs and MERW prior}

Combining edge-energy weights with endpoint constraints gives the robust transport problem \cite{chen2017robust}:
\begin{equation}\label{eq:robust}
  \min_{P:\,P_0=\mu_0,\,P_T=\mu_T}
  \left\{\beta\,\E_P\!\left[\sum_t c(X_t,X_{t+1})\right]
    + \KL(P\|\mathfrak{M}_{\mathrm{RB}})\right\}
\end{equation}
This is the SBP with reference $\mathfrak{M}_{\mathrm{RB},\beta}$, the weighted Ruelle--Bowen walk with $W_\beta(x,y)=A(x,y)e^{-\beta c(x,y)}$.
At $\beta=0$, the plan uses the MERW and spreads mass maximally.
As $\beta\to\infty$, it concentrates on minimum-cost paths of length~$T$ between their endpoints.
Between these limits the plan is a computable curve in the regularization strength: for discrete marginals the solution satisfies a well-posed ordinary differential equation in that parameter, whose integration yields the plan at every intermediate regularization value, including in the multi-marginal case and under additional linear constraints~\cite{hiew2025ordinary}.

Proposition~\ref{prop:headline} is restated as Theorem~\ref{thm:master}, with its feasibility hypothesis in symbols and its three specializations at their full parameter settings.

\begin{theorem}[The regularized path problem on a graph and its three specializations]
\label{thm:master}
Let $G=(V,E)$ be finite, directed, irreducible, and aperiodic.
Fix inverse temperature $\beta\ge 0$, horizon $T\ge 1$, edge cost $c:E\to\R$, weighted adjacency $W_\beta(x,y):=A(x,y)\,e^{-\beta
c(x,y)}$, Perron data $(\rho(\beta),\psi_\beta,u_\beta)$ of $W_\beta$
with $\sprod{u_\beta}{\psi_\beta}=1$, initial distribution $\nu\in\cP(V)$ with $\mathrm{supp}(\nu)=V$, and marginals $\mu_0,\mu_T\in\cP(V)$.
Let $K_\beta$ denote the free-energy walk kernel \eqref{eq:free_energy_transition} and let $R_\beta$ be the path measure
\[
  R_\beta(\gamma) \;=\; \nu(x_0)\prod_{t=0}^{T-1} K_\beta(x_t,x_{t+1}),
  \qquad \gamma=(x_0,\ldots,x_T)\in V^{T+1}
\]
Assume the \emph{feasibility condition}: every pair $(x_0,x_T)\in\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$ lies in the $T$-step reach set of $K_\beta$, i.e.\ $(K_\beta^T)(x_0,x_T)>0$ for every such pair.
Then the constrained minimization
\[
  \KL^\star(\mu_0,\mu_T) \;:=\;
  \min_{P\in\cP(V^{T+1}):\,P_0=\mu_0,\,P_T=\mu_T} \KL(P\|R_\beta)
\]
has finite value and a unique minimizer $P^\star$ of the boundary-weighted Gibbs form
\[
  P^\star(\gamma) \;\propto\; f(x_0)\,g(x_T)\,R_\beta(\gamma)
\]
The Schr\"odinger factors $f,g\in[0,\infty)^V$ are strictly positive on $\mathrm{supp}(\mu_0)$ and $\mathrm{supp}(\mu_T)$ respectively and vanish off them; they solve $\mu_0 = f\odot\nu\odot(\mathsf{K}_{\beta,T}\, g)$ and $\mu_T = g\odot(\mathsf{K}_{\beta,T}^\top (f\odot\nu))$, written through the endpoint kernel $\operatorname{diag}(\nu)\,\mathsf{K}_{\beta,T}$ with $\mathsf{K}_{\beta,T}=K_\beta^T$.
They are strictly positive on all of $V$ exactly when both marginals have full support.
The minimization specializes to three classical problems:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{MERW limit.} For $\beta=0$, prior initial law $\nu=\pi_{\mathrm{MERW}}$, and $\mu_0=\mu_T=
    \pi_{\mathrm{MERW}}$, the factors are $f\equiv g\equiv 1$ and $P^\star$ is the stationary path measure of the time-homogeneous kernel of Proposition~\ref{prop:merw_gibbs}.
  \item \textbf{Schr\"odinger bridge.} For general $\beta,T$ and non-stationary $(\mu_0,\mu_T)$, $P^\star$ is the graph dynamic Schr\"odinger bridge of Theorem~\ref{thm:dyn_SB} with prior $R_\beta$.
  \item \textbf{Entropically regularized transport.} For any initial law $\nu$ of full support, $\beta>0$ and general $T$,
    $P^\star$ equivalently solves the primal $\min_{P:\,P_0=\mu_0,P_T=\mu_T}\{\E_P[C_T]-\beta^{-1}\ent(P)\}$, whose objective is $\beta^{-1}\KL(P\|R_\beta)$ up to an additive constant independent of~$P$, i.e., entropically regularized optimal transport with regularization strength $\beta^{-1}$ (Proposition~\ref{prop:cost_entropy}).
\end{enumerate}
The factors $(f,g)$ are unique up to multiplying $f$ by a positive constant and $g$ by its reciprocal.
\end{theorem}

Because $R_\beta$ starts from the initial law $\nu$, that law enters the endpoint kernel.
The full-support criterion is then immediate: $\nu>0$ and $\mathsf{K}_{\beta,T}g>0$ force $f=0$ wherever $\mu_0=0$.
The system leaves $f$ free at every zero of $\mathsf{K}_{\beta,T}g$, and $g$ free at every zero of $\mathsf{K}_{\beta,T}^\top(f\odot\nu)$.
Vanishing off the supports is thus a normalization.
The uniqueness up to the rescaling $(f,g)\mapsto(cf,g/c)$, the \emph{gauge} of the factors, holds for the normalized factors.
The stationarity hypothesis in (i) is needed.
Under any other full-support $\nu$ the law with constant factors starts at $\nu\neq\pi_{\mathrm{MERW}}$, so the constant factors do not solve the Schr\"odinger system.
The minimizer $P^\star$ is still the stationary maximal-entropy path law, with $f\propto\pi_{\mathrm{MERW}}/\nu$ and $g$ constant.
Case~(i) does not need the feasibility condition, since the stationary maximal-entropy walk has both marginals itself and its path law is therefore the minimizer at every horizon.
The factors are computed by the Sinkhorn iteration of Algorithm~\ref{alg:sinkhorn} at a linear rate of at most $\lambda(\mathsf{K}_{\beta,T})^2$, with $\lambda$ the Birkhoff contraction coefficient of Proposition~\ref{prop:hilbert_contract}, whenever $\mathsf{K}_{\beta,T}$ is strictly positive.

The pairwise feasibility hypothesis asks more than positivity of the summed mass
\[
  \sum_{x_0\in\mathrm{supp}(\mu_0),\,x_T\in\mathrm{supp}(\mu_T)}
  (\mathsf{K}_{\beta,T})(x_0,x_T)>0
\]
since that sum can be positive while some individual endpoint pair remains unreachable.
Pairwise positivity $(\mathsf{K}_{\beta,T})(x_0,x_T)>0$ on $\mathrm{supp}(\mu_0)\times
\mathrm{supp}(\mu_T)$ is \emph{sufficient}, since under it Step~1 of the proof of Theorem~\ref{thm:master} builds a Doob-transform feasible point of finite relative entropy, but it is not necessary.
The exact feasibility condition is the existence of a coupling of $(\mu_0,\mu_T)$ supported on the reach set $\{(x_0,x_T):(\mathsf{K}_{\beta,T})(x_0,x_T)>0\}$.
Such a coupling can exist even when some endpoint pair is unreachable, for instance under diagonal reachability with identical two-point marginals.
The minimum is then finite, but the minimizer need not factorize at the boundary (the example after Theorem~\ref{thm:dyn_SB}).
When no reach-set coupling exists, no law with marginals $(\mu_0,\mu_T)$ is absolutely continuous with respect to $R_\beta$, and $\KL^\star=+\infty$.
The relaxed formulation of Proposition~\ref{prop:relaxed_bridge} with a relative-entropy penalty on the terminal marginal then has a finite value exactly when every state of $\mathrm{supp}(\mu_0)$ reaches some state of $\mathrm{supp}(\mu_T)$ in $T$ steps.

\subsubsection{Zero-temperature limit: minimum-cost paths of fixed length}

As the cost weight grows, the entropic plan stops hedging across routes and concentrates all its mass on the minimum-cost paths.
Conditioned on its endpoints, entropic transport thus tends, in the zero-regularization limit, to the uniform law on the minimum-cost paths of length~$T$.
At regularization strength $\varepsilon$ each costlier path keeps a conditional probability below $e^{-\vartheta/\varepsilon}$, with $\vartheta$ the smallest excess of a costlier path's cost over the minimum, so the regularization strength sets how sharply the plan commits.

\begin{proposition}[Zero-temperature concentration]
\label{prop:zero_temp}
Fix a horizon $T$ and endpoints $i,j\in V$ joined by a path of length $T$, that is $(A^T)(i,j)>0$, and condition the weighted Ruelle--Bowen law on $X_0=i$, $X_T=j$:
\begin{equation}\label{eq:softmin_bridge}
  R_T^\varepsilon(\gamma\mid X_0=i,X_T=j)
  = \frac{e^{-C_T(\gamma)/\varepsilon}}
    {\sum_{\gamma':\,i\to j,\,|\gamma'|=T}e^{-C_T(\gamma')/\varepsilon}}
\end{equation}
As $\varepsilon\downarrow 0$, the conditional law concentrates on minimum-cost $i\!\to\!j$ paths of length~$T$, and the limit is uniform on that minimizing set.
\end{proposition}

\noindent The softmin law~\eqref{eq:softmin_bridge} has the Boltzmann form of the randomized-shortest-path law \cite{kivimaki2014randomized}, with a uniform reference on the paths of length~$T$.

\section{The coalescent calculus}
\label{sec:coalescent}

Section~\ref{sec:several} states the predictive decomposition and the pressure formula.
Section~\ref{sec:diagnostics} states the pressure of one walk, the affine pressure of the maximal-entropy walk and the positive-order width of the simple walk; Appendix~\ref{app:diagnostics_negative} states its complete width (Proposition~\ref{prop:width_complete}).
The mixed pressure of several weighted Ruelle--Bowen laws, and the locus where its convexity gap vanishes, are given in Appendix~\ref{app:mixed_pressure}.
The finiteness of $V$ enters only through Perron--Frobenius and through the finite total mass of $\mu_\alpha$.
On a compact continuous state space the same growth rate is read off an integral operator by the Krein--Rutman theorem (Proposition~\ref{prop:pressure_cts}).

\subsection{The coalescent pressure and its spectrum}
\label{sec:coalescent_spectrum}

For $\alpha\in\N^N$, the quantity $Z_t(\alpha)$ is the probability that $\alpha_i$ independent copies of walker~$i$, for every $i$, all follow the same path prefix up to time~$t$.
It is a graph-structured generalization of the R\'enyi collision probability.
Its negative logarithm is the coalescent free energy $\mathcal C_t(\alpha)$ of Theorem~\ref{thm:predictive}, written $\mathcal C_t(q)$ for one walker with multiplicity $q$.

For a single irreducible chain with transition matrix~$K$, define the pressure $P(q) = \log \rho(K^{\circ q})$ for $q > 0$, where $K^{\circ q}$ is the entrywise $q$-th power.
It is $(1-q)$ times the order-$q$ R\'enyi entropy rate of the chain \cite[Section~V]{rached2001renyi}.
The \emph{coalescent spectrum} is the Legendre transform $\mathcal F(\xi) = \inf_{q > 0}\{P(q) - q\xi\}$.

\begin{proposition}[Basic properties of the pressure]
\label{prop:pressure_basic}
Let $K$ be an irreducible stochastic matrix on~$V$ with support graph $G_K := \{(x,y) : K(x,y)>0\}$.
Use the convention $0^0:=0$ and $a^0:=1$ for $a>0$, so that $K^{\circ 0}$ is the $\{0,1\}$-indicator matrix $\one_{G_K}$ of $G_K$, and let $\rho_A(G_K)$ be its Perron root.
Write $K_{\max}:=\max_{(x,y)\in G_K}K(x,y)$ and $G_K^{\max}:=\{(x,y):K(x,y)=K_{\max}\}$.
The pressure $q\mapsto P(q)=\log \rho(K^{\circ q})$ satisfies:
\begin{enumerate}[label=(\roman*)]
  \item $P(1) = 0$.
  \item $P'(1) = -h(K)$, the negative entropy rate of the stationary chain with kernel~$K$.
  \item $P$ is convex and real-analytic on $(0,\infty)$, and is affine on an interval exactly when $\log K$ is cohomologous to a constant on the support, $\log K(x,y)=c+\phi(y)-\phi(x)$ for some $\phi:V\to\R$ and constant $c$.
  \item $P(0) = \log \rho_A(G_K)$, the topological entropy of the support graph, and $P(q) = q\log K_{\max} + \log\rho_A(G_K^{\max}) + o(1)$ as $q\to\infty$ whenever $G_K^{\max}$ contains a cycle.
When it does not, $\rho_A(G_K^{\max})=0$ and the leading slope $P(q)/q$ is the maximum cycle mean $\max_{\mathrm{cycles}}\mathrm{mean}(\log K)$ in place of $\log K_{\max}$.
  \item The coalescent spectrum $\mathcal F(\xi)=\inf_{q>0}\{P(q) - q\xi\}$, equivalently $-P^*$ for $P^*$ the convex conjugate of $P$ on $(0,\infty)$, is concave and upper semicontinuous.
It is finite exactly on $(-\infty,P'(\infty)]$ and equals $P(0)$ on $(-\infty,P'(0^+)]$.
For $\xi\in\mathrm{rng}(P')$ the infimum is attained at every $q$ with $P'(q)=\xi$.
The closed range of the slopes is $\overline{\mathrm{rng}(P')} = [P'(0^+), P'(\infty)] \subseteq [\min_{(x,y)\in G_K}\log K(x,y),\, 0]$.
  \item $P$ is recovered from $\mathcal F$ by biconjugation, $P(q)=\sup_\xi\{q\xi+\mathcal F(\xi)\}$, and for $\xi\ge P'(0^+)$ the rate function of a large-deviation principle for the empirical coincidence exponent $t^{-1}\log\prod_{s<t}K(X_s,X_{s+1})$ of the chain $K$ is $-\xi-\mathcal F(\xi)$.
\end{enumerate}
\end{proposition}

\noindent Item (i) holds because $K\one=\one$.
The condition in (iii) says exactly that $\log K$ less its stationary mean is a coboundary $\phi(y)-\phi(x)$ on the support, so $P''\equiv 0$.
That coboundary class reaches beyond the regular graphs.
It contains the row-uniform kernel on an out-regular support, at $\phi$ constant.
It also contains the maximal-entropy kernel $K=P_{\mathrm{MERW}}$ on \emph{every} graph, at $\phi=\log\psi$ and $c=-\log\lambda_1$ (Corollary~\ref{cor:merw_coalescent_exact}); on an irregular graph its rows need not be uniform, yet its pressure is still affine.

The large-$q$ regime of (iv) splits on the size of $K_{\max}$.
When $K_{\max}<1$ the pressure diverges to $-\infty$.
Its slope is $\log K_{\max}<0$ when $G_K^{\max}$ contains a cycle, and the strictly smaller maximum cycle mean otherwise.
When $K_{\max}=1$, every row attaining the maximum has a single successor, so each vertex of $G_K^{\max}$ has at most one outgoing edge.
If it contains a cycle, its Perron root is $1$ and that cycle is closed under $K$, so by irreducibility $G_K$ is the cycle itself and $P\equiv0$. Otherwise its Perron root is $0$. The pressure then diverges to $-\infty$ again, with the maximum cycle mean as its slope.

At the other end, $P(0)\ge P(1)=0$ for every irreducible stochastic $K$, since $\rho_A(G_K)\ge 1$, with equality exactly when the strongly connected directed graph $G_K$ is a single directed cycle.

\paragraph{Positive-order width.}
The positive-order width $w(K):=P'(\infty)-P'(0^+)$ is the length of the closed range $\overline{\mathrm{rng}(P')}=[P'(0^+),P'(\infty)]$ of the slopes of the pressure over $q>0$ (Proposition~\ref{prop:pressure_basic}(v)), and equally of the range of the local exponents $-P'(q)$ at those orders.
Convexity of $P$ makes $P'$ increasing, so the width is non-negative, and it vanishes exactly when $P$ is affine.
The width of the simple random walk is a spectrally computable measure of graph heterogeneity.
It is not a functional of the degree sequence (Appendix~\ref{sec:srw_spectrum}).
The spectrum also has a \emph{value range}, $\sup_\xi \mathcal F(\xi) - \inf_{\xi\le P'(\infty)} \mathcal F(\xi)$.
The width and the value range are distinct functionals in general and vanish together exactly when $P$ is affine.

\noindent A finite $d$-regular graph is a degenerate case.
Its simple random walk has the constant kernel $K=A/d$ on its support, so the entrywise power factors.
The pressure is then the affine function $P(q)=(1-q)\log d$.
Its slope is the constant $-\log d$, so the positive-order width is zero, and the spectrum equals $\log d$ at every $\xi\le-\log d$ and $-\infty$ above.
Appendix~\ref{app:regular_degenerate} works the computation through on a finite $3$-regular graph and on the infinite $3$-regular tree, which has the same pressure.
Irregularity alone does not make the width positive.
By (iii), $P$ is strictly convex exactly when $\log K$ is not cohomologous to a constant.
Every biregular bipartite graph, the star among them, keeps an affine pressure although its degrees differ.
With degrees $a$ and $b$ on its two sides, $\log K(x,y)=-\log d(x)=c+\phi(y)-\phi(x)$ on every edge, with $c=-\tfrac12\log(ab)$ and with $\phi$ equal to $0$ on the side of degree~$a$ and to $\tfrac12\log(b/a)$ on the other, so (iii) applies.

Statement~(iv) of Proposition~\ref{prop:pressure_basic} gives the two temperature limits of the classical thermodynamic formalism on graphs \cite{delvenne2011centralityc}, with $q$ as the inverse temperature.
As $q$ runs from $0$ to $\infty$, the pressure $P$ passes from the topological entropy $P(0) = \log \rho_A(G_K)$ (all paths weighted equally) to the ``ground state'' regime, in which $P(q)/q$ tends to the maximum cycle mean of $\log K$ (concentration on the cycles that reach that mean).
On graphs whose simple random walk lies outside the coboundary class of Proposition~\ref{prop:pressure_basic}(iii), such as scale-free networks or diluted lattices, the spectrum of that walk has positive width and is multifractal.

\begin{corollary}[Single-chain R\'enyi pressure]
\label{cor:renyi_pressure_single}
When $N=1$ with $\alpha_1=q\ge 0$, the transfer operator is $T_q(x,y)=K(x,y)^q$, hence $P(q) = \lim_{t\to\infty}t^{-1}\log Z_t(q) = \log \rho(K^{\circ q})$.
For the unweighted-counting reference $K=\one_{G_K}$ (the $\{0,1\}$-indicator of the support graph) at any $q>0$, $P(q)$ is independent of $q$ and equals the topological entropy $\log\rho_A(G_K)$.
In particular, when $\one_{G_K}$ is the adjacency matrix $A$ of the graph, directed or not, $P(q)=\log\lambda_1$ for the Perron root $\lambda_1$ of~$A$.
\end{corollary}

\subsection{The maximal-entropy pressure on the box-counting scale}
\label{sec:merw_spectral_exact}

The maximal-entropy pressure \eqref{eq:merw_coalescent_exact} of Corollary~\ref{cor:merw_coalescent_exact} is the exact generalization to arbitrary irreducible graphs of the $d$-regular instance $P(q)=(1-q)\log d$ computed above.
Its slope is the constant $-\log\lambda_1$, so its positive-order width is identically zero.

The positive-order width is stated in the units of $P'$, a log-weight per step.
One conversion places it on the scale used in the fractal-geometry literature.
Code each admissible depth-$t$ path as a cylinder of the full shift on the vertex alphabet, so a cylinder has linear size $\varepsilon=|V|^{-t}$ and $\log\varepsilon=-t\log|V|$.
Since $Z_t(q)$ grows as $e^{tP(q)}$ (Corollary~\ref{cor:renyi_pressure_single}), the box-counting exponent defined by $\sum_\gamma P^{(1)}_t(\gamma)^q\sim\varepsilon^{\tau_{\mathrm{bc}}(q)}$ is
\begin{equation}\label{eq:boxcount}
  \tau_{\mathrm{bc}}(q) \;=\; -\,\frac{P(q)}{\log|V|}
\end{equation}
concave where $P$ is convex, and the width converts by the same factor $\log|V|$.
The denominator is the logarithm of the size of the ambient alphabet.
A graph contains of order $\rho_A(G_K)^t$ admissible paths while the full shift contains $|V|^t$.
The embedding into the full shift sets the geometric scale.
Equation~\eqref{eq:boxcount} is exact at $q=1$, where both sides vanish, and at $q=0$ it returns the box dimension of the path set, $-\tau_{\mathrm{bc}}(0)=\log\rho_A(G_K)/\log|V|$.
Away from $q=1$ it is the $t\to\infty$ limit, approached at rate $O(1/t)$ because $\log Z_t(q)=tP(q)+O(1)$.
The exponent scale is that of the multifractal formalism \cite{falconer2014fractal,halsey1986}.
Two classical reference classes calibrate this scale.
A mass of uniform local dimension filling the ambient alphabet is monofractal, with $\tau_{\mathrm{bc}}(q)=q-1$.
A log-normal cascade on the $|V|$-letter coding, whose multiplier has natural-log variance $c^2$, has the classical curved spectrum $\tau_{\mathrm{bc}}(q)=(q-1)-\tfrac{c^2}{2\log|V|}\,q(q-1)$.

\subsection{The simple-walk spectrum on heterogeneous graphs}
\label{sec:srw_spectrum}

Because the maximal-entropy pressure is affine on every graph, the whole multifractal signal sits in walks other than the maximal-entropy walk.
The canonical such walk is the simple random walk $K=P_{\mathrm{SRW}}=D^{-1}A$, with $D$ the degree diagonal.
Its pressure is affine exactly when $\log K$ is cohomologous to a constant (Proposition~\ref{prop:pressure_basic}(iii)).
That class contains every regular graph and every biregular bipartite graph.
Off it, the positive-order width $w$ of Appendix~\ref{sec:coalescent_spectrum} is positive.
In both cases the pressure reduces to a single symmetric eigenvalue problem.

\begin{proposition}[Exact reduction of the simple-walk pressure]
\label{prop:srw_reduction}
Let $G$ be an undirected graph with no self-loops and no isolated vertex, so that $A=A^\top$ has zero diagonal and every degree $d_x$ is positive.
Let $B_q:=D^{-q/2}AD^{-q/2}$, the symmetric weighted adjacency with edge weights $(d_xd_y)^{-q/2}$.
Then $D^{-q}A=D^{-q/2}B_qD^{q/2}$ is a diagonal similarity, so
\[
\log \rho\bigl(D^{-q}A\bigr)=\log\lambda_{\max}(B_q)=\log\sup_{\|v\|_2=1}\sum_{x\sim y}2\,v_xv_y\,(d_xd_y)^{-q/2}
\]
the tilted spectrum is real, and the pressure satisfies the exact anchors $P(0)=\log\lambda_1(A)$ and $P(1)=0$.
\end{proposition}

Up to the change of variable $s=1-q$, this pressure is the scaled cumulant generating function of the log-degree visited by the walk, studied on random graphs in \cite[Eq.~(39)]{coghi2019large}.
The matrix $B_q$ is the general Randi\'c matrix \cite{gu2014general}.
The positive-order width of the simple walk is the closed form of Proposition~\ref{prop:width_corrected}, which is not a summary statistic of the degree law.
Both of its functionals appear in the large-deviation analysis of \cite[Section~IV]{coghi2019large}: the tilt at $s=1$ is the maximal-entropy walk, whose mean log-degree is the first, and the smallest attainable time average is $\tfrac12\log 2$, the second functional on a dangling pair of vertices of degrees $1$ and $2$.
The star of Proposition~\ref{prop:width_corrected}(i) has $w=0$ because its bipartite symmetry makes $\log\rho(K^{\circ q})=\tfrac{1-q}{2}\log(n-1)$ affine.

The positive-order width is bounded below in terms of the Perron root of the adjacency matrix.

\begin{corollary}[A lower bound on the positive-order width]
\label{cor:width_lower}
Let $G$ be connected and undirected, let $\lambda_1$ be the Perron root of its adjacency matrix, and let $w$ be the positive-order width of $K=P_{\mathrm{SRW}}$.
\begin{enumerate}[label=(\roman*)]
\item $w\ge\log\lambda_1-\tfrac12\min_{x\sim y}\log(d_xd_y)$.
\item If more than half of the edge endpoints sit at vertices of degree at most $k_0$, then $w\ge\tfrac12\log d_{\max}-\log k_0$.
\end{enumerate}
\end{corollary}

Consider connected undirected graphs whose degree laws converge, together with their means, to a law with $\text{\upshape Pr}(d>k)\sim c\,k^{-(\theta-1)}$ for some $c>0$ and $\theta>2$, and whose largest degrees grow as $d_{\max}\asymp|V|^{1/(\theta-1)}$.
The positive-order width diverges on every such sequence.
Because the means converge to the finite mean of the law, on all large graphs of the sequence more than half of the edge endpoints sit at vertices of degree at most some $k_0$ fixed by the law.
Corollary~\ref{cor:width_lower}(ii) and the upper bound of Proposition~\ref{prop:width_corrected}(i) then give $\tfrac12\log d_{\max}-\log k_0\le w\le\log d_{\max}-\log d_{\min}$.
To leading order $w$ therefore grows between $\log|V|/(2(\theta-1))$ and $\log|V|/(\theta-1)$.
The degree sequence does not fix where $w$ falls in that range.
On one sequence of degree sequences, graphs in which no two vertices of degree above a fixed constant are adjacent sit at the lower end.
Other graphs with the same degrees contain a clique that has almost all the mass of the maximal-entropy law.
The number of vertices in the clique is $\sqrt{d_{\max}}$ times a slowly growing factor. Each of them has degree about $|V|^{a}$ for a suitable $a>1/(2(\theta-1))$.
These graphs sit strictly above the lower end, and at the upper end when $\theta>5/2$ and $a=1/(\theta-1)$ (Appendix~\ref{app:proofs}).
The convergence of the means cannot be dropped: for every $\theta>3$ the other hypotheses are met by the graphs of Proposition~\ref{prop:width_weak_limit}, whose mean degrees converge to twice the mean of the law and whose width $w$ stays bounded.

\begin{proposition}[Bounded positive-order width under a weak power-law degree limit]
\label{prop:width_weak_limit}
Let $\theta>3$, and let $p$ be the law on the positive integers with $p_k=k^{-\theta}/\sum_{j\ge1}j^{-\theta}$.
For an integer $\bar n\ge2^{\theta}\sum_{j\ge1}j^{-\theta}$, let $n_k=\lfloor\bar n\,p_k\rfloor$ for $1\le k\le\log\bar n$ and $n_k=0$ for $k>\log\bar n$.
Sums over $k$ run over $k\ge1$.
The graph $G_{\bar n}$ has a set $V_{\mathrm h}$ of $\lceil\bar n^{\theta-2}\rceil$ hubs, indexed by the integers modulo $|V_{\mathrm h}|$ and joined in a cycle.
For each hub $i$ and each $k$ it also has $n_k$ bulk vertices at $i$, each joined to the hubs $i,i+1,\dots,i+k-1$ and to no other vertex.
Then $G_{\bar n}$ is connected, simple and not bipartite, its largest degree is $d_{\max}=2+\sum_kkn_k$, and the Perron root of its adjacency matrix is $\lambda_1=1+\bigl(1+\sum_kk^2n_k\bigr)^{1/2}$.
For the simple random walk $K=P_{\mathrm{SRW}}$ on $G_{\bar n}$:
\begin{enumerate}[label=(\roman*)]
\item The positive-order width is
\[
  w=\frac{\log d_{\max}+\lambda_1^{-1}\sum_kk^2n_k\log k}{2(\lambda_1-1)}
\]
As $\bar n\to\infty$, $|V|\to\infty$, the degree laws converge to $p$ in total variation, $d_{\max}/|V|^{1/(\theta-1)}\to\sum_kkp_k$, the mean degrees $2|E|/|V|$ converge to $2\sum_kkp_k$, twice the mean of $p$, and
\[
  w\to\frac{\sum_kk^{2-\theta}\log k}{2\sum_kk^{2-\theta}}<\infty
\]
\item The complete width is $w^{\pm}=\tfrac12\log d_{\max}$.
As $\bar n\to\infty$, $w^{\pm}-\log|V|/(2(\theta-1))\to\tfrac12\log\sum_kkp_k$, so $w^{\pm}\to\infty$.
\end{enumerate}
\end{proposition}

The annealed surrogate $e^{P(q)}\approx\langle d^{2-q}\rangle/\langle d\rangle$ is the mean-field form of \cite[Eq.~(40)]{coghi2019large}, with $\langle\cdot\rangle$ the mean under the degree law.
It is exact at $q=1$.
It is also exact at every $q$ on a graph in which the degrees of every vertex's neighbors follow the size-biased degree law, a class that contains the regular graphs.
There $d^{1-q/2}$ is a positive eigenvector of $B_q$ with eigenvalue $\langle d^{2-q}\rangle/\langle d\rangle$.

The diagonal similarity of Proposition~\ref{prop:srw_reduction} also gives a family of walks for $q\in(0,1)$, between the simple and the maximal-entropy walk (Appendix~\ref{app:half_merw}).

\section{Convergence, stability and continuum limits}
\label{app:convergence}

\subsection{Sinkhorn convergence and stability on graphs}
\label{sec:sinkhorn_convergence}

The instance rate~\eqref{eq:instance_rate} and the sharp stability constant (Proposition~\ref{prop:sharp_stability}) of Section~\ref{sec:certificates} are compared there with the Birkhoff--Hopf contraction and the classical stability bound stated below.
Convergence of the iteration itself, to the relative-entropy ($I$-)projection onto the marginal-constrained set, is the classical convergence theorem for the iterative proportional fitting / Sinkhorn procedure~\cite{convergence1995}.
The Hilbert-metric bounds here follow from classical projective-metric arguments \cite{franklin1989scalingb}, specialized to the graph bridge class \eqref{eq:boundary_weighted}.

In this paragraph $K$~is the endpoint kernel of the reference path measure, $\operatorname{diag}(\nu)$ times its $T$-step kernel,
$f$~(resp.~$g$) is the Schr\"odinger forward (resp.~backward) potential, and $\mu_0$ and $\mu_T$ are the endpoint marginals.
The Sinkhorn update alternately solves $f^{(k+1)}=\mu_0\oslash(Kg^{(k)})$ and $g^{(k+1)}=\mu_T\oslash(K^{\!\top}f^{(k+1)})$, where $\oslash$ denotes component-wise division.
Under the symmetric specialization $\mu_0=\mu_T=\pi_{\mathrm{MERW}}$ and $K=A$, the Schr\"odinger factors are proportional to $(u,\psi)$, by the Perron equations $u^\top A=\lambda_1 u^\top$ and $A\psi=\lambda_1\psi$.
The coupling they define is the maximal-entropy edge law $u(x)A(x,y)\psi(y)/\lambda_1$, whose two marginals are the prescribed $\pi_{\mathrm{MERW}}=u\psi$.

\subsubsection{Hilbert projective contraction}
\label{sec:hilbert_contraction}

Let $\cH(V)$ denote the positive cone of strictly positive functions on $V$, equipped with the Hilbert projective metric
\[
  d_H(u,v) = \log\!\Biggl(\frac{\max_{x\in V}u(x)/v(x)}
    {\min_{x\in V}u(x)/v(x)}\Biggr)
\]
For two functions that are positive on a common set $V_+\subseteq V$ and vanish off it, the maximum and the minimum are taken over $V_+$.

\begin{proposition}[Birkhoff--Hopf contraction and the Sinkhorn rate]
\label{prop:hilbert_contract}
Let $M\in\R_+^{V\times V}$ be entrywise strictly positive and let $\mathcal{T}_M:u\mapsto Mu$ act on the open cone $\cH(V)$ of strictly positive functions.
Then $\mathcal{T}_M$ contracts the Hilbert projective metric with the exact ratio
\[
  \begin{gathered}
  \sup_{\substack{u,v\in\cH(V)\\ u\not\propto v}}
  \frac{d_H(\mathcal{T}_M u,\mathcal{T}_M v)}{d_H(u,v)}
  \;=\; \lambda(M) := \tanh\bigl(\tfrac14\,\mathrm{diam}_{H}(M\cH)\bigr) \;<\; 1
  \\
  \mathrm{diam}_{H}(M\cH)
  \;=\; \sup_{x,y,x',y'\in V}
  \log\!\biggl(\frac{M(x,y)\,M(x',y')}{M(x,y')\,M(x',y)}\biggr)
  \end{gathered}
\]
so that $\lambda(M)$ is the smallest contraction constant, and $\mathrm{diam}_H(M\cH)\le 2\log\mathrm{cond}(M)$ and $\lambda(M)\le \tanh\bigl(\tfrac{1}{2}\log\mathrm{cond}(M)\bigr)$ for the entry ratio $\mathrm{cond}(M):=\max M/\min M$.
If the $T$-step kernel $\mathsf{K}_T$ is entrywise strictly positive, the iterates $(\hat{f}^{(k)},\hat{g}^{(k)})$ of Algorithm~\ref{alg:sinkhorn} and the limiting Schr\"odinger factors $(\hat{f}^\star,\hat{g}^\star)$ satisfy, for every $k\ge1$,
\[
  d_H(\hat{f}^{(k)},\hat{f}^\star)
  \;\le\; \lambda(\mathsf{K}_T)^{2(k-1)}\,d_H(\hat{f}^{(1)},\hat{f}^\star)
\]
and analogously for $\hat{g}^{(k)}$.
The marginal relative-entropy error $\KL(\mu_0^{(k)}\|\mu_0)+\KL(\mu_T^{(k)}\|\mu_T)$ of the $k$-th iterate's endpoint marginals is then at most $(1+\lambda(\mathsf K_T)^2)\,\lambda(\mathsf K_T)^{2(k-1)}\,d_H(\hat f^{(1)},\hat f^\star)\le2\,\lambda(\mathsf K_T)^{2(k-1)}\,d_H(\hat f^{(1)},\hat f^\star)$.
\end{proposition}

The ratio is the Birkhoff--Hopf theorem \cite{birkhoff1957} and the rate is its consequence for the two half-steps of a Sinkhorn cycle \cite{franklin1989scalingb}, which are Hilbert-metric isometries composed with the linear map; the proof is in Appendix~\ref{app:proofs}.
For reference path-measures on a general graph, sparse or not, the proposition applies to a $T$-fold matrix product $\mathsf{K}_T:=K_0 K_1\cdots K_{T-1}$ once $T$ reaches the \emph{primitivity index} of the (aperiodic irreducible) support common to all the $K_t$.
From that index on the product has all positive entries.
That index is at most $(n-1)^2+1$ by Wielandt's bound.
It is at least the graph diameter and can exceed it, as on an odd cycle.
Irreducibility alone is insufficient, since a periodic kernel has no strictly positive power.
To keep the horizon $T$ apart from the matrix transpose, $\mathsf{K}_T$ denotes the $T$-fold composition of a homogeneous kernel~$K$ for the remainder of this section, so that $\mathsf{K}_T = K^T$ as a matrix power.
The symbol~$\top$ is reserved for transposition.

\begin{corollary}[Residual bounds for the Sinkhorn iterates]
\label{cor:sinkhorn_residual}
Let $\mu_0,\mu_T$ be probability vectors on $V$, and let the $T$-step kernel $\mathsf K_T$ be strictly positive on $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$.
Let $\lambda<1$ be the Birkhoff--Hopf coefficient of that block, defined as in Proposition~\ref{prop:hilbert_contract} with the cross-ratio supremum over its entries; it is at most $\lambda(\mathsf K_T)$ when $\mathsf K_T$ is entrywise strictly positive.
Write the iterates $(\hat f^{(k)},\hat g^{(k)})$ of Algorithm~\ref{alg:sinkhorn} with the prior absorbed into the source factor, so that $\hat f^{(k+1)}=\mu_0\oslash\mathsf K_T\hat g^{(k)}$ and $\hat g^{(k+1)}=\mu_T\oslash\mathsf K_T^\top\hat f^{(k+1)}$ for $k\ge0$, and let $(\hat f^\star,\hat g^\star)$ be the limiting factors, which solve $\mu_0=\hat f^\star\odot\mathsf K_T\hat g^\star$ and $\mu_T=\hat g^\star\odot\mathsf K_T^\top\hat f^\star$.
For $k\ge1$ let $\mathcal J^{(k)}=\diag(\hat f^{(k)})\,\mathsf K_T\diag(\hat g^{(k)})$, with source marginal $\mu_0^{(k)}=\hat f^{(k)}\odot\mathsf K_T\hat g^{(k)}$, and let $\mathcal J=\diag(\hat f^\star)\,\mathsf K_T\diag(\hat g^\star)$.
Then, for every $k\ge1$, $d_H(\hat f^{(k)},\hat f^{(k+1)})=d_H(\mu_0^{(k)},\mu_0)$ and, with $\|\cdot\|_{\mathrm{TV}}$ half the $\ell^1$ norm,
\[
  \begin{gathered}
  d_H(\hat f^{(k)},\hat f^\star)\;\le\;\frac{d_H(\mu_0^{(k)},\mu_0)}{1-\lambda^2}
  \\
  \KL(\mathcal J^{(k)}\|\mathcal J)+\KL(\mathcal J\|\mathcal J^{(k)})\;\le\;\frac{\|\mu_0^{(k)}-\mu_0\|_{\mathrm{TV}}\,d_H(\mu_0^{(k)},\mu_0)}{1-\lambda^2}
  \\
  \|\mathcal J^{(k)}-\mathcal J\|_{\mathrm{TV}}\;\le\;\frac12\biggl(\frac{\|\mu_0^{(k)}-\mu_0\|_{\mathrm{TV}}\,d_H(\mu_0^{(k)},\mu_0)}{1-\lambda^2}\biggr)^{1/2}
  \end{gathered}
\]
\end{corollary}

The bounds are vacuous at $\lambda=1$, the value of that coefficient whenever the Hilbert diameter of the block is infinite, as for a sparse kernel that keeps zero entries at a short horizon when both marginals have full support.
When $\nu>0$ on $\mathrm{supp}(\mu_0)$, let $\hat P^{(k)}$ be the path law \eqref{eq:SB_solution} with $(\hat f^{(k)}/\nu,\hat g^{(k)})$ in place of $(\hat f,\hat g)$.
Its endpoint law is $\mathcal J^{(k)}$, and, as for $\hat P$, its law given the endpoints is that of $R$, so the relative entropies of $\hat P^{(k)}$ and $\hat P$ in both directions and their total-variation distance equal those of $\mathcal J^{(k)}$ and $\mathcal J$ and obey the same bounds.

Suppose $\sigma_2>0$ and $\log(\hat f^{(k)}/\hat f^\star)$, centered under $\mu_0$, approaches zero along an eigenvector of $PP^{*}$ for the eigenvalue $\sigma_2^2$ (Proposition~\ref{prop:sharp_stability}), as it does from a generic start.
Then the potential error $d_H(\hat f^{(k)},\hat f^\star)$, the residuals $d_H(\mu_0^{(k)},\mu_0)$ and $\|\mu_0^{(k)}-\mu_0\|_{\mathrm{TV}}$, and $\|\mathcal J^{(k)}-\mathcal J\|_{\mathrm{TV}}$ contract asymptotically by $\sigma_2^2$ per cycle, the instance rate \eqref{eq:instance_rate}, and the two relative entropies and their bound, which are quadratic in the error, contract by $\sigma_2^4$.

\paragraph{The envelope and the rate on a fixed instance.}
The factor $\lambda(\mathsf K_T)^{2(k-1)}$ is a product over the $2(k-1)$ half-steps after the first update.
Each half-step applies $\mathsf K_T$ or $\mathsf K_T^\top$, whose exact worst-case Birkhoff--Hopf contraction over the whole positive cone is $\lambda(\mathsf K_T)=\lambda(\mathsf K_T^\top)$.
The factor is therefore a valid envelope for every marginal pair.
The asymptotic rate of the iterate error $d_H(\hat{f}^{(k)},\hat{f}^\star)$ from a generic start on a fixed instance is \eqref{eq:instance_rate}.
The inequality $\sigma_2(\tilde{\mathcal J})\le\lambda(\mathsf K_T)$ in that display is the Birkhoff--Hopf domination of the second singular value by the Hilbert-metric contraction coefficient.

\subsubsection{Dependence on the marginals}

The optimal Schr\"odinger factors depend Lipschitz-continuously on the marginals.
On a compact subset of $\R^d$ with a symmetric continuous cost, the Sinkhorn potentials are Lipschitz in the marginals in total variation, by a fixed-point argument in the Hilbert metric \cite[Theorem~4]{luise2019sinkhorn}.
On compact metric spaces with a Lipschitz cost, the same contraction bounds the potentials in the Hilbert metric by the 1-Wasserstein distance between the marginals, uniformly over the Sinkhorn iterates \cite{deligiannidis2024quantitative}.
Proposition~\ref{prop:nutz_wiesel} is a finite-state analogue of these results.
Its constant is set by the exact Birkhoff coefficient of the $T$-step kernel.
Its marginals and its factors are compared in the Hilbert projective metric.
The Schr\"odinger factors are unique only up to the gauge of Theorem~\ref{thm:master}, which multiplies $f$ by a positive constant and $g$ by its reciprocal.
The projective metric is unchanged by this gauge.

\begin{proposition}[Stability under marginal perturbation]
\label{prop:nutz_wiesel}
Let $(\hat{f},\hat{g})$ and $(\hat{f}',\hat{g}')$ be the Schr\"odinger factors for marginals $(\mu_0,\mu_T)$ and $(\mu_0',\mu_T')$ with common prior $R$ generated by a homogeneous irreducible kernel~$K$.
Assume $\min_x\mu_0(x),\min_y\mu_T(y),\min\mu_0',\min\mu_T'\ge\mu_{\min}>0$ and $\lambda:=\lambda(\mathsf{K}_T)<1$ (Proposition~\ref{prop:hilbert_contract}).
Then, in the Hilbert projective metric,
\[
  d_H(\hat{f},\hat{f}') + d_H(\hat{g},\hat{g}')
  \;\le\; \frac{d_H(\mu_0,\mu_0')+d_H(\mu_T,\mu_T')}{1-\lambda}
  \;\le\; \frac{2}{\mu_{\min}(1-\lambda)}\,
    \bigl(\|\mu_0-\mu_0'\|_{\mathrm{TV}}
    + \|\mu_T-\mu_T'\|_{\mathrm{TV}}\bigr)
\]
\end{proposition}

A qualitative counterpart of Proposition~\ref{prop:nutz_wiesel} on Polish spaces, for marginals converging weakly, is in \cite{nutz2023stability}.
Combined with Proposition~\ref{prop:hilbert_contract}, Proposition~\ref{prop:nutz_wiesel} certifies that finite-sample estimates of $\mu_0,\mu_T$ yield finite-sample estimates of the bridge kernels when $\lambda<1$ and every mass of the true and of the estimated marginals is at least $\mu_{\min}>0$.

\paragraph{The adjoint structure behind Proposition~\ref{prop:sharp_stability}.}
In Proposition~\ref{prop:sharp_stability} the spectrum of $PP^{*}$ is real because of the adjoint structure.
Since $\mathcal J(x,y)=\mu_0(x)P(x,y)=\mu_T(y)P^{*}(y,x)$, the kernel $P^{*}$ is the adjoint of $P$ in the $\ell^2(\mu_0)\!\leftrightarrow\!\ell^2(\mu_T)$ pairing.
The $\sigma_k=\sigma_k(P)$ are the canonical correlations of the coupling.
The angle $\theta_{\mathrm F}$ is the Friedrichs angle between the two marginal constraint subspaces of $\ell^2(\mathcal J)$, with $(X_0,X_T)\sim\mathcal J$: the functions $h_0(X_0)$ of the start and the functions $h_T(X_T)$ of the end.
When the coupling has a connected support they meet only in the constants, and $\cos\theta_{\mathrm F}=\sigma_2$.

\paragraph{Joint and coupling responses.}
The block matrix of \eqref{eq:sbp_jacobian} factors through the map that adds a function of the start to a function of the end.
The exact norms of the joint and coupling responses and the relative-entropy cost of moving the marginals follow from the factorization.

\begin{proposition}[Joint and coupling responses in named metrics]
\label{prop:response_norms}
Let $V_0=\mathrm{supp}(\mu_0)$ and $V_T=\mathrm{supp}(\mu_T)$, assume $\mathsf K_T(x,y)>0$ for every $(x,y)\in V_0\times V_T$, and let $\mathcal J$, $P$ and $P^{*}$ be as in Proposition~\ref{prop:sharp_stability}, with $(X_0,X_T)\sim\mathcal J$.
Write $\ell^2_0(\mu_0)$, $\ell^2_0(\mu_T)$ and $\ell^2_0(\mathcal J)$ for the functions on the support of each of these laws with mean zero under it, with the norm of $\ell^2$ under that law, and give $\ell^2_0(\mu_0)\oplus\ell^2_0(\mu_T)$ the direct-sum norm $\|(h_0,h_T)\|^2=\|h_0\|_{\ell^2(\mu_0)}^2+\|h_T\|_{\ell^2(\mu_T)}^2$.
Let $\tau\mapsto(\mu_0^\tau,\mu_T^\tau)$ be a curve of laws with supports $V_0$ and $V_T$, equal to $(\mu_0,\mu_T)$ at $\tau=0$ and differentiable there.
Let $\mathcal J_\tau$ be the Schr\"odinger coupling for $(\mu_0^\tau,\mu_T^\tau)$, let $\phi_\tau$ and $\eta_\tau$ be logarithms of its factors, differentiable at $\tau=0$, and write $\mathrm d$ for the derivative at $\tau=0$.
\begin{enumerate}[label=(\roman*)]
\item The scores $\mathrm d\log\mu_0$ and $\mathrm d\log\mu_T$ lie in $\ell^2_0(\mu_0)$ and $\ell^2_0(\mu_T)$, and $\E_{\mu_0}\mathrm d\phi+\E_{\mu_T}\mathrm d\eta=0$.
A change of gauge adds a constant to $\mathrm d\phi$ and subtracts it from $\mathrm d\eta$.
Exactly one choice puts $(\mathrm d\phi,\mathrm d\eta)$ in $\ell^2_0(\mu_0)\oplus\ell^2_0(\mu_T)$, and these centered derivatives have the least direct-sum norm under the gauge.
\item The map $\mathsf L(h_0,h_T)=h_0(X_0)+h_T(X_T)$ from $\ell^2_0(\mu_0)\oplus\ell^2_0(\mu_T)$ to $\ell^2_0(\mathcal J)$ has the adjoint $\mathsf L^{*}w=(w_0,w_T)$, where $w_0(x)=\E[w(X_0,X_T)\mid X_0=x]$ and $w_T(y)=\E[w(X_0,X_T)\mid X_T=y]$.
On $\ell^2_0(\mu_0)\oplus\ell^2_0(\mu_T)$ the block matrix of \eqref{eq:sbp_jacobian} factors as
\[
  \begin{pmatrix} I & P \\ P^{*} & I \end{pmatrix}=\mathsf L^{*}\mathsf L
\]
and is invertible.
The centered derivatives are $(\mathrm d\phi,\mathrm d\eta)=(\mathsf L^{*}\mathsf L)^{-1}(\mathrm d\log\mu_0,\mathrm d\log\mu_T)$.
\item For the centered derivatives, the coupling score is $\mathrm d\log\mathcal J=\mathsf L(\mathrm d\phi,\mathrm d\eta)$, and
\[
  \|\mathrm d\log\mathcal J\|_{\ell^2(\mathcal J)}^2=\langle\mathrm d\log\mu_0,\mathrm d\phi\rangle_{\mu_0}+\langle\mathrm d\log\mu_T,\mathrm d\eta\rangle_{\mu_T}
\]
\item As $\tau\to0$, $\KL(\mathcal J_\tau\|\mathcal J)=\tfrac12\tau^2\,\|\mathrm d\log\mathcal J\|_{\ell^2(\mathcal J)}^2+o(\tau^2)$.
\item If $V_0$ or $V_T$ is a single point, its centered space is $\{0\}$ and $\mathsf L^{*}\mathsf L$ is the identity.
Each map of (vi) is then zero if its input or its output space is $\{0\}$, and an isometry otherwise.
\item If $V_0$ and $V_T$ each have at least two points, then $\sigma_2=\cos\theta_{\mathrm F}<1$, and the maps from the scores to the centered derivatives and to the coupling score have the following exact norms, each attained.
\begin{center}\upshape\small
\begin{tabular}{@{}lllll@{}}
\toprule
 & Input & Output & Metrics & Norm \\
\midrule
1 & $\mathrm d\log\mu_0$, with $\mathrm d\log\mu_T=0$ & $\mathrm d\phi$ & $\ell^2(\mu_0)\to\ell^2(\mu_0)$ & $1/(1-\sigma_2^2)$ \\
2 & $\mathrm d\log\mu_T$, with $\mathrm d\log\mu_0=0$ & $\mathrm d\phi$ & $\ell^2(\mu_T)\to\ell^2(\mu_0)$ & $\sigma_2/(1-\sigma_2^2)$ \\
3 & $\mathrm d\log\mu_0$, with $\mathrm d\log\mu_T=0$ & $(\mathrm d\phi,\mathrm d\eta)$ & $\ell^2(\mu_0)\to{}$direct sum & $\sqrt{1+\sigma_2^2}/(1-\sigma_2^2)$ \\
4 & $(\mathrm d\log\mu_0,\mathrm d\log\mu_T)$ & $(\mathrm d\phi,\mathrm d\eta)$ & direct sum $\to$ direct sum & $1/(1-\sigma_2)$ \\
5 & $\mathrm d\log\mu_0$, with $\mathrm d\log\mu_T=0$ & $\mathrm d\log\mathcal J$ & $\ell^2(\mu_0)\to\ell^2(\mathcal J)$ & $1/\sqrt{1-\sigma_2^2}$ \\
6 & $(\mathrm d\log\mu_0,\mathrm d\log\mu_T)$ & $\mathrm d\log\mathcal J$ & direct sum $\to\ell^2(\mathcal J)$ & $1/\sqrt{1-\sigma_2}$ \\
\bottomrule
\end{tabular}
\end{center}
\end{enumerate}
\end{proposition}

\noindent When $V_0$ and $V_T$ each have at least two points, let $(h_0^\star,h_T^\star)$ be a second canonical pair of $\mathcal J$: unit vectors of $\ell^2_0(\mu_0)$ and $\ell^2_0(\mu_T)$ with $Ph_T^\star=\sigma_2h_0^\star$ and $P^{*}h_0^\star=\sigma_2h_T^\star$.
Rows 1, 3 and 5 are attained at $\mathrm d\log\mu_0=h_0^\star$, row 2 at $\mathrm d\log\mu_T=h_T^\star$, and rows 4 and 6 at $(h_0^\star,-h_T^\star)/\sqrt2$, which moves the two marginals in opposite senses along that pair.
Rows 1 and 2 are the norms of \eqref{eq:sharp_constants}.
The joint constants of rows 4 and 6 exceed the one-sided constants of rows 1 and 5 by the factors $1+\sigma_2$ and $\sqrt{1+\sigma_2}$.

\begin{proposition}[The rate is a contraction coefficient]
\label{prop:sdpi}
Let $J$ be a coupling of positive marginals $a$ and $b$, let $P(x,y)=J(x,y)/a(x)$ be its row kernel, and let $1=s_1\ge s_2\ge\cdots$ be the singular values of $\diag(a)^{-1/2}J\diag(b)^{-1/2}$.
Then, with $(X,Y)\sim J$,
\[
  \sup_{p\ne a}\frac{\chi^2(pP\,\|\,b)}{\chi^2(p\,\|\,a)}=s_2^2,
  \qquad
  \chi^2(J\,\|\,a\otimes b)=\sum_{k\ge2}s_k^2,
  \qquad
  I(X;Y)\le\log\Bigl(1+\sum_{k\ge2}s_k^2\Bigr)
\]
\end{proposition}

\noindent For the solved Schr\"odinger coupling with a connected support, $s_2=\sigma_2=\cos\theta_{\mathrm F}$, so the asymptotic rate \eqref{eq:instance_rate} is the coupling's contraction coefficient for chi-squared divergence.
The coefficient describes the coupling held fixed; the response of a re-solved bridge is the subject of Propositions~\ref{prop:sharp_stability} and~\ref{prop:response_norms}.
The mutual information can be arbitrarily small while $1/(1-s_2^2)$ is arbitrarily large.
For $0<\varepsilon<\tfrac12$ the coupling
\[
  J_\varepsilon=\begin{pmatrix}1-\varepsilon-\varepsilon^2&\varepsilon^2\\ \varepsilon^2&\varepsilon-\varepsilon^2\end{pmatrix}
\]
has both marginals $(1-\varepsilon,\varepsilon)$, $s_2=(1-2\varepsilon)/(1-\varepsilon)$ and $1/(1-s_2^2)=(1-\varepsilon)^2/(\varepsilon(2-3\varepsilon))$, which grows like $1/(2\varepsilon)$, while $I(X;Y)\le\ent(1-\varepsilon,\varepsilon)\to0$.
It is the Schr\"odinger coupling of the kernel $J_\varepsilon$ between its own marginals.
At $\varepsilon=10^{-6}$, $I(X;Y)=1.482\times10^{-5}$ nats and $1/(1-s_2^2)=499999.75$.

\subsection{Continuous-state limits}
\label{sec:continuous}

For $k$-nearest-neighbor ($k$NN) graphs on a manifold and for a convergent graphon sequence $G_n\to\cW$, the graph constructions have continuous-state counterparts.
The pressure and the bridge pass to the continuous state in different ways.
For the pressure, on a compact continuous state space the growth rate is read off an integral operator, with the Krein--Rutman theorem in place of Perron--Frobenius (Proposition~\ref{prop:pressure_cts}).
For the bridge, when the limiting kernel is bounded and bounded away from zero, Proposition~\ref{prop:graphon_sbp_positive} bounds the distance between the discrete and the continuous factors at each $n$ by two forcing terms, so the discrete factors converge to the continuous ones along every sequence whose forcing terms vanish.
On rings with six nearest neighbors, which fail that hypothesis, the instance rate at the primitivity index degrades as the ring grows.

\subsubsection{The bridge factors}
\label{subsec:graphon_sbp}

Write $\hat f_n,\hat g_n$ for the Schr\"odinger factors of the discrete problems, with $T$-step kernels $\mathsf K_{T,n}$ and marginals $\mu_{0,n},\mu_{T,n}$.
Write $f_{\cW},g_{\cW}$ for the factors of the continuous problem on the limit $\cW$, with $T$-step kernel $\mathsf K_{T,\cW}$ and marginals $\mu_{0,\cW},\mu_{T,\cW}$.
On a compact state space with a continuous strictly positive kernel, the Schr\"odinger system has a solution that is unique up to the gauge, and the Fortet iteration, which solves the two equations of the system in turn, contracts the Hilbert metric \cite[Proposition~1 and Lemma~4]{chen2016entropicb}.
Under a two-sided density bound, the couplings of discrete bridges with step-function kernels converge in Hellinger distance to the continuous coupling when the step kernels and the marginals converge in $L^1$ \cite{duan2026scaling}.
The discrete problems are placed in the continuous one by step functions.
The compact state space of the continuous problem is split into $n$ cells of equal reference measure, one per vertex of $G_n$, and a function on the vertices is read as the step function constant on each cell.
A discrete marginal is read as the step density that gives each cell its mass.
The discrete and the continuous factors then lie in one positive cone.
On that cone, write $\mathcal R_n g:=\mu_{0,n}\oslash\mathsf K_{T,n}g$ for the half-sweep that returns the source factor.
Write $\mathcal S_n g:=\mu_{T,n}\oslash\mathsf K_{T,n}^\top(\mathcal R_n g)$ for one full Sinkhorn sweep on the target factor.
The maps $\mathcal R_{\cW}$ and $\mathcal S_{\cW}$ are defined in the same way from the continuous problem.
All four maps act on the cone modulo scaling, and $d_H$ denotes its Hilbert projective metric.

\begin{proposition}[Discrete-to-continuous factor bound for the Schr\"odinger bridge: two-sided kernel bounds]
\label{prop:graphon_sbp_positive}
Suppose the $T$-step kernel $\mathsf K_{T,\cW}$ of the continuous problem is bounded and entrywise bounded below by $\delta>0$.
The sweep $\mathcal S_{\cW}$ is then a $\lambda_{\cW}^2$-contraction in the Hilbert projective metric with $\lambda_{\cW}=\tanh(\mathrm{diam}_H(\mathsf K_{T,\cW})/4)<1$.
Then the discrete and the continuous Schr\"odinger factors satisfy
\[
  d_H(\hat g_n,g_{\cW})
  \;\le\;
  \frac{\sup_g d_H\bigl(\mathcal S_n g,\mathcal S_{\cW} g\bigr)}{1-\lambda_{\cW}^2}
\]
and
\[
  d_H(\hat f_n,f_{\cW})
  \;\le\;
  \sup_g d_H\bigl(\mathcal R_n g,\mathcal R_{\cW} g\bigr)+\lambda_{\cW}\,d_H(\hat g_n,g_{\cW})
\]
\end{proposition}

The hypothesis holds, for instance, for a soft affinity such as a Gaussian or heat kernel on a compact space.
The contraction of $\mathcal S_{\cW}$ is the Birkhoff--Hopf theorem on a cone of positive functions \cite{birkhoff1957}.
The two forcing terms depend on the discrete problem through its $T$-step kernel and through its marginals.
With $\operatorname{osc}$ the oscillation $\sup-\inf$ of a function, the half-sweep forcing is at most $d_H(\mu_{0,n},\mu_{0,\cW})+\operatorname{osc}\log(\mathsf K_{T,n}/\mathsf K_{T,\cW})$.
The full-sweep forcing is at most
\[
  d_H(\mu_{T,n},\mu_{T,\cW})+\lambda_{\cW}\,d_H(\mu_{0,n},\mu_{0,\cW})+(1+\lambda_{\cW})\operatorname{osc}\log(\mathsf K_{T,n}/\mathsf K_{T,\cW})
\]
The oscillation is finite when $\mathsf K_{T,n}$ is bounded away from zero and both kernels are bounded.

\paragraph{The hard-$k$NN obstruction.}
The hypothesis fails for finite-range $k$-nearest-neighbor kernels.
For fixed small $T$ the discrete $\mathsf K_{T,n}$ keeps zero entries, so its Hilbert diameter is infinite and $\lambda_n:=\lambda(\mathsf K_{T,n})=1$.
Proposition~\ref{prop:nutz_wiesel} then supplies no stability constant.
Proposition~\ref{prop:graphon_sbp_positive} gives the finite prefactor $1/(1-\lambda_{\cW}^2)$ only when the limiting kernel is bounded and bounded away from zero (the soft-affinity regime).
At $T$ equal to the primitivity index of the hard kernel, $\mathsf K_{T,n}$ is entrywise positive and $\lambda_n<1$.
On rings of $n$ equally spaced points with six nearest neighbors, $\sin^2\theta_{\mathrm F}$ at that horizon still falls as $n$ grows (Appendix~\ref{sec:eval-sinkhorn-rate-vs-envelope}).

A practical route around the obstruction keeps the sparse matrix--vector products of the Sinkhorn iteration.
Damping the kernel by a rank-one teleportation term, $K_\Omega:=(1-\Omega)K+(\Omega/n)\,\one\one^\top$, makes every entry of $K_\Omega$ at least $\Omega/n$.
Its $T$-step kernel $\mathsf K_{T,\Omega}$ is then entrywise positive at every horizon.
Proposition~\ref{prop:hilbert_contract} applies with $\lambda(\mathsf K_{T,\Omega})<1$.
On the same rings, at the hard kernel's primitivity index, damping at $\Omega=0.05$ per step keeps $\sin^2\theta_{\mathrm F}$ large, while the probability of a teleport within that horizon grows with the ring (Section~\ref{sec:certificates}).
In these measurements the damping trades conditioning against fidelity.
A matrix--vector product still costs $O(|E|+n)$, because the added term acts by $v\mapsto(\Omega/n)\bigl(\sum_x v(x)\bigr)\one$.
Below the primitivity index, as $\Omega\downarrow 0$ the entries at the zero sites of $\mathsf K_{T,n}$ vanish while the others stay of constant order, so the Hilbert diameter diverges and $\lambda(\mathsf K_{T,\Omega})$ climbs back toward $1$.
The Schr\"odinger coupling of the hard kernel, when one exists, still has $\sigma_2=\cos\theta_{\mathrm F}<1$ whenever its support graph is connected, although $\lambda_n=1$ (Theorem~\ref{thm:sparse_support}).
When every state of $\mathrm{supp}(\mu_0)$ reaches every state of $\mathrm{supp}(\mu_T)$ in $T$ steps, the damped coupling approaches the hard-kernel one linearly in $\Omega$, a kernel perturbation of order $\Omega$ read through the linear-response channel of Proposition~\ref{prop:sharp_stability}.
On the two-state example after Theorem~\ref{thm:dyn_SB}, which has only a reach-set coupling, the approach is of order $\sqrt{\Omega}$.
The parameter $\Omega$ thus plays for the $k$NN bridge the role played by the regularization strength for entropic transport: it secures a finite Hilbert diameter at a quantifiable bias.

\subsubsection{The coalescent pressure}
\label{subsec:pressure_cts}

The pressure has its own continuum statement.
Proposition~\ref{prop:pressure} reads the pressure off a non-negative matrix, where Perron--Frobenius supplies the simple dominant eigenvalue that makes the growth rate well defined.
On a continuous state space the matrix becomes an integral operator, and the Krein--Rutman theorem plays that part.
A compact operator mapping a cone of non-negative functions strictly inside itself has a positive, simple, strictly dominant eigenvalue with a strictly positive eigenfunction.
Compactness stands in for finiteness of the vertex set, and strict positivity of the kernel for irreducibility.

\begin{proposition}[Continuous-state transfer operator]
\label{prop:pressure_cts}
Let $S$ be a compact metric space with a finite reference measure $\mathfrak m$ that charges every nonempty open subset of $S$,
and for each $i=1,\dots,N$ let $P^{(i)}$ be a Markov family on $S$ with initial density $\mu_i$ and transition density $k_i(x,y)$ with respect to $\mathfrak m$.
Define the positive integral operator
\[
  (T_\alpha \chi)(x):=\int_S k_\alpha(x,y)\,\chi(y)\,d\mathfrak m(y),
  \qquad k_\alpha(x,y):=\prod_i k_i(x,y)^{\alpha_i}
\]
and $\mu_\alpha:=\prod_i\mu_i^{\alpha_i}$, so that $Z_t(\alpha)=\sprod{\mu_\alpha}{T_\alpha^t\one}$ as in Section~\ref{sec:several}.
Assume $k_\alpha$ is continuous and strictly positive on $S\times S$ (a primitivity/Doeblin condition) and $0<\sprod{\mu_\alpha}{\psi_\alpha}<\infty$ for the eigenfunction $\psi_\alpha$ below.
Then $T_\alpha$ is a compact, strongly positive operator on $C(S)$;
its spectral radius $\rho(T_\alpha)>0$ is a simple eigenvalue with a strictly positive eigenfunction $\psi_\alpha$ and a left eigenmeasure $\ell$,
separated by a spectral gap from the subdominant modulus $r_2:=\sup\{|\lambda|:\lambda\in\mathrm{spec}(T_\alpha)\setminus\{\rho(T_\alpha)\}\}<\rho(T_\alpha)$.
Consequently
\begin{equation}\label{eq:pressure_cts}
  \lim_{t\to\infty}\frac1t\log Z_t(\alpha)=\log \rho(T_\alpha)
\end{equation}
\end{proposition}

With a kernel bounded between two positive constants and $0<\int_S\mu_\alpha\,d\mathfrak m<\infty$, the conclusion also follows from Birkhoff's extension of Jentzsch's theorem \cite[Theorem~4]{birkhoff1957}.
Some compactness hypothesis is needed.
For a general bounded positive operator the spectral radius may lie in the continuous spectrum with no eigenfunction at all, and $\sprod{\mu_\alpha}{T_\alpha^t\one}$ need not track the spectral radius.
The hypothesis relaxes to quasi-compactness with irreducibility, for instance a Hilbert--Schmidt kernel $k_\alpha\in L^2(\mathfrak m\otimes\mathfrak m)$ and $\mu_\alpha\in L^2(\mathfrak m)$ together with a Jentzsch/Perron primitivity condition.
The transfer operator connects the coalescent pressure of Section~\ref{sec:several} to Ruelle's thermodynamic formalism and to multifractal dimension theory \cite{falconer2014fractal,halsey1986}.

\section{Routing, walk ensembles and heat-kernel decay}
\label{sec:applications}

Routing and walk-ensemble divergences are the same optimizer read at other factor structures.
The information radius and the multi-way Bayes error exponent of independent draws from the stationary laws of a walk ensemble are two optimizations of one divergence posed on the state space.
The off-diagonal heat-kernel estimate of spectral graph theory is an exact transfer-operator identity followed by two relaxations (Appendix~\ref{sec:varopoulos}).

\subsection{Robust routing}
\label{sec:robust_routing}

In the coincidence calculus, the robust routing algorithm \cite{chen2017robust} is one instance of the regularized path problem.
It combines four simultaneous factors on the simple random walk $P_{\mathrm{SRW}}$:
\begin{enumerate}
  \item \textbf{Spatial factor:}
    $\Pi_{\mathrm{topo}} = \prod d(x_{s-1})$
    (forces uniform path exploration).
  \item \textbf{Cost factor:}
    $\Pi_{\mathrm{cost}} = \exp(-\beta\sum c(x_{s-1},x_s))$
    (penalizes expensive routes).
  \item \textbf{Source factor:}
    $\Pi_0 = \exp(\phi_0(x_0))$
    (enforces departure marginal).
  \item \textbf{Target factor:}
    $\Pi_T = \exp(\eta_T(x_T))$
    (enforces arrival marginal).
\end{enumerate}
By Theorem~\ref{thm:gibbs_var}, the log-partition function is
\[
  \log Z_T = \sup_Q \bigl\{
    \E_Q[\log\Pi_{\mathrm{topo}} + \log\Pi_{\mathrm{cost}}
      + \phi_0(X_0) + \eta_T(X_T)]
    - \KL(Q\|P_{\mathrm{SRW}})\bigr\}
\]

\subsection{Multi-agent route coincidence}

Setting $N=1$ and $\alpha_1 = q \in \N$ in \eqref{eq:path_partition}, the partition function $Z_t(q)$ is the probability that $q$ independent agents routed simultaneously share the same physical path prefix.
Minimizing $Z_t(q)$, equivalently maximizing the coalescent free energy $\mathcal C_t(q) = -\log Z_t(q)$, makes it less likely that all $q$ agents follow one identical route up to time~$t$.
This whole-path coincidence is a multi-agent routing objective.
It does not count collisions at a single shared edge or vertex.

\subsection{Coincidence divergences of walk ensembles}
\label{sec:games}
\label{sec:minimax}

Given distributions $\pi_1,\ldots,\pi_N$ on a finite state space~$\cX$, the multi-way coincidence divergence
\[
  C_{\tilde\alpha}(\pi_1,\ldots,\pi_N)
  = -\log \sum_{x\in\cX}\prod_{i=1}^N \pi_i(x)^{\tilde\alpha_i}
  = \min_{p\in\cP(\cX)} \sum_{i=1}^N \tilde\alpha_i\,\KL(p\|\pi_i),
  \qquad \tilde\alpha\in\Delta_N
\]
is Theorem~\ref{thm:gibbs_var} for counting measure on $\cX$ and the factor $\prod_i\pi_i^{\tilde\alpha_i}$, which may vanish, whenever $\sum_{x\in\cX}\prod_i\pi_i(x)^{\tilde\alpha_i}>0$.
The divergence $C_{\tilde\alpha}$ is read with the conventions $0^0:=0$ and $\tilde\alpha_i\KL(p\|\pi_i):=+\infty$ whenever $p$ is not absolutely continuous with respect to $\pi_i$, also when $\tilde\alpha_i=0$.
Its optimizer is then $p^\star \propto \prod_i \pi_i^{\tilde\alpha_i}$.
Its structure is established in the coincidence calculus \cite{balsubramani2026information}: the maximum of $C_{\tilde\alpha}$ over the simplex is the information radius $\min_{p}\max_{i}\KL(p\|\pi_i)$, the multi-way Bayes error exponent is $\min_{i\ne j}\max_{s\in[0,1]}C_{(s,1-s)}(\pi_i,\pi_j)$, and the optimizer $p^\star$ is the logarithmic opinion pool.
Under regularity conditions it is the only pooling rule that commutes with Bayesian updating \cite{genest1984}.
The radius bounds the exponent above, since the simplex contains each of its edges $\Delta_{ij}$.
For two laws the radius and the exponent are equal.
For three or more laws with a common support they are equal only when the laws coincide, since $C_{\tilde\alpha}$ is concave and real-analytic in $\tilde\alpha$ and vanishes at the vertices of the simplex.
The gap is the slack of the cooperative radius against the pairwise bottleneck that governs the error.
On graphs the natural instance takes $\pi_i$ to be the stationary laws of $N$ candidate walks, such as the simple walk, the maximal-entropy walk and free-energy walks at several $\beta$.
The radius then measures how well the stationary laws separate the candidate walks.

The radius is itself an error exponent.
From independent draws of one of the laws, the least probability of error in naming a law that did not produce them decays at the rate of the radius \cite{mishra2023optimal}.
For the laws $(0.8,0.1,0.1)$, $(0.1,0.8,0.1)$ and $(0.1,0.1,0.8)$ the radius is $-\log0.6=0.5108$, while the least probability of error in naming the law that did produce the draws decays at the pairwise Chernoff exponent $-\log(0.1+2\sqrt{0.08})=0.4069$.
The same holds for paths, with minus the coalescent pressure in place of the divergence.

\begin{proposition}[Excluding a walker]
\label{prop:exclusion}
Let $K_1,\ldots,K_N$ be stochastic matrices with one common support $E$ on which the graph $(V,E)$ is strongly connected, let $w_1,\ldots,w_N>0$ be prior weights summing to one, and let some state have positive mass under every initial law $\mu_i$.
Let $P^{(i)}_T$ be the law of $X_{0:T}$ under walker $i$, and let $e_T=\sum_{x_{0:T}}\min_iw_iP^{(i)}_T(x_{0:T})$ be the least probability of error in naming a walker that did not produce the path.
Then
\[
  \lim_{T\to\infty}-\frac1T\log e_T
  =\mathcal E
  :=\max_{\alpha\in\Delta_N}\bigl\{-\log\rho(T_\alpha)\bigr\}
  =\min_{\varpi}\max_i\KL(\varpi\|K_i)
\]
where $\varpi$ ranges over the stationary edge laws on $E$, $\bar\varpi(x)=\sum_y\varpi(x,y)$, and
\[
  \KL(\varpi\|K_i)=\sum_{x,y}\varpi(x,y)\log\frac{\varpi(x,y)}{\bar\varpi(x)K_i(x,y)}
\]
\end{proposition}

\noindent No aperiodicity is needed.
Naming the walker that did produce the path is at least as hard: since a sum of non-negative numbers less its largest term is at least its smallest, that error is at least $e_T$.

Observation lowers the multi-way divergence by an exact amount.
Let the laws $p_i>0$ live on a finite set $\cX$, let $\tilde\alpha$ be in the relative interior of the simplex, and let a channel $O(y\mid x)$ with no all-zero column observe them, so $q_i=p_iO$ and $r_i(x\mid y)=p_i(x)O(y\mid x)/q_i(y)$.
Write $G_{\mathcal X}\propto\prod_ip_i^{\tilde\alpha_i}$ and $G_{\mathcal Y}\propto\prod_iq_i^{\tilde\alpha_i}$ for the two pools, $\hat G_{\mathcal Y}=G_{\mathcal X}O$ for the observed pool, and $c(y)=-\log\sum_x\prod_ir_i(x\mid y)^{\tilde\alpha_i}\ge0$ for the disagreement hidden behind the observation $y$.
Then $\hat G_{\mathcal Y}\propto G_{\mathcal Y}e^{-c}$, and
\[
  C_{\tilde\alpha}(p_1,\ldots,p_N)-C_{\tilde\alpha}(q_1,\ldots,q_N)
  =\E_{\hat G_{\mathcal Y}}[c]+\KL\bigl(\hat G_{\mathcal Y}\,\|\,G_{\mathcal Y}\bigr)
  =\E_{G_{\mathcal Y}}[c]-\KL\bigl(G_{\mathcal Y}\,\|\,\hat G_{\mathcal Y}\bigr)
\]
Since the $\tilde\alpha_i$ sum to one, $\prod_ip_i(x)^{\tilde\alpha_i}O(y\mid x)=\prod_iq_i(y)^{\tilde\alpha_i}\prod_ir_i(x\mid y)^{\tilde\alpha_i}$.
Summing over $x$ shows that the two divergences differ by $-\log\E_{G_{\mathcal Y}}e^{-c}$. The two forms are the Gibbs variational identities of this tilt.
The disagreement is non-negative by the weighted inequality of arithmetic and geometric means, $\prod_ir_i^{\tilde\alpha_i}\le\sum_i\tilde\alpha_ir_i$, which sums to one over $x$.
Observation loses nothing exactly when $c=0$.
Pooling commutes with observation exactly when $c$ is constant. The constant can be positive: if $\cX$ has two coordinates, $O$ reads the first, and each $p_i$ factors with second-coordinate laws $(0.9,0.1)$ and $(0.1,0.9)$ at equal weights, then $c=\log(1/0.6)$ everywhere, so the pools commute while $\log(1/0.6)$ nats are lost.
The linear pool $\sum_i\tilde\alpha_ip_i$ commutes with every channel by linearity; for marginalization, the restriction to a sub-$\sigma$-algebra, this is the property studied by McConway~\cite{mcconway1981marginalization}.

\subsection{Heat-kernel decay: the classical bound as two relaxations of an identity}
\label{sec:varopoulos}

The pressure calculus of Section~\ref{sec:several} and Appendix~\ref{sec:coalescent} is a statement about path counts, and so is the standard off-diagonal heat-kernel estimate of spectral graph theory.
Through the transfer operator, that estimate is an exact operator identity followed by two relaxations.
The identity is Carne's transmutation formula \cite{carne1985transmutation}.
The two relaxations give the Carne--Varopoulos bound \cite{carne1985transmutation,varopoulos1985long}.

Let $P$ be reversible with stationary law $\pi$, write $\mathsf S:=\operatorname{diag}(\pi)^{1/2}P\operatorname{diag}(\pi)^{-1/2}$ for its symmetrization, so $\mathsf S$ is symmetric with spectrum in $[-1,1]$ and $P^t(x,y)=\sqrt{\pi(y)/\pi(x)}\;\mathsf S^t(x,y)$.
Write $\operatorname{dist}(x,y)$ for the graph distance between $x$ and $y$ in the support of $P$.
Let $(Y_t)$ be the simple random walk on $\Z$ started at $0$, with $p_t(k)=\text{\upshape Pr}(Y_t=k)$, and let $\mathfrak T_k$ denote the Chebyshev polynomial of the first kind.

\begin{proposition}[Off-diagonal decay as a coincidence identity]
\label{prop:varopoulos-identity}
For every $t\ge0$,
\begin{equation}\label{eq:carne-identity}
  \mathsf S^{\,t}\;=\;\E\bigl[\mathfrak T_{|Y_t|}(\mathsf S)\bigr]
  \;=\;\sum_{k\in\Z}p_t(k)\,\mathfrak T_{|k|}(\mathsf S)
\end{equation}
and $\mathfrak T_{|k|}(\mathsf S)(x,y)=0$ whenever $|k|<\operatorname{dist}(x,y)$. Consequently
\begin{equation}\label{eq:carne-exact}
  P^t(x,y)\;=\;\sqrt{\frac{\pi(y)}{\pi(x)}}\sum_{|k|\ge \operatorname{dist}(x,y)}p_t(k)\,c_k(x,y),
  \qquad c_k(x,y):=\mathfrak T_{|k|}(\mathsf S)(x,y),\quad |c_k(x,y)|\le1
\end{equation}
and therefore
\begin{equation}\label{eq:carne-tail}
  \bigl|P^t(x,y)\bigr|\;\le\;\sqrt{\frac{\pi(y)}{\pi(x)}}\;
  \mathfrak B_t\bigl(\operatorname{dist}(x,y)\bigr),
  \qquad \mathfrak B_t(r):=\text{\upshape Pr}\bigl(|Y_t|\ge r\bigr)
\end{equation}
For $t\ge1$ and $r\ge0$, $\mathfrak B_t(r)\le2e^{-r^2/2t}$.
\end{proposition}

Here $\mathfrak B_t(r)$ is a binomial tail, which can be computed exactly.
The textbook bound is \eqref{eq:carne-exact} after relaxing its overlap terms and its binomial tail.

The first is the \emph{Chebyshev-overlap} relaxation $|c_k(x,y)|\le1$.
The $c_k(x,y)$ are the graph's own path-counting data: the overlap between $x$ and $y$ under the $k$-th Chebyshev image of the walk operator.
Replacing them by their extreme value discards that path-counting geometry.
For the simple random walk on a path graph and two vertices at distance $r=6$ that both lie more than $7$ steps from either end, the exact left side at $t=20$ is $7.4\times10^{-2}$ against $2.6\times10^{-1}$ for \eqref{eq:carne-tail}: the overlap term accounts for a factor of about $3.6$.

The second is the \emph{Hoeffding} relaxation on the $\Z$-walk.
The exact exponential rate of $\mathfrak B_t(r)$ is the Bernoulli relative entropy,
\[
  -\tfrac1t\log\mathfrak B_t(ut)\;\longrightarrow\;
  \mathcal I(u):=\tfrac{1+u}{2}\log(1+u)+\tfrac{1-u}{2}\log(1-u)\;\ge\;\tfrac{u^2}{2}
\]
whereas $2e^{-r^2/2t}$ substitutes the Gaussian surrogate $u^2/2$.
For symmetric nearest-neighbor random walks on groups, the binomial-tail bound, sharpened by the $t$-th power of the spectral radius $\rho(P)$, and its exponential form at the rate $\mathcal I$ are stated in \cite[Remark~4.3 of arXiv:1209.3378v3]{gouezel2015sharp}, where the exponential form is credited to L{\oe}uillot.
The gap $\mathcal I(u)-u^2/2$ is the difference of the Legendre transforms of the cumulant generating function $\log\cosh s$ of a $\pm1$ step and of its Hoeffding majorant $s^2/2$.
It is $1.4\times10^{-4}$,
$2.3\times10^{-3}$ and $1.3\times10^{-2}$ nats per step at $u=0.2,\,0.4,\,0.6$, and it compounds with the horizon.
Keeping the binomial tail in place of its Gaussian relaxation already tightens the estimate.
At the horizon $t=20$ used above, $2e^{-r^2/2t}$ exceeds $\mathfrak B_t(r)$ by factors of $2.7$, $3.5$ and $4.6$ at $u=0.2,\,0.4,\,0.6$, and by $4.8$, $8.5$ and $27$ at $t=100$.
Of each factor, the exponential gap $e^{t(\mathcal I(u)-u^2/2)}$ accounts for at most $1.3$ at $t=20$ and at most $3.6$ at $t=100$.
The remaining factor comes from the leading $2$ and the subexponential prefactor of the binomial tail.

The first residual is graph geometry computed by the transfer operator. The second is, at the exponential scale, a relative entropy replaced by its quadratic surrogate.
The identity does not deliver the conductance side of spectral graph theory.
The spectral gap is tied to the conductance by the Cheeger inequality.
The conductance is the minimum, over nonempty proper vertex subsets, of the number of edges leaving the subset divided by the smaller of the degree sums of the subset and its complement.
A Gibbs law on those subsets with that ratio as its energy concentrates at zero temperature on the subsets attaining the conductance.
The question whether the conductance is at most a given value is answered by one evaluation of its partition function, within a constant factor, at an inverse temperature of polynomial size.
That question is NP-complete on general graphs~\cite{sima2005npcompleteness}.
Unless $\mathrm{P}=\mathrm{NP}$, the partition function therefore has no non-negative transfer-operator form computable in polynomial time.
The pressure of every tilt of the walk, by contrast, is the logarithm of a spectral radius computable in polynomial time.
The extremal object of the conductance is a vertex subset in place of a tilt of the walk.
Doob's $L^p$ maximal inequality for martingales also has an extremal object that is not a Gibbs tilt: in the pathwise treatment of~\cite{balsubramani2026trajectories} it is a dominating supermartingale.

\section{Worked instances}
\label{app:worked_instances}

\subsection{The path graph: boundary repulsion in closed form}
\label{app:worked_path}

Take the undirected path $P_n$ on vertices $\{1,2,\ldots,n\}$ with adjacency matrix $A$ supported on $|i-j|=1$.
The Perron eigenvector of the path graph is the standing-wave $\psi(k) = \sin(k\pi/(n+1))$, $k=1,\ldots,n$, with eigenvalue $\lambda_1 = 2\cos(\pi/(n+1))$.
The MERW transition probabilities are
\[
  P_{\mathrm{MERW}}(k,k\pm 1)
  = \frac{1}{\lambda_1}\frac{\psi(k\pm 1)}{\psi(k)}
  = \frac{\sin((k\pm 1)\pi/(n+1))}{2\cos(\pi/(n+1))\,\sin(k\pi/(n+1))}
\]
and the stationary distribution \eqref{eq:merw_stationary}, which needs only irreducibility (Proposition~\ref{prop:nonrev_born_exact}), is $\pi_{\mathrm{MERW}}(k) \propto \sin^2(k\pi/(n+1))$, peaked at the middle of the path.
The simple random walk on $P_n$, by contrast,
has degree-proportional stationary distribution $\pi_{\mathrm{SRW}}(k) \propto d(k)$, which equals $1$ at the endpoints and $2$ in the bulk.
Thus the MERW \emph{repels} mass from the boundary (the $\psi^2$ profile vanishes at $k=0,n+1$),
while the SRW only mildly depletes the boundary, its endpoint mass being half the bulk value, so it stays comparatively uniform exactly where the MERW strongly repels.

\subsection{A continuous-state parallel: growth-optimal diffusions}
\label{app:diffusion_parallel}

A structurally parallel decomposition organizes the continuous-state setting, with the roles of the gradient and residual parts exchanged relative to Appendix~\ref{subsec:nonrev_born}.
Consider a diffusion on a known region with known instantaneous covariation $c$ and unknown drift, and let $p$ be a prescribed limiting occupancy density.
The strategy maximizing asymptotic growth uniformly over every admissible drift is generated by $\hat u=\exp(\hat\phi/2)$, where $\hat\phi$ minimizes $\int(\nabla\phi-\ell)^\top c\,(\nabla\phi-\ell)\,p$ over $\phi$ with $\ell=\nabla p/p+c^{-1}\operatorname{div}(c)$.
The rate it attains is the Donsker--Varadhan occupancy-time rate function at $p$, equal to the $c$-weighted Dirichlet energy of $\nabla\log\hat u$ against $p$~\cite{kardaras2021ergodic}.
The half-power form $\exp(\hat\phi/2)$ matches the diagonal gauge $e^{\varsigma/2}$ of Appendix~\ref{subsec:nonrev_born}.
In the diffusion problem the attained value is computed from the gradient part recovered by the projection, whereas in the graph setting the defect is measured by the non-gradient residual $\omega_\perp$.

\subsection{A ring: a divergence that no snapshot shows}
\label{app:worked_ring}

On a ring of $n\ge3$ vertices let one walk step clockwise, counterclockwise or stay with probabilities $(p,q,r)$, $p,q>0$, and another with $(q,p,r)$, both started uniform.
Both kernels are doubly stochastic, so both marginals stay uniform and $\mathrm{Now}_t=0$ at every $t$.
Each row compares $(p,q,r)$ with $(q,p,r)$ on three distinct vertices, so $\delta_t=(p-q)\log(p/q)$, and reversing either walk against the uniform law swaps its two directions, so $\overleftarrow{\delta}_t=(p-q)\log(p/q)$ as well.
With $\mathrm{Past}_0=0$ and $\mathrm{Next}_T=0$, \eqref{eq:transfer} gives $\mathrm{Past}_t=t(p-q)\log(p/q)$ and $\mathrm{Next}_t=(T-t)(p-q)\log(p/q)$.
At $(p,q,r)=(0.7,0.2,0.1)$ the rate is $\tfrac12\log3.5=0.626$ nats per step, so on six vertices over $T=4$ steps the path laws part by $2.51$ nats while their marginals agree at every time.

\subsection{Two routes: temperature read in transit}
\label{app:worked_two_routes}

Let a walk on a finite irreducible aperiodic graph go from $s$ to $z$ through $u$ or through $v$, with path costs $2$ and $6$, both endpoints fixed and a uniform reference on the two routes.
The costly route has probability $p_\beta=1/(1+e^{4\beta})$, so $\E[C]=2+4p_\beta$ and the sensitivity of Proposition~\ref{prop:temperature_fisher} is $\chi_\beta=16p_\beta(1-p_\beta)$.
The vertex at $t=1$ names the route and has all of the sensitivity, while the vertices at $t=0$ and $t=2$ have none: the current vertex has $(0,\chi_\beta,0)$ and the prefix $(0,\chi_\beta,\chi_\beta)$.
At $\beta=0.7$ the costly route has probability $0.0573$ and $\chi_\beta=0.865$.

\subsection{The regular graph: a spectrum of width zero}
\label{app:regular_degenerate}

Take any finite connected $3$-regular graph $G$, for definiteness a large $3$-regular expander or a honeycomb torus.
Every vertex has exactly three neighbors and the simple random walk moves uniformly to one of them, so $K=A/3$ is row-uniform with constant entry $K\equiv 1/3$ on its support.
At $q=1$, $K$ is stochastic, so $P(1)=0$
(Proposition~\ref{prop:pressure_basic}(i)).  At $q=0$, $K^{\circ
0}=\one_{G_K}$ is the indicator of the support graph $G$; because $G$
is $3$-regular its adjacency matrix has the all-ones Perron eigenvector with eigenvalue equal to the degree, so $\rho_A(G_K)=3$ and $P(0)=\log 3\approx 1.10$.
Because the kernel is constant on its support, the entrywise power factors exactly,
$K^{\circ q}=(1/3)^q\,\one_{G_K}$, so $\rho(K^{\circ q})=(1/3)^q\,\rho_A$ with $\rho_A=3$, and the pressure is \emph{affine}:
$P(q) = q\log(1/3) + \log 3 = (1-q)\log 3$ for all $q>0$,
matching Proposition~\ref{prop:pressure_basic}(iv) (here the constant term $\log\rho_A(G_K^{\max})$ is $\log 3$ and the $o(1)$ vanishes) and consistent with $P(1)=0$.
An affine pressure has constant slope $P'(q)\equiv\log(1/3)=-h(K)$, so by Proposition~\ref{prop:pressure_basic}(v) the closed range of the slopes is the single point $\overline{\mathrm{rng}(P')}=\{\log(1/3)\}$.
Since $P(q)-q\xi=\log 3-q(\xi+\log 3)$, the spectrum $\mathcal F(\xi)=\inf_{q>0}\{P(q)-q\xi\}$ equals $\log 3$ for $\xi\le\log(1/3)$ and $-\infty$ for larger $\xi$.
At $\xi=-h(K)$ that value is the growth rate of the level set it scores.
Every admissible path has the same exponent $\log(1/3)$ per step, so the level set is the whole path set, with $\rho_A^t=3^t$ paths from each vertex.
The positive-order width $w=P'(\infty)-P'(0^+)$ is $0$ because the slope is constant.
The spectrum's value range is $0$ as well.
Corollary~\ref{cor:merw_coalescent_exact} extends the zero width to the maximal-entropy walk on every graph, the regular ones included.
On the \emph{infinite} $3$-regular tree the walk is transient, but the partition functions are the same: a walk started at one vertex has $Z_t(q)=3^{t(1-q)}$, so $P(q)=(1-q)\log 3$ and $P(1)=0$ there too.
The operators differ: on $\ell^2$ the adjacency of the tree has spectral radius $2\sqrt{2}<3$, so $K=A/3$ has $\ell^2$ spectral radius $2\sqrt{2}/3<1$.
On the tree $P(q)$ therefore exceeds the logarithm of the $\ell^2$ spectral radius of $K^{\circ q}$ by $\log(3/(2\sqrt{2}))$ at every $q$.
All other $d$-regular graphs in the paper are finite.

\subsection{A star: increments that alternate}
\label{app:worked_star}

Let $V=\{0,1,2\}$ be a star with hub $0$ and leaves $1$ and $2$.
Two walkers start at the hub. Each returns from a leaf to the hub with probability one.
From the hub the first walker steps to leaves $1$ and $2$ with probabilities $\tfrac45$ and $\tfrac15$, the second with probabilities $\tfrac15$ and $\tfrac45$.
At equal weights $\mu_\alpha$ is the point mass at the hub. The matrix $T_\alpha$ has hub row $(0,\tfrac25,\tfrac25)$ and entry $1$ from each leaf to the hub.
Then $T_\alpha\one=(\tfrac45,1,1)$ and $T_\alpha^2\one=\tfrac45\one$, so $Z_{2k}(\alpha)=(\tfrac45)^k$ and $Z_{2k+1}(\alpha)=(\tfrac45)^{k+1}$ for every $k\ge0$.
At even $t$ both walkers sit at the hub, where their kernels differ, and the increment $\mathcal C_{t+1}(\alpha)-\mathcal C_t(\alpha)$ is $\log\tfrac54$.
At odd $t$ both sit at a leaf, where their kernels agree, and the increment is $0$, the equality case of Theorem~\ref{thm:predictive}.
The matrix $T_\alpha$ is irreducible with period two, with eigenvalues $0$ and $\pm2/\sqrt5$, so $-\log\rho(T_\alpha)=\tfrac12\log\tfrac54$.
The average of the increments converges to this value, the limit given by Proposition~\ref{prop:pressure}, while the increments themselves do not converge; Proposition~\ref{prop:coalescent_limits} gives a limit only for a primitive $T_\alpha$.

\section{Further specializations and scope}
\label{app:further_specializations}

\subsection{Oriented edge flows and a gauged Born rule}
\label{subsec:nonrev_born}
The product form $\pi_{\mathrm{MERW}}=u\psi$ of~\eqref{eq:merw_stationary} holds for any irreducible kernel, so it already covers graphs whose kernel is a non-reversible oriented edge flow, with no symmetry assumed.
It does not say when that product collapses to a squared amplitude.
The collapse holds when one Hodge invariant of the flow vanishes.

For a kernel $K$ with $K(x,y)>0$ exactly when $K(y,x)>0$, write its log-asymmetry edge $1$-form, $\omega(x\to y)=\log[K(x,y)/K(y,x)]$, and take its combinatorial Hodge decomposition $\omega=\operatorname{grad}(\varsigma)+\omega_\perp$ into a gradient potential $\varsigma$ and a residual harmonic-plus-curl part $\omega_\perp$, with the orientation convention $\operatorname{grad}(\varsigma)(x\to y)=\varsigma(y)-\varsigma(x)$.
When the flow is purely gradient, with $\omega_\perp=0$, the diagonal gauge $\operatorname{diag}(e^{\varsigma/2})$ symmetrizes the kernel.
The stationary law then obeys the \emph{gauged} Born rule $\pi_{\mathrm{MERW}}\propto\psi^2e^{\varsigma}$, the undirected $\psi^2$ rule dressed by $e^{\varsigma}$.

\begin{proposition}[Gauged Born rule]
\label{prop:nonrev_born_exact}
Let $K$ be an irreducible kernel with $K(x,y)>0$ exactly when $K(y,x)>0$, and with right and left Perron vectors $\psi,u$
\textup{($K\psi=\rho\psi$, $u^\top K=\rho u^\top$)}, so that $\pi:=\pi_{\mathrm{MERW}}\propto\psi\odot u$ by~\eqref{eq:merw_stationary}.
With the Hodge decomposition $\omega=\operatorname{grad}(\varsigma)+\omega_\perp$ above, the gauged Born rule $\pi\propto\psi^2e^{\varsigma}$ is the statement $u\propto\psi\odot e^{\varsigma}$, which holds if $\omega_\perp=0$; the undirected rule $\pi\propto\psi^2$ is the further case $u\propto\psi$.
In general, $\pi(x)\propto\sum_{\mathcal U\in\mathcal T_x}\prod_{(y\to z)\in\mathcal U}P_{\mathrm{MERW}}(y,z)$ over spanning trees rooted at $x$.
For a fixed symmetric part $\sqrt{K(x,y)K(y,x)}$, $\pi$ depends on $\omega$ only through the cycle affinities $a_C:=\oint_C\omega=\oint_C\omega_\perp$.
The gauged-Born defect, the total-variation distance from $\pi$ to the law $\propto\psi^2e^{\varsigma}$, is not a function of $\|\omega_\perp\|_2$: flows of equal $\|\omega_\perp\|_2$ can produce different defects.
\end{proposition}

For a small residual $\omega_\perp$, first-order perturbation makes the gauged-Born defect $O(\|\omega_\perp\|_2)$.
With two or more independent cycles its leading coefficient can depend on the direction of $\omega_\perp$ in cycle space.
On the instance in the proof, the total-variation defect per unit $\|\omega_\perp\|_2$ tends to $0.0131$ for a circulation on the triangle and to $0.0223$ for one on the square as $\|\omega_\perp\|_2\to0$.
A structurally parallel gradient-plus-residual decomposition organizes the continuous-state growth-optimal diffusion problem, with the roles of the two parts exchanged (Appendix~\ref{app:diffusion_parallel}).

\subsection{Complete widths beyond the simple walk}
\label{subsec:width_general}
Every irreducible kernel has a complete width $w^{\pm}=P'(\infty)-P'(-\infty)$, the length of the range of the slope of its pressure over all real orders.
For the simple walk it is computed in Proposition~\ref{prop:width_complete}.
A reversible kernel with stationary law $\pi$ is the gradient case $\omega_\perp=0$ of Appendix~\ref{subsec:nonrev_born}, with $\varsigma=\log\pi$, so a diagonal gauge symmetrizes its entrywise powers and the two ends of its pressure depend only on the symmetric part $\sqrt{K(x,y)K(y,x)}$.
Without reversibility the two ends are the extreme cycle means of $\log K$.

\begin{proposition}[The complete width of reversible and directed kernels]
\label{prop:width_general}
Let $K$ be an irreducible stochastic matrix on $V$ with support graph $G_K$, let $P(q)=\log\rho(K^{\circ q})$ for every real $q$, with entrywise powers taken on $G_K$, and let $w^{\pm}(K)=P'(\infty)-P'(-\infty)$ with $P'(\pm\infty)=\lim_{q\to\pm\infty}P'(q)$.
\begin{enumerate}[label=(\roman*)]
\item\textup{(Reversible kernels.)} Let $K$ be reversible with stationary law $\pi$.
For every real $q$, $\operatorname{diag}(\pi)^{q/2}K^{\circ q}\operatorname{diag}(\pi)^{-q/2}=(K\circ K^\top)^{\circ q/2}$, a symmetric matrix, so $P(q)=\log\lambda_{\max}\bigl((K\circ K^\top)^{\circ q/2}\bigr)$.
The two ends and the complete width are
\begin{align*}
  P'(\infty)&=\tfrac12\max_{(x,y)\in G_K}\log\bigl(K(x,y)K(y,x)\bigr)\\
  P'(-\infty)&=\tfrac12\min_{(x,y)\in G_K}\log\bigl(K(x,y)K(y,x)\bigr)\\
  w^{\pm}(K)&=\frac12\log\frac{\max_{(x,y)\in G_K}K(x,y)K(y,x)}{\min_{(x,y)\in G_K}K(x,y)K(y,x)}
\end{align*}
and $P'(0)=\tfrac12\sum_{(x,y)\in G_K}\varpi_{\mathrm{MERW}}(x,y)\log\bigl(K(x,y)K(y,x)\bigr)$, where $\varpi_{\mathrm{MERW}}(x,y)=\psi(x)\psi(y)/\rho_A(G_K)$ on $G_K$, with $\psi$ the unit Perron vector of $\one_{G_K}$ and $\rho_A(G_K)$ its Perron root.
\item\textup{(Weighted undirected walks.)} Let $W$ be a symmetric non-negative matrix with irreducible support and strengths $d_x=\sum_yW(x,y)>0$, and let $K(x,y)=W(x,y)/d_x$.
Then $K$ is reversible with stationary law $\pi(x)=d_x/\sum_yd_y$, and $K(x,y)K(y,x)=W(x,y)^2/(d_xd_y)$ on $G_K$.
\item\textup{(Directed kernels.)} With no symmetry assumed, $P'(\infty)$ and $P'(-\infty)$ are the largest and the smallest of the cycle means $\mathrm{mean}_C(\log K)=|C|^{-1}\sum_{(x,y)\in C}\log K(x,y)$ over the simple directed cycles $C$ of $G_K$, loops included, where $|C|$ is the length of $C$.
Hence $w^{\pm}(K)=\max_C\mathrm{mean}_C(\log K)-\min_C\mathrm{mean}_C(\log K)$.
\end{enumerate}
\end{proposition}

\noindent The weight $\varpi_{\mathrm{MERW}}$ in (i) is the stationary edge law of the maximal-entropy walk on $G_K$.
For the adjacency matrix $W=A$ of a connected graph, $K(x,y)K(y,x)=1/(d_xd_y)$ on the edges. The edge law $\varpi_{\mathrm{MERW}}$ has the marginals $\pi_{\mathrm{MERW}}$.
Parts (i) and (ii) then return $P'(0)$, $P'(\pm\infty)$ and the three widths of Propositions~\ref{prop:width_corrected} and~\ref{prop:width_complete}.

Part (iii) follows from Friedland's limit theorem \cite{friedland1986limit}, applied to $K$ as $q\to\infty$ and to the entrywise reciprocal of $K$ on $G_K$ as $q\to-\infty$.
Theorem~6 of \cite{akian2014tropical} restates the theorem: for a non-negative matrix $M$, $\rho(M^{\circ r})^{1/r}$ tends as $r\to\infty$ to the largest geometric mean of the entries of $M$ along a simple directed cycle, loops included.
Through (iii), the theorem also gives the two ends in (i).
Edgar and Mauldin state the limits of (iii) on the scale of local dimensions, for Markov measures on digraphs with at least two edges leaving each vertex (Proposition~3.3 of \cite{edgar1992multifractal}); when every edge has the same contraction ratio $r$, their exponent is $P'(q)/\log r$.
At $q=1$ the diagonal gauge in (i) is the symmetrization of a reversible chain \cite[proof of Lemma~12.2]{levin2017}. The reversibility in (ii) is that of the random walk on a weighted graph \cite[Section~9.1]{levin2017}.
For a H\"older potential $f$ on the full shift, the derivative in $q$ of the pressure of $qf$ is the mean of $f$ under the equilibrium law of $qf$ (Section~2.2.2 of \cite{baraviera2013ergodic}).
The formula for $P'(0)$ in (i) is its analogue on the subshift of $G_K$, where $\log K$ is finite and the equilibrium law at $q=0$ is the maximal-entropy walk, whose stationary edge law is symmetric.

Let $W$ be an irreducible non-negative matrix with Perron root $\rho(W)$ and right Perron vector $\psi_W$, and let $P_W(x,y)=W(x,y)\psi_W(y)/(\rho(W)\psi_W(x))$ be its Doob walk.
Then $P_W^{\circ q}=\rho(W)^{-q}\operatorname{diag}(\psi_W)^{-q}\,W^{\circ q}\operatorname{diag}(\psi_W)^{q}$, so the pressure of $P_W$ is $\log\rho(W^{\circ q})-q\log\rho(W)$.
When $W$ is symmetric, $P_W$ is reversible with $P_W(x,y)P_W(y,x)=W(x,y)^2/\rho(W)^2$, and by (i) its complete width is the logarithm of the ratio of the largest to the smallest entry of $W$ on its support.
For symmetric $W$, the pressure of $P_W$ is affine exactly when that width vanishes, that is, when $W$ is constant on its support.
Corollary~\ref{cor:merw_coalescent_exact} therefore asks for a binary adjacency.

\subsection{Relaxed endpoint constraints}

Soft constraints on the terminal marginal are often preferable to exact matching.
The coincidence calculus accommodates this by replacing the terminal term $\sprod{\eta}{\mu_T}$ of the dual~\eqref{eq:sb_dual} with a Legendre conjugate.

\begin{proposition}[Relaxed endpoint bridge]
\label{prop:relaxed_bridge}
Let $F:\cP(V)\to\R\cup\{+\infty\}$ be a proper, convex, lower semicontinuous penalty, and consider
\begin{equation}\label{eq:relaxed_primal}
  \inf\bigl\{\KL(Q\|R) + F(Q_T): Q\in\cP(\Gamma_{0:T}),\,Q_0=\mu_0\bigr\}
\end{equation}
The Fenchel dual is
\begin{equation}\label{eq:relaxed_dual}
  \sup_{\phi,\eta}\bigl\{\sprod{\phi}{\mu_0} - F^*(-\eta)
    - \log\E_R[e^{\phi(X_0)+\eta(X_T)}]\bigr\}
\end{equation}
When the supremum in \eqref{eq:relaxed_dual} is attained, the primal optimizer is $Q^\star(\gamma)\propto f_0(x_0)\prod_t K_t(x_t,x_{t+1})\,g_T(x_T)$, of the boundary-weighted form \eqref{eq:boundary_weighted}.
\end{proposition}

Two choices of $F$ recover known problems.
Taking $F(p)=\iota_{\{\mu_T\}}(p)$, the indicator of $\{\mu_T\}$ with conjugate $F^*(\eta)=\sprod{\eta}{\mu_T}$, recovers the Schr\"odinger bridge, with the terminal law fixed.
Taking $F(p)=\lambda\KL(p\|\mu_T)$, with $F^*(\eta)=\lambda\log\E_{\mu_T}[e^{\eta/\lambda}]$, gives a relative-entropy-regularized terminal-marginal matching, the graph analogue of the relaxation in unbalanced optimal transport \cite{liero2018optimal}.
With $\lambda=1$ this case is the relaxed Schr\"odinger bridge of \cite[Theorem~1]{chen2019relaxedschrodinger}, whose solution is given by a generalized Schr\"odinger system.
A general weight $\lambda$ is treated in \cite[Section~IV-C]{chen2019relaxedschrodinger}.
On a strongly connected directed graph, the most likely flow when the endpoint marginals are known only on subsets of the nodes, or only through some of their moments, is characterized in \cite{pathan2024entropy}.

\subsection{The \texorpdfstring{$q$}{q}-deformed walk family}
\label{app:half_merw}

The diagonal similarity of Proposition~\ref{prop:srw_reduction} organizes the band $q\in(0,1)$, where the walk explores more aggressively than the simple random walk without reaching the maximal-entropy limit.
Its midpoint is a walk in its own right.

\begin{proposition}[The $q$-deformed walk family and the half-MERW]
\label{prop:half_merw}
For a connected undirected unweighted graph and every real $q$, the $q$-tilted simple-random-walk kernel $P_{\mathrm{SRW}}^{\circ q}=D^{-q}A$ is similar, via the diagonal conjugation $D^{q/2}(D^{-q}A)D^{-q/2}$, to the symmetric matrix $B_q=D^{-q/2}A\,D^{-q/2}$ of Proposition~\ref{prop:srw_reduction}.
Hence $P(q)=\log\rho(D^{-q}A)=\log\rho(B_q)$, the tilted spectrum is real,
and the associated maximal-entropy (Doob/Ruelle--Bowen) walk $\hat K_q(x,y)=\dfrac{(D^{-q}A)(x,y)\,\psi_q(y)}{\rho(B_q)\,\psi_q(x)}$, with $\psi_q=D^{-q/2}\phi_q$ and $B_q\phi_q=\rho(B_q)\phi_q$ ($\phi_q>0$ the Perron vector), is row-stochastic and reversible, with the Born-rule stationary law $\pi_q(x)\propto\phi_q(x)^2$.
Its spectrum is $\mathrm{spec}(\hat K_q)=\mathrm{spec}(B_q)/\rho(B_q)$, so its relaxation gap is $\mathrm{gap}(q)=1-\lambda_2(B_q)/\lambda_1(B_q)$.
With the absolute spectral gap $\mathrm{gap}_\star(q)=1-\max_{k\ge2}\lvert\lambda_k(B_q)\rvert/\lambda_1(B_q)$, its mixing time obeys, for $0<\varepsilon<\tfrac12$, the reversible-chain envelope $(\mathrm{gap}(q)^{-1}-1)\log\tfrac1{2\varepsilon}\le t_{\mathrm{mix}}(\varepsilon)
\le\mathrm{gap}_\star(q)^{-1}\log\tfrac{1}{\varepsilon\,\pi_{\min}(q)}$, where $\pi_{\min}(q)=\min_x\pi_q(x)$.
The family $q\mapsto B_q$ is a real-analytic homotopy of symmetric matrices interpolating the MERW ($q=0$: $B_0=A$) and the SRW ($q=1$:
$B_1=D^{-1/2}AD^{-1/2}$, the normalized adjacency).
The \emph{half-MERW} is $q=\tfrac12$: the Doob walk of $D^{-1/2}A$, with symmetric representative $B_{1/2}=D^{-1/4}A\,D^{-1/4}$, Born law $\pi_{1/2}\propto\phi_{1/2}^2$, and $\mathrm{gap}(\tfrac12)=1-\lambda_2(B_{1/2})/\lambda_1(B_{1/2})$.
\end{proposition}

\noindent The walks $\hat K_q$ and their stationary laws $\pi_q$ are the driven process of the log-degree tilt in \cite[Eqs.~(18), (29) and (39)]{coghi2019large}, at $s=1-q$.

\subsection{Mixed Ruelle--Bowen pressure}
\label{app:mixed_pressure}

\begin{corollary}[Mixed Ruelle--Bowen pressure and its convexity in $\alpha$]
\label{cor:mixed_pressure}
Let $R_T^{W_i}$ be weighted Ruelle--Bowen laws for irreducible weight matrices $W_i$, $i=1,\ldots,m$, and $\alpha\in\Delta_m$.
Define $W_\alpha(x,y)=\prod_i W_i(x,y)^{\alpha_i}$, with $0^0:=0$.  Then $\alpha\mapsto\log\rho(W_\alpha)$ is convex on the simplex, and
\begin{equation}\label{eq:mixed_pressure}
  \lim_{T\to\infty}\frac{1}{T}\log
  \sum_{x_{0:T}} \prod_{i=1}^m R_T^{W_i}(x_{0:T})^{\alpha_i}
  = \log\rho(W_\alpha) - \sum_{i=1}^m \alpha_i\log\rho(W_i)
\end{equation}
This mixed-pressure gap is \emph{non-positive},
\begin{equation}\label{eq:mixed_pressure_sign}
  \log\rho(W_\alpha) \;\le\; \sum_{i=1}^m \alpha_i\log\rho(W_i)
\end{equation}
Equality holds if $W_i=c_i\,\Theta_i\,W\,\Theta_i^{-1}$ for a single irreducible $W$, scalars $c_i>0$ and positive diagonal $\Theta_i$, in particular if the $W_i$ are \emph{proportional}, $W_i=c_i\,W$.
\end{corollary}

\noindent The sign follows from the convexity, with $\rho(W_{e_i})\le\rho(W_i)$ at the vertices $e_i$ of the simplex (Proposition~\ref{prop:pressure}), or equivalently from the weighted AM--GM step of Theorem~\ref{thm:predictive}.
Under the equality condition, $W_\alpha$ is a diagonal conjugate of $(\prod_i c_i^{\alpha_i})\,W$, so $\log\rho(W_\alpha)=\sum_i\alpha_i\log\rho(W_i)$.
A common right Perron eigenvector is \emph{not} sufficient: two distinct irreducible row-stochastic kernels both have the constant right eigenvector $\mathbf 1$ with $\rho=1$, yet at every interior $\alpha$ the elementwise geometric mean $W_\alpha$ has $\rho(W_\alpha)<1$, so \eqref{eq:mixed_pressure_sign} is strict.
For weight matrices with a common support, the exact equality locus is characterized in Proposition~\ref{prop:mixed_pressure_equality}.

Inequality~\eqref{eq:mixed_pressure_sign} for any number of kernels is the Hadamard weighted geometric-mean inequality for the spectral radius \cite[Theorem~1.1]{bogdanovic2022hadamard}, which goes back to Kingman \cite{kingman1961convexity}.

Write $L_i:=\log_{\circ}W_i$ for the entrywise logarithm of $W_i$, with $-\infty$ off the common support, so that $W_\alpha=\exp_{\circ}(\sum_i\alpha_iL_i)$ and $\log\rho(W_\alpha)=\widetilde\Psi(\sum_i\alpha_iL_i)$ for the graph pressure functional $\widetilde\Psi(L):=\log\rho(\exp_{\circ}L)$.
$\widetilde\Psi$ is convex (Kingman, as in Proposition~\ref{prop:pressure}).
Its gradient at $L$ is the Ruelle--Bowen edge measure $\varpi_L(x,y)=u(x)\,e^{L(x,y)}\,v(y)/(\rho\,\langle u,v\rangle)$ with $u,v$ the left and right Perron vectors of $\exp_{\circ}L$.

\begin{proposition}[Equality locus of the mixed-pressure gap]
\label{prop:mixed_pressure_equality}
Let the irreducible weight matrices $W_i$ of Corollary~\ref{cor:mixed_pressure} have a common support.
For every interior $\alpha\in\mathrm{relint}\,\Delta_m$ the following are equivalent:
\begin{enumerate}[label=(\arabic*)]
\item equality holds in \eqref{eq:mixed_pressure_sign};
\item $\widetilde\Psi$ is affine on $\mathrm{conv}\{L_i\}$ (the Ruelle--Bowen edge measure is constant across the hull);
\item for every $i,j$ the ratio $1$-form $\log\bigl(W_i(x,y)/W_j(x,y)\bigr)$ is, on the common support, a coboundary plus constant:
  $\log\frac{W_i(x,y)}{W_j(x,y)}=c_{ij}+\phi_{ij}(y)-\phi_{ij}(x)$ for scalars $c_{ij}$ and vertex potentials $\phi_{ij}$;
\item the $W_i$ are pairwise diagonally similar up to positive scalars, $W_i=s_i\,\Theta_i\,W\,\Theta_i^{-1}$ for positive diagonal matrices $\Theta_i$,
  one irreducible $W$ and scalars $s_i>0$; equivalently, for every cycle $C$ in the common support the normalized cycle products $\bigl(\prod_{(x,y)\in C}W_i(x,y)\bigr)^{1/|C|}/\rho(W_i)$ are independent of $i$.
\end{enumerate}
\end{proposition}

For two kernels, the equivalence of (1) and (4) is Nussbaum's equality case \cite[Theorem~1.1, Corollary~1.2 and Remark~1.1]{nussbaum1986convexity}.
The step from (2) to (3) is the Liv\v{s}ic reading of the variance of the pressure \cite[Proposition~4.12]{parry1990zeta}.
For kernels with a common support, the diagonal-similarity condition of Corollary~\ref{cor:mixed_pressure} is therefore necessary and sufficient.
A shared right Perron eigenvector constrains no cycle product and so does not force equality.

The mixed pressure of a walk and its time reversal measures circulation.
Let $K$ be irreducible with a symmetric support and stationary law $\pi$, and let $K^\dagger(x,y)=\pi(y)K(y,x)/\pi(x)$ be its reversal, with the same support.
The function $\Psi(a)=\log\rho\bigl(K^{\circ a}\circ(K^\dagger)^{\circ(1-a)}\bigr)$ satisfies $\Psi(a)=\Psi(1-a)$, by a diagonal similarity and transposition, with $\Psi(0)=\Psi(1)=0$ and $\Psi'(1)=\sum_{x,y}\pi(x)K(x,y)\log\bigl(\pi(x)K(x,y)/(\pi(y)K(y,x))\bigr)$, the relative entropy rate of $K$ against $K^\dagger$.
By convexity its minimum is $\Psi(\tfrac12)=\log\rho\bigl(\sqrt{K\circ K^\top}\bigr)$, with the square root taken entrywise.
With $N=2$ and equal priors, Proposition~\ref{prop:exclusion} makes $-\log\rho(\sqrt{K\circ K^\top})$ the error exponent for telling whether a stationary path of $K$ runs forward or backward in time.
It is also the least relative entropy rate to $K$ of a reversible walk on the same support \cite{wolfer2021information}.
Every stationary walk in this paper's figures is reversible, so the exponent is zero for each of them: it measures circulation, which the heterogeneity measured by the positive-order width does not imply.

\section{Measurement details}
\label{app:measurements}

\subsection{The accounts along the karate-club bridge}
\label{sec:eval-ledger}

Figure~\ref{fig:information_ledger} and the paragraph headed \emph{Measured} in Section~\ref{sec:information_ledger} use the bridge of Figure~\ref{fig:four-algorithms_capstone}(b): the karate club with unit edge weights, the maximal-entropy walk started at its stationary law as reference, horizon $T=5$, and endpoint marginals uniform on the $17$ members of each faction.
The Sinkhorn factors of the $5$-step kernel give the bridge kernels and marginals through Proposition~\ref{prop:doob}.
The past and future parts come from the forward and backward recursions of Section~\ref{sec:information_ledger}, and the endpoint information from the laws of $X_0$ and $X_T$ given each vertex, computed along the same passes.
The temperature family puts Zachary's interaction strengths on the edges as costs and refits the factors at each $\beta$.
Its $\chi_0$ is computed both from the projection, as $\E[C_\perp^2]$, and as a finite difference of $\E[C]$ in $\beta$; its step increments and its prefix and current-vertex parts come from the differentiated kernels.
Each identity of Section~\ref{sec:information_ledger} is computed with its two sides separately, and an enumeration of all $65{,}304$ walks of positive probability checks the marginals, the step laws and $\chi_0$; each pair agrees.

\subsection{Predicted versus observed Sinkhorn contraction}
\label{sec:eval-sinkhorn-rate-vs-envelope}

The per-instance contraction $\rho_\star=\sigma_2(\tilde{\mathcal J})^2=1-\sin^2\theta_{\mathrm F}$ and the sharp stability constant $1/\sin^2\theta_{\mathrm F}$ are identities, so an implemented solver should attain the contraction from a generic start and the constant in the first-order response of $\phi$ to $\log\mu_0$.
Both are measured on six instances from five graph families.
The graphs are Zachary's karate club, an Erd\H{o}s--R\'enyi graph with $n=60$ and $p=0.12$, a Barab\'asi--Albert graph with $n=80$ and $m=2$, a stochastic block model with two blocks of $40$ vertices, and a Watts--Strogatz graph with $n=60$, $k=4$ and $p=0.2$.
In five instances the reference kernel is the maximal-entropy walk of the graph.
The cost-weighted karate-club instance uses the free-energy walk at $\beta=1$, with random edge energies in $[0.5,2]$.
Each reference kernel is raised to its own primitivity index, so the Birkhoff--Hopf hypothesis holds.
The endpoint marginals are Dirichlet draws with every parameter equal to $4$.

At the solved factors the rate is read from a finite-difference Jacobian of the implemented Sinkhorn cycle map and from the singular value decomposition of the balanced coupling.
The two readings agree on all six instances (Figure~\ref{fig:eval-sinkhorn-rate}(b)).
On the two karate-club instances the error is also tracked directly, as the Hilbert-metric distance of each iterate to the converged factor (Figure~\ref{fig:eval-sinkhorn-rate}(a)).
Over the asymptotic cycles of each run a fitted per-cycle rate matches $\sigma_2^2$ to within a tenth of a percent.
The bound of Proposition~\ref{prop:hilbert_contract} holds at every cycle.
On all six instances the iteration is also run until the certificate of the stopping rule of Corollary~\ref{cor:sinkhorn_residual} falls to $10^{-12}$, with the error tracked as above.
The certificate bounds the error at every cycle and reaches $10^{-12}$ at most three cycles later than the error.
The Jacobian gives the rate on all six instances, including those where the iteration converges within a few asymptotic cycles.
The Birkhoff--Hopf envelope $\lambda^2$ inflates the iteration count for a fixed tolerance by the factor $\log\rho_\star/\log\lambda^2$.
That factor runs from $3.8$ to $32$ over the six instances.

A perturbation of the source marginal moves $\log\mu_0$ by $10^{-6}$ times a unit direction in $\ell^2(\mu_0)$, the $\sigma_2$ eigendirection or a random one.
Then $\mu_0$ is renormalized and the bridge is solved again with $\mu_T$ held fixed.
The response is the ratio of the $\ell^2(\mu_0)$ norms of the constant-free parts of the changes in $\phi$ and in $\log\mu_0$.
Perturbing $\log\mu_0$ along the $\sigma_2$ eigendirection of $PP^{*}$ recovers $1/\sin^2\theta_{\mathrm F}$ on all six instances (Figure~\ref{fig:eval-sinkhorn-rate}(c)).
Along that direction the constant is attained by Proposition~\ref{prop:sharp_stability}.
The bound itself is checked by eight random directions per instance, standard Gaussian vectors projected onto the constant-free subspace and normalized in $\ell^2(\mu_0)$.
On all six instances none of them exceeds the constant, and all of them fall strictly below the extremal response.
The joint perturbation moves $\log\mu_0$ by $10^{-6}h/\sqrt2$ and $\log\mu_T$ by $-10^{-6}P^{*}h/(\sigma_2\sqrt2)$, with $h$ the unit $\sigma_2$ eigendirection of $PP^{*}$.
Then both laws are renormalized and the bridge is solved again.
The joint response is the ratio of the direct-sum norms of the constant-free parts of the changes in $(\phi,\eta)$ and in $(\log\mu_0,\log\mu_T)$. On all six instances it recovers the joint constant $1/(1-\sigma_2)$.
The constant $1/(1-\lambda^2)$ of a $\lambda^2$-contraction exceeds the sharp one-sided constant $1/\sin^2\theta_{\mathrm F}$ by factors from $2.2$ to $20.9$ (Figure~\ref{fig:eval-sinkhorn-rate}(c)).
That comparison crosses metrics.
The cone constant bounds the source response in the Hilbert projective metric.
The sharp constant is the norm of the same response on $\ell^2(\mu_0)$.
Since $\sigma_2\le\lambda$, the cone constant also bounds that $\ell^2(\mu_0)$ norm.
The constant $1/(1-\lambda)$ of Proposition~\ref{prop:nutz_wiesel} is larger by the further factor $1+\lambda$, between $1.78$ and $1.99$ on these instances.
It bounds a two-sided response in the same Hilbert metric.
On $\ell^2(\mu_0)\oplus\ell^2(\mu_T)$ with the direct-sum norm the sharp constant of that response is $1/(1-\sigma_2)$ (Proposition~\ref{prop:response_norms}). The constant $1/(1-\lambda)$ exceeds the sharp constant by factors from $2.8$ to $25.7$ (Figure~\ref{fig:eval-sinkhorn-rate}(c)).

The hard $k$-nearest-neighbor kernels of Appendix~\ref{subsec:graphon_sbp} are taken on rings of $n\in\{40,60,80,120,160,220\}$ equally spaced points with $k=6$.
The endpoint laws on each ring are Dirichlet draws with every parameter equal to $4$.
Each kernel is evaluated at its own primitivity index, $T=7$, $10$, $14$, $20$, $27$ and $37$ in order of $n$.
At that horizon $\sin^2\theta_{\mathrm F}$ falls monotonically, from $0.541$ at $n=40$ to $0.126$ at $n=220$ (Figure~\ref{fig:eval-sinkhorn-rate}(d)).
Under a rank-one damping $K_\Omega=(1-\Omega)K+(\Omega/n)\,\one\one^\top$ at $\Omega=0.05$ and the same horizon, it lies between $0.772$ and $0.980$ and rises with $n$ from its minimum at $n=60$ to its maximum at $n=220$.
A walk under $K_\Omega$ teleports at least once in $T$ steps with probability $r=1-(1-\Omega)^T$.
At $\Omega=0.05$ that probability grows with the horizon: $r=0.30$, $0.40$, $0.51$, $0.64$, $0.75$ and $0.85$ in order of $n$.
When $\Omega$ is set on each ring so that $r$ stays at $0.30$, its value on the smallest ring, $\sin^2\theta_{\mathrm F}$ falls with $n$, from $0.776$ at $n=40$ to $0.571$ at $n=220$ (Figure~\ref{fig:eval-sinkhorn-rate}(d)).

\subsection{The width, the two-walk diagnostics and the coalescent ledger on real networks}
\label{sec:eval-protocols}

Figures~\ref{fig:width_slopes}(b) and~\ref{fig:coalescent-ledger} and the diagnostics of Section~\ref{sec:diagnostics} use two real networks shipped with networkx \cite{hagberg2008exploring}: Zachary's karate club \cite{zachary1977information} ($34$ vertices, $78$ edges) and the co-occurrence network of the characters of Les Mis\'erables \cite{knuth1993stanford} ($77$ vertices), both read as unweighted simple graphs.
Both are connected non-bipartite graphs.
Every value comes from a deterministic computation on a fixed graph, from an adaptive quadrature of such computations, or from the seeded rewirings described below.

The positive-order width curves are $-P'(q)$ on a grid of $620$ orders $q$, the mean of $\tfrac12\log(d_xd_y)$ under the edge law $\phi_q(x)\,B_q(x,y)\,\phi_q(y)/\lambda_{\max}(B_q)$, where $\phi_q$ is the unit Perron vector of $B_q$.
Their two ends are compared with the two functionals of Proposition~\ref{prop:width_corrected}(i), computed separately.
The affinity is computed twice, as $\langle\psi,\sqrt d\rangle/\sqrt{2m}$ and as $\sum_x\sqrt{\pi_{\mathrm{MERW}}(x)\pi_{\mathrm{SRW}}(x)}$.
The two sides of \eqref{eq:entropy_ledger} are also computed separately.
Each pair of computations agrees.
The rewirings are $200$ seeded runs of double-edge swaps, $10$ swaps per edge, each keeping every degree.
All $200$ rewired graphs stayed connected.

The increments of Figure~\ref{fig:coalescent-ledger}(a) are computed for $t=0,\dots,40$ by two routes, the logarithm of the ratio $Z_t(\alpha)/Z_{t+1}(\alpha)$ of partition functions and the predictive form $-\log\E_{Q^\alpha_t}[\zeta^\alpha_t(X_t)]$ of Theorem~\ref{thm:predictive}; both routes give the same increments.
The increments approach their limits geometrically, at the ratio of the second eigenvalue modulus of $T_\alpha$ to its Perron root.
Each $T_\alpha$ here has the support of the adjacency matrix of a connected non-bipartite graph and so is primitive, the condition under which Proposition~\ref{prop:coalescent_limits} bounds the errors by $C\kappa^t$ for every $\kappa$ above that ratio.
The limits agree with the closed form of Section~\ref{sec:several}.

The vertex shares of Proposition~\ref{prop:width_fisher} and Figure~\ref{fig:width_slopes}(c) integrate $i_q(x)$ over $q\in[0,100]$ with an adaptive rule that has a breakpoint at each avoided crossing of the top two eigenvalues of $B_q$.
The tail $P'(\infty)-P'(100)$ is below $10^{-14}$ on the karate club.
On Les Mis\'erables the curvature peaks at two such crossings, at $q=1.094$ and $q=1.267$.
The orders within $0.05$ of the first crossing account for $35\%$ of the positive-order width, and those within $0.05$ of the second for $38\%$.
The sum of the shares and the closed form of Proposition~\ref{prop:width_corrected}(i) are computed separately and agree.

\section{Deferred proofs}
\label{app:proofs}

\subsection{Proofs for the path-space Gibbs problem}

\begin{proof}[Proof of Corollary~\ref{cor:mixed}.]
Set $g(x) = \prod_i \Pi_i(x)^{\alpha_i}$; then $g>0$ and $0<\int g\,d\mu<\infty$.
Applying Theorem~\ref{thm:gibbs_var} with this~$g$ gives $\log Z(\alpha) = \log\int g\,d\mu = \sup_Q\{\E_Q[\log g] - \KL(Q\|\mu)\}$, with the bracket read as the single integral $\E_Q[\log\{g/(dQ/d\mu)\}]$.
That integral is the bracket of \eqref{eq:mixed} read as in the statement.
When every $\E_Q[\log\Pi_i]$ is finite, $\log g$ is $Q$-integrable and the single integral splits as $\sum_i\alpha_i\E_Q[\log\Pi_i]-\KL(Q\|\mu)$.
The optimizer is $dQ^\star/d\mu = g/\int g\,d\mu\propto\prod_i\Pi_i^{\alpha_i}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:thermo}.]
\emph{Convexity of $\Lambda$ and of $\Phi$.}
For any $\alpha,\alpha'$ in the finiteness set and $t\in[0,1]$, H\"older with exponents $1/t,1/(1-t)$ gives $Z(t\alpha+(1-t)\alpha') \le
Z(\alpha)^t Z(\alpha')^{1-t} < \infty$, so the finiteness set is convex, hence so is its interior $\Lambda$,
and the same inequality (after taking logs) is the convexity of~$\Phi$.

\emph{Real analyticity of $\Phi$.}
Let $\mu_\Pi$ be the push-forward of $\mu$ under $x\mapsto(\log\Pi_1(x),\ldots,\log\Pi_N(x))$, a finite Borel measure on~$\R^N$.
Then $Z(\alpha)=\int_{\R^N}\exp(\sum_i\alpha_iy_i)\,\mu_\Pi(dy)$ is the Laplace transform of~$\mu_\Pi$.
The effective domain $\{\alpha : Z(\alpha)<\infty\}$ of this Laplace transform contains $\Lambda$ in its interior.
A Laplace transform is real-analytic on the interior of its effective domain \cite[Theorem~2.7]{Brown86}.
Hence $Z$ is real-analytic on~$\Lambda$.
Since $Z>0$ on~$\Lambda$, the composition $\Phi=\log Z$ is real-analytic on~$\Lambda$.

\emph{Cumulant identities.}
For $\alpha$ and $\alpha+s$ in $\Lambda$, $Z(\alpha+s)/Z(\alpha)=\E_{Q^\star_\alpha}\bigl[\exp\bigl(\sum_is_i\log\Pi_i\bigr)\bigr]$, so $s\mapsto\Phi(\alpha+s)-\Phi(\alpha)$ is the cumulant-generating function of $(\log\Pi_1,\ldots,\log\Pi_N)$ under $Q^\star_\alpha$.
Differentiating $\log Z(\alpha)$ under the integral (justified because every $\alpha\in\Lambda$ has, by the definition of $\Lambda$ as the interior, a neighborhood on which $Z$ is finite, hence dominated convergence applies to $\partial_{\alpha_i}\prod_j\Pi_j^{\alpha_j} = (\log\Pi_i)\prod_j
\Pi_j^{\alpha_j}$) yields
\[
  \partial_{\alpha_i}\log Z
  = \frac{\int (\log\Pi_i)\prod_j \Pi_j^{\alpha_j}\,d\mu}
    {\int \prod_j\Pi_j^{\alpha_j}\,d\mu}
  = \E_{Q^\star_\alpha}[\log\Pi_i]
\]
A second differentiation yields the covariance.
The Hessian is therefore positive semi-definite as a covariance matrix.
The Hessian is singular iff some nontrivial combination $\sum_i c_i\log\Pi_i$ has zero variance under $Q^\star_\alpha$, that is, iff it is constant on the support of $Q^\star_\alpha$.
Every $Q^\star_\alpha$ has the support of $\mu$, so such a combination is constant for every $\alpha$ or for none.
If it is, $\Phi$ is affine along $c$.
If not, the Hessian is positive definite on $\Lambda$ and $\Phi$ is strictly convex.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:axis-representation}.]
The objective $Q\mapsto\KL(Q\|R)$ is strictly convex and the constraint set is a nonempty closed convex polytope, so the minimizer exists and is unique.
Let $Q_1$ be a feasible law with $Q_1>0$ on every path.
If $Q^\star(\gamma)=0$ for some path, then moving from $Q^\star$ toward $Q_1$ stays feasible and lowers the objective at an infinite initial rate, since $\tfrac{d}{ds}\,s\log s\to-\infty$ as $s\downarrow0$.
So $Q^\star>0$ on every path, and only the equality constraints are active at $Q^\star$.
Stationarity of the Lagrangian $\KL(Q\|R)-\sum_i\lambda_i(\E_Q[\Pi_i]-c_i)-\lambda_0(\sum_\gamma Q(\gamma)-1)$ in $Q(\gamma)$ then gives $\log(Q(\gamma)/R(\gamma))+1-\sum_i\lambda_i\Pi_i(\gamma)-\lambda_0=0$ with finite multipliers, since the constraints are affine,
i.e.\ \eqref{eq:axis-representation} after absorbing the constants into $Z(\lambda)$.
This is the case of full support in \cite[Theorem~3.2]{csiszar2004information}.
Identifying $\exp(\Pi_i)$ with the factors of Corollary~\ref{cor:mixed} puts $Q^\star$ at $\alpha=\lambda$.
\end{proof}

\subsection{Proofs for the maximal-entropy and free-energy walks}

\begin{proof}[Proof of Proposition~\ref{prop:merw_srw_affinity}.]
The normalized adjacency $B_1:=D^{-1/2}AD^{-1/2}$ satisfies $B_1\sqrt{d}=D^{-1/2}A\mathbf 1=D^{-1/2}d=\sqrt{d}$, so $\sqrt{d}$ is a strictly positive eigenvector of $B_1$ and hence its Perron vector; normalizing gives $\psi_{\mathrm n}$ with $\psi_{\mathrm n}^2=d/2m=\pi_{\mathrm{SRW}}$. Both $\pi_{\mathrm{MERW}}=\psi^2$ and $\pi_{\mathrm{SRW}}=\psi_{\mathrm n}^2$ are squares of unit non-negative vectors, so $\sqrt{\pi_{\mathrm{MERW}}\pi_{\mathrm{SRW}}}=\psi\,\psi_{\mathrm n}$ pointwise and $\mathrm{BC}=\sum_x\psi\psi_{\mathrm n}=\langle\psi,\psi_{\mathrm n}\rangle$. Equality of the laws forces $\psi\propto\sqrt{d}$, i.e.\ $\psi_{\mathrm n}=\psi$, and conversely; since $\psi$ is $A$'s Perron vector this holds exactly when $A\sqrt{d}=\lambda_1\sqrt{d}$, which reads $\sum_{y\sim x}\sqrt{d(y)}=\lambda_1\sqrt{d(x)}$ at every $x$. Constant $d$ solves the equation. It is not the only solution: on $K_{a,b}$ an $a$-side vertex has $b$ neighbors of degree $a$, so $(A\sqrt{d})(x)=b\sqrt{a}=\sqrt{ab}\,\sqrt{b}=\lambda_1\sqrt{d(x)}$, and symmetrically on the other side.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:free_energy_var}.]
Let $P$ be an ergodic Markov kernel on $G$ with stationary law $\pi_P$, so $P(x,y)>0$ only where $A(x,y)=1$.
On those edges \eqref{eq:free_energy_transition} gives $\log P_\beta(x,y)=-\beta U(x,y)+\log\psi_\beta(y)-\log\psi_\beta(x)-\log\rho(\beta)$.
Stationarity gives $\E_{\pi_P,P}[\log\psi_\beta(X_1)]=\E_{\pi_P,P}[\log\psi_\beta(X_0)]$.
So averaging $\log P-\log P_\beta$ against the edge law $\pi_P(x)P(x,y)$ cancels the potential terms and gives
\[
  \sum_x\pi_P(x)\,\KL\bigl(P(x,\cdot)\,\|\,P_\beta(x,\cdot)\bigr)
  \;=\;\log\rho(\beta)-\bigl\{h(P)-\beta\,\E_{\pi_P,P}[U]\bigr\}
\]
The left side is non-negative, so the supremum in \eqref{eq:free_energy_principle} is at most $\log\rho(\beta)$.
It vanishes iff $P(x,\cdot)=P_\beta(x,\cdot)$ at every $x$ with $\pi_P(x)>0$, which for an ergodic $P$ is every $x$.
The kernel $P_\beta$ is row-stochastic by $W_\beta\psi_\beta=\rho(\beta)\psi_\beta$ and has the support of the irreducible aperiodic $W_\beta$, so it is ergodic.
Hence $P_\beta$ attains $\log\rho(\beta)$ and is the unique maximizer.
Stationarity of $\pi_\beta = u_\beta\psi_\beta$ follows from $u_\beta^\top W_\beta = \rho(\beta) u_\beta^\top$.

The maximizer is also the long-horizon limit of the finite-horizon Gibbs law.
Theorem~\ref{thm:gibbs_var} on the counting measure on length-$t$ paths with factor $g(\gamma)=\prod_{s<t} W_\beta(x_s,x_{s+1}) = e^{-\beta\sum_s U(x_s,x_{s+1})}$ gives the Gibbs law $Q_t^\star\propto g$, and $(1/t)\log Z^{U}_t(\beta)\to\log\rho(\beta)$ by Perron--Frobenius.
The one-step conditional of $Q_t^\star$ at time $s<t$ is $W_\beta(x,y)\,[W_\beta^{t-s-1}\one](y)/[W_\beta^{t-s}\one](x)$.
By Perron--Frobenius, $W_\beta^k\one=\rho(\beta)^k[\psi_\beta\sprod{u_\beta}{\one}+o(1)]$ entrywise as $k\to\infty$, so the conditional converges to $P_\beta(x,y) = W_\beta(x,y)\psi_\beta(y)/(\rho(\beta)\psi_\beta(x))$ as $t-s\to\infty$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nonrev_born_exact}.]
Write $P_{\mathrm{MERW}}(x,y)=K(x,y)\psi(y)/(\rho\psi(x))$ for the maximal-entropy kernel of the irreducible $K$.
That $\pi\propto\psi\odot u$ is stationary is a one-line verification:
\[
  \sum_x \psi(x)u(x)\,P_{\mathrm{MERW}}(x,y)
  \;=\;\frac{\psi(y)}{\rho}\sum_x u(x)K(x,y)
  \;=\;\frac{\psi(y)}{\rho}\,\rho\,u(y)
  \;=\;\psi(y)u(y)
\]
using $u^\top K=\rho u^\top$; irreducibility makes the stationary law unique, so $\pi_{\mathrm{MERW}}\propto\psi\odot u$, which is~\eqref{eq:merw_stationary}.

For the gauged form, suppose $\omega_\perp=0$, so $\omega=\operatorname{grad}(\varsigma)$ and $K(x,y)/K(y,x)=e^{\varsigma(y)-\varsigma(x)}$ on the support.
Put $\Theta=\operatorname{diag}(e^{\varsigma/2})$ and $M:=\Theta K\Theta^{-1}$, so $M(x,y)=e^{\varsigma(x)/2}K(x,y)e^{-\varsigma(y)/2}$.
Then
\[
  \frac{M(x,y)}{M(y,x)}=e^{\varsigma(x)-\varsigma(y)}\,\frac{K(x,y)}{K(y,x)}=e^{\varsigma(x)-\varsigma(y)}e^{\varsigma(y)-\varsigma(x)}=1
\]
so $M$ is symmetric.
Let $\psi_M>0$ be its Perron vector.
From $K\psi=\rho\psi$ we get $M(\Theta\psi)=\rho\,(\Theta\psi)$, and from $u^\top K=\rho u^\top$ we get $(\Theta^{-1}u)^\top M=\rho\,(\Theta^{-1}u)^\top$; since $M$ is symmetric its left and right Perron vectors coincide, so $\Theta\psi\propto\psi_M\propto\Theta^{-1}u$, i.e.\ $u\propto\Theta^{2}\psi=\psi\odot e^{\varsigma}$.
Then $\pi\propto\psi\odot u\propto\psi^2e^{\varsigma}$, the gauged Born rule, and $\varsigma\equiv\mathrm{const}$ returns the undirected $\psi^2$ rule.

The tree formula is the Markov-chain tree theorem applied to the irreducible kernel $P_{\mathrm{MERW}}$, which is determined by $K$.
Fix the symmetric part $K_{\mathrm{sym}}(x,y)=\sqrt{K(x,y)K(y,x)}$, so that $K=K_{\mathrm{sym}}\odot e^{\omega/2}$ entrywise.
Two forms with the same cycle integrals differ by a gradient, $\omega'=\omega+\operatorname{grad}(\phi)$, so the kernel $K_{\mathrm{sym}}\odot e^{\omega'/2}$ equals $\Theta'^{-1}K\Theta'$ with $\Theta'=\operatorname{diag}(e^{\phi/2})$.
A diagonal similarity leaves $P_{\mathrm{MERW}}$ and hence $\pi$ unchanged, so with $K_{\mathrm{sym}}$ fixed $\pi$ depends on $\omega$ only through the cycle integrals $a_C=\oint_C\omega=\oint_C\omega_\perp$, the gradient part integrating to zero around every cycle.
One instance shows that the defect is not a function of $\|\omega_\perp\|_2$.
Take a triangle and a square that share one vertex, with $K(x,y)\,K(y,x)=1$ on every edge.
Put a circulation of strength $\varepsilon_3$ on each triangle edge, or one of strength $\varepsilon_4$ on each square edge, with $3\varepsilon_3^2=4\varepsilon_4^2$.
The two flows then have the same norm $\|\omega_\perp\|_2$, in which each undirected edge counts once.
A circulation is orthogonal to every gradient, so $\varsigma$ is constant and the gauged-Born law is $\psi^2$ normalized.
At $\|\omega_\perp\|_2=1$ the total-variation distance between $\pi$ and that law is $1.270\times10^{-2}$ for the triangle and $2.225\times10^{-2}$ for the square.
\end{proof}

\subsection{Proofs for the Schr\"odinger bridge}

\begin{proof}[Proof of Proposition~\ref{prop:doob}.]
The identity $\sprod{f_t}{g_t} = \sprod{f_{t-1}}{g_{t-1}}$ follows from $\sprod{W_{t-1}^\top f_{t-1}}{g_t}
= \sprod{f_{t-1}}{W_{t-1}g_t} = \sprod{f_{t-1}}{g_{t-1}}$.
Induction gives $\sprod{f_t}{g_t} = Z_T$.
Summing the path law over the paths with $X_t=x$ gives $f_t(x)g_t(x)/Z_T$, which is (ii).
On a path of positive probability every $g_t(x_t)$ is positive, since $g_T(x_T)>0$ and $g_t(x_t)\ge W_t(x_t,x_{t+1})\,g_{t+1}(x_{t+1})$, so the ratios $g_{t+1}(x_{t+1})/g_t(x_t)$ telescope to $g_T(x_T)/g_0(x_0)$ and the path law is $\mu_0(x_0)\prod_{t=0}^{T-1}W_t(x_t,x_{t+1})\,g_{t+1}(x_{t+1})/g_t(x_t)$.
For (iii), the process is therefore Markov with the kernels \eqref{eq:bridge_kernel} at every $x$ with $\mu_t(x)>0$.
The law of the chain built from these kernels does not depend on its rows at states with $\mu_t(x)=0$.
At every $x$ with $g_t(x)>0$, and so by (ii) at every $x$ with $\mu_t(x)>0$, the row of \eqref{eq:bridge_kernel} sums to one, since $\sum_y W_t(x,y)\,g_{t+1}(y)=g_t(x)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:schrodinger_system}.]
Apply Proposition~\ref{prop:doob} with $W_t=K_t$, $f_0=\hat{f}\cdot\nu$,
$g_T=\hat{g}$, for which $Z_T=1$ because $\hat P$ is a probability law.
These boundary functions can vanish off the supports of the marginals, as Proposition~\ref{prop:doob} allows.
Part~(ii) gives $\mu_t=\hat{\varphi}_t\odot\varphi_t$
(matching the notation $f_t=\hat{\varphi}_t,g_t=\varphi_t$); part~(iii) gives the kernel $K_t^*$, since the row of \eqref{eq:bridge_kernel} sums to one wherever $\varphi_t(x)>0$.
The endpoint constraints are the special cases $t=0$ and $t=T$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:closure}.]
Multiplying the explicit densities and summing over paths gives \eqref{eq:mixed_graph_pressure}.
The factor $\bar Q:=\prod_i (Q^{(i)})^{\alpha_i}$ is non-negative.
By \eqref{eq:mixed_graph_pressure} its sum is positive, since $Z_T(W^\alpha,f^\alpha,g^\alpha)>0$.
Since $\alpha\in\Delta_m$, $\E_Q[\log\bar Q]+\ent(Q)=-\sum_i\alpha_i\KL(Q\|Q^{(i)})$, so the Gibbs variational formula (Theorem~\ref{thm:gibbs_var}) for counting measure on paths says
\[
  -\log\sum_\gamma \prod_i Q^{(i)}(\gamma)^{\alpha_i}
  = \inf_Q \sum_i \alpha_i \KL(Q\|Q^{(i)})
\]
with unique minimizer the normalized geometric mean, which is $Q_T^{W^\alpha,f^\alpha,g^\alpha}$ because $\prod_iQ^{(i)}(\gamma)^{\alpha_i}$ is a constant times $f_0^\alpha(x_0)\prod_tW_t^\alpha(x_t,x_{t+1})\,g_T^\alpha(x_T)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bridge_of_bridge}.]
The new bridge has density
\[
  \propto \tilde{f}_0(x_0)\tilde{g}_T(x_T)\,
  Q(\gamma) \propto f_0(x_0)\tilde{f}_0(x_0)\prod_t W(x_t,x_{t+1})
  \,g_T(x_T)\tilde{g}_T(x_T)
\]
relative to counting measure, which is the claimed boundary-weighted form.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:invariant_paths}.]
For fixed endpoints, $f_0(x_0)g_T(x_T)=f_0(i)g_T(j)$ is constant in $\gamma$; thus $Q(\gamma\mid X_0=i,X_T=j) \propto \prod_t W(x_t,x_{t+1})$.
By Proposition~\ref{prop:bridge_of_bridge} any rebridging only multiplies the endpoint factors, leaving the conditional ranking invariant.
\end{proof}

\subsection{Proofs for the accounts along a walk}
\label{app:ledger_proofs}

\begin{proof}[Proof of Theorem~\ref{thm:ledger}.]
Since $\KL(Q\|R)<\infty$, $Q\ll R$.
Fix $t$.
For a path $x$ with $Q(x)>0$, factor $Q(x)=\mu_t(x_t)\,Q(x_{0:t-1}\mid x_t)\,Q(x_{t+1:T}\mid x_{0:t})$ and $R$ likewise.
Each law is Markov, so its last factor depends on $x_{0:t}$ only through $x_t$, and
\[
  \log\frac{Q(x)}{R(x)}=\log\frac{\mu_t(x_t)}{\nu_t(x_t)}+\log\frac{Q(x_{0:t-1}\mid x_t)}{R(x_{0:t-1}\mid x_t)}+\log\frac{Q(x_{t+1:T}\mid x_t)}{R(x_{t+1:T}\mid x_t)}
\]
For probability vectors $p$ and $q$ the negative part of $p\log(p/q)$ sums to at most one, so each term has an integrable negative part, and the expectations under $Q$ of the three terms are $\mathrm{Now}_t$, $\mathrm{Past}_t$ and $\mathrm{Next}_t$.
This proves \eqref{eq:ledger}.
For \eqref{eq:transfer}, the law of $(X_t,X_{t+1})$ is $J_t(x,y)=\mu_{t+1}(y)\overleftarrow{L}_t(y,x)$ under $Q$ and $\nu_t(x)K_t(x,y)=\nu_{t+1}(y)\overleftarrow{K}_t(y,x)$ under $R$.
The chain rule for the relative entropy of this pair law, taken in the two orders, gives $\mathrm{Now}_t+\delta_t=\mathrm{Now}_{t+1}+\overleftarrow{\delta}_t$.
Given $X_t$, the past is independent of $X_{t+1}$ under each law, so $Q(x_{0:t}\mid x_{t+1})=\overleftarrow{L}_t(x_{t+1},x_t)\,Q(x_{0:t-1}\mid x_t)$, and the chain rule gives $\mathrm{Past}_{t+1}=\overleftarrow{\delta}_t+\mathrm{Past}_t$.
Likewise $Q(x_{t+1:T}\mid x_t)=L_t(x_t,x_{t+1})\,Q(x_{t+2:T}\mid x_{t+1})$ gives $\mathrm{Next}_t=\delta_t+\mathrm{Next}_{t+1}$.
\end{proof}

\paragraph{The future part of a bridge.}
Let $Q\propto f(x_0)\,g(x_T)\,R(x)$ with $f,g\ge0$, and let $g_T=g$ and $g_t=K_tg_{t+1}$, so that $g_t(x)=\E_R[g(X_T)\mid X_t=x]$ and $L_t(x,y)=K_t(x,y)g_{t+1}(y)/g_t(x)$ as in Proposition~\ref{prop:doob}.
At every $x_t$ with $g_t(x_t)>0$ the product of the kernels telescopes: $\prod_{s\ge t}L_s(x_s,x_{s+1})=R(x_{t+1:T}\mid x_t)\,g(x_T)/g_t(x_t)$.
Hence $Q(x_{t+1:T}\mid x_t)=R(x_{t+1:T}\mid x_t)\,g(x_T)/g_t(x_t)$ wherever $g_t(x_t)>0$, which holds on the support of $\mu_t$, and
\[
  \mathcal I_t(x):=\KL\bigl(Q(X_{t+1:T}\in\cdot\mid X_t=x)\,\big\|\,R(X_{t+1:T}\in\cdot\mid X_t=x)\bigr)=\E_Q[\log g(X_T)\mid X_t=x]-\log g_t(x)
\]
so $\mathrm{Next}_t=\sum_x\mu_t(x)\mathcal I_t(x)$.
The splitting $Q(x_{t+1:T}\mid x_t)=L_t(x_t,x_{t+1})\,Q(x_{t+2:T}\mid x_{t+1})$, the same splitting for $R$, and the chain rule give \eqref{eq:info_to_go}.

\begin{proof}[Proof of Proposition~\ref{prop:endpoint_maps}.]
Under the Markov law $Q$, $U_0\to X_t\to X_{t+1}$ is a Markov chain, since $U_0$ is a function of $X_0$.
So $I(U_0;X_t)=I(U_0;X_t,X_{t+1})=I(U_0;X_{t+1})+I(U_0;X_t\mid X_{t+1})$, and
\[
  I(U_0;X_t\mid X_{t+1})=\sum_{x,y}J_t(x,y)\,\KL\bigl(Q(U_0\in\cdot\mid X_t=x,X_{t+1}=y)\,\big\|\,a_{t+1}^y\bigr)=\sum_{x,y}J_t(x,y)\,\KL\bigl(a_t^x\,\|\,a_{t+1}^y\bigr)
\]
because $Q(U_0\in\cdot\mid X_t=x,X_{t+1}=y)=a_t^x$.
Likewise $X_t\to X_{t+1}\to U_T$ gives $I(X_{t+1};U_T)-I(X_t;U_T)=I(X_{t+1};U_T\mid X_t)=\sum_{x,y}J_t(x,y)\KL(b_{t+1}^y\|b_t^x)$.
The sums telescope to $I(U_0;X_0)-I(U_0;X_T)=\ent(U_0)-I(U_0;X_T)$, since $U_0$ is a function of $X_0$, and to $\ent(U_T)-I(X_0;U_T)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:temperature_fisher}.]
The free-energy reference weights a path by
\[
  R_\beta(x)=\nu(x_0)\,\rho(\beta)^{-T}\,\frac{\psi_\beta(x_T)}{\psi_\beta(x_0)}\,e^{-\beta C(x)}\prod_tA(x_t,x_{t+1})
\]
so the bridge against $R_\beta$ with marginals $(\mu_0,\mu_T)$ is $P^\star_\beta\propto f_\beta(x_0)\,g_\beta(x_T)\,e^{-\beta C(x)}R_0(x)$ once the endpoint terms are absorbed into the factors.
The reach hypothesis makes the endpoint kernel, the sum of $e^{-\beta C}R_0$ over the paths from $x$ to $y$, positive on $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$ for every $\beta$.
The factors then exist, are unique up to the gauge $(cf,g/c)$, and are real-analytic in $\beta$ by the implicit function theorem, whose Jacobian is invertible on the gauge-fixed subspace by Proposition~\ref{prop:sharp_stability}.
The support of $P^\star_\beta$ does not depend on $\beta$.
With the normalizer absorbed into the factors, the score is $S=\partial_\beta\log P^\star_\beta=\eta_0(X_0)+\eta_T(X_T)-C$ for $\eta_0=\partial_\beta\log f_\beta$ and $\eta_T=\partial_\beta\log g_\beta$.
Both marginals are fixed, so $\E[S\mid X_0]=0$ and $\E[S\mid X_T]=0$, and $S$ is orthogonal in $L^2(P^\star_\beta)$ to every function of the form $h_0(X_0)+h_T(X_T)$.
Since $S+C=\eta_0(X_0)+\eta_T(X_T)$ has that form, $\Pi C=S+C$ and $S=-C_\perp$.
Then $\frac{d}{d\beta}\E[C]=\E[CS]=-\E[CC_\perp]=-\E[C_\perp^2]$.
By Proposition~\ref{prop:doob}, $P^\star_\beta$ is Markov with the fixed initial law $\mu_0$ and the kernels $L_{\beta,t}$, so $S=\sum_t\xi_t(X_t,X_{t+1})$.
Each row of $L_{\beta,t}$ sums to one for every $\beta$, so $\sum_yL_t(x,y)\xi_t(x,y)=0$, the partial sums $M_t=\sum_{s<t}\xi_s$ form a martingale, and $\E[S^2]=\sum_t\E[\xi_t^2]$, which is \eqref{eq:temperature_fisher}.
The law of $X_{0:t}$ has score $M_t$ and Fisher information $\E[M_t^2]$, the partial sum through $t-1$.
The law of $X_t$ has score $\E[S\mid X_t]$, which vanishes at $t=0$ and $t=T$.
The law of $(X_0,X_T)$ has score $\E[S\mid X_0,X_T]=-(\E[C\mid X_0,X_T]-\Pi C)$, since $\Pi C$ is a function of the endpoints, and $\E[S^2]$ exceeds its Fisher information by $\E\,\Var(S\mid X_0,X_T)=\E\,\Var(C\mid X_0,X_T)$.
\end{proof}

\noindent Appendix~\ref{app:worked_two_routes} computes the Fisher information of the prefix and of the current vertex on two routes between fixed endpoints.

\subsection{Proofs for entropic transport and the regularized path problem}

\begin{proof}[Proof of Proposition~\ref{prop:cost_entropy}.]
By \eqref{eq:RB} applied to the weighted matrix $W^\varepsilon$,
\[
  \log R_T^\varepsilon(x_{0:T})
  = \log l_\varepsilon(x_0) + \log r_\varepsilon(x_T)
    - T\log\rho_\varepsilon
    - \frac{1}{\varepsilon}C_T(x_{0:T})
\]
since $A(x_t,x_{t+1})=1$ on feasible paths.
Therefore $\KL(Q\|R_T^\varepsilon) = -\ent(Q) + T\log\rho_\varepsilon
+ \varepsilon^{-1}\E_Q[C_T]
- \E_{\mu_0}[\log l_\varepsilon] - \E_{\mu_T}[\log r_\varepsilon]$.
For fixed marginals, only $\E_Q[C_T]$ and $\ent(Q)$ depend on~$Q$,
so minimizing $\KL(Q\|R_T^\varepsilon)$ is equivalent to minimizing $\E_Q[C_T]-\varepsilon\,\ent(Q)$ over the same constraint set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:master}.]
\emph{Step 1: Finite value and uniqueness.}
The objective $P\mapsto\KL(P\|R_\beta)$ is strictly convex and lower semicontinuous on the simplex $\cP(V^{T+1})$ (the latter a compact convex set).
The constraint set $\{P : P_0=\mu_0,\,P_T=\mu_T\}$ is an affine slice of the simplex,
hence convex and compact.  The feasibility hypothesis gives the constraint set a point of finite value.
Letting $\mathfrak{J}\in\cP(V^{T+1})$ denote the path law obtained by drawing $X_0\sim\mu_0$, $X_T\sim\mu_T$ and, conditional on $(X_0,X_T)$, running the Doob $h$-transform of $R_\beta$ with terminal-reward $\delta_{X_T}$ (which is well defined because feasibility makes $\mathsf{K}_{\beta,T}(x_0,x_T)>0$ for all endpoints), $\mathfrak{J}\ll R_\beta$ is a feasible point with $\KL(\mathfrak{J}\|R_\beta)<\infty$.
Strict convexity of $\KL$ then gives uniqueness of the minimizer $P^\star$.

\emph{Step 2: Gibbs form.}
Introduce Lagrange multipliers $\phi:V\to\R$ and $\eta:V\to\R$ for the marginal constraints.  The Lagrangian
\[
  \mathcal{L}(P;\phi,\eta) \;=\; \KL(P\|R_\beta) -
  \sprod{\phi}{P_0-\mu_0} - \sprod{\eta}{P_T-\mu_T}
\]
is convex in $P$ and affine in $(\phi,\eta)$ on the compact-convex simplex; Sion's minimax theorem \cite{sion1958general} gives strong duality.
The inner minimization over $P$ is an unconstrained Gibbs problem whose optimizer, by Theorem~\ref{thm:gibbs_var} applied to $R_\beta$ with factor $\exp(\phi(X_0)+\eta(X_T))$, is
\[
  P^\star(\gamma) \;\propto\; e^{\phi(x_0)+\eta(x_T)} R_\beta(\gamma)
\]
Setting $f=e^\phi$ and $g=e^\eta$, the constraint $P^\star_0=\mu_0$ becomes $\mu_0(x_0) = f(x_0)\,\nu(x_0)\,[\mathsf{K}_{\beta,T} g](x_0)/Z$,
and symmetrically for $\mu_T$; folding the normalizer $Z$ into $f$ gives the displayed Schr\"odinger system $\mu_0=f\odot\nu\odot(\mathsf{K}_{\beta,T}g)$,
$\mu_T=g\odot(\mathsf{K}_{\beta,T}^\top(f\odot\nu))$ through the endpoint kernel $\operatorname{diag}(\nu)\mathsf{K}_{\beta,T}$.
The gauge ambiguity, which multiplies $f$ by a positive constant and $g$ by its reciprocal, arises because $P^\star$ and the system depend on $f$ and $g$ only through the products $f(x_0)g(x_T)$, which are invariant under that rescaling.
Here $\nu>0$ on $V$, and no column of $\mathsf{K}_{\beta,T}$ vanishes because $K_\beta$ is irreducible.
So by Theorem~\ref{thm:dyn_SB}, factors strictly positive on all of $V$, that is finite multipliers, exist exactly when both marginals have full support.
For marginals with zeros the minimization restricts to the sub-simplex of paths with endpoints in $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$ (feasibility is the stated reach-set condition on those pairs).
The factors then extend by zero off the supports, which is the support-scoped form in the statement.
The factors are unique up to multiplying $f$ by a positive constant and $g$ by its reciprocal.
For any solution of the system, $f(x_0)\,g(x_T)\,R_\beta(\gamma)$ is a feasible law that minimizes the Lagrangian at $\phi=\log f$, $\eta=\log g$ on the supports, so it is the unique minimizer $P^\star$.
Since $R_\beta$ charges every pair in $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$, the products $f(x_0)g(x_T)$ are determined there.
For two solutions $(f,g)$ and $(f',g')$, the ratios $f'(x_0)/f(x_0)$ and $g(x_T)/g'(x_T)$ therefore agree on every such pair, so both equal one constant.

\emph{Step 3: Specializations.}
(i) At $\beta=0$, $W_\beta=A$ and $K_\beta=P_{\mathrm{MERW}}$
(Proposition~\ref{prop:merw_gibbs}).
Take $\nu=\pi_{\mathrm{MERW}}$ in the prior; under stationarity $\mu_0=\mu_T=\pi_{\mathrm{MERW}}$, the constant factors $f\equiv g\equiv 1$ solve the displayed Schr\"odinger system, since $P_{\mathrm{MERW}}$ is row-stochastic ($P_{\mathrm{MERW}}^T\mathbf{1}=\mathbf{1}$) and stationary ($\pi_{\mathrm{MERW}}^\top P_{\mathrm{MERW}}=\pi_{\mathrm{MERW}}^\top$), and $P^\star$ is therefore the time-homogeneous MERW path measure.
The solution is unique up to the rescaling of the factors stated in the theorem.

(ii) For general $\beta$ and nontrivial marginals, the objective and solution form coincide with Theorem~\ref{thm:dyn_SB} specialized to reference $R_\beta$.

(iii) Using $K_\beta(x,y) = W_\beta(x,y)\psi_\beta(y)/
(\rho(\beta)\psi_\beta(x))$ with $W_\beta(x,y)=A(x,y)e^{-\beta c(x,y)}$, the telescoping product along the path gives $\prod_t K_\beta(x_t,x_{t+1}) = e^{-\beta C_T}\cdot
\psi_\beta(x_T)/\psi_\beta(x_0)\cdot\rho(\beta)^{-T}$
on admissible paths.  Hence for any $\nu$ of full support,
$-\log R_\beta(\gamma) = \beta C_T -\log\nu(x_0)
-\log\psi_\beta(x_T)+\log\psi_\beta(x_0) + T\log\rho(\beta)$, and $\KL(P\|R_\beta) = -\ent(P) + \beta\,\E_P[C_T] + \text{const}(\mu_0,\mu_T)$,
where the constant is determined by the fixed marginals, with no dependence on~$P$.
Therefore $\min\KL(\cdot\|R_\beta) = \min\{\beta\,\E_P[C_T]-\ent(P)\}$ up to this additive constant, and the minimizer coincides with the EOT solution at regularization strength $\beta^{-1}$ independently of the choice of~$\nu$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:zero_temp}.]
Expanding the joint density \eqref{eq:RB} with $W^\varepsilon=
A\cdot e^{-c/\varepsilon}$ on feasible paths, the joint factor $l_\varepsilon(x_0)r_\varepsilon(x_T)\rho_\varepsilon^{-T}$ is a constant in $\gamma$ once we fix $X_0=i,X_T=j$, so the $(i,j)$-conditional law reduces to \eqref{eq:softmin_bridge}.
For the zero-temperature limit, set $C^\star=\min_{\gamma':\,i\to j,\,|\gamma'|=T}C_T(\gamma')$ (a minimum over a finite set, nonempty because $(A^T)(i,j)>0$).
The denominator in \eqref{eq:softmin_bridge} factors as $e^{-C^\star/\varepsilon}\bigl[
M + \sum_{\gamma:\,C_T(\gamma)>C^\star}
e^{-(C_T(\gamma)-C^\star)/\varepsilon}\bigr]$, where $M$ is the cardinality of the minimum-cost set.
Each surplus exponent satisfies $C_T(\gamma)-C^\star \ge \vartheta:=\min_{\gamma:\,C_T(\gamma)
>C^\star}(C_T(\gamma)-C^\star)>0$ (a finite minimum over a finite set), so the surplus sum is at most $(A^T)(i,j)\,e^{-\vartheta/\varepsilon}\to 0$, where $(A^T)(i,j)$ counts the paths of length~$T$ from $i$ to $j$.
Hence each non-minimizing path has conditional probability $O(e^{-\vartheta/\varepsilon})\to 0$ and each minimizing path has conditional probability $\to 1/M$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:relaxed_bridge}.]
\emph{Step 1: Fenchel duality on the terminal marginal.}
By the proper-convex-l.s.c.\ assumption on~$F$, Fenchel--Moreau biconjugacy gives $F(p) = \sup_\eta\{\sprod{\eta}{p} - F^*(\eta)\}$ for all $p\in\cP(V)$.
Substitute this into the primal \eqref{eq:relaxed_primal} and move the supremum out of the sum with~$\KL(Q\|R)$:
\[
  \inf_{Q:\,Q_0=\mu_0}\!\Bigl\{\KL(Q\|R) + \sup_\eta\bigl[
    \sprod{\eta}{Q_T}-F^*(\eta)\bigr]\Bigr\}
  = \inf_{Q:\,Q_0=\mu_0}\sup_\eta\bigl\{\KL(Q\|R) +
    \sprod{\eta}{Q_T} - F^*(\eta)\bigr\}
\]
The set $\{Q:Q_0=\mu_0\}$ is convex and compact, and the dual variable $\eta$ ranges over the convex set $\R^V$.
The objective is convex and lower semicontinuous in~$Q$.
Because $F^*$ is convex and lower semicontinuous, the objective is concave and upper semicontinuous in~$\eta$.
Sion's minimax theorem \cite{sion1958general} therefore applies and the order of $\inf_Q$ and $\sup_\eta$ may be exchanged, since that theorem needs compactness on one side only.

\emph{Step 2: Inner Gibbs minimization.}
Replace $\eta$ by $-\eta$, so the penalty term reads $-\sprod{\eta}{Q_T}-F^*(-\eta)$.
For fixed $\phi:V\to\R$ Lagrange-multiplying the source constraint $Q_0=\mu_0$, the inner $\inf_Q$ becomes an unconstrained Gibbs problem on $\cP(\Gamma_{0:T})$ with reference $R$ and factor $e^{\phi(X_0)+\eta(X_T)}$.
Sion's theorem applies again, since the Lagrangian is convex and lower semicontinuous in $Q$ on the compact convex set $\cP(\Gamma_{0:T})$ and affine in~$\phi$.
The supremum over $\phi$ may therefore be taken outside this infimum.
By Theorem~\ref{thm:gibbs_var},
\[
  \inf_{Q\in\cP(\Gamma_{0:T})}\!\bigl\{\KL(Q\|R) - \sprod{\phi}{Q_0}
    - \sprod{\eta}{Q_T}\bigr\}
  = -\log\E_R[e^{\phi(X_0)+\eta(X_T)}]
\]
attained uniquely at the Gibbs law $Q^\star\propto
e^{\phi(X_0)+\eta(X_T)}R$.

\emph{Step 3: Dual form and optimizer structure.}
Substituting the inner minimum, adding the term $\sprod{\phi}{\mu_0}$ of the source constraint and the term $-F^*(-\eta)$ from Step~1, and taking the supremum over $(\phi,\eta)$ yields \eqref{eq:relaxed_dual}.
When that supremum is attained at $(\hat\phi,\hat\eta)$, the primal optimizer minimizes the Lagrangian at those multipliers, so it is the Gibbs law $Q^\star\propto e^{\hat\phi(X_0)+\hat\eta(X_T)}R$ of Step~2.
This law has the boundary-weighted form $f_0(x_0)\prod_t K_t(x_t,x_{t+1})g_T(x_T)$ with $f_0=e^{\hat\phi}\nu$, $g_T=e^{\hat\eta}$.
\end{proof}

\subsection{Proofs for the coalescent pressure and the width}

\begin{proof}[Proof of Theorem~\ref{thm:predictive}.]
\emph{Step 1: Factorization.}
Every path of length $t+1$ extends a prefix $\gamma$ of length~$t$ by appending one step $x_t\to y$:
\begin{align*}
  Z_{t+1}(\alpha)
  &= \sum_\gamma \sum_{y\in V}
    \prod_{i=1}^N [P^{(i)}_t(\gamma)\,K_i(x_t,y)]^{\alpha_i} \\
  &= \sum_\gamma \prod_i P^{(i)}_t(\gamma)^{\alpha_i}
    \sum_{y\in V}\prod_i K_i(x_t,y)^{\alpha_i} \\
  &= Z_t(\alpha)\cdot\frac{1}{Z_t(\alpha)}
    \sum_\gamma \zeta^\alpha_t(x_t)\prod_i P^{(i)}_t(\gamma)^{\alpha_i} \\
  &= Z_t(\alpha)\,\E_{Q^\alpha_t}[\zeta^\alpha_t(X_t)]
\end{align*}

\emph{Step 2: Bound on the predictive kernel.}
For $\alpha\in\Delta_N$, the weighted AM--GM inequality (equivalently,
H\"older with exponents $1/\alpha_i$) gives
\[
  \zeta^\alpha_t(x) = \sum_y \prod_i K_i(x,y)^{\alpha_i}
  \le \prod_i\biggl(\sum_y K_i(x,y)\biggr)^{\alpha_i}
  = \prod_i 1^{\alpha_i} = 1
\]
When every $\alpha_i$ is positive, equality holds iff $K_i(x,y)$ is independent of~$i$ for all~$y$
(equivalently, $K_1(x,\cdot)=\cdots=K_N(x,\cdot)$).
Taking the logarithm of \eqref{eq:predictive_decomp} and negating gives \eqref{eq:free_energy_decomp}.
Since $\zeta^\alpha_t\le1$, the mean $\E_{Q^\alpha_t}[\zeta^\alpha_t(X_t)]$ equals $1$ exactly when $\zeta^\alpha_t(X_t)=1$ almost surely under $Q^\alpha_t$, that is, for positive weights, when the rows $K_i(X_t,\cdot)$ agree almost surely.
Step~1 uses no property of the simplex, so \eqref{eq:predictive_decomp} holds for every $\alpha\in\R^N_+$ with $Z_t(\alpha)>0$.
Outside the simplex the increment can be negative: one walker with weight $q\in(0,1)$ has $\zeta^\alpha_t(x)=\sum_yK(x,y)^q>1$ at every $x$ with at least two successors.
\end{proof}

\paragraph{The laws $Q^\alpha_t$.}
The weight $\prod_iP^{(i)}_t(x_{0:t})^{\alpha_i}$ of a path equals $\mu_\alpha(x_0)\prod_{s<t}T_\alpha(x_s,x_{s+1})$, so $Q^\alpha_t$ is the law \eqref{eq:boundary_weighted} with horizon $t$, $W_s=T_\alpha$, $f_0=\mu_\alpha$ and $g_t=\one$, with partition function $Z_t(\alpha)$ and backward potentials $g_s=T_\alpha^{t-s}\one$.
Here $T_\alpha\ge0$, $\mu_\alpha\ge0$, $\one>0$ and $Z_t(\alpha)>0$, so Proposition~\ref{prop:doob} applies.
When $Z_{t+1}(\alpha)>0$ as well, summing $Q^\alpha_{t+1}$ over its last state and using \eqref{eq:predictive_decomp} gives
\[
  \sum_{y\in V}Q^\alpha_{t+1}(x_{0:t},y)
  =Q^\alpha_t(x_{0:t})\,\frac{\zeta^\alpha_t(x_t)}{\E_{Q^\alpha_t}[\zeta^\alpha_t(X_t)]}
\]
which equals $Q^\alpha_t(x_{0:t})$ for every prefix exactly when $\zeta^\alpha_t$ is constant on the support of $Q^\alpha_t(X_t\in\cdot)$.

\begin{proof}[Proof of Proposition~\ref{prop:coalescent_limits}.]
Write $T=T_\alpha$, $\rho=\rho(T_\alpha)$ and $\mu=\mu_\alpha$.
Because $T$ is primitive, $\rho>0$ is an algebraically simple eigenvalue with positive left and right eigenvectors, and every other eigenvalue has modulus less than $\rho$ \cite{horn2013}; so $\ell$ and $r$ exist and $\rho_2(T_\alpha)<\rho$.
Let $\Pi=r\ell^\top$, so that $\Pi^2=\Pi$ and $T\Pi=\Pi T=\rho\Pi$.
The matrix $T(I-\Pi)$ is zero on $r$ and equals $T$ on the $T$-invariant complement $\{v:\sprod{\ell}{v}=0\}$ of $r$, so its eigenvalues are $0$ and the eigenvalues of $T$ other than $\rho$, and its spectral radius is $\rho_2(T_\alpha)$.
For $t\ge1$ the cross terms of $(\rho\Pi+T(I-\Pi))^t$ vanish, so $E_t:=\rho^{-t}T^t-\Pi$ equals $(\rho^{-1}T(I-\Pi))^t$, and Gelfand's formula gives a constant $C_0$ with $\|E_t\|\le C_0\kappa^t$ for every $t\ge0$.
Since $\one\ge r/\max_xr(x)$ entrywise and $T\ge0$, $Z_t(\alpha)=\mu^\top T^t\one\ge\rho^t\sprod{\mu}{r}/\max_xr(x)>0$, because $\mu\ge0$, $\mu\neq0$ and $r>0$.
By Proposition~\ref{prop:doob}(ii) for the instance above, $Q^\alpha_t(X_s=x)=(\mu^\top T^s)(x)\,(T^{t-s}\one)(x)/(\mu^\top T^t\one)$.
Substituting $T^k=\rho^k(r\ell^\top+E_k)$ for $k=s,t-s,t$, with $a:=\sprod{\mu}{r}\sprod{\ell}{\one}>0$,
\[
  Q^\alpha_t(X_s=x)
  =\frac{\bigl(\sprod{\mu}{r}\ell(x)+(\mu^\top E_s)(x)\bigr)\bigl(\sprod{\ell}{\one}r(x)+(E_{t-s}\one)(x)\bigr)}{a+\mu^\top E_t\one}
\]
At $s=t$ the second factor equals $1$, so the right side differs from $\ell(x)/\sprod{\ell}{\one}$ by $O(\|E_t\|)$, which gives~(i).
For $0\le s\le t$ the right side differs from $\ell(x)r(x)$ by $O(\|E_s\|+\|E_{t-s}\|+\|E_t\|)=O(\kappa^{\min(s,t-s)})$.
The law $\ell r$ is stationary for $H_\alpha(x,y)=T(x,y)r(y)/(\rho\,r(x))$, since $\sum_x\ell(x)r(x)H_\alpha(x,y)=r(y)(\ell^\top T)(y)/\rho=\ell(y)r(y)$, and $H_\alpha$ is irreducible, so $\ell r=\pi_\alpha$, which completes~(ii).
For~(iii), $\mathcal C_{t+1}(\alpha)-\mathcal C_t(\alpha)=-\log(Z_{t+1}(\alpha)/Z_t(\alpha))$ and $Z_{t+1}(\alpha)/Z_t(\alpha)=\rho\,(a+\mu^\top E_{t+1}\one)/(a+\mu^\top E_t\one)=\rho\,(1+O(\kappa^t))$.
These estimates hold once $|\mu^\top E_t\one|\le a/2$. Since $Z_t(\alpha)>0$ keeps every quantity finite at the finitely many earlier $t$, one constant $C$ serves all $t$.
\end{proof}

\noindent The error in part~(iii) of Proposition~\ref{prop:coalescent_limits} can fall faster than the ratio $\rho_2(T_\alpha)/\rho(T_\alpha)$ when $\mu_\alpha$ has no component along the left generalized eigenvectors of $T_\alpha$ at the eigenvalues of modulus $\rho_2(T_\alpha)$, or $\one$ none along the right ones. If $\zeta^\alpha_t$ is constant, for instance, $\one$ is a right Perron vector and every increment equals $-\log\rho(T_\alpha)$.

\begin{proof}[Proof of Proposition~\ref{prop:pressure}.]
Let $v>0$ be the right Perron eigenvector of the irreducible $T_\alpha$, and set $c_1=1/\max_x v(x)$ and $c_2=1/\min_x v(x)$, so that $c_1v\le\one\le c_2v$ entrywise.
Since $T_\alpha$ is non-negative and $T_\alpha^tv=\rho(T_\alpha)^tv$, this gives $c_1\rho(T_\alpha)^tv\le T_\alpha^t\one\le c_2\rho(T_\alpha)^tv$ for every $t$.
Pairing with $\mu_\alpha\ge0$, for which $\sprod{\mu_\alpha}{v}>0$ because $\mu_\alpha\neq0$, gives $c_1\rho(T_\alpha)^t\sprod{\mu_\alpha}{v}\le Z_t(\alpha)\le c_2\rho(T_\alpha)^t\sprod{\mu_\alpha}{v}$, and $t^{-1}\log$ of these bounds gives the claimed limit.
The bounds need no aperiodicity.
Convexity of $\alpha\mapsto\log
\rho(T_\alpha)$ follows because $T_\alpha$ is a log-convex family (entrywise, $T_\alpha$ is a weighted geometric mean of $K_i$, whose logarithm is linear in $\alpha$).
The log spectral radius of a log-convex family of non-negative matrices is convex by Kingman's theorem \cite{kingman1961convexity}.
\end{proof}

\paragraph{The limit rate by vertex.}
Let the $K_i$ share the support $E$ of an irreducible $T_\alpha$, with $\alpha\in\Delta_N$; let $r$ be the right Perron vector of $T_\alpha$, $H_\alpha(x,y)=T_\alpha(x,y)r(y)/(\rho(T_\alpha)r(x))$, and $\pi_\alpha$ the stationary law of $H_\alpha$.
For every stationary edge law $\varpi$ on $E$, with $\bar\varpi$ and $\KL(\varpi\|K_i)$ as in Proposition~\ref{prop:exclusion},
\begin{equation}\label{eq:flow_identity}
  \sum_i\alpha_i\KL(\varpi\|K_i)=-\log\rho(T_\alpha)+\sum_x\bar\varpi(x)\,\KL\bigl(\varpi(x,\cdot)/\bar\varpi(x)\,\|\,H_\alpha(x,\cdot)\bigr)
\end{equation}
because $\sum_i\alpha_i=1$ makes the left side $\sum_{x,y}\varpi(x,y)\log\bigl(\varpi(x,y)/(\bar\varpi(x)T_\alpha(x,y))\bigr)$, $\log T_\alpha=\log H_\alpha+\log\rho(T_\alpha)+\log r(x)-\log r(y)$ on $E$, and the terms in $r$ cancel when summed against an edge law whose two marginals agree.
The last sum vanishes exactly at the edge law $\pi_\alpha H_\alpha$, which gives \eqref{eq:pressure_vertices} and $-\log\rho(T_\alpha)=\min_\varpi\sum_i\alpha_i\KL(\varpi\|K_i)$.

\begin{proof}[Proof of Proposition~\ref{prop:exclusion}.]
The map $\alpha\mapsto-\log\rho(T_\alpha)$ is concave, as a minimum of functions affine in $\alpha$, and continuous on the closed simplex, because the support of $T_\alpha$ stays $E$ there.
Let $\alpha^\star$ maximize it, with value $\mathcal E$, and let $H^\star=H_{\alpha^\star}$ and $\varpi^\star=\pi_{\alpha^\star}H^\star$.
First, $\KL(\varpi^\star\|K_j)\le\mathcal E$ for every $j$.
Otherwise move to $\alpha_s=(1-s)\alpha^\star+s\,e_j$, with $e_j$ the $j$-th vertex of $\Delta_N$: by \eqref{eq:flow_identity}, $-\log\rho(T_{\alpha_s})\ge(1-s)\mathcal E+s\,\KL(\varpi_s\|K_j)$ for the edge law $\varpi_s$ of $H_{\alpha_s}$, and $\varpi_s\to\varpi^\star$ as $s\to0$, so the value would exceed $\mathcal E$ for small $s$.
Since the $\alpha^\star$-average of the $\KL(\varpi^\star\|K_i)$ is $\mathcal E$, equality holds where $\alpha^\star_i>0$, and \eqref{eq:flow_identity} at $\alpha^\star$ gives $\max_i\KL(\varpi\|K_i)\ge\mathcal E$ for every $\varpi$, so $\mathcal E=\min_\varpi\max_i\KL(\varpi\|K_i)$.

For the upper bound on the error, $\min_ia_i\le\prod_ia_i^{\alpha_i}$ for every $\alpha\in\Delta_N$ and $a_i\ge0$, so $e_T\le\sum_xc_\alpha(x)(T_\alpha^T\one)(x)$ with $c_\alpha(x)=\prod_i(w_i\mu_i(x))^{\alpha_i}$.
The Perron bounds in the proof of Proposition~\ref{prop:pressure}, which need no aperiodicity, give $e_T\le C_\alpha\,\rho(T_\alpha)^T$, so $\liminf_T-\frac1T\log e_T\ge-\log\rho(T_\alpha)$ for every $\alpha$ and the liminf is at least $\mathcal E$.

For the lower bound, let $Q$ be the walk $H^\star$ started from a state charged by every $\mu_i$.
Its edge process is an irreducible chain on $E$, so the ergodic theorem, which needs no aperiodicity, gives $\frac1T\log\bigl(Q(X_{0:T})/P^{(i)}_T(X_{0:T})\bigr)\to\KL(\varpi^\star\|K_i)\le\mathcal E$ in $Q$-probability for each $i$.
Fix $\varepsilon>0$ and let $A_T$ be the set of paths on which $P^{(i)}_T\ge Q\,e^{-T(\mathcal E+\varepsilon)}$ for every $i$.
Then $Q(A_T)\to1$ and $e_T\ge\min_iw_i\,e^{-T(\mathcal E+\varepsilon)}Q(A_T)$, so $\limsup_T-\frac1T\log e_T\le\mathcal E+\varepsilon$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pressure_basic}.]
(i): $K^{\circ 1}=K$, and $\rho(K)=1$ for a stochastic matrix.

(ii): The map $q\mapsto T_q:=K^{\circ q}$ is entrywise log-linear,
hence smooth on $(0,\infty)$.  For an irreducible non-negative matrix $T_q$, the Perron eigenvalue is simple and differentiable; by the standard eigenvalue-perturbation formula (applied in the form of Proposition~\ref{prop:thermo} with $\alpha_1=q$ and $\log\Pi_1 = \log K$, so $T_q = e^{q\log K}$ entrywise),
$P'(q) = \E_{\pi^{(2)}_q}[\log K(X_0,X_1)]$, where $\pi^{(2)}_q(x,y) :=
\pi_q(x)\hat K_q(x,y)$ is the stationary edge law of the Gibbs walk associated with weight $T_q$.  At $q=1$, $T_1=K$ is stochastic and the Gibbs walk coincides with the Markov chain of~$K$, so $\pi_1=\pi_K$ and $\hat K_1=K$; hence $P'(1) = \sum_{x,y}\pi_K(x)K(x,y)\log K(x,y)
= -h(K)$.

(iii): Tilting the kernel itself by $q$ makes $P''(q)$ the asymptotic (Green--Kubo) variance of the edge functional $\log
K(X_0,X_1)$ along the stationary $q$-tilted Gibbs chain:
\[
  P''(q) = \lim_{t\to\infty}\frac1t\,\Var\Bigl(\sum_{s<t}\log K(X_s,X_{s+1})\Bigr)
\]
This is the variance of the Gaussian limit of $t^{-1/2}\bigl(\sum_{s<t}\log
K(X_s,X_{s+1})-t\,P'(q)\bigr)$ under the tilted chain (the eigenvalue-perturbation identity $\rho_q'' = \langle u_q, (\partial_q^2 T_q)\, r_q\rangle +
2\langle u_q, (\partial_q T_q)(\rho_q I - T_q)^{\dagger}(\partial_q
T_q)\, r_q\rangle$ for $\sprod{u_q}{r_q}=1$, with $(\cdot)^\dagger$ the group inverse and $P''=\rho_q''/\rho_q-P'(q)^2$,
contributes the autocovariance correction through the second term).
When $K$ is aperiodic, the autocovariances of $\log K(X_s,X_{s+1})$ along the tilted chain decay geometrically and the limit is the covariance series
\[
  \mathrm{Var}_{\pi^{(2)}_q}(\log K) + 2\sum_{k\ge 1}
  \mathrm{Cov}_{\pi^{(2)}_q}\!\bigl(\log K(X_0,X_1),\log K(X_k,X_{k+1})\bigr)
\]
For every irreducible $K$ the limit is the Ces\`aro sum of that series.
The Poisson equation of the tilted chain has a solution $\phi:V\to\R$ for which $M(x,y):=\log K(x,y)-P'(q)-\phi(y)+\phi(x)$ has conditional mean zero given $X_0=x$.
The terms $M(X_s,X_{s+1})$ are then stationary martingale differences.
Their sum over $s<t$ differs from $\sum_{s<t}\log K(X_s,X_{s+1})-t\,P'(q)$ by the bounded quantity $\phi(X_t)-\phi(X_0)$, so the limit is the variance of $M(X_0,X_1)$, which vanishes exactly when $M=0$ on the support.
Thus $P''(q)\ge 0$, with $P''=0$ on an open interval iff the centered functional $\log K - \E_{\pi^{(2)}_q}[\log K]$ is a.s.\ a coboundary, i.e.\ $\log K(x,y)=c+\phi(y)-\phi(x)$ on the support for a potential $\phi$ and constant $c$, which is the coboundary degeneracy of Proposition~\ref{prop:pressure_basic}(iii).
Kingman's theorem \cite{kingman1961convexity} supplies a derivative-free proof of convexity itself: the family $q\mapsto T_q$ is log-convex entrywise, hence $q\mapsto \log \rho(T_q)$ is convex.
Real-analyticity comes from simplicity: for irreducible $T_q$ the Perron eigenvalue is simple, so it stays simple under perturbation and analytic perturbation theory applies to the entrywise-analytic family $q\mapsto T_q=e^{q\log K}$, making $q\mapsto\log \rho(T_q)$ real-analytic on $(0,\infty)$.

(iv): At $q=0$, $K^{\circ 0}=\one_{G_K}$, the indicator of the support;
$P(0)=\log \rho(\one_{G_K})$ is the topological entropy of the support graph \cite{delvenne2011centralityc}.
For the large-$q$ limit, the entrywise bound $K^{\circ q}(x,y) \le
K_{\max}^q\one_{G_K}(x,y)$ gives $\rho(K^{\circ q}) \le K_{\max}^q\,
\rho_A(G_K)$, hence $P(q) \le q\log K_{\max} + \log\rho_A(G_K)$.
A matching lower bound comes from restricting to the subgraph $G_K^{\max}:=\{(x,y):K(x,y)=K_{\max}\}$, on which $K^{\circ q}
\ge K_{\max}^q\one_{G_K^{\max}}$ entrywise; monotonicity of the spectral radius in the entrywise order gives $\rho(K^{\circ q}) \ge K_{\max}^q\,\rho_A(G_K^{\max})$.
Since $K^{\circ q}/K_{\max}^q\to\one_{G_K^{\max}}$ entrywise as $q\to\infty$ and the spectral radius is continuous, the off-maximal entries contribute a vanishing relative correction when $G_K^{\max}$ contains a cycle, so $P(q) = q\log K_{\max} + \log\rho_A(G_K^{\max}) +
o(1)$; the additive constant is exactly $\log\rho_A(G_K^{\max})$, and $P(q)/q\to\log K_{\max}$.  When $K_{\max}<1$, $q\log
K_{\max}\to-\infty$, so $P(q)\to-\infty$.  The additive constant $\log\rho_A(G_K^{\max})$ is finite exactly when the maximizing entries contain a cycle; if instead those entries form an acyclic set then $\rho_A(G_K^{\max})=0$. In that case $P(q)/q$ tends to the maximum cycle mean $\kappa$ of $\log K$. The edges of a walk of length $t$ split into simple cycles and a path of fewer than $|V|$ edges, and $\kappa\le0$, so the product of the entries of $K^{\circ q}$ along the walk is at most $e^{q\kappa(t-|V|+1)}$. At most $|V|(d^+_{\max})^t$ such walks exist, with $d^+_{\max}$ the largest out-degree in $G_K$, so letting $t\to\infty$ gives $P(q)\le q\kappa+\log d^+_{\max}$. A cycle of length $L$ through $x$ that attains $\kappa$ gives $\rho(K^{\circ q})^L\ge(K^{\circ q})^L(x,x)\ge e^{qL\kappa}$, so $P(q)\ge q\kappa$.

(v) and (vi): Both use Legendre duality \cite{dembo1998b} for the proper convex function $P$.
Writing $P^*(\xi)=\sup_{q>0}\{q\xi-P(q)\}$ for the convex conjugate, $\mathcal F=-P^*$; concavity and upper semicontinuity of $\mathcal F$ are immediate.
The derivative of $q\mapsto P(q)-q\xi$ is $P'(q)-\xi$. Because $P$ is convex, $P'$ is non-decreasing.
For $\xi\le P'(0^+)$ the derivative is non-negative, so the infimum is the limit $P(0)$ as $q\downarrow0$.
For $\xi\in\mathrm{rng}(P')$ the convex function attains its infimum at every $q$ with $P'(q)=\xi$.
For $\xi>P'(\infty)$ the derivative is at most $P'(\infty)-\xi<0$, so $P(q)-q\xi\to-\infty$.
By convexity and (iv), $P'(\infty)=\lim_{q\to\infty}P(q)/q$ is the maximum cycle mean of $\log K$.
The cycle bound in the proof of (iv) gives $P(q)\ge qP'(\infty)$.
At $\xi=P'(\infty)$ the function $P(q)-q\xi$ is therefore non-increasing and bounded below by $0$, so its infimum is finite.
Hence $\mathcal F$ is finite exactly on $(-\infty,P'(\infty)]$.
Biconjugation is Fenchel--Moreau applied to the closed proper convex $P$: $P=P^{**}$, i.e.\ $P(q)=\sup_\xi\{q\xi-P^*(\xi)\}=\sup_\xi\{q\xi+\mathcal F(\xi)\}$.
For the large-deviation statement, extend $P(q)=\log \rho(K^{\circ q})$ to all real $q$, with the entrywise power taken on the support; it stays convex and real-analytic by the arguments of (ii) and (iii).
Under the chain $K$ each path probability already contains one factor $\prod_{s<t}K(X_s,X_{s+1})$, so the exponent has scaled cumulant generating function $\lim_t t^{-1}\log\E_K\bigl[\prod_{s<t}K(X_s,X_{s+1})^{\theta}\bigr]=P(1+\theta)$, finite and differentiable for every real $\theta$.
The G\"artner--Ellis theorem then gives a large-deviation principle with rate function $\sup_\theta\{\theta\xi-P(1+\theta)\}=\sup_{q}\{(q-1)\xi-P(q)\}$.
For $\xi\ge P'(0^+)$ the concave function $q\mapsto(q-1)\xi-P(q)$ has derivative $\xi-P'(q)\ge0$ on $q\le0$, so the supremum may be taken over $q\ge0$, where it equals $-\xi-\mathcal F(\xi)$.
This rate is convex as a Legendre transform.
Since $P$ is convex, $P'$ is non-decreasing and, over $q>0$, $\overline{\mathrm{rng}(P')}=[P'(0^+),P'(\infty)]$. Both endpoints are at most $0$: at every $q$, $P'(q) = \E_{\pi^{(2)}_q}[\log K] = \sum_x\pi_q(x)\bigl[-\KL(\hat K_q(x,\cdot)\|K(x,\cdot))-\ent(\hat K_q(x,\cdot))\bigr]\le 0$, which at $q=1$ is $-h(K)$. As an average of $\log K$, $P'(q)$ is also at least $\min_{(x,y)\in G_K}\log K(x,y)$, so the closed range lies in $[\min_{(x,y)\in G_K}\log K(x,y),\,0]$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:renyi_pressure_single}.]
The first claim is Proposition~\ref{prop:pressure} specialized to $N=1$: the transfer operator collapses to the entrywise $q$-th power of $K$,
and the pressure formula \eqref{eq:pressure} gives the displayed limit.
For the second claim, observe that $\one_{G_K}^{\circ q} =
\one_{G_K}$ for every $q>0$ (since $0^q=0$ and $1^q=1$), so $\rho(\one_{G_K}^{\circ q}) = \rho(\one_{G_K}) = \rho_A(G_K)$, the spectral radius of the support adjacency matrix, whose logarithm is by definition the topological entropy \cite{delvenne2011centralityc,dembo1998b}.
No symmetry of the support graph is used.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:merw_coalescent_exact}.]
Since $A$ is a $\{0,1\}$ matrix, $A^{\circ q}=A$, so the entrywise $q$-th power factors as a diagonal similarity of $A$:
$P_{\mathrm{MERW}}^{\circ q}(x,y)=A(x,y)\,\psi(y)^q/(\lambda_1^q\psi(x)^q)
=\lambda_1^{-q}\,[\operatorname{diag}(\psi)^{-q}\,A\,
\operatorname{diag}(\psi)^{q}](x,y)$.  A diagonal similarity leaves the spectrum unchanged, so $\rho(P_{\mathrm{MERW}}^{\circ q})=\lambda_1^{-q}\,\rho(A)=\lambda_1^{1-q}$,
and \eqref{eq:merw_coalescent_exact} follows on taking logarithms.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:srw_reduction}.]
Since $D$ is positive diagonal, $D^{-q/2}B_qD^{q/2}=D^{-q/2}\bigl(D^{-q/2}AD^{-q/2}\bigr)D^{q/2}=D^{-q}A$, a diagonal similarity, so $D^{-q}A$ and $B_q$ have the same spectrum and in particular $\rho(D^{-q}A)=\rho(B_q)$.
$B_q$ is symmetric and non-negative, so its spectrum is real and its spectral radius is its largest eigenvalue, the Rayleigh supremum $\lambda_{\max}(B_q)=\sup_{\|v\|_2=1}v^\top B_qv$.
Expanding $v^\top B_qv=\sum_{x,y}A(x,y)(d_xd_y)^{-q/2}v_xv_y$ and using $A=A^\top$ with zero diagonal collects each edge twice, giving the stated form $\sum_{x\sim y}2v_xv_y(d_xd_y)^{-q/2}$.
For the anchors, $q=0$ gives $B_0=A$ and $P(0)=\log\lambda_1(A)$; $q=1$ gives $B_1=D^{-1/2}AD^{-1/2}$, which satisfies $B_1\sqrt d=D^{-1/2}A\one=D^{-1/2}d=\sqrt d$, so $\sqrt d>0$ is a Perron vector with eigenvalue $1$ and $P(1)=\log 1=0$ (equivalently, $D^{-1}A$ is row-stochastic).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:width_corrected}.]
\textup{(i)} The matrix $B_q$ is symmetric with unit Perron vector $\phi_q>0$, and $\partial_q B_q=-\tfrac12 B_q\circ(\log d_x+\log d_y)$ entrywise.
Since $\lambda_{\max}$ of a symmetric matrix with simple top eigenvalue is differentiable with $\partial_q\lambda_{\max}=\phi_q^\top(\partial_qB_q)\phi_q$,
\[
  P'(q)=\frac{\phi_q^\top(\partial_qB_q)\phi_q}{\lambda_{\max}(B_q)}
       =-\frac{1}{2\lambda_{\max}(B_q)}\sum_{x,y}\phi_q(x)\phi_q(y)B_q(x,y)\bigl(\log d_x+\log d_y\bigr)
\]
Every factor $\phi_q(x)\phi_q(y)B_q(x,y)$ is non-negative and they sum to $\lambda_{\max}(B_q)$, so $P'(q)$ is a negated average of $\tfrac12(\log d_x+\log d_y)\in[\log d_{\min},\log d_{\max}]$; hence $P'(q)\in[-\log d_{\max},-\log d_{\min}]$ for every $q>0$.

The lower endpoint is read off at $q=0$.
There $B_0=A$ and $\phi_0=\psi$, the unit Perron vector of $A$, and $\sum_y\psi(x)\psi(y)A(x,y)=\lambda_1\psi(x)^2$.
By the symmetry of the summand in $(x,y)$, the average therefore puts mass $\psi(x)^2=\pi_{\mathrm{MERW}}(x)$ on $\log d_x$, so $P'(0)=-\sum_x\pi_{\mathrm{MERW}}(x)\log d_x$.
The entries of $B_q$ are analytic in $q$ on all of $\R$ and the top eigenvalue of the connected graph is simple, so $P'(0^+)=P'(0)$.

The upper endpoint is read off as $q\to\infty$.
Since $P'$ is non-decreasing and bounded above by $-\log d_{\min}$, the limit $P'(\infty)$ exists and equals $\lim_{q\to\infty}P(q)/q$.
In either case of Proposition~\ref{prop:pressure_basic}(iv) that limit is the maximum cycle mean of $\log K(x,y)=-\log d_x$.
Along a closed walk each visit to a vertex is the tail of one step and the head of one step.
The mean of $-\log d$ over its visits therefore equals the mean of $-\tfrac12\log(d_xd_y)$ over its steps, which is at most $-\tfrac12\min_{x\sim y}\log(d_xd_y)$.
The closed walk $x,y,x$ on a minimizing edge attains that value, so $P'(\infty)=-\tfrac12\min_{x\sim y}\log(d_xd_y)$.
Subtracting the two endpoints gives the stated identity for $w$.
The upper bound follows, since the average of $\log d$ is at most $\log d_{\max}$ and every edge has $\tfrac12\log(d_xd_y)\ge\log d_{\min}$.

For looseness, take the star on $n$ vertices with hub degree $n-1$ and leaf degree $1$.
The graph is bipartite between hub and leaves, so $(D^{-q}A)^2$ maps the hub to itself with weight $(n-1)^{-q}\cdot 1\cdot(n-1)=(n-1)^{1-q}$, giving $\rho(D^{-q}A)=(n-1)^{(1-q)/2}$ and $P(q)=\tfrac{1-q}{2}\log(n-1)$.
This is affine in $q$, so $w=0$, while $\log d_{\max}-\log d_{\min}=\log(n-1)\to\infty$.

\textup{(ii)} It suffices to exhibit the stated pair.
If $G$ is bipartite and biregular with side degrees $d_1,d_2$, then $D^{-q}A$ maps each side to the other, so $(D^{-q}A)^2$ preserves each side, and for $x$ on the $d_1$-side
\[
  \sum_z\bigl((D^{-q}A)^2\bigr)(x,z)=\sum_{y\sim x}\ \sum_{z\sim y}d_1^{-q}d_2^{-q}=d_1d_2\,(d_1d_2)^{-q}=(d_1d_2)^{1-q}
\]
The row sums are constant, so $\one$ is a positive eigenvector and the Perron root of $(D^{-q}A)^2$ is exactly $(d_1d_2)^{1-q}$.
Bipartiteness makes the spectrum symmetric about $0$, so $\rho(D^{-q}A)=(d_1d_2)^{(1-q)/2}$ and
\[
  P(q)=\tfrac{1-q}{2}\log(d_1d_2)
\]
This is affine in $q$, so $P'$ is constant, its range is a point, and $w=0$.
Taking $d_1=5$, $d_2=2$ gives $w(K_{2,5})=0$; taking $d_1=n-1$, $d_2=1$ recovers the star formula used in \textup{(i)}.
Let $z,z'$ be the two $d_1$-vertices of $K_{2,5}$ and let $x,y$ be two distinct $d_2$-vertices.
The swap replacing $\{z,x\},\{z',y\}$ by $\{z,z'\},\{x,y\}$ preserves every degree but joins $z$ and $z'$, creating an odd cycle, so the graph is no longer bipartite.
Its positive-order width is $w=0.5225$ by the identity of \textup{(i)}, computed from the Perron vector of $A$ and the edge minimum $\log 2$ at $\{x,y\}$.
The width is positive, so $P$ is not affine and, by Proposition~\ref{prop:pressure_basic}(iii), is strictly convex.
The two graphs share a degree sequence, so the degree sequence does not determine $w$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:width_complete}.]
Write $c_-=\tfrac12\min_{x\sim y}\log(d_xd_y)$ and $c_+=\tfrac12\max_{x\sim y}\log(d_xd_y)$.

\textup{(i)} The entries of $D^{-q}A$ are $d_x^{-q}$ on the edges, log-linear in $q$, so $P$ is convex on $\R$ by Kingman's theorem \cite{kingman1961convexity}.
Since the entries of $B_q$ are analytic in $q$ and the top eigenvalue of the irreducible matrix $B_q$ is simple, $P$ is real-analytic on $\R$.
On an edge, $e^{qc_-}B_q(x,y)=\exp\bigl(-q\bigl(\tfrac12\log(d_xd_y)-c_-\bigr)\bigr)$, which tends to $1$ on $E_{\min}$ and to $0$ on the other edges as $q\to\infty$, so $e^{qc_-}B_q\to\one_{E_{\min}}$ entrywise.
The set $E_{\min}$ contains both orientations of an edge, a closed walk of length $2$, so $\rho_A(E_{\min})\ge1$.
The spectral radius is continuous, so $P(q)+qc_-=\log\rho(e^{qc_-}B_q)\to\log\rho_A(E_{\min})$.
In the same way $e^{qc_+}B_q\to\one_{E_{\max}}$ as $q\to-\infty$, so $P(q)+qc_+\to\log\rho_A(E_{\max})$.
The convex function $g(q)=P(q)+qc_-$ has a finite limit as $q\to\infty$.
Its derivative is non-decreasing, so it is at most $0$, or $g$ would grow linearly, and it tends to $0$, or $g$ would fall below every bound.
Hence $P'(\infty)=-c_-$.
The convex function $h(q)=P(q)+qc_+$ has a finite limit as $q\to-\infty$, so in the same way $h'\ge0$ and $h'(q)\to0$ as $q\to-\infty$, and $P'(-\infty)=-c_+$.

\textup{(ii)} The proof of Proposition~\ref{prop:width_corrected}(i) gives $P'(0)=-\sum_x\pi_{\mathrm{MERW}}(x)\log d_x$.
With (i) this gives the stated $w^-$, and $w^{\pm}=c_+-c_-$, which is the stated ratio; $w^{\pm}=w+w^-$ because $w=P'(\infty)-P'(0)$.
If $d_xd_y$ takes the same value on every edge, then $c_-=c_+$, $B_q=e^{-qc_-}A$ and $P(q)=\log\lambda_1-qc_-$ is affine, so all three widths vanish.
If one of them vanishes, then $P'$, which is non-decreasing, is constant on a half-line, so $P''$ vanishes on an open interval.
Since $P$ is real-analytic, $P''$ then vanishes on $\R$, so $P'(-\infty)=P'(\infty)$, that is $c_-=c_+$.

\textup{(iii)} As an infimum of affine functions of $\xi$, $\mathcal F^{\pm}$ is concave.
For $\xi$ strictly between $P'(-\infty)$ and $P'(\infty)$, the continuous non-decreasing $P'$ takes the value $\xi$ at some $q$, where the convex function $q\mapsto P(q)-q\xi$ attains its infimum, so $\mathcal F^{\pm}(\xi)$ is finite.
At $\xi=P'(\infty)$ that function is $g$, which is non-increasing, so its infimum is its limit $\log\rho_A(E_{\min})$ as $q\to\infty$.
At $\xi=P'(-\infty)$ it is $h$, which is non-decreasing, so its infimum is its limit $\log\rho_A(E_{\max})$ as $q\to-\infty$.
For $\xi>P'(\infty)$, $P(q)-q\xi=g(q)-q(\xi-P'(\infty))\to-\infty$ as $q\to\infty$.
For $\xi<P'(-\infty)$, $P(q)-q\xi=h(q)+|q|(\xi-P'(-\infty))\to-\infty$ as $q\to-\infty$.
For $\xi\ge P'(0)$ the derivative $P'(q)-\xi$ is non-positive on $q\le0$, so the infimum over $\R$ equals the infimum over $q\ge0$, which is $\mathcal F(\xi)$ because $P$ is continuous at $0$.
For the rate function, let the walk start from a law $\mu$ and let $\theta$ be real.
Then $\E_\mu\bigl[\prod_{s<t}K(X_s,X_{s+1})^{\theta}\bigr]=\sum_x\mu(x)\bigl((D^{-(1+\theta)}A)^t\one\bigr)(x)$.
The matrix $D^{-(1+\theta)}A$ is irreducible with Perron root $e^{P(1+\theta)}$, so the Perron bounds in the proof of Proposition~\ref{prop:pressure}, which need no aperiodicity, give this expectation the growth rate $P(1+\theta)$.
That rate is finite and differentiable at every real $\theta$, so the G\"artner--Ellis theorem \cite{dembo1998b} gives a large-deviation principle with rate function $\sup_\theta\{\theta\xi-P(1+\theta)\}=\sup_q\{(q-1)\xi-P(q)\}=-\xi-\mathcal F^{\pm}(\xi)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:width_general}.]
As in the proof of Proposition~\ref{prop:pressure_basic}(v), $P$ is convex and real-analytic on $\R$, so $P'$ is non-decreasing and $P'(\pm\infty)=\lim_{q\to\pm\infty}P(q)/q$.

\textup{(iii)} Let $\kappa_+$ and $\kappa_-$ be the largest and the smallest cycle means of $\log K$, and let $\kappa_q=\kappa_+$ for $q\ge0$ and $\kappa_q=\kappa_-$ for $q<0$, so that $q\,\mathrm{mean}_C(\log K)\le q\kappa_q$ for every simple cycle $C$.
The edges of a walk of length $t$ in $G_K$ split into simple cycles and a path of fewer than $|V|$ edges.
The product of the entries of $K^{\circ q}$ along the walk is therefore at most $\exp\bigl(q\kappa_qt+2|q|\,|V|\max_{G_K}|\log K|\bigr)$.
At most $|V|(d^+_{\max})^t$ such walks exist, with $d^+_{\max}$ the largest out-degree in $G_K$, and $\rho(K^{\circ q})^t$ is at most the sum of the entries of $(K^{\circ q})^t$, which is the sum of these products over the walks.
Letting $t\to\infty$ gives $P(q)\le q\kappa_q+\log d^+_{\max}$.
A simple cycle $C$ through a vertex $x$ with mean $\kappa_q$ gives $\rho(K^{\circ q})^{|C|}\ge(K^{\circ q})^{|C|}(x,x)\ge e^{q|C|\kappa_q}$, so $P(q)\ge q\kappa_q$.
Dividing by $q$ gives $P(q)/q\to\kappa_+$ as $q\to\infty$ and $P(q)/q\to\kappa_-$ as $q\to-\infty$, which is (iii).

\textup{(i)} Detailed balance, $\pi(x)K(x,y)=\pi(y)K(y,x)$, makes $G_K$ symmetric and gives, on $G_K$,
\[
  K(x,y)=\Bigl(\frac{\pi(y)}{\pi(x)}\Bigr)^{1/2}\bigl(K(x,y)K(y,x)\bigr)^{1/2}
\]
Raising this identity to the power $q$ gives the stated similarity entrywise. A diagonal similarity keeps the spectrum.
The matrix $M_q=(K\circ K^\top)^{\circ q/2}$ is symmetric, non-negative and irreducible, so its spectral radius is its largest eigenvalue, which is simple.
On $G_K$ the same identity gives $\log K(x,y)=\tfrac12\log\bigl(K(x,y)K(y,x)\bigr)+\tfrac12\log\pi(y)-\tfrac12\log\pi(x)$.
The terms in $\pi$ cancel around a cycle, so the mean of $\log K$ over a cycle equals the mean of $\tfrac12\log\bigl(K(x,y)K(y,x)\bigr)$ over it, which lies between the smallest and the largest value of that function on $G_K$.
A pair $(x,y)$ that attains either value gives a cycle with that mean: the loop at $x$ when $y=x$, and the cycle $x,y,x$ otherwise.
By (iii) the largest value is $P'(\infty)$ and the smallest is $P'(-\infty)$, so $w^{\pm}(K)$ is their difference.
For $P'(0)$, let $\phi_q$ be the unit Perron vector of $M_q$.
The entries of $M_q$ are analytic in $q$ and its top eigenvalue is simple, so $P'(q)=\phi_q^\top(\partial_qM_q)\phi_q/\lambda_{\max}(M_q)$, where $\partial_qM_q(x,y)=\tfrac12M_q(x,y)\log\bigl(K(x,y)K(y,x)\bigr)$ on $G_K$.
At $q=0$, $M_0=\one_{G_K}$, $\phi_0=\psi$ and $\lambda_{\max}(M_0)=\rho_A(G_K)$, which gives the stated $P'(0)$.
The maximal-entropy walk on $G_K$ has kernel $\one_{G_K}(x,y)\psi(y)/(\rho_A(G_K)\psi(x))$ and stationary law $\psi^2$, so its stationary edge law is $\varpi_{\mathrm{MERW}}$.

\textup{(ii)} Since $W$ is symmetric, $d_xK(x,y)=W(x,y)=d_yK(y,x)$, which is detailed balance for the law proportional to $d$, and $K(x,y)K(y,x)=W(x,y)^2/(d_xd_y)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:width_lower}.]
The maximal-entropy average of $\log d$ is at least $\log\lambda_1$, since the maximal-entropy kernel has entropy rate $\log\lambda_1$ (the terms $\log\psi(y)-\log\psi(x)$ of $\log P_{\mathrm{MERW}}(x,y)$ average to zero under its stationary law) and its row at $x$ has entropy at most $\log d_x$.
Proposition~\ref{prop:width_corrected}(i) then gives (i), so $w\ge\log\lambda_1-\tfrac12\log(d_xd_y)$ on every edge $x\sim y$.
For (ii), if every edge had at most one endpoint of degree at most $k_0$, those endpoints would number at most half of all edge endpoints, against the hypothesis of (ii).
So some edge joins two such vertices, and on it $\tfrac12\log(d_xd_y)\le\log k_0$.
Also $\log\lambda_1\ge\tfrac12\log d_{\max}$ by the star at a vertex of maximum degree.
Hence $w\ge\tfrac12\log d_{\max}-\log k_0$.
\end{proof}

\paragraph{The two ends of the range of $w$.}
Let a sequence of graphs satisfy the hypotheses stated after Corollary~\ref{cor:width_lower}.
Fix a constant $M$, and call a vertex high when its degree exceeds $M$ and low otherwise.
By the proof of that corollary some edge joins two vertices of degree at most $k_0$, so the edge minimum $\tfrac12\min_{x\sim y}\log(d_xd_y)$ lies between $0$ and $\log k_0$ on all large graphs of the sequence.

Suppose first that no two high vertices are adjacent, so that $d_xd_y\le Md_{\max}$ on every edge.
The stationary edge law of the maximal-entropy walk has both marginals $\pi_{\mathrm{MERW}}$, so $\sum_x\pi_{\mathrm{MERW}}(x)\log d_x$ is its mean of $\tfrac12\log(d_xd_y)$, which is at most $\tfrac12\log(Md_{\max})$.
Proposition~\ref{prop:width_corrected}(i) and Corollary~\ref{cor:width_lower}(ii) then give $w=\tfrac12\log d_{\max}+O(1)$, the lower end.

Suppose next that $m$ vertices of degree $|V|^{a+o(1)}$ form a clique $S$, that no other edge joins two high vertices, and that $m/\sqrt{d_{\max}}\to\infty$.
Write $A=A_S+A'$ with $A_S$ the adjacency matrix of the clique, and let $\psi$ be the unit Perron vector of $A$, so that $\pi_{\mathrm{MERW}}=\psi^2$.
The matrix $D^{-1/2}A'D^{-1/2}$ is entrywise at most $D^{-1/2}AD^{-1/2}$, whose spectral radius is $1$, and $d_xd_y\le Md_{\max}$ on the edges of $A'$, so $\rho(A')\le\sqrt{Md_{\max}}$.
The clique gives $\lambda_1\ge m-1$.
Since $\lambda_1=\psi^\top A\psi\le(m-1)\,\pi_{\mathrm{MERW}}(S)+\sqrt{Md_{\max}}$, it follows that $\pi_{\mathrm{MERW}}(S)\ge1-\sqrt{Md_{\max}}/(m-1)\to1$.
Since $\log d_{\max}=O(\log|V|)$, the maximal-entropy average of $\log d$ is $(a+o(1))\log|V|$, and so is $w$.
The width is therefore strictly above the lower end when $a>1/(2(\theta-1))$ and at the upper end when $a=1/(\theta-1)$.

Both kinds of graph occur on one sequence of degree sequences.
Take $m=\sqrt{d_{\max}}\,|V|^{o(1)}$ with $m/\sqrt{d_{\max}}\to\infty$, and $1/(2(\theta-1))<a\le1/(\theta-1)$ with $a+1/(2(\theta-1))<1$.
Such an $a$ exists for every $\theta>2$.
The value $a=1/(\theta-1)$ is allowed when $\theta>5/2$.
The $m$ vertices have $|V|^{a+1/(2(\theta-1))+o(1)}=o(|V|)$ edge endpoints in all, so they leave the limit law and the limit of the means unchanged.
Let every degree be at least $3$.
For $M$ large the edge endpoints at high vertices are fewer than the low vertices, so each of them can be joined to a low vertex of its own.
Draw a cycle through all the low vertices.
The remaining edge endpoints sit at low vertices.
Their number is of order $|V|$ and no vertex has more than $M$ of them, so on a large graph they can be paired without a loop or a repeated edge.
The resulting graph is simple, connected and of the first kind.
For each pair $h,h'$ of the $m$ vertices choose edges $hx$ and $h'y$ to two low vertices $x$ and $y$ that are not adjacent, no edge being chosen twice, and replace them by $hh'$ and $xy$.
Such edges exist, because each of the $m$ vertices has $|V|^{a+o(1)}$ low neighbors, many more than $m+M$, and no low vertex has two high neighbors.
Every degree is unchanged.
The new graph is simple, connected and of the second kind.

\begin{proof}[Proof of Proposition~\ref{prop:width_weak_limit}.]
Sums over $j$ and $k$ run over the positive integers.
Since $1<\sum_jj^{-\theta}<1+\int_1^\infty x^{-\theta}\,dx<\tfrac32$, the law $p$ has $p_1>\tfrac23$ and $p_2<2^{-\theta}<\tfrac18$.
The hypothesis on $\bar n$ is $\bar n\,p_2\ge1$, so $\bar n>8$, $\log\bar n>2$ and $n_1\ge n_2\ge1$.
By comparison with $\int_k^\infty x^{-\theta}\,dx$, the tail of $p$ is $\sum_{j>k}p_j\sim k^{-(\theta-1)}/\bigl((\theta-1)\sum_jj^{-\theta}\bigr)$.

\emph{The graph.}
Since $\theta-2>1$, $|V_{\mathrm h}|\ge\bar n^{\theta-2}>\bar n>\log\bar n$.
So the $k$ hubs of each bulk vertex are distinct, the hub cycle has more than two vertices, and $G_{\bar n}$ is simple.
The hubs are joined by their cycle and every bulk vertex has a hub neighbor, so $G_{\bar n}$ is connected.
A triangle is formed by a bulk vertex with $k=2$ and its hubs $i$ and $i+1$, which are adjacent on the cycle, so $G_{\bar n}$ is not bipartite.
A bulk vertex joined to $k$ hubs has degree $k$.
For each $k$, a hub $i$ is joined to the $n_k$ bulk vertices of degree $k$ at each of the hubs $i-k+1,\dots,i$, and to its two neighbors on the cycle, so its degree is $2+\sum_kkn_k$.
Since this degree is at least $2+n_1>\bar n\,p_1+1>\log\bar n$ and every bulk degree is at most $\log\bar n$, the largest degree is $d_{\max}=2+\sum_kkn_k$; also $d_{\min}=1$ because $n_1\ge1$.
Counting gives $|V|=|V_{\mathrm h}|\bigl(1+\sum_kn_k\bigr)$ and $|E|=|V_{\mathrm h}|\bigl(1+\sum_kkn_k\bigr)$.

\emph{Moments.}
Since $0\le\bar n\,p_k-n_k<1$ for $k\le\log\bar n$ and $\sum_{k\le\log\bar n}k^3\le(\log\bar n)^4$, replacing $p_k$ by $n_k/\bar n$ in the sum over $k\le\log\bar n$ of $p_k$ times a weight between $0$ and $k^3$ lowers that sum by at most $(\log\bar n)^4/\bar n$, which tends to $0$.
The weights $1$, $k$, $k^2$ and $k^2\log k$ have finite means under $p$ because $\theta>3$, and the sums over $k\le\log\bar n$ of $p_k$ times these weights tend to the means.
Hence
\[
  \frac{\sum_kn_k}{\bar n}\to1,\qquad
  \frac{\sum_kkn_k}{\bar n}\to\sum_kkp_k,\qquad
  \frac{\sum_kk^2n_k}{\bar n}\to\sum_kk^2p_k,\qquad
  \frac{\sum_kk^2n_k\log k}{\bar n}\to\sum_kk^2p_k\log k
\]

\emph{Degrees.}
For a fixed $k$ and all large $\bar n$, the fraction $\hat p_k$ of vertices of degree $k$ is $n_k/(1+\sum_jn_j)$.
It tends to $p_k$, since $n_k/\bar n\to p_k$ and $\bar n^{-1}(1+\sum_jn_j)\to1$.
The total variation distance between the degree law and $p$ is $\sum_k(p_k-\hat p_k)^+$, a sum of terms that tend to $0$ and are at most $p_k$, so it tends to $0$ by dominated convergence.
Next, $|V|\ge|V_{\mathrm h}|\to\infty$, and $|V|/\bar n^{\theta-1}\to1$ because $|V_{\mathrm h}|/\bar n^{\theta-2}\to1$ and $\bar n^{-1}\bigl(1+\sum_kn_k\bigr)\to1$.
With $d_{\max}/\bar n\to\sum_kkp_k$ this gives $d_{\max}/|V|^{1/(\theta-1)}\to\sum_kkp_k$, and $2|E|/|V|=2\bigl(1+\sum_kkn_k\bigr)/\bigl(1+\sum_kn_k\bigr)\to2\sum_kkp_k$.

\emph{The Perron pair.}
Let $\lambda=1+\bigl(1+\sum_kk^2n_k\bigr)^{1/2}$, so that $\lambda^2=2\lambda+\sum_kk^2n_k$, and let $\psi$ be $1$ at every hub and $k/\lambda$ at every bulk vertex of degree $k$.
At a bulk vertex $x$ of degree $k$, $(A\psi)(x)=k=\lambda\psi(x)$.
At a hub $x$, $(A\psi)(x)=2+\sum_kkn_k\cdot k/\lambda=\lambda=\lambda\psi(x)$.
So $\psi$ is a positive eigenvector of the irreducible matrix $A$, and $\lambda=\lambda_1$ by the Perron--Frobenius theorem.
By Proposition~\ref{prop:merw_srw_affinity}, $\pi_{\mathrm{MERW}}=\psi^2/\|\psi\|_2^2$, where $\|\psi\|_2^2=|V_{\mathrm h}|\bigl(1+\lambda_1^{-2}\sum_kk^2n_k\bigr)=2|V_{\mathrm h}|(\lambda_1-1)/\lambda_1$.
Under $\pi_{\mathrm{MERW}}$ the hubs have total mass $\lambda_1/(2(\lambda_1-1))=\tfrac12+1/(2(\lambda_1-1))$, while the bulk vertices of degree $k$ have total mass $k^2n_k/(2\lambda_1(\lambda_1-1))$.

\emph{The two widths.}
An edge of the hub cycle has $d_xd_y=d_{\max}^2$. An edge at a bulk vertex of degree $k$ has $d_xd_y=kd_{\max}$.
Since $n_1\ge1$ and every bulk degree is below $d_{\max}$, the smallest product over the edges is $d_{\max}$ and the largest is $d_{\max}^2$.
Proposition~\ref{prop:width_corrected}(i) therefore gives
\[
  w=\Bigl(\frac12+\frac1{2(\lambda_1-1)}\Bigr)\log d_{\max}+\sum_k\frac{k^2n_k\log k}{2\lambda_1(\lambda_1-1)}-\frac12\log d_{\max}
\]
which is the stated formula.
By the moment limits, $\lambda_1/\bar n^{1/2}$ and $(\lambda_1-1)/\bar n^{1/2}$ tend to $\bigl(\sum_kk^2p_k\bigr)^{1/2}$, which is finite and positive, and $\log d_{\max}=\log\bar n+O(1)$.
So the first term of the stated formula, $\log d_{\max}/(2(\lambda_1-1))$, tends to $0$.
The second term is $\bar n^{-1}\sum_kk^2n_k\log k$ divided by $2\lambda_1(\lambda_1-1)/\bar n$, so it tends to $\sum_kk^2p_k\log k/(2\sum_kk^2p_k)$.
This is the stated limit because $p_k$ is proportional to $k^{-\theta}$.
Proposition~\ref{prop:width_complete}(ii) gives $w^{\pm}=\tfrac12\log(d_{\max}^2/d_{\max})=\tfrac12\log d_{\max}$.
Then $w^{\pm}-\log|V|/(2(\theta-1))=\tfrac12\log\bigl(d_{\max}/|V|^{1/(\theta-1)}\bigr)\to\tfrac12\log\sum_kkp_k$, and $w^{\pm}\to\infty$ because $|V|\to\infty$.
Finally, the fraction $\bigl(2+\sum_kkn_k\bigr)/\bigl(2+2\sum_kkn_k\bigr)>\tfrac12$ of the edge endpoints sits at the hubs.
So for every $k_0<d_{\max}$ fewer than half of the edge endpoints sit at vertices of degree at most $k_0$. Corollary~\ref{cor:width_lower}(ii) therefore applies to no such $k_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:width_fisher}.]
Let $m_q(x,y)=\pi_q(x)\hat K_q(x,y)$ be the stationary edge law of $\hat K_q$; both of its marginals are $\pi_q$ and its mass is one for every $q$.
On the edges, $\log\hat K_q(x,y)=-q\log d_x+\log r_q(y)-\log r_q(x)-P(q)$, so $\xi_q(x,y):=\partial_q\log\hat K_q(x,y)=-\log d_x-P'(q)+h_q(y)-h_q(x)$ with $h_q=\partial_q\log r_q$.
By the proof of Proposition~\ref{prop:pressure_basic}(ii), $P'(q)=\sum_{x,y}m_q(x,y)(-\log d_x)$, so $P''(q)=\sum_{x,y}m_q'(x,y)(-\log d_x)$.
Substitute $-\log d_x=\xi_q(x,y)+P'(q)-h_q(y)+h_q(x)$.
The term in $P'$ vanishes because the mass of $m_q$ is constant. The terms in $h_q$ vanish because both marginals of $m_q$ equal $\pi_q$ for every $q$, so that $\sum m_q'(h_q(x)-h_q(y))=\sum_xh_q\pi_q'-\sum_yh_q\pi_q'=0$.
Hence $P''=\sum m_q'\xi_q$.
Next, $m_q'=\pi_q'\hat K_q+\pi_q\hat K_q\xi_q$ and $\sum_y\hat K_q(x,y)\xi_q(x,y)=\partial_q\sum_y\hat K_q(x,y)=0$, so $P''(q)=\sum_x\pi_q(x)\sum_y\hat K_q(x,y)\xi_q(x,y)^2$, the Fisher information about $q$ of one step of the stationary walk, given the current vertex.
In $y$, $\xi_q(x,y)$ is $h_q(y)$ less a constant and has mean zero under $\hat K_q(x,\cdot)$, so the inner sum is $\Var_{\hat K_q(x,\cdot)}(h_q)$.
Integrating, $w=P'(\infty)-P'(0)=\int_0^\infty P''(q)\,dq=\sum_x\int_0^\infty i_q(x)\,dq$ by Tonelli's theorem, since $i_q\ge0$.
Because $\pi_q(x)>0$, $w_x=0$ exactly when $h_q$ is constant on the neighbors of $x$ for almost every $q\ge0$, and so, by real-analyticity in $q$, for every $q$.
\end{proof}

\noindent Over $q\in[0,1]$ the same terms, weighted by $1-q$ and by $q$, split the two relative entropy rates of the walks by vertex: the rate of $P_{\mathrm{MERW}}$ against $P_{\mathrm{SRW}}$ is $\int_0^1(1-q)P''(q)\,dq$ and the reverse rate is $\int_0^1qP''(q)\,dq$, the two Taylor remainders of $P$ between $0$ and $1$.

\begin{proof}[Proof of Proposition~\ref{prop:half_merw}.]
The similarity $D^{q/2}(D^{-q}A)D^{-q/2}=D^{-q/2}AD^{-q/2}=B_q$ is immediate, so $P(q)=\log\rho(D^{-q}A)=\log\rho(B_q)$ and the tilted spectrum is real.
Write $\rho=\rho(B_q)$ and $\psi_q=D^{-q/2}\phi_q$.
Row-stochasticity of $\hat K_q$ follows from $\psi_q$ being the Perron vector of $D^{-q}A$:
\[
  \bigl(D^{-q}A\,\psi_q\bigr)(x)=d_x^{-q}\!\sum_y A(x,y)d_y^{-q/2}\phi_q(y)
  =d_x^{-q/2}\bigl(B_q\phi_q\bigr)(x)=\rho\,d_x^{-q/2}\phi_q(x)=\rho\,\psi_q(x)
\]
so $\sum_y\hat K_q(x,y)=\bigl(D^{-q}A\psi_q\bigr)(x)/(\rho\psi_q(x))=1$.
For the stationary law, $\phi_q(x)^2/\psi_q(x)=\phi_q(x)d_x^{q/2}$, hence
\[
  \sum_x\phi_q(x)^2\,\hat K_q(x,y)
  =\frac{1}{\rho}\sum_x\phi_q(x)\,d_x^{-q/2}A(x,y)\,d_y^{-q/2}\phi_q(y)
  =\frac{\phi_q(y)}{\rho}\bigl(B_q\phi_q\bigr)(y)=\phi_q(y)^2
\]
so $\pi_q\propto\phi_q^2$; the same display shows $\pi_q(x)\hat K_q(x,y)=\phi_q(x)B_q(x,y)\phi_q(y)/\rho$, symmetric in $(x,y)$, so $\hat K_q$ is reversible.
Since $\hat K_q=\operatorname{diag}(\psi_q)^{-1}(D^{-q}A)\operatorname{diag}(\psi_q)/\rho$ and $D^{-q}A$ is similar to $B_q$, $\hat K_q$ is similar to $B_q/\rho$, giving $\mathrm{spec}(\hat K_q)=\mathrm{spec}(B_q)/\rho$ and the gap identity $\mathrm{gap}(q)=1-\lambda_2(B_q)/\lambda_1(B_q)$.
For an aperiodic $\hat K_q$ the standard reversible-chain bounds \cite[Theorems~12.4 and~12.5]{levin2017} give $(\mathrm{gap}_\star^{-1}-1)\log\tfrac1{2\varepsilon}\le t_{\mathrm{mix}}(\varepsilon)\le\mathrm{gap}_\star^{-1}\log\tfrac1{\varepsilon\,\pi_{\min}}$ in the relaxation time $\mathrm{gap}_\star^{-1}$.
For $\varepsilon<\tfrac12$ the logarithm is positive, so the lower bound also holds with $\mathrm{gap}\ge\mathrm{gap}_\star$ in place of $\mathrm{gap}_\star$.
A periodic $\hat K_q$ has the eigenvalue $-1$, so $\mathrm{gap}_\star(q)=0$ and $t_{\mathrm{mix}}=\infty$, and the envelope holds trivially.
Each entry of $B_q$ is $A(x,y)e^{-\frac q2(\log d_x+\log d_y)}$, real-analytic in $q$, and the top eigenvalue is simple by Perron--Frobenius, so $q\mapsto B_q$ is a real-analytic homotopy with $B_0=A$ and $B_1=D^{-1/2}AD^{-1/2}$; $q=\tfrac12$ is the stated half-MERW.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mixed_pressure}.]
By the weighted Ruelle--Bowen density formula,
\[
  R_T^{W_i}(x_{0:T}) = l_i(x_0)\,r_i(x_T)\,\rho(W_i)^{-T}\prod_{t<T}W_i(x_t,x_{t+1})
\]
with $l_i$ and $r_i$ the left and right Perron vectors of $W_i$, normalized so that $\sprod{l_i}{r_i}=1$.
Therefore
\[
  \prod_{i=1}^m R_T^{W_i}(x_{0:T})^{\alpha_i}
  = \left(\prod_i \rho(W_i)^{-T\alpha_i}\right)
    \prod_i l_i(x_0)^{\alpha_i}r_i(x_T)^{\alpha_i}
    \prod_{t<T}W_\alpha(x_t,x_{t+1})
\]
Summing over paths and using, with $l_\alpha^{\mathrm{bdry}}:=\prod_i l_i^{\alpha_i}$ and $r_\alpha^{\mathrm{bdry}}:=\prod_i r_i^{\alpha_i}$, $\sum_{x_{0:T}}l_\alpha^{\mathrm{bdry}}(x_0)\prod_t W_\alpha(x_t,x_{t+1})\,r_\alpha^{\mathrm{bdry}}(x_T) =
\sprod{l_\alpha^{\mathrm{bdry}}}{W_\alpha^T\,r_\alpha^{\mathrm{bdry}}}$, the expression under the limit in \eqref{eq:mixed_pressure} equals $\frac1T\log\sprod{l_\alpha^{\mathrm{bdry}}}{W_\alpha^T\,r_\alpha^{\mathrm{bdry}}}-\sum_i\alpha_i\log\rho(W_i)$.
The Perron vectors $l_i,r_i$ of the irreducible $W_i$ are strictly positive, so with $c:=\min l_\alpha^{\mathrm{bdry}}\,\min r_\alpha^{\mathrm{bdry}}>0$ and $C:=\max l_\alpha^{\mathrm{bdry}}\,\max r_\alpha^{\mathrm{bdry}}$ the non-negative $W_\alpha^T$ satisfies
\[
  c\,\one^\top W_\alpha^T\one\le\sprod{l_\alpha^{\mathrm{bdry}}}{W_\alpha^T\,r_\alpha^{\mathrm{bdry}}}\le C\,\one^\top W_\alpha^T\one
\]
Here $\one^\top W_\alpha^T\one$ is the entrywise $\ell^1$ norm of $W_\alpha^T$, so Gelfand's formula $\rho(M)=\lim_{T\to\infty}\|M^T\|^{1/T}$ gives $(\one^\top W_\alpha^T\one)^{1/T}\to\rho(W_\alpha)$.
When $\rho(W_\alpha)>0$, the two bounds then give $\frac1T\log\sprod{l_\alpha^{\mathrm{bdry}}}{W_\alpha^T\,r_\alpha^{\mathrm{bdry}}}\to\log\rho(W_\alpha)$, and \eqref{eq:mixed_pressure} follows.
When $\rho(W_\alpha)=0$, $W_\alpha$ is nilpotent and the sum in \eqref{eq:mixed_pressure} vanishes for $T\ge|V|$, so both sides are $-\infty$.

For the sign of \eqref{eq:mixed_pressure_sign}: by Proposition~\ref{prop:pressure}, the map $\alpha\mapsto\log\rho(W_\alpha)$ is convex on the simplex (Kingman's theorem \cite{kingman1961convexity} applied to the log-convex matrix family $\alpha\mapsto W_\alpha$, whose entries are weighted geometric means $W_\alpha(x,y)=\prod_i W_i(x,y)^{\alpha_i}$ of the $W_i(x,y)$).
Convexity at the simplex point $\alpha=\sum_i\alpha_i e_i$, where $e_i$ is the $i$-th standard basis vector, gives $\log\rho(W_\alpha)\le\sum_i\alpha_i\log\rho(W_{e_i})$.
Each $W_{e_i}\le W_i$ entrywise (with $0^0:=0$, $W_{e_i}$ is $W_i$ restricted to the intersection of the supports of the $W_j$), so monotonicity of the spectral radius in the entrywise order gives $\rho(W_{e_i})\le\rho(W_i)$, which yields \eqref{eq:mixed_pressure_sign}.
Equivalently, in the row-stochastic case $\sum_y W_i(x,y)=1$, the weighted AM--GM step in the proof of Theorem~\ref{thm:predictive} (Step 2) gives $\sum_y\prod_i W_i(x,y)^{\alpha_i}\le \prod_i(\sum_y W_i(x,y))^{\alpha_i}
= 1$ at every~$x$.
Every row sum of $W_\alpha$ is then at most $1$, so $\rho(W_\alpha)\le1$, which is \eqref{eq:mixed_pressure_sign} because $\rho(W_i)=1$ for every $i$.
General irreducible $W_i$ reduce to this case through their Ruelle--Bowen kernels $\widetilde W_i(x,y):=W_i(x,y)\,r_i(y)/(\rho(W_i)\,r_i(x))$.
These kernels are row-stochastic.
With $\bar r:=\prod_i r_i^{\alpha_i}$, they satisfy $\prod_i\widetilde W_i(x,y)^{\alpha_i}=W_\alpha(x,y)\,\bar r(y)/\bigl(\bar r(x)\prod_i\rho(W_i)^{\alpha_i}\bigr)$.
The right side is a diagonal similarity of $W_\alpha/\prod_i\rho(W_i)^{\alpha_i}$, so the row-stochastic case gives \eqref{eq:mixed_pressure_sign}.
For two distinct irreducible row-stochastic kernels and interior $\alpha$ the inequality is strict.
By H\"older's inequality every row sum of $W_\alpha$ is at most $1$, with strict inequality on each row where the two kernels differ.
A communicating class of $W_\alpha$ with spectral radius $1$ would need unit row sums and no exit.
It would then be closed under the first kernel and hence equal to $V$, so the two kernels would be equal.

For the sufficient equality condition: if the $W_i$ are proportional,
$W_i = c_i W$, then $W_\alpha(x,y) = \prod_i(c_iW(x,y))^{\alpha_i}
= (\prod_i c_i^{\alpha_i})\,W(x,y)$, so $W_\alpha = (\prod_i
c_i^{\alpha_i})\,W$ and $\log\rho(W_\alpha) = \sum_i\alpha_i\log c_i
+ \log\rho(W) = \sum_i\alpha_i\log\rho(W_i)$.  Diagonal similarity is the same computation up to a conjugation that preserves the spectral radius: if $W_i = c_i\Theta_iW\Theta_i^{-1}$ then $W_\alpha(x,y) =
\prod_i(c_i\Theta_i(x)W(x,y)\Theta_i(y)^{-1})^{\alpha_i}$, which is the conjugate of $(\prod_i c_i^{\alpha_i})\,W$ by the diagonal matrix $\prod_i\Theta_i^{\alpha_i}$, again giving equality.
The rank-1 family $W_i = c_i\mathbf{1}v^\top$ with shared $v$ is the proportional case (all $W_i$ are scalar multiples of the single matrix $\mathbf{1}v^\top$) and exhibits the equality exactly.
Pointwise tightness of the AM--GM step of Theorem~\ref{thm:predictive} applied to the $W_i$ themselves (row-wise proportional kernels $W_i(x,y)=c_i(x)\,W(x,y)$) is \emph{not} enough for spectral equality.
By Proposition~\ref{prop:mixed_pressure_equality}, for interior $\alpha$ equality holds exactly when each $\log(c_i/c_j)$ is a coboundary plus a constant on the common support.
Off that class a row-dependent ratio leaves $\log\rho(W_\alpha)$ strictly below $\sum_i\alpha_i\log\rho(W_i)$.
Within the row-wise proportional family, the spectral-level condition is therefore stronger than the per-step condition.
Proportionality is not necessary, since $W_1=W$ and $W_2=\Theta W\Theta^{-1}$ with a non-scalar positive diagonal $\Theta$ give equality without being proportional.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mixed_pressure_equality}.]
Along every line $L+s\Xi$ each entry $e^{L(x,y)+s\Xi(x,y)}$ is either identically zero or log-affine in $s$, so $\widetilde\Psi$ is convex by Kingman's theorem; \eqref{eq:mixed_pressure_sign} is convexity evaluated at the vertices $e_i$.
Differentiating $\widetilde\Psi(L)=\log\rho(\exp_{\circ}L)$ with $\partial\rho/\partial M(x,y)=u(x)v(y)/\langle u,v\rangle$ and $\partial M(x,y)/\partial L(x,y)=M(x,y)$ gives $\nabla\widetilde\Psi(L)=\varpi_L$, a probability measure on edges.
For a convex $\widetilde\Psi$ and weights $\alpha_i>0$,
Jensen equality at the interior point $\bar L=\sum_i\alpha_iL_i$ holds iff $\widetilde\Psi$ is affine on $\mathrm{conv}\{L_i\}$, giving (1)$\Leftrightarrow$(2).
Along a direction $\Xi$, the second derivative $\tfrac{d^2}{ds^2}\widetilde\Psi(\bar L+s\Xi)\ge0$ is $\lim_t t^{-1}\Var\bigl(\sum_{r<t}\Xi(X_r,X_{r+1})\bigr)$, the asymptotic (Green--Kubo) variance of $\Xi$ along the stationary Ruelle--Bowen chain, as in the proof of Proposition~\ref{prop:pressure_basic}(iii).
The chain is irreducible on the common support, which is therefore its recurrent support.
The variance vanishes iff $\Xi$ is cohomologous to a constant on that support, i.e.\ $\Xi(x,y)=c+\phi(y)-\phi(x)$ there, by the argument of that proof.
Taking $\Xi=L_i-L_j$ turns this into $\log(W_i/W_j)=c_{ij}+\phi_{ij}(y)-\phi_{ij}(x)$, which with $\Theta=\mathrm{diag}(e^{-\phi_{ij}})$ reads $W_i=s_i\,\Theta\,W_j\,\Theta^{-1}$;
fixing a reference gives (3)$\Leftrightarrow$(4).
Under (2) the variance along each $L_i-L_j$ vanishes, which gives (3).
By the sufficient condition of Corollary~\ref{cor:mixed_pressure}, (4) implies (1).
Under (4), the product of $W_i$ over a cycle $C$ is $s_i^{|C|}$ times that of $W$ and $\rho(W_i)=s_i\rho(W)$, so the normalized cycle products do not depend on $i$.
Conversely, if they agree for $i$ and $j$, then $\log(W_i/W_j)-\log(\rho(W_i)/\rho(W_j))$ sums to zero around every cycle of the common support.
Because that support is strongly connected, this function of the edge has the form $\phi(y)-\phi(x)$, which gives (3).
This is the classical criterion for diagonal similarity of non-negative matrices with a common irreducible zero pattern \cite[Corollary~4.4]{engel1973cyclic}.
\end{proof}

\subsection{Proofs for the Sinkhorn solver}

\begin{proof}[Proof of Proposition~\ref{prop:hilbert_contract}.]
The Birkhoff--Hopf theorem \cite{birkhoff1957} states that every linear operator~$\mathcal{T}$ mapping the open positive cone into itself has Hilbert projective Lipschitz constant exactly $\tanh(\mathrm{diam}_H(\mathcal{T}\cH)/4)$, the smallest Lipschitz constant and hence the exact contraction ratio, where $\mathrm{diam}_H(\mathcal{T}\cH)$ is the Hilbert diameter of the image cone.
For a strictly positive matrix $M$, the Hilbert diameter of $M\cH$ is the cross-ratio supremum displayed in the statement (see \cite{chen2016modeling,peyr2019computationalc} for the finite-state case).
The entry-ratio upper bound follows from $\log[M(x,y)M(x',y')/(M(x,y')M(x',y))]\le
2(\log\max M - \log\min M) = 2\log\mathrm{cond}(M)$.
Absorbing the prior into the source factor multiplies that factor by a fixed positive vector, so $d_H$ is unchanged.
Steps 2(b) and 2(d) of Algorithm~\ref{alg:sinkhorn} then read $\hat f^{(k+1)}=\mu_0\oslash\mathsf K_T\hat g^{(k)}$ and $\hat g^{(k+1)}=\mu_T\oslash\mathsf K_T^\top\hat f^{(k+1)}$.
Each factor therefore follows its own sweep.
The source factor obeys $\hat f^{(k+1)}=\mu_0\oslash\mathsf K_T(\mu_T\oslash\mathsf K_T^\top\hat f^{(k)})$ for $k\ge1$, and the target factor obeys $\hat g^{(k+1)}=\mu_T\oslash\mathsf K_T^\top(\mu_0\oslash\mathsf K_T\hat g^{(k)})$ for $k\ge0$.
Dividing a fixed marginal by a vector is a coordinatewise inversion followed by a coordinatewise (Hadamard) product with that marginal.
Both of these elementary operations are isometries of the Hilbert projective metric, since the Hilbert metric depends on coordinates only through multiplicative ratios.
Linear action by $\mathsf{K}_T$ (resp.\ $\mathsf{K}_T^\top$) contracts by $\lambda$.
Each sweep applies $\mathsf K_T$ once and $\mathsf K_T^\top$ once, so it contracts by $\lambda^2$.
The Schr\"odinger factors are fixed points of their sweeps, so each sweep shrinks the distance of its factor to the limit by the factor $\lambda^2$.
When $\mu_0$ or $\mu_T$ lacks full support, the updated factors vanish off the supports of their marginals and the metric is taken over those supports.
The two elementary operations are then isometries on the supports, and the linear maps act through the block of $\mathsf{K}_T$ on $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$.
The cross-ratio supremum of that block runs over fewer entries, so its coefficient is at most $\lambda$.
The iterate bound starts at $k=1$, because Algorithm~\ref{alg:sinkhorn} does not define an $f^{(0)}$ and its initial factor $g^{(0)}_T\equiv1$ is positive also off $\mathrm{supp}(\mu_T)$, where $\hat g^\star$ vanishes.
In the iterate $(\hat f^{(k)},\hat g^{(k)})$ the factor $\hat g^{(k)}$ is fitted to $\hat f^{(k)}$, so the coupling $\operatorname{diag}(\hat f^{(k)})\,\mathsf K_T\operatorname{diag}(\hat g^{(k)})$ has terminal marginal $\mu_T$ and total mass one.
Its source marginal is $\mu_0^{(k)}=\hat f^{(k)}\odot\mathsf K_T\hat g^{(k)}$, against $\mu_0=\hat f^\star\odot\mathsf K_T\hat g^\star$.
For probability vectors $\mu,\mu'$ the ratio $\mu/\mu'$ has minimum at most one, so $\KL(\mu\|\mu')\le\max_x\log(\mu(x)/\mu'(x))\le d_H(\mu,\mu')$.
The Hilbert metric is subadditive under coordinatewise products.
Also $d_H(\hat g^{(k)},\hat g^\star)=d_H(\mathsf K_T^\top\hat f^{(k)},\mathsf K_T^\top\hat f^\star)\le\lambda\,d_H(\hat f^{(k)},\hat f^\star)$.
Hence $\KL(\mu_0^{(k)}\|\mu_0)\le d_H(\hat f^{(k)},\hat f^\star)+\lambda\,d_H(\hat g^{(k)},\hat g^\star)\le(1+\lambda^2)\,d_H(\hat f^{(k)},\hat f^\star)$.
The iterate bound and $\KL(\mu_T^{(k)}\|\mu_T)=0$ then give the stated bound, with the constant $1+\lambda^2\le2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sinkhorn_residual}.]
Fix $k\ge1$.
As $\mathsf K_T>0$ on $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$ and the updates read $0/0$ as $0$, the factors $\hat f^{(k)}$ and $\hat f^\star$ are positive exactly on $\mathrm{supp}(\mu_0)$ and the factors $\hat g^{(k)}$ and $\hat g^\star$ exactly on $\mathrm{supp}(\mu_T)$, and each Hilbert distance below is taken over these supports.
The updates give $\hat f^{(k+1)}/\hat f^{(k)}=\mu_0/\mu_0^{(k)}$ on $\mathrm{supp}(\mu_0)$.
The Hilbert metric depends on two functions only through their ratio, so $d_H(\hat f^{(k)},\hat f^{(k+1)})=d_H(\mu_0^{(k)},\mu_0)$.
The source sweep $f\mapsto\mu_0\oslash\mathsf K_T(\mu_T\oslash\mathsf K_T^\top f)$ takes $\hat f^{(k)}$ to $\hat f^{(k+1)}$ and $\hat f^\star$ to itself. It contracts $d_H$ by the factor $\lambda^2$, as in the proof of Proposition~\ref{prop:hilbert_contract}.
The triangle inequality through $\hat f^{(k+1)}$ gives $d_H(\hat f^{(k)},\hat f^\star)\le d_H(\mu_0^{(k)},\mu_0)+\lambda^2\,d_H(\hat f^{(k)},\hat f^\star)$. The first bound follows because $d_H(\hat f^{(k)},\hat f^\star)$ is finite and $\lambda<1$.

The coupling $\mathcal J^{(k)}$ has target marginal $\hat g^{(k)}\odot\mathsf K_T^\top\hat f^{(k)}=\mu_T$.
So $\mathcal J^{(k)}$ and $\mathcal J$ are probability vectors with the same target marginal, both positive exactly on $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$.
For two such vectors $p,q$, $\KL(p\|q)+\KL(q\|p)=\sum(p-q)\log(p/q)$.
Here $\log(\mathcal J^{(k)}(x,y)/\mathcal J(x,y))=a(x)+b(y)$ with $a=\log(\hat f^{(k)}/\hat f^\star)$ and $b=\log(\hat g^{(k)}/\hat g^\star)$, and the terms in $b$ cancel because the target marginals agree, so
\[
  \KL(\mathcal J^{(k)}\|\mathcal J)+\KL(\mathcal J\|\mathcal J^{(k)})
  =\sum_x\bigl(\mu_0^{(k)}(x)-\mu_0(x)\bigr)\,a(x)
\]
The vector $\mu_0^{(k)}-\mu_0$ sums to zero, so $a$ may be shifted by the midpoint of its range, after which $|a|\le\tfrac12d_H(\hat f^{(k)},\hat f^\star)$.
The sum is therefore at most $\|\mu_0^{(k)}-\mu_0\|_{\mathrm{TV}}\,d_H(\hat f^{(k)},\hat f^\star)$, so the first bound gives the second.
The function $h(t)=\log t-2(t-1)/(t+1)$ vanishes at $t=1$ and has $h'(t)=(t-1)^2/(t(t+1)^2)\ge0$, so $(t-1)\log t\ge2(t-1)^2/(t+1)$ for every $t>0$.
With $t=p/q$ in each entry and the Cauchy--Schwarz inequality,
\[
  \KL(p\|q)+\KL(q\|p)\;\ge\;2\sum\frac{(p-q)^2}{p+q}\;\ge\;\frac{2\bigl(\sum|p-q|\bigr)^2}{\sum(p+q)}\;=\;4\,\|p-q\|_{\mathrm{TV}}^2
\]
and the second bound gives the third.

For the path laws after the corollary, $\hat P^{(k)}(\gamma)=\mathcal J^{(k)}(x_0,x_T)\,R(\gamma\mid x_0,x_T)$ and $\hat P(\gamma)=\mathcal J(x_0,x_T)\,R(\gamma\mid x_0,x_T)$, so their relative entropies and their total-variation distance reduce to those of the endpoint laws.
For the rates, holding both marginals fixed in \eqref{eq:sbp_jacobian} gives the derivatives $\mathrm d\eta=-P^{*}\mathrm d\phi$ of the target update and $\mathrm d\phi'=-P\,\mathrm d\eta$ of the source update at the solution.
The source sweep therefore has derivative $PP^{*}$ there, with eigenvalues $\sigma_j^2$, $j\ge2$, on the functions centered under $\mu_0$ (Proposition~\ref{prop:sharp_stability}).
Along an eigenvector $v$ for $\sigma_2^2$, the centered $a_k=\log(\hat f^{(k)}/\hat f^\star)$ is $c_kv+o(c_k)$ with $c_{k+1}/c_k\to\sigma_2^2$.
Hence $\mathcal J^{(k)}(x,y)-\mathcal J(x,y)=c_k\,\mathcal J(x,y)\bigl(v(x)-(P^{*}v)(y)\bigr)+o(c_k)$, a first-order term with source marginal $(1-\sigma_2^2)c_k\,\mu_0v\ne0$, and $\log(\mu_0^{(k)}/\mu_0)=(1-\sigma_2^2)c_kv+o(c_k)$.
The potential error, the residuals and $\|\mathcal J^{(k)}-\mathcal J\|_{\mathrm{TV}}$ are thus $|c_k|$ times positive constants up to $o(c_k)$, and the relative entropies and the product of the residuals are $c_k^2$ times positive constants up to $o(c_k^2)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:nutz_wiesel}.]
Write $\mathcal S g:=\mu_T\oslash\mathsf K_T^\top(\mu_0\oslash\mathsf K_T g)$ for a full Sinkhorn sweep on the target factor, as in Appendix~\ref{subsec:graphon_sbp}, and $\mathcal S'$ for the same map with the primed marginals.
As in the proof of Proposition~\ref{prop:hilbert_contract}, both maps are $\lambda^2$-contractions of the Hilbert projective metric, and $\lambda^2<1$.
The positive cone modulo scaling is complete under that metric.
By the Banach fixed-point theorem the target factors $\hat g$ and $\hat g'$ are therefore the unique fixed points of $\mathcal S$ and $\mathcal S'$ up to scaling, and they fix the source factors through $\hat f=\mu_0\oslash\mathsf K_T\hat g$.
The Hilbert metric is subadditive under coordinatewise products and quotients.
The maps $\mathsf K_T$ and $\mathsf K_T^\top$ contract it by $\lambda$.
So $d_H(\mathcal S g,\mathcal S' g)\le d_H(\mu_T,\mu_T')+\lambda\,d_H(\mu_0,\mu_0')$ for every $g$.
The triangle inequality through $\mathcal S'\hat g$ gives
\[
  d_H\bigl(\hat{g},\hat{g}'\bigr)
  \;\le\; d_H(\mu_T,\mu_T')+\lambda\,d_H(\mu_0,\mu_0')+\lambda^2 d_H\bigl(\hat{g},\hat{g}'\bigr)
\]
and $\hat f=\mu_0\oslash\mathsf K_T\hat g$ gives $d_H(\hat f,\hat f')\le d_H(\mu_0,\mu_0')+\lambda\,d_H(\hat g,\hat g')$.
Adding the two bounds and using $(1+\lambda)/(1-\lambda^2)=1/(1-\lambda)$ gives the first inequality of the statement.
For the second, $\lvert\log(\mu(x)/\mu'(x))\rvert\le\lvert\mu(x)-\mu'(x)\rvert/\mu_{\min}\le\|\mu-\mu'\|_{\mathrm{TV}}/\mu_{\min}$ when both masses are at least $\mu_{\min}$, so $d_H(\mu,\mu')\le2\|\mu-\mu'\|_{\mathrm{TV}}/\mu_{\min}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharp_stability}.]
The Schr\"odinger system is $\mu_0(x)=\hat f(x)(\mathsf K_T\hat g)(x)$ and $\mu_T(y)=\hat g(y)(\mathsf K_T^\top\hat f)(y)$.
In log-potential form $\phi=\log\hat f$, $\eta=\log\hat g$, differentiating $\log\mu_0=\phi+\log(\mathsf K_T e^{\eta})$ gives
\[
  \mathrm d\log\mu_0(x)=\mathrm d\phi(x)+\frac{\sum_y \mathsf K_T(x,y)\hat g(y)\,\mathrm d\eta(y)}{(\mathsf K_T\hat g)(x)}
  =\mathrm d\phi(x)+\sum_y P(x,y)\,\mathrm d\eta(y)
\]
because $P(x,y)=\mathcal J(x,y)/\mu_0(x)=\mathsf K_T(x,y)\hat g(y)/(\mathsf K_T\hat g)(x)$.
The symmetric computation gives $\mathrm d\log\mu_T=\mathrm d\eta+P^{*}\mathrm d\phi$, which is~\eqref{eq:sbp_jacobian}; inverting the block system gives source-to-forward block $(I-PP^{*})^{-1}$ and sink-to-forward block $-(I-PP^{*})^{-1}P$.
From $\mathcal J(x,y)=\mu_0(x)P(x,y)=\mu_T(y)P^{*}(y,x)$ we get $\langle Pa,b\rangle_{\mu_0}=\sum_{x,y}\mathcal J(x,y)a(y)b(x)=\langle a,P^{*}b\rangle_{\mu_T}$, so $P^{*}$ is the adjoint of $P$ and $PP^{*}$ is self-adjoint on $\ell^2(\mu_0)$ with non-negative eigenvalues.
Writing $\tilde{\mathcal J}=\operatorname{diag}(\mu_0)^{-1/2}\mathcal J\operatorname{diag}(\mu_T)^{-1/2}$, the singular values of $\tilde{\mathcal J}$ are the canonical correlations $\sigma_k$ of the coupling and the eigenvalues of $PP^*$ are exactly $\sigma_k^2$; the constants are the top singular pair, so $\sigma_1=1$ with eigenvector $\mathbf 1$, and $\sigma_2=\cos\theta_{\mathrm F}$ is the cosine of the Friedrichs angle between the two marginal constraint subspaces.
The hypothesis makes $\mathcal J$ positive on $\mathrm{supp}(\mu_0)\times\mathrm{supp}(\mu_T)$, so the stochastic matrix $PP^{*}$ is entrywise positive on $\mathrm{supp}(\mu_0)$.
By Perron--Frobenius its eigenvalue $1$ is simple and every other eigenvalue has modulus below $1$.
Potentials are determined only up to adding a constant to $\phi$ and subtracting it from $\eta$, so the response operators act on the constant-free subspace.
If $\mu_0$ is a point mass, that subspace of $\ell^2(\mu_0)$ is $\{0\}$, so the gauge-fixed $\mathrm d\phi$ vanishes and both operators are zero.
Otherwise the subspace is nonzero. The largest eigenvalue of $PP^{*}$ on it is $\sigma_2^2<1$.
Hence $\|(I-PP^{*})^{-1}\|=1/(1-\sigma_2^2)=1/\sin^2\theta_{\mathrm F}$ and $\|(I-PP^{*})^{-1}P\|=\sigma_2/(1-\sigma_2^2)=\cos\theta_{\mathrm F}/\sin^2\theta_{\mathrm F}$, which is~\eqref{eq:sharp_constants}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:response_norms}.]
The factors are positive on the supports, so $\mathcal J>0$ on $V_0\times V_T$ and $\ell^2(\mathcal J)$ is an inner-product space of functions on $V_0\times V_T$.
If $V_0$ and $V_T$ each have at least two points, Theorem~\ref{thm:sparse_support}(iv) applies with $\mathcal B=V_0\times V_T$, as noted after it, so the factors with the gauge fixed are differentiable functions of marginals with the same supports.
If $V_0=\{x_0\}$, the only coupling is $\mathcal J_\tau(x_0,y)=\mu_T^\tau(y)$, with factors $\hat f_\tau(x_0)=1$ and $\hat g_\tau(y)=\mu_T^\tau(y)/\mathsf K_T(x_0,y)$. The case of a single target point is symmetric.
In every case $\phi_\tau$ and $\eta_\tau$ can be chosen differentiable at $\tau=0$, which makes $\mathcal J_\tau$ differentiable there.
Two factorizations of $\mathcal J_\tau$ on $V_0\times V_T$ satisfy $\phi'_\tau(x)-\phi_\tau(x)=\eta_\tau(y)-\eta'_\tau(y)$ for every $(x,y)$, so they differ by a gauge $(c_\tau,-c_\tau)$ with $c_\tau$ real.

(i) Differentiating $\sum_x\mu_0^\tau(x)=1$ gives $\E_{\mu_0}\mathrm d\log\mu_0=0$, and likewise $\E_{\mu_T}\mathrm d\log\mu_T=0$.
Since $\log\mathcal J_\tau(x,y)=\phi_\tau(x)+\log\mathsf K_T(x,y)+\eta_\tau(y)$ on $V_0\times V_T$ and $\mathsf K_T$ is fixed, $\mathrm d\log\mathcal J(x,y)=\mathrm d\phi(x)+\mathrm d\eta(y)$.
Differentiating $\sum_{x,y}\mathcal J_\tau(x,y)=1$ then gives $\E_{\mu_0}\mathrm d\phi+\E_{\mu_T}\mathrm d\eta=0$.
A change of gauge adds $(\mathrm dc,-\mathrm dc)$ to $(\mathrm d\phi,\mathrm d\eta)$.
Only $\mathrm dc=-\E_{\mu_0}\mathrm d\phi$ centers $\mathrm d\phi$, and by the last identity it centers $\mathrm d\eta$ as well.
For a centered pair and real $c$, $\|\mathrm d\phi+c\|_{\ell^2(\mu_0)}^2+\|\mathrm d\eta-c\|_{\ell^2(\mu_T)}^2=\|(\mathrm d\phi,\mathrm d\eta)\|^2+2c^2$, which is least at $c=0$.

(ii) A centered pair has $\E[h_0(X_0)+h_T(X_T)]=\E_{\mu_0}h_0+\E_{\mu_T}h_T=0$, so $\mathsf L$ maps into $\ell^2_0(\mathcal J)$.
For $w\in\ell^2_0(\mathcal J)$, conditioning on $X_0$ in one term and on $X_T$ in the other gives
\[
  \E\bigl[\bigl(h_0(X_0)+h_T(X_T)\bigr)\,w(X_0,X_T)\bigr]=\langle h_0,w_0\rangle_{\mu_0}+\langle h_T,w_T\rangle_{\mu_T}
\]
and $\E_{\mu_0}w_0=\E_{\mu_T}w_T=\E\,w(X_0,X_T)=0$, so $\mathsf L^{*}w=(w_0,w_T)$.
As $\E[h_T(X_T)\mid X_0=x]=(Ph_T)(x)$ and $\E[h_0(X_0)\mid X_T=y]=(P^{*}h_0)(y)$, $\mathsf L^{*}\mathsf L(h_0,h_T)=(h_0+Ph_T,\,P^{*}h_0+h_T)$.
If this is zero, then $\|\mathsf L(h_0,h_T)\|_{\ell^2(\mathcal J)}^2=\langle(h_0,h_T),\mathsf L^{*}\mathsf L(h_0,h_T)\rangle=0$, and since $\mathcal J>0$ on $V_0\times V_T$, $h_0(x)=-h_T(y)$ for every $(x,y)$.
Then $h_0$ and $-h_T$ are one constant, which centering makes zero, so $\mathsf L^{*}\mathsf L$ is invertible on the finite-dimensional centered space.
The derivation of \eqref{eq:sbp_jacobian} in the proof of Proposition~\ref{prop:sharp_stability} holds for any supports. For the centered derivatives \eqref{eq:sbp_jacobian} reads $\mathsf L^{*}\mathsf L(\mathrm d\phi,\mathrm d\eta)=(\mathrm d\log\mu_0,\mathrm d\log\mu_T)$.

(iii) By (i), $\mathrm d\log\mathcal J=\mathsf L(\mathrm d\phi,\mathrm d\eta)$, so $\|\mathrm d\log\mathcal J\|_{\ell^2(\mathcal J)}^2=\langle(\mathrm d\phi,\mathrm d\eta),\mathsf L^{*}\mathsf L(\mathrm d\phi,\mathrm d\eta)\rangle$, which is the stated pairing by (ii).

(iv) Both $\mathcal J_\tau$ and $\mathcal J$ are laws on $V_0\times V_T$, so writing $\mathcal J_\tau=\mathcal J\,(1+\delta_\tau)$ there gives $\E\,\delta_\tau=0$, and $\delta_\tau=\tau\,\mathrm d\log\mathcal J+o(\tau)$.
For $|\delta|\le\tfrac12$, Taylor's theorem shows that $(1+\delta)\log(1+\delta)$ differs from $\delta+\tfrac12\delta^2$ by at most $|\delta|^3$.
Hence $\KL(\mathcal J_\tau\|\mathcal J)=\E[(1+\delta_\tau)\log(1+\delta_\tau)]=\tfrac12\E[\delta_\tau^2]+O(\max|\delta_\tau|^3)$, with $\E[\delta_\tau^2]=\tau^2\|\mathrm d\log\mathcal J\|_{\ell^2(\mathcal J)}^2+o(\tau^2)$ and $\max|\delta_\tau|^3=O(\tau^3)$.

(v) Let $V_T=\{y_0\}$.
Then $\ell^2_0(\mu_T)=\{0\}$, and $P^{*}h_0=\E_{\mu_0}h_0=0$ for centered $h_0$, so $\mathsf L^{*}\mathsf L$ is the identity on $\ell^2_0(\mu_0)\oplus\{0\}$.
By (ii) and (iii), $\mathrm d\phi=\mathrm d\log\mu_0$, $\mathrm d\eta=0$ and $\mathrm d\log\mathcal J=\mathrm d\log\mu_0(X_0)$, whose $\ell^2(\mathcal J)$ norm is the $\ell^2(\mu_0)$ norm of $\mathrm d\log\mu_0$.
Each map is therefore an isometry when its input and output spaces are nonzero, and zero otherwise.
The case $V_0=\{x_0\}$ is symmetric, and when both supports are points every space is $\{0\}$.

(vi) Every centered pair $(r,s)$ is the pair of scores of the curve $\mu_0^\tau\propto\mu_0e^{\tau r}$, $\mu_T^\tau\propto\mu_Te^{\tau s}$.
By (ii) and (iii) the six maps are therefore $(\mathsf L^{*}\mathsf L)^{-1}$, its blocks and its restriction to the pairs with $s=0$, and their compositions with $\mathsf L$.
Multiplication by $\sqrt{\mu_0}$ and by $\sqrt{\mu_T}$ maps $\ell^2(\mu_0)$ and $\ell^2(\mu_T)$ isometrically onto Euclidean spaces, transforms $P$ into $\tilde{\mathcal J}$, and maps the centered spaces to the orthogonal complements of the top singular vectors $\sqrt{\mu_0}$ and $\sqrt{\mu_T}$.
Hence $P$ maps $\ell^2_0(\mu_T)$ to $\ell^2_0(\mu_0)$ with singular triples $(\sigma_k,h_{0,k},h_{T,k})$ for $2\le k\le\min(|V_0|,|V_T|)$, where $Ph_{T,k}=\sigma_kh_{0,k}$ and $P^{*}h_{0,k}=\sigma_kh_{T,k}$.
The map $P^{*}$ vanishes on the orthogonal complement of the $h_{0,k}$ in $\ell^2_0(\mu_0)$, and $P$ on that of the $h_{T,k}$ in $\ell^2_0(\mu_T)$.
By the proof of Proposition~\ref{prop:sharp_stability}, $\sigma_2<1$.
On the plane spanned by $(h_{0,k},0)$ and $(0,h_{T,k})$, $\mathsf L^{*}\mathsf L$ acts as $\bigl(\begin{smallmatrix}1&\sigma_k\\ \sigma_k&1\end{smallmatrix}\bigr)$, with eigenvalues $1\pm\sigma_k$ along $(h_{0,k},\pm h_{T,k})$, and on the remaining directions it is the identity.
Rows 1 and 2 are \eqref{eq:sharp_constants}, attained at $h_{0,2}$ and at $h_{T,2}$, since $(I-PP^{*})^{-1}h_{0,2}=h_{0,2}/(1-\sigma_2^2)$ and $(I-PP^{*})^{-1}Ph_{T,2}=\sigma_2h_{0,2}/(1-\sigma_2^2)$.
For row 3 write $\mathrm d\log\mu_0=\sum_k\alpha_kh_{0,k}+r_\perp$ with $P^{*}r_\perp=0$.
Then $\mathrm d\phi=(I-PP^{*})^{-1}\mathrm d\log\mu_0=\sum_k\alpha_kh_{0,k}/(1-\sigma_k^2)+r_\perp$ and $\mathrm d\eta=-P^{*}\mathrm d\phi=-\sum_k\sigma_k\alpha_kh_{T,k}/(1-\sigma_k^2)$, so
\[
  \|(\mathrm d\phi,\mathrm d\eta)\|^2=\sum_k\alpha_k^2\,\frac{1+\sigma_k^2}{(1-\sigma_k^2)^2}+\|r_\perp\|_{\ell^2(\mu_0)}^2
\]
The factor increases with $\sigma_k$ on $[0,1)$ and equals one at $\sigma_k=0$, which gives row 3, attained at $h_{0,2}$.
Row 4 is the largest eigenvalue $1/(1-\sigma_2)$ of $(\mathsf L^{*}\mathsf L)^{-1}$, attained at $(h_{0,2},-h_{T,2})/\sqrt2$.
By (ii) and (iii) the squared norm of the coupling score is $\langle y,(\mathsf L^{*}\mathsf L)^{-1}y\rangle$ at $y=(\mathrm d\log\mu_0,\mathrm d\log\mu_T)$, at most $\|y\|^2/(1-\sigma_2)$ with equality at $y=(h_{0,2},-h_{T,2})/\sqrt2$, which is row 6.
With $\mathrm d\log\mu_T=0$ it is $\langle\mathrm d\log\mu_0,(I-PP^{*})^{-1}\mathrm d\log\mu_0\rangle_{\mu_0}$, at most $\|\mathrm d\log\mu_0\|_{\ell^2(\mu_0)}^2/(1-\sigma_2^2)$ with equality at $h_{0,2}$, which is row 5.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sdpi}.]
Write a law $p$ on the start as $p=a(1+h)$ with $\E_ah=0$, so $\chi^2(p\|a)=\|h\|^2_{L^2(a)}$.
Then $pP=b(1+P^\ast h)$ with $(P^\ast h)(y)=\sum_xJ(x,y)h(x)/b(y)=\E_J[h(X)\mid Y=y]$, which has mean zero under $b$, so $\chi^2(pP\|b)=\|P^\ast h\|^2_{L^2(b)}$.
The map $h\mapsto P^\ast h$ from the mean-zero functions in $L^2(a)$ to those in $L^2(b)$ is unitarily equivalent, through multiplication by $\sqrt a$ and $\sqrt b$, to the transpose of $\diag(a)^{-1/2}J\diag(b)^{-1/2}$ restricted to the complement of its top singular vector, so its norm is $s_2$.
It is attained by the second singular vector. Since $a>0$, the corresponding $p$ is a law once that vector is scaled small enough.
Next, $\chi^2(J\|a\otimes b)=\sum_{x,y}J(x,y)^2/(a(x)b(y))-1=\sum_ks_k^2-1=\sum_{k\ge2}s_k^2$.
Last, Jensen's inequality under $J$ gives $I(X;Y)=\E_J\log\frac{J}{a\otimes b}\le\log\E_J\frac{J}{a\otimes b}=\log\bigl(1+\chi^2(J\|a\otimes b)\bigr)$.
For the example, a $2\times2$ coupling has $s_2=|\det J|/\sqrt{a_1a_2b_1b_2}$, here $(\varepsilon-2\varepsilon^2)/(\varepsilon(1-\varepsilon))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sparse_support}.]
Write $\Pi_{\mathcal B}$ for the set of couplings of $\mu_0$ and $\mu_T$ supported in $\mathcal B$, and, with $0\log0=0$,
\[
  \Phi(J)=\sum_{(x,y)\in\mathcal B}J(x,y)\log\frac{J(x,y)}{\mathsf K_T(x,y)}
\]
By the chain rule of relative entropy, the law of $(X_0,X_T)$ under the bridge \eqref{eq:dyn_SB} minimizes the relative entropy to the prior's endpoint law $\nu(x)\mathsf K_T(x,y)$ over the couplings of $\mu_0$ and $\mu_T$.
For $\nu>0$ on $V_0$ this relative entropy is $\Phi(J)-\E_{\mu_0}\log\nu$ on $\Pi_{\mathcal B}$ and infinite off $\Pi_{\mathcal B}$, so that law is the minimizer $\mathcal J$ of (ii).

(i) If $J\in\Pi_{\mathcal B}$ and $S\subseteq V_0$, then $\mu_0(S)=J(S\times\mathcal B(S))\le\mu_T(\mathcal B(S))$.
Conversely, suppose that $\Pi_{\mathcal B}$ is empty, so that the marginal equations have no non-negative solution on $\mathcal B$.
Farkas' lemma then gives functions $h_0$ on $V_0$ and $h_T$ on $V_T$ with $h_0(x)+h_T(y)\ge0$ for every $(x,y)\in\mathcal B$ and $\E_{\mu_0}h_0+\E_{\mu_T}h_T<0$.
For real $t$ let $S_t=\{x\in V_0:h_0(x)<-t\}$.
If $x\in S_t$ and $(x,y)\in\mathcal B$, then $h_T(y)\ge-h_0(x)>t$, so $\mathcal B(S_t)\subseteq\{h_T>t\}$.
Since
\[
  \E_{\mu_T}h_T+\E_{\mu_0}h_0=\int_{\R}\bigl(\mu_T(\{h_T>t\})-\mu_0(S_t)\bigr)\,\mathrm dt<0
\]
some $t$ has $\mu_0(S_t)>\mu_T(\{h_T>t\})\ge\mu_T(\mathcal B(S_t))$. The inequality therefore fails at $S=S_t$.

(ii) Every element of $\Pi_{\mathcal B}$ vanishes off $\mathcal B_\star$.
For each $(x,y)\in\mathcal B_\star$ choose $J_{xy}\in\Pi_{\mathcal B}$ with $J_{xy}(x,y)>0$; their average $\bar J$ lies in the convex set $\Pi_{\mathcal B}$ and is positive on all of $\mathcal B_\star$.
The set $\Pi_{\mathcal B}$ is compact and $\Phi$ is continuous and strictly convex on it, so $\Phi$ has a unique minimizer $\mathcal J$ on $\Pi_{\mathcal B}$.
Suppose that $\mathcal J$ vanishes at some pair of $\mathcal B_\star$, and let $J_\tau=\mathcal J+\tau(\bar J-\mathcal J)\in\Pi_{\mathcal B}$ for $0<\tau\le1$.
In the derivative of $\tau\mapsto\Phi(J_\tau)$, each pair $(x,y)$ with $\mathcal J(x,y)=0<\bar J(x,y)$ contributes $\bar J(x,y)\bigl(\log(\tau\bar J(x,y)/\mathsf K_T(x,y))+1\bigr)$, which tends to $-\infty$ as $\tau\downarrow0$, and every other pair contributes a bounded term.
So $\Phi(J_\tau)<\Phi(\mathcal J)$ for small $\tau$, a contradiction, and the support of $\mathcal J$ is $\mathcal B_\star$.
As $\mathcal J>0$ on $\mathcal B_\star$, it minimizes the smooth function $\Phi$ on an open subset of the affine space of solutions on $\mathcal B_\star$ of the marginal equations.
The gradient $\log(\mathcal J/\mathsf K_T)+1$ is therefore orthogonal to the null space of the marginal map, so it equals $1+\phi(x)+\eta(y)$ on $\mathcal B_\star$ for some functions $\phi$ and $\eta$, and $\hat f=e^{\phi}$ and $\hat g=e^{\eta}$ give the factorization.
Every state of $V_0$ and of $V_T$ has positive marginal mass, so it lies in a pair of $\mathcal B_\star$.
If two pairs of factors give $\mathcal J$, then $\log(\hat f'/\hat f)(x)=-\log(\hat g'/\hat g)(y)$ for every $(x,y)\in\mathcal B_\star$.
Along the edges of the support graph of $\mathcal B_\star$, the ratio $\hat f'/\hat f$ is therefore one constant on the source states of each component, and $\hat g'/\hat g$ is its reciprocal on the target states; every such rescaling leaves $\mathcal J$ unchanged.

(iii) Let $(X_0,X_T)\sim\mathcal J$.
The top singular value of $\tilde{\mathcal J}$ is one, with singular vectors $\sqrt{\mu_0}$ and $\sqrt{\mu_T}$.
Writing a unit vector orthogonal to $\sqrt{\mu_0}$ as $h_0\sqrt{\mu_0}$, and one orthogonal to $\sqrt{\mu_T}$ as $h_T\sqrt{\mu_T}$, therefore gives
\[
  \sigma_2(\tilde{\mathcal J})=\max\bigl\{\E[h_0(X_0)h_T(X_T)]:\E h_0(X_0)=\E h_T(X_T)=0,\ \E h_0(X_0)^2=\E h_T(X_T)^2=1\bigr\}
\]
If the support graph of $\mathcal B_\star$ is connected and the maximum is one, the Cauchy--Schwarz inequality holds with equality, so $h_0(x)=h_T(y)$ for every $(x,y)\in\mathcal B_\star$.
Connectedness then makes $h_0$ and $h_T$ one constant, which centering makes zero, a contradiction.
If the graph is not connected, let $V_0'\subseteq V_0$ and $V_T'\subseteq V_T$ be the vertex classes of one component.
Every component has states on both sides, since every state lies in a pair of $\mathcal B_\star$.
No pair of $\mathcal B_\star$ joins $V_0'$ to $V_T\setminus V_T'$ or $V_0\setminus V_0'$ to $V_T'$, so $\mu_0(V_0')=\mathcal J(V_0'\times V_T')=\mu_T(V_T')=:\varrho$, with $0<\varrho<1$.
With $\one_{V_0'}$ the indicator of $V_0'$, the functions $h_0=(\one_{V_0'}-\varrho)/\sqrt{\varrho(1-\varrho)}$ and $h_T=(\one_{V_T'}-\varrho)/\sqrt{\varrho(1-\varrho)}$ are centered, have unit variance and satisfy $h_0(X_0)=h_T(X_T)$ almost surely, so $\sigma_2(\tilde{\mathcal J})=1$.

(iv) Here $\mathcal B_\star=\mathcal B$, and $\mathsf K_T$ vanishes on $(V_0\times V_T)\setminus\mathcal B$, so $\mathcal J=\hat f\,\mathsf K_T\,\hat g$ on $V_0\times V_T$.
On the supports the factors solve $\mu_0=\hat f\odot\mathsf K_T\hat g$ and $\mu_T=\hat g\odot\mathsf K_T^\top\hat f$, so they are a fixed point of the cycle \eqref{eq:sinkhorn_cycle}.
In the logarithms the system reads $F(\phi,\eta)=(\log\mu_0,\log\mu_T)$ for $F(\phi,\eta)=(\phi+\log\mathsf K_Te^{\eta},\,\eta+\log\mathsf K_T^\top e^{\phi})$, a smooth map because every state lies in a pair of $\mathcal B$.
Differentiating gives $\mathrm d\log\mu_0=\mathrm d\phi+P\,\mathrm d\eta$ and $\mathrm d\log\mu_T=\mathrm d\eta+P^{*}\mathrm d\phi$ with $P(x,y)=\mathsf K_T(x,y)\hat g(y)/(\mathsf K_T\hat g)(x)=\mathcal J(x,y)/\mu_0(x)$ and $P^{*}(y,x)=\mathcal J(x,y)/\mu_T(y)$, which is \eqref{eq:sbp_jacobian}.
From $\sum_{x,y}\mathcal J(x,y)h_0(x)h_T(y)=\langle h_0,Ph_T\rangle_{\mu_0}=\langle P^{*}h_0,h_T\rangle_{\mu_T}$, the kernel $P^{*}$ is the adjoint of $P$, and $PP^{*}$ is self-adjoint on $\ell^2(\mu_0)$ with eigenvalues $\sigma_k(\tilde{\mathcal J})^2$.
By (iii) its eigenvalue $1$, whose eigenvectors are the constants, is simple.
A pair $(h_0,h_T)$ in the null space of the block matrix of \eqref{eq:sbp_jacobian} has $h_T=-P^{*}h_0$ and $h_0=PP^{*}h_0$, so $h_0$ is a constant and $h_T=-h_0$: the null space is the gauge direction.
The block matrix is self-adjoint on $\ell^2(\mu_0)\times\ell^2(\mu_T)$, so its range is the orthogonal complement of that direction, the pairs with $\E_{\mu_0}h_0=\E_{\mu_T}h_T$.
That range is the tangent space of the pairs $(\log\mu_0',\log\mu_T')$ of equal total mass, in which $F$ takes its values, and the derivative maps the slice $\E_{\mu_0}\phi=0$ one to one onto that range.
By the inverse function theorem, marginals near $(\mu_0,\mu_T)$ with the same supports have factors near $(\hat f,\hat g)$ that depend smoothly on them.
These factors define a coupling $\mathcal J'$ positive on $\mathcal B$ with those marginals. The coupling $\mathcal J'$ minimizes $\Phi$ for them: every coupling $J$ supported in $\mathcal B$ with the same marginals has $\Phi(J)-\Phi(\mathcal J')=\KL(J\|\mathcal J')\ge0$, since $\log(\mathcal J'/\mathsf K_T)$ is a function of $x$ plus a function of $y$ and has the same mean under $J$ and $\mathcal J'$.
The derivative of the factors therefore solves \eqref{eq:sbp_jacobian}.
On the gauge-fixed subspace the singular value decomposition of $\tilde{\mathcal J}$ gives $(I-PP^{*})^{-1}$ the eigenvalues $1/(1-\sigma_k^2)$ and $(I-PP^{*})^{-1}P$ the singular values $\sigma_k/(1-\sigma_k^2)$, for $k\ge2$.
Both increase with $\sigma_k$ on $[0,1)$, so the norms are those of \eqref{eq:sharp_constants}.
Last, the cycle maps $g^{(k)}$ to $g^{(k+1)}=\mu_T\oslash\mathsf K_T^\top(\mu_0\oslash\mathsf K_Tg^{(k)})$, and in logarithms its derivative at $\hat g$ is $P^{*}P$.
This operator fixes the constants, and on their orthogonal complement in $\ell^2(\mu_T)$ its spectral radius is $\sigma_2^2=\cos^2\theta_{\mathrm F}$.
The derivative of the cycle on the pair $(\phi,\eta)$ is $\bigl(\begin{smallmatrix}0&-P\\0&P^{*}P\end{smallmatrix}\bigr)$, since the new pair depends on the old one only through $g^{(k)}$.
This block-triangular matrix shares its nonzero spectrum with $P^{*}P$. Its eigenvector for the eigenvalue $1$ is the gauge direction $(\one,-\one)$.

The support graph of $\mathcal B_\star$ is not connected when $\mathcal B_\star\ne\mathcal B$, which gives the remark after the theorem.
Let $(x,y)\in\mathcal B\setminus\mathcal B_\star$ and $0<\varepsilon<\min\{\mu_0(x),\mu_T(y)\}$.
Removing mass $\varepsilon$ at $x$ from $\mu_0$ and at $y$ from $\mu_T$ leaves two measures of equal mass with the supports $V_0$ and $V_T$.
They have no coupling supported in $\mathcal B$, since adding mass $\varepsilon$ at $(x,y)$ to such a coupling would give a coupling of $\mu_0$ and $\mu_T$ supported in $\mathcal B$ that gives positive mass to $(x,y)$.
By (i), applied to the two measures normalized, some $S\subseteq V_0$ therefore has $\mu_0(S)-\varepsilon\one_S(x)>\mu_T(\mathcal B(S))-\varepsilon\one_{\mathcal B(S)}(y)$.
Since $\mu_0(S)\le\mu_T(\mathcal B(S))$ by (i), this forces $x\notin S$, $y\in\mathcal B(S)$ and $\mu_T(\mathcal B(S))-\mu_0(S)<\varepsilon$.
As $V_0$ has finitely many subsets, one such $S$ serves for arbitrarily small $\varepsilon$, so $\mu_0(S)=\mu_T(\mathcal B(S))$.
Every coupling supported in $\mathcal B$ sends the mass $\mu_0(S)$ of $S$ into $\mathcal B(S)$, which receives $\mu_T(\mathcal B(S))=\mu_0(S)$ in all, so it sends no mass from $V_0\setminus S$ into $\mathcal B(S)$.
No pair of $\mathcal B_\star\subseteq\mathcal B$ then joins $S\cup\mathcal B(S)$, which contains $y$, to the other states, which include $x$, and the support graph of $\mathcal B_\star$ is not connected.
\end{proof}

\subsection{Proofs for the continuous-state limits}

\begin{proof}[Proof of Proposition~\ref{prop:graphon_sbp_positive}.]
Take $\mathcal R_n$, $\mathcal R_{\cW}$, $\mathcal S_n$, $\mathcal S_{\cW}$ and $d_H$ as defined before the statement.
Each half-sweep applies $\mathsf K_{T,\cW}$, or $\mathsf K_{T,\cW}^\top$ in the half-sweep that returns the target factor, and divides a fixed positive marginal by the result.
That division is a coordinatewise inversion followed by a coordinatewise product with the marginal.
Both operations are isometries of $d_H$, since $d_H$ depends on coordinates only through multiplicative ratios, so the contraction comes entirely from the kernel.
By the Birkhoff--Hopf theorem on a cone of positive functions \cite{birkhoff1957}, a positive kernel contracts $d_H$ by exactly its Birkhoff coefficient $\tanh(\mathrm{diam}_H/4)$.
The two-sided bound on $\mathsf K_{T,\cW}$ makes $\mathrm{diam}_H(\mathsf K_{T,\cW})$ finite, so $\lambda_{\cW}=\tanh(\mathrm{diam}_H(\mathsf K_{T,\cW})/4)<1$.
So $\mathcal R_{\cW}$ is a $\lambda_{\cW}$-contraction, and $\mathcal S_{\cW}$, being two half-sweeps, is a $\lambda_{\cW}^2$-contraction.
The Schr\"odinger system gives $\hat f_n=\mathcal R_n\hat g_n$ and $\hat g_n=\mathcal S_n\hat g_n$ up to scaling, and likewise $f_{\cW}=\mathcal R_{\cW}g_{\cW}$ and $g_{\cW}=\mathcal S_{\cW}g_{\cW}$.
Then
\[
  d_H(\hat g_n,g_{\cW})=d_H(\mathcal S_n\hat g_n,\mathcal S_{\cW}g_{\cW})
  \le d_H(\mathcal S_n\hat g_n,\mathcal S_{\cW}\hat g_n)+d_H(\mathcal S_{\cW}\hat g_n,\mathcal S_{\cW}g_{\cW})
  \le\sup_g d_H(\mathcal S_ng,\mathcal S_{\cW}g)+\lambda_{\cW}^2\,d_H(\hat g_n,g_{\cW})
\]
If the supremum is infinite, the first bound is trivial.
Otherwise $d_H(\hat g_n,g_{\cW})$ is finite, because $d_H(\mathcal S_{\cW}\hat g_n,\mathcal S_{\cW}g_{\cW})\le\mathrm{diam}_H(\mathsf K_{T,\cW}^\top)=\mathrm{diam}_H(\mathsf K_{T,\cW})<\infty$.
Rearranging then gives the bound.
The triangle inequality through $\mathcal R_{\cW}\hat g_n$ gives the second bound, $d_H(\hat f_n,f_{\cW})\le d_H(\mathcal R_n\hat g_n,\mathcal R_{\cW}\hat g_n)+\lambda_{\cW}\,d_H(\hat g_n,g_{\cW})$.

For the forcing bounds stated after the proposition, the ratio $(\mathsf K_{T,n}g)/(\mathsf K_{T,\cW}g)$ lies pointwise between the infimum and the supremum of $\mathsf K_{T,n}/\mathsf K_{T,\cW}$.
Hence $d_H(\mathsf K_{T,n}g,\mathsf K_{T,\cW}g)\le\operatorname{osc}\log(\mathsf K_{T,n}/\mathsf K_{T,\cW})$, and the same holds for the adjoints.
Subadditivity of $d_H$ under coordinatewise products and quotients then gives the half-sweep bound.
For the full sweep, the triangle inequality through $\mathsf K_{T,\cW}^\top(\mathcal R_ng)$ and the $\lambda_{\cW}$-contraction of $\mathsf K_{T,\cW}^\top$ give
\[
  d_H(\mathcal S_ng,\mathcal S_{\cW}g)\le d_H(\mu_{T,n},\mu_{T,\cW})+\operatorname{osc}\log(\mathsf K_{T,n}/\mathsf K_{T,\cW})+\lambda_{\cW}\,d_H(\mathcal R_ng,\mathcal R_{\cW}g)
\]
and inserting the half-sweep bound gives the full-sweep bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pressure_cts}.]
Continuity of $k_\alpha$ on the compact $S\times S$ makes it uniformly continuous and bounded, so, since $\mathfrak m$ is finite, $\{T_\alpha \chi:\|\chi\|_\infty\le1\}$ is uniformly bounded and equicontinuous and $T_\alpha:C(S)\to C(S)$ is compact by Arzel\`a--Ascoli.
A nonzero $\chi\ge0$ in $C(S)$ is positive on a nonempty open set, which $\mathfrak m$ charges, so by strict positivity of $k_\alpha$ the operator $T_\alpha$ maps every nonzero element of the non-negative cone into its interior.
Krein--Rutman then gives $\rho(T_\alpha)>0$ as a simple eigenvalue with strictly positive eigenfunction $\psi_\alpha$ and left eigenmeasure $\ell$, normalized so that $\sprod{\ell}{\psi_\alpha}=1$, and, because $T_\alpha$ maps every nonzero element of the cone into its interior and is compact, a spectral gap $r_2<\rho(T_\alpha)$.
Decomposing $\one$ along the leading eigenspace, $T_\alpha^t\one=\sprod{\ell}{\one}\,\rho(T_\alpha)^t \psi_\alpha+O(r^t)$ in the supremum norm for every fixed $r\in(r_2,\rho(T_\alpha))$.
Since $\psi_\alpha\ge\min_S\psi_\alpha>0$, the hypothesis $\sprod{\mu_\alpha}{\psi_\alpha}<\infty$ makes $\mu_\alpha$ integrable, so pairing the expansion with $\mu_\alpha$ gives
\[
  Z_t(\alpha)=\sprod{\mu_\alpha}{T_\alpha^t\one}
  =\sprod{\ell}{\one}\,\sprod{\mu_\alpha}{\psi_\alpha}\,\rho(T_\alpha)^t\bigl(1+O((r/\rho(T_\alpha))^t)\bigr)
\]
The hypothesis $\sprod{\mu_\alpha}{\psi_\alpha}>0$ keeps the leading coefficient away from zero.
Taking $t^{-1}\log$ gives~\eqref{eq:pressure_cts}.
\end{proof}

\subsection{Proofs for the heat-kernel identity}

\begin{proof}[Proof of Proposition~\ref{prop:varopoulos-identity}.]
$\E[\mathfrak T_{Y_t}(\cos\theta)]=\E[\cos(Y_t\theta)]=\Re\,\E[e^{iY_t\theta}]=(\cos\theta)^t$,
so \eqref{eq:carne-identity} holds on the spectrum of $\mathsf S$ and hence as operators, using $\mathfrak T_{-k}=\mathfrak T_k$. $\mathfrak T_k$ has degree $k$ and $\mathsf S^{\,j}(x,y)=0$ for $j<\operatorname{dist}(x,y)$, so $\mathfrak T_{|k|}(\mathsf S)(x,y)$ vanishes for $|k|<\operatorname{dist}(x,y)$, giving \eqref{eq:carne-exact}; $|\mathfrak T_k|\le1$ on $[-1,1]$ makes $\|\mathfrak T_k(\mathsf S)\|\le1$ and hence $|c_k|\le1$, giving \eqref{eq:carne-tail}.
For $t\ge1$, $Y_t$ is a sum of $t$ independent $\pm1$ steps, so Hoeffding's inequality gives $\mathfrak B_t(r)\le2e^{-r^2/2t}$ for every $r\ge0$.
\end{proof}

\section*{Acknowledgments}

We acknowledge the use of large language models in preparing this work.

\bibliographystyle{plainnat}
\bibliography{merw_schrodinger}

\begin{thebibliography}{114}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Abbas(2009)]{abbas2009klloglinearpool}
Ali~E Abbas.
\newblock A {Kullback-Leibler} view of linear and log-linear pools.
\newblock \emph{Decision Analysis}, 6\penalty0 (1):\penalty0 25--37, 2009.
\newblock \doi{10.1287/deca.1080.0133}.

\bibitem[Akian et~al.(2014)Akian, Gaubert, and Marchesini]{akian2014tropical}
Marianne Akian, Stephane Gaubert, and Andrea Marchesini.
\newblock Tropical bounds for eigenvalues of matrices.
\newblock \emph{Linear Algebra and its Applications}, 446:\penalty0 281--303,
  2014.

\bibitem[Altschuler and Boix-Adser{\`a}(2022)]{altschuler2022wasserstein}
Jason~M. Altschuler and Enric Boix-Adser{\`a}.
\newblock Wasserstein barycenters are {NP}-hard to compute.
\newblock \emph{SIAM Journal on Mathematics of Data Science}, 4\penalty0
  (1):\penalty0 179--203, 2022.
\newblock \doi{10.1137/21M1390062}.

\bibitem[Arampatzis et~al.(2015)Arampatzis, Katsoulakis, and
  Pantazis]{arampatzis2015pathwise}
Georgios Arampatzis, Markos~A Katsoulakis, and Yannis Pantazis.
\newblock Pathwise sensitivity analysis in transient regimes.
\newblock In \emph{Stochastic Equations for Complex Systems: Theoretical and
  Computational Topics}, pages 105--124. Springer, 2015.

\bibitem[Balsubramani(2026{\natexlab{a}})]{balsubramani2026costaugmented}
Akshay Balsubramani.
\newblock Cost-augmented {S}chr{\"o}dinger bridges on graphs are exactly
  solvable: a {F}eynman--{K}ac tilt replaces learned control.
\newblock \emph{arXiv preprint arXiv:2610.02195}, 2026{\natexlab{a}}.

\bibitem[Balsubramani(2026{\natexlab{b}})]{balsubramani2026information}
Akshay Balsubramani.
\newblock Information from coincidences.
\newblock \emph{arXiv preprint arXiv:2606.25042}, 2026{\natexlab{b}}.

\bibitem[Balsubramani(2026{\natexlab{c}})]{balsubramani2026trajectories}
Akshay Balsubramani.
\newblock Information on trajectories: martingales and random times.
\newblock \emph{arXiv preprint arXiv:2608.20337}, 2026{\natexlab{c}}.

\bibitem[Baraviera et~al.(2013)Baraviera, Leplaideur, and
  Lopes]{baraviera2013ergodic}
Alexandre~Tavares Baraviera, Renaud Leplaideur, and Artur~Oscar Lopes.
\newblock Ergodic optimization, zero temperature limits and the max-plus
  algebra.
\newblock \emph{arXiv preprint arXiv:1305.2396}, 2013.

\bibitem[Benamou et~al.(2015)Benamou, Carlier, Cuturi, Nenna, and
  Peyr{\'e}]{benamou2026iterative}
Jean-David Benamou, Guillaume Carlier, Marco Cuturi, Luca Nenna, and Gabriel
  Peyr{\'e}.
\newblock Iterative {Bregman} projections for regularized transportation
  problems.
\newblock \emph{SIAM Journal on Scientific Computing}, 37\penalty0
  (2):\penalty0 A1111--A1138, 2015.
\newblock \doi{10.1137/141000439}.

\bibitem[Bengio et~al.(2023)Bengio, Lahlou, Deleu, Hu, Tiwari, and
  Bengio]{bengio2023gflownet}
Yoshua Bengio, Salem Lahlou, Tristan Deleu, Edward~J. Hu, Mo~Tiwari, and
  Emmanuel Bengio.
\newblock {GFlowNet} foundations.
\newblock \emph{Journal of Machine Learning Research}, 24:\penalty0 1--55,
  2023.

\bibitem[Birkhoff(1957)]{birkhoff1957}
Garrett Birkhoff.
\newblock Extensions of {Jentzsch's} theorem.
\newblock \emph{Transactions of the American Mathematical Society}, 85\penalty0
  (1):\penalty0 219--227, 1957.
\newblock \doi{10.1090/S0002-9947-1957-0087058-6}.

\bibitem[Bogdanovi{\'c} and Peperko(2022)]{bogdanovic2022hadamard}
K.~Bogdanovi{\'c} and A.~Peperko.
\newblock Hadamard weighted geometric mean inequalities for the spectral and
  essential spectral radius of positive operators on {Banach} function and
  sequence spaces.
\newblock \emph{arXiv preprint arXiv:2107.09459}, 2022.

\bibitem[Born(1983)]{born1983quantum}
Max Born.
\newblock On the quantum mechanics of collision processes.
\newblock In J.~A. Wheeler and W.~H. Zurek, editors, \emph{Quantum Theory and
  Measurement}, pages 52--55. Princeton Univ.\ Press, 1983.
\newblock \doi{10.1515/9781400854554}.
\newblock English translation of ``Zur Quantenmechanik der
  Sto{\ss}vorg\"ange,'' Z.\ Physik 37:863--867, 1926.

\bibitem[Brown(1986)]{Brown86}
L.D. Brown.
\newblock \emph{Fundamentals of Statistical Exponential Families, with
  Applications in Statistical Decision Theory}, volume~9 of \emph{Institute of
  Mathematical Statistics Lecture Notes--Monograph Series}.
\newblock Institute of Mathematical Statistics, Hayward, CA, 1986.
\newblock \doi{10.1214/lnms/1215466757}.

\bibitem[Burda et~al.(2010)Burda, Duda, Luck, and Waclaw]{burda2010various}
Z~Burda, J~Duda, JM~Luck, and B~Waclaw.
\newblock The various facets of random walk entropy.
\newblock \emph{arXiv preprint arXiv:1004.3667}, 2010.

\bibitem[Burda et~al.(2009)Burda, Duda, Luck, and
  Waclaw]{burda2009localization}
Zdzislaw Burda, Jarek Duda, Jean-Marc Luck, and Bartek Waclaw.
\newblock Localization of the maximal entropy random walk.
\newblock \emph{Physical review letters}, 102\penalty0 (16):\penalty0 160602,
  2009.
\newblock \doi{10.1103/physrevlett.102.160602}.

\bibitem[Campbell et~al.(2024)Campbell, Yim, Barzilay, Rainforth, and
  Jaakkola]{campbell2024generative}
Andrew Campbell, Jason Yim, Regina Barzilay, Tom Rainforth, and Tommi Jaakkola.
\newblock Generative flows on discrete state-spaces: enabling multimodal flows
  with applications to protein co-design.
\newblock In \emph{International Conference on Machine Learning (ICML)}, 2024.

\bibitem[Carne(1985)]{carne1985transmutation}
Thomas~Keith Carne.
\newblock A transmutation formula for {Markov} chains.
\newblock \emph{Bull. Sci. Math. (2)}, 109\penalty0 (4):\penalty0 399--405,
  1985.

\bibitem[Chen(2016)]{chen2016modeling}
Yongxin Chen.
\newblock \emph{Modeling and Control of Collective Dynamics: From
  {Schroedinger} Bridges to Optimal Mass Transport}.
\newblock PhD thesis, University of Minnesota, 2016.

\bibitem[Chen et~al.(2016{\natexlab{a}})Chen, Georgiou, and
  Pavon]{chen2016entropicb}
Yongxin Chen, Tryphon~T. Georgiou, and Michele Pavon.
\newblock Entropic and displacement interpolation: a computational approach
  using the {Hilbert} metric.
\newblock \emph{SIAM Journal on Applied Mathematics}, 76\penalty0 (6):\penalty0
  2375--2396, 2016{\natexlab{a}}.
\newblock \doi{10.1137/16m1061382}.

\bibitem[Chen et~al.(2016{\natexlab{b}})Chen, Georgiou, and
  Pavon]{chen2016relationb}
Yongxin Chen, Tryphon~T. Georgiou, and Michele Pavon.
\newblock On the relation between optimal transport and {Schr{\"o}dinger}
  bridges: A stochastic control viewpoint.
\newblock \emph{Journal of Optimization Theory and Applications}, 169\penalty0
  (2):\penalty0 671--691, 2016{\natexlab{b}}.
\newblock \doi{10.1007/s10957-015-0803-z}.

\bibitem[Chen et~al.(2017)Chen, Georgiou, Pavon, and
  Tannenbaum]{chen2017robust}
Yongxin Chen, Tryphon~T. Georgiou, Michele Pavon, and Allen Tannenbaum.
\newblock Robust transport over networks.
\newblock \emph{IEEE Transactions on Automatic Control}, 62:\penalty0
  4675--4682, 2017.
\newblock \doi{10.1109/tac.2016.2626796}.

\bibitem[Chen et~al.(2018)Chen, Georgiou, Pavon, and
  Tannenbaum]{chen2018efficient}
Yongxin Chen, Tryphon~T. Georgiou, Michele Pavon, and Allen Tannenbaum.
\newblock Efficient-robust routing for single commodity network flows.
\newblock \emph{IEEE Transactions on Automatic Control}, 63\penalty0
  (7):\penalty0 2287--2294, 2018.
\newblock \doi{10.1109/TAC.2017.2763418}.

\bibitem[Chen et~al.(2020)Chen, Georgiou, Pavon, and
  Tannenbaum]{chen2019relaxedschrodinger}
Yongxin Chen, Tryphon~T. Georgiou, Michele Pavon, and Allen Tannenbaum.
\newblock Relaxed {Schr{\"o}dinger} bridges and robust network routing.
\newblock \emph{IEEE Transactions on Control of Network Systems}, 7\penalty0
  (2):\penalty0 923--931, 2020.
\newblock \doi{10.1109/TCNS.2019.2935623}.

\bibitem[Chertkov et~al.(2025)Chertkov, Behjoo, and
  Ahn]{chertkov2025samplingdecisions}
Michael Chertkov, Hamidreza Behjoo, and Sungsoo Ahn.
\newblock Sampling decisions: Exact path-space control for physics-informed
  generative sampling.
\newblock \emph{arXiv preprint arXiv:2503.14549}, 2025.

\bibitem[Chetrite and
  Touchette(2015{\natexlab{a}})]{chetrite2015nonequilibriumb}
Rapha\"el Chetrite and Hugo Touchette.
\newblock Nonequilibrium {Markov} processes conditioned on large deviations.
\newblock \emph{Annales Henri Poincar\'e}, 16\penalty0 (9):\penalty0
  2005--2057, 2015{\natexlab{a}}.
\newblock \doi{10.1007/s00023-014-0375-8}.

\bibitem[Chetrite and Touchette(2015{\natexlab{b}})]{chetrite2015variational}
Rapha\"el Chetrite and Hugo Touchette.
\newblock Variational and optimal control representations of conditioned and
  driven processes.
\newblock \emph{Journal of Statistical Mechanics: Theory and Experiment},
  2015:\penalty0 P12001, 2015{\natexlab{b}}.
\newblock \doi{10.1088/1742-5468/2015/12/p12001}.

\bibitem[Chewi et~al.(2024)Chewi, Niles-Weed, and
  Rigollet]{chewi2024statistical}
Sinho Chewi, Jonathan Niles-Weed, and Philippe Rigollet.
\newblock Statistical optimal transport.
\newblock \emph{arXiv preprint arXiv:2407.18163}, 2024.

\bibitem[Choi and Choi(2024)]{choi2024euot}
Jaemoo Choi and Jaewoong Choi.
\newblock Scalable simulation-free entropic unbalanced optimal transport.
\newblock \emph{arXiv preprint arXiv:2410.02656}, 2024.

\bibitem[Coghi et~al.(2019)Coghi, Morand, and Touchette]{coghi2019large}
F.~Coghi, J.~Morand, and H.~Touchette.
\newblock Large deviations of random walks on random graphs.
\newblock \emph{Physical Review E}, 99:\penalty0 022137, 2019.

\bibitem[Conforti and Tamanini(2021)]{conforti2021formula}
Giovanni Conforti and Luca Tamanini.
\newblock A formula for the time derivative of the entropic cost and
  applications.
\newblock \emph{Journal of Functional Analysis}, 281\penalty0 (6):\penalty0
  109061, 2021.
\newblock \doi{10.1016/j.jfa.2021.109061}.

\bibitem[Csisz{\'a}r(1975)]{csisz1975idivergenceb}
Imre Csisz{\'a}r.
\newblock {$I$}-divergence geometry of probability distributions and
  minimization problems.
\newblock \emph{The Annals of Probability}, 3\penalty0 (1):\penalty0 146--158,
  1975.
\newblock \doi{10.1214/aop/1176996454}.

\bibitem[Csisz{\'a}r and Shields(2004)]{csiszar2004information}
Imre Csisz{\'a}r and Paul~C Shields.
\newblock Information theory and statistics: A tutorial.
\newblock \emph{Foundations and Trends{\textregistered} in Communications and
  Information Theory}, 1\penalty0 (4):\penalty0 417--528, 2004.
\newblock \doi{10.1561/0100000004}.

\bibitem[Cuturi(2013)]{cuturi2013sinkhornb}
Marco Cuturi.
\newblock Sinkhorn distances: Lightspeed computation of optimal transport.
\newblock \emph{Advances in neural information processing systems}, 26, 2013.

\bibitem[De~Bortoli et~al.(2021)De~Bortoli, Thornton, Heng, and
  Doucet]{bortoli2021diffusiond}
Valentin De~Bortoli, James Thornton, Jeremy Heng, and Arnaud Doucet.
\newblock Diffusion {Schr\"odinger} bridge with applications to score-based
  generative modeling.
\newblock In \emph{Advances in Neural Information Processing Systems
  (NeurIPS)}, 2021.

\bibitem[Deleu et~al.(2024)Deleu, Nouri, Malkin, Precup, and
  Bengio]{deleu2024discreteb}
Tristan Deleu, Padideh Nouri, Nikolay Malkin, Doina Precup, and Yoshua Bengio.
\newblock Discrete probabilistic inference as control in multi-path
  environments.
\newblock \emph{arXiv preprint arXiv:2402.10309}, 2024.

\bibitem[Deligiannidis et~al.(2024)Deligiannidis, De~Bortoli, and
  Doucet]{deligiannidis2024quantitative}
George Deligiannidis, Valentin De~Bortoli, and Arnaud Doucet.
\newblock Quantitative uniform stability of the iterative proportional fitting
  procedure.
\newblock \emph{The Annals of Applied Probability}, 34\penalty0 (1A), 2024.
\newblock \doi{10.1214/23-AAP1970}.

\bibitem[Delvenne and Libert(2011)]{delvenne2011centralityc}
Jean-Charles Delvenne and Anne-Sophie Libert.
\newblock Centrality measures and thermodynamic formalism for complex networks.
\newblock \emph{Physical Review E}, 83:\penalty0 046117, 2011.
\newblock \doi{10.1103/physreve.83.046117}.

\bibitem[Dembo et~al.(2001)Dembo, Kagan, and Shepp]{dembo2001remarks}
A.~Dembo, A.~Kagan, and L.~A. Shepp.
\newblock Remarks on the maximum correlation coefficient.
\newblock \emph{Bernoulli}, 7\penalty0 (2):\penalty0 343--350, 2001.

\bibitem[Dembo and Zeitouni(1998)]{dembo1998b}
Amir Dembo and Ofer Zeitouni.
\newblock \emph{Large Deviations Techniques and Applications}.
\newblock Springer, second edition, 1998.
\newblock \doi{10.1007/978-1-4612-5320-4}.

\bibitem[Dong et~al.(2026)Dong, Sheng, Mao, and Chen]{dong2026maximumentropy}
Anqi Dong, Anzhi Sheng, Xin Mao, and Can Chen.
\newblock Maximum-entropy random walks on hypergraphs.
\newblock \emph{arXiv preprint arXiv:2603.12098}, 2026.

\bibitem[Dro{\.z}d{\.z} and O{\'s}wi{\k{e}}cimka(2015)]{drozdz2015detecting}
Stanis{\l}aw Dro{\.z}d{\.z} and Pawe{\l} O{\'s}wi{\k{e}}cimka.
\newblock Detecting and interpreting distortions in hierarchical organization
  of complex time series.
\newblock \emph{Physical Review E}, 91\penalty0 (3):\penalty0 030902, 2015.

\bibitem[Duan et~al.(2026)Duan, Lyu, and Powell]{duan2026scaling}
D.~Duan, H.~Lyu, and W.~Powell.
\newblock Scaling limit of {Sinkhorn}-rescaled random matrices via stability of
  static {Schr\"odinger} bridges.
\newblock \emph{arXiv preprint arXiv:2604.23461}, 2026.

\bibitem[Duda(2012)]{duda2012extended}
J.~Duda.
\newblock \emph{Extended Maximal Entropy Random Walk}.
\newblock PhD thesis, Jagiellonian University, 2012.

\bibitem[Eckstein and Lakhal(2026)]{eckstein2025exponential}
Stephan Eckstein and Aziz Lakhal.
\newblock Exponential convergence of general iterative proportional fitting
  procedures.
\newblock \emph{SIAM Journal on Optimization}, 36:\penalty0 912--937, 2026.
\newblock \doi{10.1137/25m1752584}.

\bibitem[Eckstein and Nutz(2022)]{eckstein2022quantitative}
Stephan Eckstein and Marcel Nutz.
\newblock Quantitative stability of regularized optimal transport and
  convergence of {Sinkhorn's} algorithm.
\newblock \emph{SIAM Journal on Mathematical Analysis}, 54\penalty0
  (6):\penalty0 5922--5948, 2022.
\newblock \doi{10.1137/22M1519645}.

\bibitem[Edgar and Mauldin(1992)]{edgar1992multifractal}
GA~Edgar and R~Daniel Mauldin.
\newblock Multifractal decompositions of digraph recursive fractals.
\newblock \emph{Proceedings of the London Mathematical Society}, 65\penalty0
  (3):\penalty0 604--628, 1992.
\newblock \doi{10.1112/plms/s3-65.3.604}.

\bibitem[Engel and Schneider(1973)]{engel1973cyclic}
Gernot~M Engel and Hans Schneider.
\newblock Cyclic and diagonal products on a matrix.
\newblock \emph{Linear Algebra and its Applications}, 7\penalty0 (4):\penalty0
  301--335, 1973.

\bibitem[Faber(2024)]{faber2024stationary}
Manfried Faber.
\newblock Stationary {Schr\"odinger} equation and {Darwin} term from maximal
  entropy random walk.
\newblock \emph{Particles}, 7\penalty0 (1):\penalty0 25--39, 2024.
\newblock \doi{10.3390/particles7010002}.

\bibitem[Falconer(2003)]{falconer2014fractal}
Kenneth Falconer.
\newblock \emph{Fractal Geometry: Mathematical Foundations and Applications}.
\newblock John Wiley \& Sons, Chichester, second edition, 2003.
\newblock \doi{10.1002/0470013850}.

\bibitem[Franklin and Lorenz(1989)]{franklin1989scalingb}
Joel Franklin and Jens Lorenz.
\newblock On the scaling of multidimensional matrices.
\newblock \emph{Linear Algebra and its applications}, 114:\penalty0 717--735,
  1989.
\newblock \doi{10.1016/0024-3795(89)90490-4}.

\bibitem[Friedland(1986)]{friedland1986limit}
Shmuel Friedland.
\newblock Limit eigenvalues of nonnegative matrices.
\newblock \emph{Linear Algebra and its Applications}, 74:\penalty0 173--178,
  1986.

\bibitem[Gale(1957)]{gale1957theorem}
David Gale.
\newblock A theorem on flows in networks.
\newblock \emph{Pacific Journal of Mathematics}, 7\penalty0 (2):\penalty0
  1073--1082, 1957.
\newblock \doi{10.2140/pjm.1957.7.1073}.

\bibitem[Gao et~al.(2026)Gao, Qu, Ye, and Udell]{gao2026tight}
Wenzhi Gao, Zhaonan Qu, Yinyu Ye, and Madeleine Udell.
\newblock Tight nonasymptotic local convergence of {Sinkhorn-Knopp}.
\newblock \emph{arXiv preprint arXiv:2608.11760}, 2026.

\bibitem[Gat et~al.(2024)Gat, Remez, Shaul, Kreuk, Chen, Synnaeve, Adi, and
  Lipman]{gat2024discrete}
Itai Gat, Tal Remez, Neta Shaul, Felix Kreuk, Ricky T.~Q. Chen, Gabriel
  Synnaeve, Yossi Adi, and Yaron Lipman.
\newblock Discrete flow matching.
\newblock In \emph{Advances in Neural Information Processing Systems
  (NeurIPS)}, 2024.

\bibitem[Genest(1984)]{genest1984}
Christian Genest.
\newblock A characterization theorem for externally {B}ayesian groups.
\newblock \emph{The Annals of Statistics}, 12\penalty0 (3):\penalty0
  1100--1105, 1984.
\newblock \doi{10.1214/aos/1176346726}.

\bibitem[Ghosal and Nutz(2025)]{ghosal2025convergence}
Promit Ghosal and Marcel Nutz.
\newblock On the convergence rate of {Sinkhorn's} algorithm.
\newblock \emph{Mathematics of Operations Research}, 51:\penalty0 1080--1096,
  2025.
\newblock \doi{10.1287/moor.2024.0427}.

\bibitem[Gonz{\'a}lez-Sanz et~al.(2022)Gonz{\'a}lez-Sanz, Loubes, and
  Niles-Weed]{gonzalezsanz2022weak}
A.~Gonz{\'a}lez-Sanz, J.-M. Loubes, and J.~Niles-Weed.
\newblock Weak limits of entropy regularized optimal transport; potentials,
  plans and divergences.
\newblock \emph{arXiv preprint arXiv:2207.07427}, 2022.

\bibitem[Gou{\"e}zel et~al.(2015)Gou{\"e}zel, Math{\'e}us, and
  Maucourant]{gouezel2015sharp}
S{\'e}bastien Gou{\"e}zel, Fr{\'e}d{\'e}ric Math{\'e}us, and Fran{\c{c}}ois
  Maucourant.
\newblock Sharp lower bounds for the asymptotic entropy of symmetric random
  walks.
\newblock \emph{Groups, Geometry, and Dynamics}, 9\penalty0 (3):\penalty0
  711--735, 2015.

\bibitem[Gu et~al.(2014)Gu, Huang, and Li]{gu2014general}
R.~Gu, F.~Huang, and X.~Li.
\newblock General {Randi\'c} matrix and general {Randi\'c} energy.
\newblock \emph{Transactions on Combinatorics}, 3\penalty0 (3):\penalty0
  21--33, 2014.

\bibitem[Guex et~al.(2019)Guex, Kivim{\"a}ki, and Saerens]{guex2019randomized}
Guillaume Guex, Ilkka Kivim{\"a}ki, and Marco Saerens.
\newblock Randomized optimal transport on a graph: framework and new distance
  measures.
\newblock \emph{Network Science}, 7\penalty0 (1):\penalty0 88--122, 2019.
\newblock \doi{10.1017/nws.2018.29}.

\bibitem[Gushchin et~al.(2023)Gushchin, Kolesov, Mokrov, Karpikova, Spiridonov,
  Burnaev, and Korotin]{gushchin2024building}
Nikita Gushchin, Alexander Kolesov, Petr Mokrov, Polina Karpikova, Andrei
  Spiridonov, Evgeny Burnaev, and Alexander Korotin.
\newblock Building the bridge of {Schr\"odinger}: A continuous entropic optimal
  transport benchmark.
\newblock In \emph{Advances in Neural Information Processing Systems (NeurIPS)
  Datasets and Benchmarks Track}, volume~36, pages 18932--18963, 2023.

\bibitem[Gushchin et~al.(2024)Gushchin, Kholkin, Burnaev, and
  Korotin]{gushchin2024lightschrodinger}
Nikita Gushchin, Sergei Kholkin, Evgeny Burnaev, and Alexander Korotin.
\newblock Light and optimal {Schr\"odinger} bridge matching.
\newblock In \emph{Proceedings of the 41st International Conference on Machine
  Learning}, volume 235 of \emph{Proceedings of Machine Learning Research},
  pages 17100--17122, 2024.

\bibitem[Hagberg et~al.(2008)Hagberg, Swart, and Schult]{hagberg2008exploring}
Aric Hagberg, Pieter~J Swart, and Daniel~A Schult.
\newblock Exploring network structure, dynamics, and function using {NetworkX}.
\newblock Technical report, Los Alamos National Laboratory (LANL), 2008.

\bibitem[Halsey et~al.(1986)Halsey, Jensen, Kadanoff, Procaccia, and
  Shraiman]{halsey1986}
Thomas~C. Halsey, Mogens~H. Jensen, Leo~P. Kadanoff, Itamar Procaccia, and
  Boris~I. Shraiman.
\newblock Fractal measures and their singularities: the characterization of
  strange sets.
\newblock \emph{Physical Review A}, 33\penalty0 (2):\penalty0 1141--1151, 1986.
\newblock \doi{10.1103/PhysRevA.33.1141}.

\bibitem[Hayashi and Watanabe(2014)]{hayashi2014information}
Masahito Hayashi and Shun Watanabe.
\newblock Information geometry approach to parameter estimation in {Markov}
  chains.
\newblock In \emph{2014 IEEE International Symposium on Information Theory},
  pages 1091--1095. IEEE, 2014.

\bibitem[Hiew et~al.(2025)Hiew, Nenna, and Pass]{hiew2025ordinary}
Joshua Zoen-Git Hiew, Luca Nenna, and Brendan Pass.
\newblock An ordinary differential equation for entropic optimal transport and
  its linearly constrained variants.
\newblock \emph{Numerische Mathematik}, 157\penalty0 (6):\penalty0 2211--2249,
  2025.
\newblock \doi{10.1007/s00211-025-01499-y}.

\bibitem[Horn and Johnson(2013)]{horn2013}
Roger~A. Horn and Charles~R. Johnson.
\newblock \emph{Matrix Analysis}.
\newblock Cambridge University Press, Cambridge, second edition, 2013.
\newblock ISBN 978-0-521-83940-2.
\newblock \doi{10.1017/CBO9781139020411}.

\bibitem[Jaynes(1957)]{jaynes1957informationc}
E.~T. Jaynes.
\newblock Information theory and statistical mechanics.
\newblock \emph{Physical Review}, 106\penalty0 (4):\penalty0 620--630, 1957.
\newblock \doi{10.1103/PhysRev.106.620}.

\bibitem[Jenkinson(2019)]{jenkinson2019ergodic}
Oliver Jenkinson.
\newblock Ergodic optimization in dynamical systems.
\newblock \emph{Ergodic Theory and Dynamical Systems}, 39\penalty0
  (10):\penalty0 2593--2618, 2019.

\bibitem[Kardaras and Robertson(2021)]{kardaras2021ergodic}
Constantinos Kardaras and Scott Robertson.
\newblock Ergodic robust maximization of asymptotic growth.
\newblock \emph{The Annals of Applied Probability}, 31\penalty0 (4):\penalty0
  1787--1819, 2021.
\newblock \doi{10.1214/20-AAP1634}.

\bibitem[Kim et~al.(2025)Kim, Kim, Moon, Kim, Woo, and Kim]{kim2024discrete}
Jun~Hyeong Kim, Seonghwan Kim, Seokhyun Moon, Hyeongwoo Kim, Jeheon Woo, and
  Woo~Youn Kim.
\newblock Discrete diffusion {Schr\"odinger} bridge matching for graph
  transformation.
\newblock In \emph{Proceedings of the International Conference on Learning
  Representations (ICLR)}, 2025.

\bibitem[Kingman(1961)]{kingman1961convexity}
J.~F.~C. Kingman.
\newblock A convexity property of positive matrices.
\newblock \emph{The Quarterly Journal of Mathematics}, 12\penalty0
  (1):\penalty0 283--284, 1961.
\newblock \doi{10.1093/qmath/12.1.283}.

\bibitem[Kivim\"aki et~al.(2014)Kivim\"aki, Shimbo, and
  Saerens]{kivimaki2014randomized}
Ilkka Kivim\"aki, Masashi Shimbo, and Marco Saerens.
\newblock Developments in the theory of randomized shortest paths with a
  comparison of graph node distances.
\newblock \emph{Physica A: Statistical Mechanics and its Applications},
  393:\penalty0 600--616, 2014.

\bibitem[Knight(2008)]{knight2008sinkhorn}
Philip~A. Knight.
\newblock The {Sinkhorn--Knopp} algorithm: Convergence and applications.
\newblock \emph{SIAM Journal on Matrix Analysis and Applications}, 30\penalty0
  (1):\penalty0 261--275, 2008.
\newblock \doi{10.1137/060659624}.

\bibitem[Knuth(1993)]{knuth1993stanford}
Donald~E. Knuth.
\newblock \emph{The Stanford {GraphBase}: a platform for combinatorial
  computing}.
\newblock ACM Press, New York, 1993.

\bibitem[L{\'e}onard(2014)]{leonard2014survey}
Christian L{\'e}onard.
\newblock A survey of the {Schr{\"o}dinger} problem and some of its connections
  with optimal transport.
\newblock \emph{Discrete \& Continuous Dynamical Systems-A}, 34\penalty0
  (4):\penalty0 1533--1574, 2014.
\newblock \doi{10.3934/dcds.2014.34.1533}.

\bibitem[Levin and Peres(2017)]{levin2017}
David~A. Levin and Yuval Peres.
\newblock \emph{Markov Chains and Mixing Times}.
\newblock American Mathematical Society, second edition, 2017.
\newblock ISBN 978-1-4704-2962-1.

\bibitem[Li et~al.(2011)Li, Yu, and Liu]{li2011linkprediction}
Rong-Hua Li, Jeffrey~Xu Yu, and Jianquan Liu.
\newblock Link prediction: the power of maximal entropy random walk.
\newblock In \emph{Proceedings of the 20th ACM International Conference on
  Information and Knowledge Management (CIKM)}, pages 1147--1156. ACM, 2011.
\newblock \doi{10.1145/2063576.2063741}.

\bibitem[Liero et~al.(2018)Liero, Mielke, and Savar\'e]{liero2018optimal}
Matthias Liero, Alexander Mielke, and Giuseppe Savar\'e.
\newblock Optimal entropy-transport problems and a new {Hellinger-Kantorovich}
  distance between positive measures.
\newblock \emph{Inventiones Mathematicae}, 211\penalty0 (3):\penalty0
  969--1117, 2018.
\newblock \doi{10.1007/s00222-017-0759-8}.

\bibitem[Lipman et~al.(2023)Lipman, Chen, Ben-Hamu, Nickel, and
  Le]{lipman2023flow}
Yaron Lipman, Ricky T.~Q. Chen, Heli Ben-Hamu, Maximilian Nickel, and Matt Le.
\newblock Flow matching for generative modeling.
\newblock In \emph{Proceedings of the International Conference on Learning
  Representations (ICLR)}, 2023.

\bibitem[Liu et~al.(2023)Liu, Vahdat, Huang, Theodorou, Nie, and
  Anandkumar]{liu2023i2sb}
Guan-Horng Liu, Arash Vahdat, De-An Huang, Evangelos~A. Theodorou, Weili Nie,
  and Anima Anandkumar.
\newblock {I$^2$SB}: Image-to-image {Schr\"odinger} bridge.
\newblock In \emph{International Conference on Machine Learning (ICML)}, 2023.

\bibitem[Luise et~al.(2019)Luise, Salzo, Pontil, and
  Ciliberto]{luise2019sinkhorn}
Giulia Luise, Saverio Salzo, Massimiliano Pontil, and Carlo Ciliberto.
\newblock Sinkhorn barycenters with free support via {Frank--Wolfe} algorithm.
\newblock In \emph{Advances in Neural Information Processing Systems}, 2019.

\bibitem[Masuda et~al.(2017)Masuda, Porter, and Lambiotte]{masuda2017random}
Naoki Masuda, Mason~A. Porter, and Renaud Lambiotte.
\newblock Random walks and diffusion on networks.
\newblock \emph{Physics Reports}, 716--717:\penalty0 1--58, 2017.
\newblock \doi{10.1016/j.physrep.2017.07.007}.

\bibitem[McConway(1981)]{mcconway1981marginalization}
Kevin~J McConway.
\newblock Marginalization and linear opinion pools.
\newblock \emph{Journal of the American Statistical Association}, 76\penalty0
  (374):\penalty0 410--414, 1981.

\bibitem[Mishra et~al.(2023)Mishra, Nussbaum, and Wilde]{mishra2023optimal}
HK~Mishra, M~Nussbaum, and MM~Wilde.
\newblock On the optimal error exponents for classical and quantum
  antidistinguishability.
\newblock \emph{arXiv preprint arXiv:2309.03723}, 2023.

\bibitem[Mohammadpour et~al.(2024)Mohammadpour, Bengio, Frejinger, and
  Bacon]{mohammadpour2024maxentgfn}
Sobhan Mohammadpour, Emmanuel Bengio, Emma Frejinger, and Pierre-Luc Bacon.
\newblock Maximum entropy {GFlowNets} with soft {Q}-learning.
\newblock In \emph{Proceedings of the 27th International Conference on
  Artificial Intelligence and Statistics}, volume 238 of \emph{Proceedings of
  Machine Learning Research}, pages 2593--2601, 2024.

\bibitem[Nagaoka(2017)]{nagaoka2017exponential}
Hiroshi Nagaoka.
\newblock The exponential family of {Markov} chains and its information
  geometry.
\newblock \emph{arXiv preprint arXiv:1701.06119}, 2017.

\bibitem[Nikeghbali and Yor(2005)]{NY05}
Ashkan Nikeghbali and Marc Yor.
\newblock A definition and some characteristic properties of pseudo-stopping
  times.
\newblock \emph{The Annals of Probability}, 33\penalty0 (5):\penalty0
  1804--1824, 2005.
\newblock \doi{10.1214/009117905000000297}.

\bibitem[Nussbaum(1986)]{nussbaum1986convexity}
R.~D. Nussbaum.
\newblock Convexity and log convexity for the spectral radius.
\newblock \emph{Linear Algebra Appl.}, 73:\penalty0 59--122, 1986.

\bibitem[Nutz and Wiesel(2022)]{nutz2022entropicb}
Marcel Nutz and Johannes Wiesel.
\newblock Entropic optimal transport: Convergence of potentials.
\newblock \emph{Probability Theory and Related Fields}, 184:\penalty0 401--424,
  2022.
\newblock \doi{10.1007/s00440-021-01096-8}.

\bibitem[Nutz and Wiesel(2023)]{nutz2023stability}
Marcel Nutz and Johannes Wiesel.
\newblock Stability of {Schr\"odinger} potentials and convergence of
  {Sinkhorn's} algorithm.
\newblock \emph{Annals of Probability}, 51\penalty0 (2):\penalty0 699--722,
  2023.
\newblock \doi{10.1214/22-AOP1611}.

\bibitem[Pantazis and Katsoulakis(2013)]{pantazis2013relative}
Yannis Pantazis and Markos~A Katsoulakis.
\newblock A relative entropy rate method for path space sensitivity analysis of
  stationary complex stochastic dynamics.
\newblock \emph{The Journal of chemical physics}, 138\penalty0 (5), 2013.

\bibitem[Parry(1964)]{parry1964intrinsicb}
William Parry.
\newblock Intrinsic {Markov} chains.
\newblock \emph{Transactions of the American Mathematical Society},
  112\penalty0 (1):\penalty0 55--66, 1964.
\newblock \doi{10.1090/s0002-9947-1964-0161372-1}.

\bibitem[Parry and Pollicott(1990)]{parry1990zeta}
William Parry and Mark Pollicott.
\newblock \emph{Zeta functions and the periodic orbit structure of hyperbolic
  dynamics}.
\newblock Number 187-188 in Ast\'erisque. Soci\'et\'e math\'ematique de France,
  1990.

\bibitem[Pathan and Pavon(2024)]{pathan2024entropy}
Aayan~Masood Pathan and Michele Pavon.
\newblock Entropy-regularized optimal transport over networks with incomplete
  marginals information.
\newblock \emph{arXiv preprint arXiv:2404.00348}, 2024.

\bibitem[Peyr{\'e} and Cuturi(2019)]{peyr2019computationalc}
Gabriel Peyr{\'e} and Marco Cuturi.
\newblock \emph{Computational Optimal Transport with Applications to Data
  Sciences}, volume~11 of \emph{Foundations and Trends in Machine Learning}.
\newblock now Publishers, 2019.
\newblock \doi{10.1561/2200000073}.

\bibitem[Pooladian and Niles-Weed(2021)]{pooladian2024entropic}
Aram-Alexandre Pooladian and Jonathan Niles-Weed.
\newblock Entropic estimation of optimal transport maps.
\newblock \emph{arXiv preprint arXiv:2109.12004}, 2021.

\bibitem[Rached et~al.(2001)Rached, Alajaji, and Campbell]{rached2001renyi}
Ziad Rached, Fady Alajaji, and L.~Lorne Campbell.
\newblock R\'enyi's divergence and entropy rates for finite alphabet {M}arkov
  sources.
\newblock \emph{IEEE Transactions on Information Theory}, 47\penalty0
  (4):\penalty0 1553--1561, 2001.
\newblock \doi{10.1109/18.923736}.

\bibitem[Raginsky(2016)]{raginsky2016strong}
Maxim Raginsky.
\newblock Strong data processing inequalities and {$\Phi$}-{S}obolev
  inequalities for discrete channels.
\newblock \emph{IEEE Transactions on Information Theory}, 62\penalty0
  (6):\penalty0 3355--3389, 2016.

\bibitem[Rigollet and Stromme(2025)]{rigollet2025sample}
Philippe Rigollet and Austin~J Stromme.
\newblock On the sample complexity of entropic optimal transport.
\newblock \emph{The Annals of Statistics}, 53\penalty0 (1):\penalty0 61--90,
  2025.

\bibitem[R\"uschendorf(1995)]{convergence1995}
Ludger R\"uschendorf.
\newblock Convergence of the iterative proportional fitting procedure.
\newblock \emph{The Annals of Statistics}, 23\penalty0 (4):\penalty0
  1160--1174, 1995.
\newblock \doi{10.1214/aos/1176324703}.

\bibitem[Shi et~al.(2023)Shi, De~Bortoli, Campbell, and
  Doucet]{shi2024diffusionb}
Yuyang Shi, Valentin De~Bortoli, Andrew Campbell, and Arnaud Doucet.
\newblock Diffusion {Schr\"odinger} bridge matching.
\newblock In \emph{Advances in Neural Information Processing Systems
  (NeurIPS)}, volume~36, pages 62183--62223, 2023.

\bibitem[Shore and Johnson(1980)]{johnson1979axiomatic}
John~E. Shore and Rodney~W. Johnson.
\newblock Axiomatic derivation of the principle of maximum entropy and the
  principle of minimum cross-entropy.
\newblock \emph{IEEE Transactions on Information Theory}, 26\penalty0
  (1):\penalty0 26--37, 1980.
\newblock \doi{10.1109/TIT.1980.1056144}.

\bibitem[{\v{S}}{\'\i}ma and Schaeffer(2005)]{sima2005npcompleteness}
Ji{\v{r}}{\'\i} {\v{S}}{\'\i}ma and Satu~Elisa Schaeffer.
\newblock On the {NP}-completeness of some graph cluster measures.
\newblock \emph{arXiv preprint arXiv:cs/0506100}, 2005.

\bibitem[Sinatra et~al.(2011)Sinatra, G\'omez-Garde\~nes, Lambiotte, Nicosia,
  and Latora]{sinatra2011}
Roberta Sinatra, Jes\'us G\'omez-Garde\~nes, Renaud Lambiotte, Vincenzo
  Nicosia, and Vito Latora.
\newblock Maximal-entropy random walks in complex networks with limited
  information.
\newblock \emph{Physical Review E}, 83\penalty0 (3):\penalty0 030103(R), 2011.
\newblock \doi{10.1103/physreve.83.030103}.

\bibitem[Sion(1958)]{sion1958general}
Maurice Sion.
\newblock On general minimax theorems.
\newblock \emph{Pacific Journal of Mathematics}, 8\penalty0 (1):\penalty0
  171--176, 1958.
\newblock \doi{10.2140/pjm.1958.8.171}.

\bibitem[Theodoropoulos et~al.(2026)Theodoropoulos, Nam, Theodorou, and
  Choi]{theodoropoulos2026generalizedschrodingergraphs}
Panagiotis Theodoropoulos, Juno Nam, Evangelos Theodorou, and Jaemoo Choi.
\newblock Generalized {Schr\"odinger} bridge on graphs.
\newblock \emph{arXiv preprint arXiv:2602.04675}, 2026.

\bibitem[Todorov(2006)]{todorov2006linearly}
Emanuel Todorov.
\newblock Linearly-solvable {Markov} decision problems.
\newblock In \emph{Advances in Neural Information Processing Systems},
  volume~19, 2006.

\bibitem[Tong et~al.(2024)Tong, Fatras, Malkin, Huguet, Zhang, Rector-Brooks,
  Wolf, and Bengio]{tong2024improving}
Alexander Tong, Kilian Fatras, Nikolay Malkin, Guillaume Huguet, Yanlei Zhang,
  Jarrid Rector-Brooks, Guy Wolf, and Yoshua Bengio.
\newblock Improving and generalizing flow-based generative models with
  minibatch optimal transport.
\newblock \emph{Transactions on Machine Learning Research}, 2024.

\bibitem[Varopoulos(1985)]{varopoulos1985long}
Nicholas~Th. Varopoulos.
\newblock Long range estimates for {Markov} chains.
\newblock \emph{Bull. Sci. Math. (2)}, 109\penalty0 (3):\penalty0 225--252,
  1985.

\bibitem[Wolfer and Watanabe(2021)]{wolfer2021information}
Geoffrey Wolfer and Shun Watanabe.
\newblock Information geometry of reversible {Markov} chains.
\newblock \emph{Information Geometry}, 4\penalty0 (2):\penalty0 393--433, 2021.

\bibitem[Xu et~al.(2019)Xu, Hu, Leskovec, and Jegelka]{xu2019gin}
Keyulu Xu, Weihua Hu, Jure Leskovec, and Stefanie Jegelka.
\newblock How powerful are graph neural networks?
\newblock In \emph{International Conference on Learning Representations
  (ICLR)}, 2019.

\bibitem[Zachary(1977)]{zachary1977information}
Wayne~W. Zachary.
\newblock An information flow model for conflict and fission in small groups.
\newblock \emph{Journal of Anthropological Research}, 33\penalty0 (4):\penalty0
  452--473, 1977.
\newblock \doi{10.1086/jar.33.4.3629752}.

\end{thebibliography}

\end{document}